\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,enumitem,microtype}
\usepackage[obeyspaces,spaces,hyphens]{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A frequency bound of 0.3888 for union-closed families}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{estimate}{Estimate}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\F}{\mathcal F}
\newcommand{\E}{\mathbb E}
\newcommand{\Law}{\mathcal L}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TC}{\operatorname{TC}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\KLb}{d_{\mathrm B}}
\newcommand{\Avg}{\overline{\sum}}
\DeclareRobustCommand{\code}[1]{\nolinkurl{#1}}
\makeatletter
\newcommand{\rec}[1]{\textup{[\hyperlink{rec:#1}{S\@ifundefined{recno@#1}{??}{\csname recno@#1\endcsname}}]}}
\newcommand{\recdef}[2]{\expandafter\gdef\csname recno@#1\endcsname{#2}}
\makeatother
\newcommand{\recordnote}[1]{\par\noindent{\footnotesize Record \texttt{#1} of the ancillary dataset.}\par\smallskip}
\newenvironment{computation}{\par\smallskip\noindent\textit{Computation.}\ \ignorespaces}{\par\smallskip}

\title{A frequency bound of $0.3888$ for union-closed families}

\author{
Yaoran Yang\\
\small School of Mathematics, Sichuan University\\
\small Chengdu, China
\and
Yutong Zhang\\
\small School of Mathematics, Sichuan University\\
\small Chengdu, China
}
\recdef{197e50a5e76a59c0}{1}
\recdef{3af70b561935669b}{2}
\recdef{e5ab67859117e4ab}{3}
\recdef{9fbf034490260c4d}{4}
\recdef{94ac32dd4d325635}{5}
\recdef{9cf2ef61bccf261d}{6}
\recdef{96ddf1f74717d7f7}{7}
\recdef{65788b31efa44571}{8}
\recdef{c21ce954db3834f5}{9}
\recdef{3cebc45c19022ec0}{10}
\recdef{37879e3cd2c812d6}{11}
\recdef{57c347e0d7243c88}{12}
\recdef{76100a9c505644df}{13}
\recdef{49a8652993727c8f}{14}
\recdef{7c9abda048a8f406}{15}
\recdef{90d4abc9c62df523}{16}
\recdef{5d445cdfc89fc606}{17}
\recdef{c7f54d39f52fc926}{18}
\recdef{a1e6651d3d0763bd}{19}
\recdef{5b56a02ef4cb5c21}{20}
\recdef{4342b4591f820d89}{21}
\recdef{adc8acd7e3660a36}{22}
\recdef{33e24e5cc16469b3}{23}
\recdef{19c769c5a02dd719}{24}
\recdef{ce83d723af6ef425}{25}
\recdef{551e6481e090b404}{26}
\recdef{384a04efca96a307}{27}
\recdef{a063ba0d0b14cc2f}{28}
\recdef{242106edc16e98a7}{29}
\recdef{b615ad847f75685c}{30}
\recdef{b218523cf7f889a8}{31}
\recdef{9b347c5eb991cf24}{32}
\recdef{e4e43983b8c9eca6}{33}
\recdef{d2c6346d3e14dfbc}{34}
\recdef{90adf00be8c4e207}{35}
\recdef{f2728246056eebff}{36}
\recdef{b2047026324a8951}{37}
\recdef{3ae47d8df89ebab1}{38}
\recdef{ef9395c4a47ae9eb}{39}
\recdef{e4e3eeea57013edc}{40}

\begin{document}
\maketitle

\begin{abstract}
Let $\F$ be a finite union-closed family of finite sets with nonempty union.
We prove that some element belongs to strictly more than $0.38880|\F|$
members of $\F$. The proof uses the entropy method of Gilmer. We combine
three sampling experiments on the family: the union of two independent
members; the union of two members that are conditionally independent given
their common restriction to a random set of elements; and unions of one
member from each of two or three pairs of members, the pairs being resampled
conditionally on a common record of an independent pair (for each element of a
retained part of the ground set, the number of members of the pair that
contain it, and the union of the pair on the remaining elements). The
entropies of these experiments are related by an exact signed identity. The
retained part of the ground set is obtained by deleting elements one at a
time, according to their conditional entropy given the elements that remain
and to a second test on the conditional probability that the element is
absent; this reduces the last local estimate to a narrow range of one
parameter fitted to the law of that conditional probability. The
proof is computer-assisted: the terms of the identity are bounded by
analytic reductions that end in finitely many certified numerical
comparisons, carried out with directed interval arithmetic. These
comparisons, their inputs and the source code accompany the paper in
the \code{anc/} directory of the source ZIP (Appendix~\ref{app:replay}).

\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:c1-intro}

A family $\F$ of sets is \emph{union-closed} if $A\cup B\in\F$ whenever
$A,B\in\F$. The union-closed sets conjecture, posed by Frankl in 1979,
asserts that for every finite union-closed family of finite sets with
nonempty union, some element lies in at least half of the members of the
family.

Gilmer \cite{gilmer} proved the first constant bound: by an entropy argument,
some element lies in at least a proportion $0.01$ of the members. This bound
was sharpened to $(3-\sqrt5)/2\approx0.38197$ by Alweiss, Huang and Sellke
\cite{ahs}, Chase and Lovett \cite{chaselovett}, Sawin \cite{sawin} and
Pebody \cite{pebody}. Sawin \cite{sawin} observed that the bound can be
pushed slightly further, and Yu \cite{yu} obtained approximately $0.38234$
along these lines. Liu \cite{liu} obtained approximately $0.38271$ under
numerically verified hypotheses.

The purpose of this paper is to prove the following bound.

\begin{theorem}\label{thm:main}
Let $\F$ be a finite union-closed family of finite sets with nonempty union.
Then some element belongs to strictly more than $0.38880\,|\F|$ members of
$\F$.
\end{theorem}

The proof is computer-assisted. The argument reduces the theorem to three
estimates (Estimates~\ref{cond:ext}, \ref{cond:outer} and \ref{cond:bands}),
each of which is proved by an analytic reduction to finitely many numerical
comparisons. These comparisons are verified with directed interval
arithmetic. The comparisons, their inputs and the source code are in the
\code{anc/} directory of the source ZIP, described in Appendix~\ref{app:replay}.
Run the calculation commands in this paper from that directory.

\subsection{Outline of the proof}\label{sec:c1-outline}

Gilmer's entropy method begins with the observation that the union of two
random members of a union-closed family $\F$ with $N$ members has entropy at
most $\ln N$ \cite{gilmer}. We use that observation with several sampling
rules and retain their exact cross entropies. We argue by contradiction and
assume that every element lies in at most $0.38880N$ members.

\emph{Set-up and parameters} (Section~\ref{sec:c1-setup}). We fix the
numerical parameters of the proof and the constant $C_0$ that will carry the
final contradiction.

\emph{Deletion} (Section~\ref{sec:deletion}). A two-pass deletion procedure
splits the ground set into a retained set $V$ and an exterior $E$. The first
pass begins by deleting the set $D_*$ of all sites outside a set $P$ of
representatives of the maximal incidence classes
(Definition~\ref{def:c1-deletion}); it then deletes sites whose conditional
entropy given the remaining sites is at most $0.295$. The second pass deletes
sites according to an entropy threshold $0.350$ and a feature test. The
sites are then read as follows: $V$ first (in the random order of
Section~\ref{sec:experiments}), then $E$ in reverse deletion order. The
deletion guarantees the bounds \eqref{eq:feature} at every read within $V$.
Lemma~\ref{lem:fit} is a product fit for independent omission forecasts; it
is used in Lemma~\ref{lem:c1-nonempty} to show that $V$ is nonempty.

\emph{Three sampling experiments} (Section~\ref{sec:experiments}). The
sites of $V$ are read in a uniformly random order given by independent
priorities, and a read is early or late according to its priority. We
consider three unions of random members: the independent union $Z=X\cup Y$;
the union $W$ of two completions of a common trace on the early sites; and,
for $j=2,3$, the pooled union of $j$ returns drawn conditionally on the
receipt $R=(K,Z_E)$. The cross entropy of each resulting word on $V$ against
the law of $X_V$ is given exactly by a logarithmic fibre count.

\emph{The exact signed identity} (Section~\ref{sec:identity}). We expand
the three experiments along the reading order by chain rules. The result is
Proposition~\ref{prop:balance}: the exact identity \eqref{eq:unpaired}, in
which the constant $C_0n$, an exterior term $\mathcal X_E^*$, and a sum of
site terms over $V$ add up to zero. The individual terms may have either
sign.

\emph{Pairing} (Section~\ref{sec:pair}). The priorities are realized by a
coupling in which each site has an early and a late evaluation at a common
public record. A change of reference law gives the identity
\eqref{eq:paired-kl}. Combining it with \eqref{eq:unpaired} we obtain the
exact paired identity \eqref{eq:paired},
\[
 0=(C_0-\theta\epsilon-rd)n+\mathcal X_E^*+r\sum_{i\in V}\E P_i^{\rm pair},
\]
in which the constant $C_0-\theta\epsilon-rd$ is strictly positive.

\emph{The three certified estimates} (Section~\ref{sec:signs}).
Estimate~\ref{cond:ext} asserts that $\mathcal X_E^*\ge0$.
Estimate~\ref{cond:outer} asserts that the early contribution $E_i^A$ is
nonnegative and that the paired score $P_i^{\rm pair}$ is nonnegative
outside a bounded range of the mean $m$ and of the fitted rate $q$ of the
late omission forecast. Estimate~\ref{cond:bands} covers the
remaining range by three local comparisons; in the last of these the feature
bound in \eqref{eq:feature} is used. With these three estimates the right
side of \eqref{eq:paired} is strictly positive, which is a contradiction and
proves Theorem~\ref{thm:main}.

\emph{Analytic lemmas} (Section~\ref{sec:analytic}). We collect the
analytic parts of the three estimates: a bound for the orientation term
$\mathcal K_j$ of the exterior term $\mathcal X_E^*$
(Lemma~\ref{lem:held}); the contribution of dominated
exterior sites; the relation between $\mathcal X_E^*$ and the quantity
evaluated in the exterior certificate; a uniform estimate for the early
contribution (Lemma~\ref{lem:stop}); the separation of the count term
(Lemma~\ref{lem:countreserve}); a rank shift and a bound for the common cell
(Lemma~\ref{lem:common}); and the finite-support reduction used in the last
interval of Estimate~\ref{cond:bands}. Appendix~\ref{app:log} contains the
elementary rational bounds for logarithms that are used in the main text.

\emph{Details} (Appendix~\ref{app:details}). This appendix contains the
proofs of the three estimates. The sign of $\mathcal X_E^*$ follows from
Proposition~\ref{prop:c2-certext} and Corollary~\ref{cor:c2-extsign}, whose
inputs are proved in
Appendices~\ref{app:full-exterior}--\ref{app:exterior-reassembly}; the
reduction of Estimate~\ref{cond:outer} is proved in
Appendix~\ref{app:outer-domain}, and the three local comparisons of Estimate~\ref{cond:bands} in
Appendices~\ref{app:lower-bands}, \ref{app:adjacent-bands} and
\ref{app:last-band}, respectively. The other subsections of Appendix~\ref{app:details}
contain intermediate statements used in these proofs.

\emph{Computations} (Appendix~\ref{app:replay}). This appendix describes
the ancillary files and explains how the certified numerical comparisons
can be run again.

\subsection{Notation and conventions}\label{sec:c1-notation}

Throughout, $\F$ is a finite family of distinct finite sets which is closed
under unions. The elements of $\F$ are called \emph{members}, and the
elements of the ground set $\bigcup\F$ are called \emph{sites}.

All logarithms are natural, and entropies are expressed in nats. The binary
entropy is
\[
 h(x)=-x\ln x-(1-x)\ln(1-x),
\]
with continuous endpoint values. We write $H$ and $I$ for entropy and mutual
information, $D$ for relative entropy, $\KLb(p\Vert q)$ for Bernoulli
relative entropy, and $x_+=\max(x,0)$. A conditional divergence is averaged
over its conditioning law. We write $\Law(\cdot)$ for the law of a random
variable, $\E$ and $\Var$ for expectation and variance, and $\ind$ for an
indicator.

Every terminating decimal denotes an exact rational number.

A word on a set of sites $A$ is an element of $\{0,1\}^A$; a set $F$ is
identified with its indicator word, and $F_A$ denotes its subword on $A$.

\section{Set-up and parameters}\label{sec:c1-setup}

Let $\F$ be a finite family of distinct finite sets, closed under unions,
with $U=\bigcup\F\ne\varnothing$ and $N=|\F|$. We show that some $i\in U$
occurs in strictly more than $0.38880N$ members.

Write $X,Y$ for independent uniform members, $Z=X\cup Y$, and
$X_i=\ind_{\{i\in X\}}$. For a set of sites $A$, $X_A$ denotes the subword
on $A$.

Assume $N\ge2$ and $\Pr(X_i=1)\le 0.38880$ for every $i$. This assumption
is in force in Sections~\ref{sec:c1-setup}--\ref{sec:analytic} and in the
appendices; the contradiction is reached at the end of
Section~\ref{sec:signs}. Set
\begin{gather*}
 s=0.61120,\quad \gamma=2s-1,\quad T=9.55,\quad L=T\gamma,\\
 \theta=\frac{1/2-s^2}{s-s^2}-0.014,\quad r=1-\theta,\\
 a_j=2^{-j},\quad w_2=0.03,\quad w_3=0.97,\quad A_j=h(a_j)/\ln2,\\
 \bar a=\sum_{j=2}^3 w_ja_j,\quad A=\sum_{j=2}^3 w_j A_j,\quad
 \nu=\frac{1-(1-\bar a)(1+\gamma)}{\gamma},\quad
 \sigma=\frac{\bar a(1-\gamma)}{\gamma},\quad B=T+\nu,\\
 d_0=h(s^2)-h(s),\quad \mu_\theta=\theta s+rs^2,\quad
 k=h'(s^2)-h'(\mu_\theta),\\
 f(m)=\sum_{j=2}^3w_j h(m^2+2a_jm(1-m))-h(m),\\
 C_0=f(s)+\nu d_0+T\{d_0+\gamma[h(\mu_\theta)-h(s)]\}.
\end{gather*}
In particular $B=257363/27800$. Throughout, $m_i=\Pr(X_i=0)\ge s$.

\section{Deletion and fitted omission laws}\label{sec:deletion}

\subsection{Omission forecasts and the deletion procedure}
\label{sec:c1-deletion-procedure}

\begin{definition}[Omission forecast, entropy moment, feature]
\label{def:c1-forecast}
For a set of sites $A$ and a site $i\notin A$, the \emph{omission forecast}
of $i$ on $A$ is
\[
 Q_i(A)=\Pr(X_i=0\mid X_A),
\]
a random variable under the uniform law on $\F$. Define
\[
 \chi(x)=h(0.91x)/0.91-h(x)+x\ln(0.91),\qquad
 e_i(A)=\E h(Q_i(A)),\qquad \psi_i(A)=\frac{\E\chi(Q_i(A))}{m_i}.
\]
We call $e_i(A)$ the \emph{entropy moment} and $\psi_i(A)$ the
\emph{feature} of $i$ on $A$. Thus $e_i(A)=H(X_i\mid X_A)$. The
\emph{incidence} of a site $i$ is $\{F\in\F:i\in F\}$. The sites with a
given incidence form an \emph{incidence class}; an incidence class is
\emph{maximal} (or inclusion-maximal) if its incidence is not properly
contained in the incidence of another site.
\end{definition}

\begin{definition}[Two-pass deletion and reading order]
\label{def:c1-deletion}
Sites are deleted one at a time from a current set of sites $D$, which is
initially $U$. When a site $i\in D$ is considered for deletion, the
quantities $e_i(A)$ and $\psi_i(A)$ are evaluated at $A=D\setminus\{i\}$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{First pass.} Let $P$ contain one representative of each
maximal incidence class. Start by deleting $D_*=U\setminus P$.
Then exhaust deletions with $e_i(A)\le 0.295$.
\item \emph{Second pass.} After the first pass, exhaust deletions with
$e_i(A)\le 0.350$ and $\psi_i(A)>0.158$.
\item \emph{Retained set and exterior.} Write $V$ for the retained sites and
$E$ for the others. We call $V$ the \emph{retained set} and $E$ the
\emph{exterior}.
\item \emph{Reading order.} Read $V$ first, then $E$ in reverse deletion
order. At the read of a site $i$, its \emph{predecessor set}, the set of
sites read before $i$, is denoted by $P_i$. The exterior reads use exactly
the conditioning sets of the corresponding deletions.
\end{enumerate}
\end{definition}

The initial deletion of $D_*$ in step~(1) is admissible in the first pass:
if the incidence of $i$ is contained in that of a retained site $j$, then
\[
 H(X_i\mid X_j)\le\Pr(X_j=1)\ln2<0.295 .
\]
The order of the reads within $V$ is chosen in
Section~\ref{sec:experiments}.

\begin{lemma}[Entropy floor and feature bound on the retained set]
\label{lem:c1-feature}
The function $\chi$ is convex. For every $i\in V$ and every predecessor set
$P_i\subseteq V\setminus\{i\}$,
\begin{equation}\label{eq:feature}
 e_i(P_i)>0.295,\qquad e_i(P_i)\le 0.350\ \Longrightarrow\ \psi_i(P_i)\le 0.158 .
\end{equation}
\end{lemma}
\begin{proof}
The function $\chi$ is convex, since
$\chi''(x)/[-h''(x)]=0.09x/(1-0.91x)$ on $(0,1)$. If $A\subseteq D$, the
forecast on $A$ is the conditional expectation of the forecast on $D$. Thus
the entropy moment decreases and the feature increases as more sites are
supplied.

The first inequality in \eqref{eq:feature} uses the first pass. For the
implication, the full final complement $V\setminus\{i\}$ has entropy moment
at most $e_i(P_i)$, and hence its feature is at most $0.158$ by the second
pass. The conditional Jensen inequality passes that upper bound to $P_i$.
\end{proof}

\subsection{The independent product fit}\label{sec:c1-fit}

Throughout the paper we write
\[
 A_0(x)=h(x)/x\qquad(0<x\le1).
\]

\begin{lemma}[Independent product fit]\label{lem:fit}
Let $Q,Q'$ be independent draws from a finitely supported law on $[0,1]$
with mean $m>0$ and entropy moment $e=\E h(Q)$, and let $q\in(0,1]$ solve
$A_0(q)=e/m$. Then $q\ge m$ and
\[
 \E h(QQ')\ge m^2 A_0(q^2).
\]
Consequently, if $m\ge s$ and $0<e\le 0.350$, then $\E h(QQ')>e$.
\end{lemma}
\begin{proof}
\emph{Step 1: existence of $q$ and the bound $q\ge m$.}
The derivative $A_0'(x)=\ln(1-x)/x^2$ yields existence and uniqueness of
$q$. The Jensen inequality gives $e\le h(m)$, whence $q\ge m$.

\medskip\noindent\emph{Step 2: the product inequality.}
For $0<y<1$ the function $a\mapsto A_0(yA_0^{-1}(a))$ is convex, as in
Pebody's product fit \cite{pebody}. We give the direct argument. At
$a=A_0(x)$ its derivative is
\[
 \frac{\ln(1-xy)}{y\ln(1-x)} .
\]
Apart from the factor $1/y$, this is the mean of $y^k$ in the probability
distribution proportional to $x^k/k$, $k\ge1$. Its derivative in $x$ is the
covariance of $k$ with $y^k$, divided by $x$, and is nonpositive. Since
$A_0$ decreases, the derivative is nondecreasing in $a$. The case $y=1$ is
affine. Let $\mu$ denote the law of $Q$. Under the size-biased law
$x\,d\mu(x)/m$ the mean of $A_0$ is $e/m$. Successive applications of the
Jensen inequality in the two size-biased variables give the result.

\medskip\noindent\emph{Step 3: the strict comparison.}
Write $R(x)=A_0(x^2)/A_0(x)$. We show that $R$ increases on $[0.8,1)$. For
\[
 u=1-x,\qquad \ell=-\ln x,\qquad J=-\ln u,\qquad J_2=J-\ln(1+x),
 \qquad K=\ln(1+x)-uJ,
\]
the sign of $R'(x)$ is the sign of
\[
 2\ell K-u^2JJ_2/x.
\]
Here $K$ increases on $[0.8,1)$, and
$2xK\ge(8/5)[\ln(9/5)-\ln(5)/5]>0.42$. With $c=\ln(9/5)$,
\[
 uJJ_2\le \exp(-J)(J-c/2)^2\le 4\exp(-2)/\sqrt{9/5}<9/22<0.42 .
\]
The last strict bound uses $\exp(2)>22/3$ and $\sqrt{9/5}>4/3$. Since
$\ell\ge u$, this proves the sign. The two inequalities
\[
 sA_0(0.82)>0.350\qquad\text{and}\qquad s\,h(0.82^2)>0.82\,h(0.82)
\]
follow from the rational logarithm bounds in Appendix~\ref{app:log}. They
give $q>0.82$ and $\E h(QQ')/e\ge m R(q)>1$.
\end{proof}

The letters $R$, $u$, $\ell$, $J$, $J_2$, $K$ and $c$ in the preceding proof
are local to that proof.

\subsection{The retained set is nonempty}\label{sec:c1-nonempty}

For every site $i$ put
\[
 e_i=\E h(Q_i(P_i)),\qquad u_i=\E h\big(Q_i(P_i)Q'_i(P_i)\big),
\]
with the prime evaluated on $Y$, that is,
$Q'_i(P_i)=\Pr(Y_i=0\mid Y_{P_i})$.

\begin{lemma}\label{lem:c1-nonempty}
The retained set is nonempty: $n=|V|>0$.
\end{lemma}
\begin{proof}
If $V$ were empty, the exterior order would give $\sum_i e_i=\ln N>0$.
Conditioning the union chain on the two full predecessor histories and
using Lemma~\ref{lem:fit} at each positive-entropy read (every exterior read
has $e_i\le 0.350$ by Definition~\ref{def:c1-deletion}, and $m_i\ge s$)
would give
\[
 H(Z)\ge\sum_i u_i>\ln N ;
\]
at a zero-entropy read $u_i=0$. This is impossible, since $Z$ is a member of
$\F$ and so $H(Z)\le\ln N$. Thus $n=|V|>0$.
\end{proof}

\section{Three ways of sampling unions}\label{sec:experiments}

\subsection{Priorities, early and late reads}\label{sec:c1-priorities}

Assign independent uniform priorities $\Pi_i$ in $[0,1]$ to the sites of $V$
and read $V$ in increasing order of priority. A bar over a sum, as in
$\Avg_{i\in V}$, averages over the priorities. Put
\[
 M_i=\ind_{\{\Pi_i\le\theta\}},\qquad C=\{i:M_i=1\}.
\]
A read in $C$ is \emph{early}. A read in $V\setminus C$ is \emph{late}. We
call $M=(M_i)_{i\in V}$ the \emph{mask} and $C$ the \emph{cut}; ``at a fixed
cut'' means at a fixed value of the mask. The symbol $\Avg_{M_i=0}$ denotes
the average over the priorities of the sum over the late sites only.

A word on $V$ is called a \emph{high word}; a \emph{supported word on
$V$} is a word in the support of $X_V$. Let
\[
 G=Z_V,\qquad K=X_V+Y_V,\qquad R=(K,Z_E).
\]
Here $K$ is the vector of presence counts in $\{0,1,2\}^V$. We call
$R$ the \emph{receipt}.

The first experiment is the independent union $Z=X\cup Y$ of
Section~\ref{sec:c1-setup}. The other two are as follows.

\subsection{The common trace}\label{sec:c1-common-trace}

Draw the \emph{common trace} $X_C$ with the law that it has when $X$ is a
uniform member, and draw two independent \emph{completions} of that trace on
$V$. Here a completion of a trace $x_C$ is a word on $V$ drawn from the
conditional law of $X_V$ given $X_C=x_C$; the two completions are conditionally
independent given the trace. Each completion is then extended through $E$,
site by site in the exterior order of Definition~\ref{def:c1-deletion}. At
each site $i\in E$ the two new bits may be drawn jointly in any way such
that the bit of each extended completion has the conditional law of $X_i$
given that completion's preceding word. The two extended completions are
called the \emph{arms}. Each arm is a member of $\F$, and their union $W$
belongs to $\F$ and has $W_C=X_C$. The bits $W_i=X_i$, $i\in C$, are called
the \emph{copied bits}, and an event $\{X_C=x_C\}$ is called a \emph{common
cell}.

The calculation below depends only on the conditional law of the high word
$W_V$, so the choice of the extension through $E$ has no effect on it.

\subsection{Returns at the full receipt}\label{sec:c1-returns}

For $j=2,3$, draw $j$ ordered pairs $(X^{b},Y^{b})$, $1\le b\le j$, that
are conditionally independent given $R$, each with the conditional law of
$(X,Y)$ given $R$. Each such pair
is called a \emph{return}, and $X^b$, $Y^b$ are its two \emph{arms}. Use the
high word
\[
 U_j=\Big(\bigcup_{b=1}^j X^{b}\Big)_V ,
\]
which we call the \emph{$j$-pool}. This is a supported word on $V$.

Exchanging the two arms of any return preserves the conditional law. Thus
the omission probability of $U_{j,i}$ given the full receipt is $1$, $a_j$,
$0$ at $K_i=0,1,2$, respectively. The same holds given $K$.

\subsection{Cross entropies and fibre counts}\label{sec:c1-fibres}

For a supported word $v$ on $V$, the \emph{fibre} over $v$ is
$\F_{V,v}=\{F\in\F:F_V=v\}$. Let $P_X=\Law(X_V)$ and write
\[
 C_W=\E\ln|\F_{V,W_V}|,\qquad C_j=\E\ln|\F_{V,U_j}|,
 \qquad H_E=\sum_{i\in E} e_i,\qquad L_E=\sum_{i\in E}u_i.
\]
If $A'$ is a random supported word on $V$, then the cross entropy of $A'$
against $P_X$ is exactly $\ln N-\E\ln|\F_{V,A'}|$. In particular,
$\ln N-C_W$ and $\ln N-C_j$ are the cross entropies of $W_V$ and of $U_j$
against $P_X$; the terms $C_W$ and $C_j$ are expected logarithms of fibre
sizes, that is, of numbers of distinct members of $\F$.

\section{The signed entropy identity}\label{sec:identity}

In this section we define the terms of the exact identity and prove it
(Proposition~\ref{prop:balance}). Here and in
Sections~\ref{sec:pair}--\ref{sec:analytic}, the subscript ${<i}$ restricts
a high word to the predecessors of $i$ within $V$ at the read under
consideration.

\subsection{Site terms}\label{sec:c1-site-terms}

At each fixed read order, write
\[
 Q_i=Q_i(P_i),\qquad Q'_i=\Pr(Y_i=0\mid Y_{P_i}).
\]
For $i\in V$, define
\begin{gather*}
 t_i=h(m_i)-e_i,\qquad S_i=u_i-e_i-d_0,\qquad O_i=h(m_i^2)-u_i,\\
 g_i=H(G_i\mid K_{<i})-u_i,\qquad \alpha_i=I(K_i;K_{<i}\mid G_i),\\
 \mathcal R_i=\E\KLb\big(\E[Q_iQ'_i\mid K_{<i}]\Vert Q_i(P_i)(Z_{P_i})\big),
 \qquad D_{j,i}=I(U_{j,i};K_{<i}).
\end{gather*}
Here $Q_i(P_i)(z)$ means the omission forecast $Q_i(P_i)$ under the uniform
law on $\F$, evaluated at $X_{P_i}=z$. The union $Z$ is a member of $\F$, so
this forecast is evaluated on the support of $X_{P_i}$.

\subsection{Common-trace terms}\label{sec:c1-common-terms}

At a late read set
\[
 m_i^C=\E[Q_i\mid X_C],\qquad v_i^C=\Var(m_i^C),
\]
and let $u_i^C$ be the mean of $h(QQ')$ when $Q,Q'$ are drawn independently
from the same $X_C$-conditional omission law, then averaged over $X_C$. Put
\[
 g_i^W=H(W_i\mid W_{<i},\Pi)-u_i^C
\]
at the fixed priorities, and $g_i^W=0$ on early reads. This is nonnegative
because the two completion histories refine the joined history. We use
\begin{align*}
 R_\theta(m,y)&=h(\theta m+ry)-\theta h(m)-rh(y),\\
 R_\theta(m)&=R_\theta(m,m^2),\\
 J_\theta(m,v)&=R_\theta(m,m^2+v)-R_\theta(m,m^2)+rkv,\\
 B_i&= S_i+\gamma[R_\theta(m_i)-R_\theta(s)]
       +\ind_{\{M_i=0\}}\gamma(u_i^C-kv_i^C-e_i-d_0),\\
 \Delta_i&=TB_i+(1-2A)t_i+\nu S_i+f(m_i)-f(s)\\
 &\quad -\sum_j w_jD_{j,i}+AO_i+A\alpha_i+(B-A)g_i .
\end{align*}
We call $J_\theta$ the \emph{rank term}. The common-cell term in $B_i$, that is, the term carrying the factor
$\ind_{\{M_i=0\}}$, is absent on an early read.

\subsection{Pool terms}\label{sec:c1-pool-terms}

The \emph{pooled receiving term} for the $j$-pool is
\begin{align*}
 P_{j,i}={}&\E\KLb\big(\Pr(U_{j,i}=0\mid K_{<i},U_{j,<i})
                    \Vert Q_i(P_i)(U_{j,<i})\big)\\
 &+I(K_i;U_{j,<i}\mid K_{<i},U_{j,i}).
\end{align*}
We call $\mathcal R_i$ the \emph{independent receiving term} and $g_i^W$,
together with the divergence $D_i^\sigma$ introduced in
Section~\ref{sec:c1-reference-law}, the \emph{common receiving term}; thus
$\mathcal R_i$, $g_i^W+D_i^\sigma$ and $P_{j,i}$ are the independent, common
and pooled receiving terms.

For a high word $A'$ define
\[
 \TC(A'\mid S)=\sum_i H(A'_i\mid S)-H(A'\mid S),
\]
with the same formula without $S$ for the unconditional total correlation.
Define the following exact, possibly signed term:
\[
 \mathcal K_j=A_j\big(2\TC(X_V)-\TC(K)\big)-\TC(U_j\mid K).
\]

\subsection{Exterior terms}\label{sec:c1-exterior-terms}

The exterior term $\mathcal X_E^*$ is defined entirely in terms of the
experiments of Section~\ref{sec:experiments}. Put
\begin{gather*}
 \mathcal D_E=\sum_{i\in E}(2m_i e_i-u_i),\qquad Q_E=2\sum_{i\in E}(m_i-s)e_i,\\
 \mathcal A_E=\mathcal D_E-Q_E=(1+\gamma)H_E-L_E,\\
 \lambda=H(Z_E\mid K)-L_E,\qquad I_0=I(K;Z_E\mid G),\\
 \Xi_E=\ln N-H(Z)-D(\Law(G)\Vert P_X),
\end{gather*}
and
\begin{align*}
 \mathcal X_E^*={}&LC_W-(T+\sigma)\mathcal A_E+\bar a Q_E+B(\lambda+\Xi_E+I_0)\\
 &+\sum_jw_j[C_j-(1-a_j)L_E-a_j\mathcal D_E+\mathcal K_j].
\end{align*}
We call $\lambda$ the \emph{receipt reserve}. The extension through $E$ in
the common-trace experiment does not enter these definitions. One can use it
to bound $C_W$ from below by a chain of conditional entropies over the
exterior: given $W_V=v$, the union $W$ is a member of the fibre $\F_{V,v}$,
so that $H(W_E\mid W_V)\le C_W$.

\subsection{The exact balance}\label{sec:c1-balance}

\begin{proposition}[Exact balance before pairing]\label{prop:balance}
Put $\bar v_i=\E[v_i^C\mid M_i=0]$ and
$\mathcal M=I(M;W_V)-\sum_i I(M_i;W_i)$. Then
\begin{align}
0={}&C_0 n+\mathcal X_E^*+\Avg_{i\in V}\Big[\Delta_i+B\mathcal R_i+Lg_i^W+\sum_jw_jP_{j,i}\Big]\notag\\
 &+L\left[D(\Law(W_V)\Vert P_X)+\mathcal M+\sum_i J_\theta(m_i,\bar v_i)\right].\label{eq:unpaired}
\end{align}
\end{proposition}
\begin{proof}
\emph{Step 1: two chain rules for the independent union.}
Set $\ell=\ln N-L_E-\Avg_{i\in V}u_i$ and $g^G=H(G)-\Avg_{i\in V}u_i$. Two
chain rules give
\begin{equation}\label{eq:chain-ell}
 \ell=\lambda+\Xi_E+D(\Law(G)\Vert P_X)+I_0+g^G,
 \qquad
 \gamma H_E=\mathcal A_E-\ell-\Avg_{i\in V} S_i-d_0n .
\end{equation}
For the first, use $H(Z)=H(G)+H(Z_E\mid K)+I_0$. For the second, use
$\ln N=H_E+\Avg_{i\in V} e_i$. The Bernoulli divergence chain splits at
$\E[Q_iQ'_i\mid G_{<i}]$. In consequence,
\begin{equation}\label{eq:ind-kl}
 \Avg_{i\in V}\mathcal R_i=D(\Law(G)\Vert P_X)+g^G-\Avg_{i\in V}g_i .
\end{equation}

\medskip\noindent\emph{Step 2: the common word.}
To account for the common word, subtract its cross entropy from $\ln N$ and
use the chain rule conditional on the priorities and the common trace. The
early part of $W_V$ is exactly $X_C$. This gives
\begin{equation}\label{eq:common}
 H_E-C_W=D(\Law(W_V)\Vert P_X)+I(W_V;M)
     +\Avg_{M_i=0}(u_i^C+g_i^W-e_i).
\end{equation}
Indeed, the unconditional cross entropy is $\ln N-C_W$ and equals the
divergence plus $H(W_V)$. The law of the high word $W_V$ given the
priorities depends only on the mask. At a fixed mask the word of its copied
bits has the law of $X_C$, and the conditional entropy of the rest is the sum of the
late joined-bit entropies. Subtracting the identical chain for $X_V$ proves
\eqref{eq:common}.

The omission marginals of $W_i$ conditional on $M_i=1$ and on $M_i=0$ are
$m_i$ and $m_i^2+\bar v_i$, respectively. Hence
\[
 I(W_V;M)=\mathcal M+\sum_i R_\theta(m_i,m_i^2+\bar v_i).
\]
Insert this into \eqref{eq:common}. Using
$R_\theta(s)+rd_0=h(\mu_\theta)-h(s)$ and \eqref{eq:chain-ell} yields
\begin{multline*}
 \gamma C_W-\mathcal A_E+\ell+\Avg_{i\in V}B_i\\
 +\gamma\left[D(\Law(W_V)\Vert P_X)+\mathcal M+\sum_iJ_\theta(m_i,\bar v_i)+\Avg_{i\in V}g_i^W\right]\\
 =-\{d_0+\gamma[h(\mu_\theta)-h(s)]\}n.
\end{multline*}
We call this the common identity.

\medskip\noindent\emph{Step 3: the pools.}
For a pool, compute $H(K,U_j)$ by interleaving $U_{j,i}$ and $K_i$ in that
order within each site, then by supplying $K$ first. Because the one-site
channel depends only on $K_i$, this gives
\[
 \sum_i H(U_{j,i}\mid K_{<i},U_{j,<i})
 =\sum_i\big[H(U_{j,i}\mid K_{<i})+I(K_i;U_{j,<i}\mid K_{<i},U_{j,i})\big]
   -\TC(U_j\mid K).
\]
Adding the Bernoulli divergences against the omission forecasts of the
uniform law on $\F$ gives the pool cross entropy. Also
$\TC(K)=\sum_i (O_i-g_i+\alpha_i)$, by decomposing $I(K_i;K_{<i})$ through
$G_i$. We also use, at each fixed read order of $V$, the identities
$\TC(X_V)=\sum_{i\in V}t_i$ and $\ln N=H_E+\sum_{i\in V}e_i$; the average of
the latter over the priorities is $\ln N=H_E+\Avg_{i\in V}e_i$. Thus, with
$f_j(m)=h(m^2+2a_jm(1-m))-h(m)$,
\begin{align*}
0={}&C_j-H_E+\mathcal K_j+f_j(s)n\\
 &+\sum_{i\in V}\big[(1-2A_j)t_i+f_j(m_i)-f_j(s)-D_{j,i}
                          + A_j(O_i-g_i+\alpha_i)+P_{j,i}\big].
\end{align*}

\medskip\noindent\emph{Step 4: assembly.}
Let $\nu_j=[1-(1-a_j)(1+\gamma)]/\gamma$. Add and subtract
$\nu_j\sum_i S_i$ and use the second equation in \eqref{eq:chain-ell},
together with $\nu_j+1-a_j=a_j/\gamma$. This step also uses
$\mathcal D_E=\mathcal A_E+Q_E$, $L_E=(1+\gamma)H_E-\mathcal A_E$ and
$\nu_j+1-2a_j=a_j(1-\gamma)/\gamma$, whose weighted mean over $j$ is
$\sigma$. Together with the second equation in \eqref{eq:chain-ell} these
identities give
\begin{align*}
 -H_E={}&-(1-a_j)L_E-a_j\mathcal D_E-\frac{a_j(1-\gamma)}{\gamma}\mathcal A_E
        +a_jQ_E\\
 &+\nu_j\Big(\ell+\Avg_{i\in V}S_i+d_0n\Big).
\end{align*}
Multiply the common identity by $T$
and add the weighted pool identities. In the resulting sum separate
$D(\Law(G)\Vert P_X)+g^G$ by \eqref{eq:ind-kl}. The remaining exterior and
constant terms are exactly $\mathcal X_E^*$ and $C_0n$. The remaining site
terms are those in \eqref{eq:unpaired}.
\end{proof}

\section{Pairing the early and late evaluations}\label{sec:pair}

\subsection{Coupled priorities and the public record}
\label{sec:c1-public-record}

We realize the priorities of Section~\ref{sec:experiments} as follows. The
letter $u_i$ is used in this section for the uniform variables of step~(1)
below. It should not be confused with the product entropy moment $u_i$ of
Section~\ref{sec:deletion}, which enters this section only through the
terms defined in Section~\ref{sec:identity}.

\begin{definition}[Paired priorities, public record]\label{def:c1-pairing}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Priorities.} Draw independent uniform variables $u_i$ on $[0,1]$
and independent Bernoulli-$\theta$ mask bits $M_i$. Set
\[
 \Pi_i=\theta(1-u_i)\ \text{ if } M_i=1,\qquad
 \Pi_i=\theta+ru_i\ \text{ otherwise}.
\]
These are independent uniform priorities.
\item \emph{Exposure order and public record.} Expose the mask in decreasing
order of $u_i$. At the focal site $i$ let $J_i=\{j:u_j>u_i\}$. The fixed
$u$ vector together with the known mask bits in $J_i$ is the \emph{public
record} of the site.
\item \emph{Averages at the public record.} Write $\langle\cdot\rangle_i$
for the conditional expectation over the remaining mask given this record
and $M_i=0$.
\item \emph{Early and late evaluations.} A superscript $A$ means the
hypothetical early evaluation at the same record. The early predecessor set
is
\[
 P_i^A=C\cap J_i,
\]
and the late predecessor set is
\[
 P_i^L=(C\cap J_i)\cup\{j:u_j<u_i\}.
\]
\end{enumerate}
\end{definition}

In particular both sets are known at the public record, and
$P_i^A\subseteq C$ even in the late evaluation.

\subsection{The reference law and the divergence chain}
\label{sec:c1-reference-law}

Put $\zeta_i=\langle v_i^C\rangle_i$. At a fixed $u$ vector, write
$P=\Law(W_V,M)$ and define a reference law by
\[
 P^\sigma(w,b)=P_X(w)\prod_i P(M_i=b_i\mid W_i=w_i,M_{J_i}=b_{J_i}).
\]
For each $w$ this product is normalized by summing the mask bits in reverse
exposure order. The conditional probabilities of both values of the mask bit
$M_i$ are positive for either value of $w_i$, since the two omission
marginals at the public record are $m_i$ and $m_i^2+\zeta_i$, both in
$(0,1)$. The superscript $\sigma$ in $P^\sigma$, and in $D_i^\sigma$ below,
is a label; it is unrelated to the constant $\sigma$ of
Section~\ref{sec:c1-setup}.

We reveal the pair $(W_V,M)$ in the following order.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Reveal first the mask and its copied bits in decreasing $u_i$ order,
revealing a copied bit just after its mask bit. At site $i$ this step has
the three outcomes $\{M_i=0\}$, $\{M_i=1,W_i=0\}$ and $\{M_i=1,W_i=1\}$; we
call it the \emph{stopped step}. Denote the mean divergence of the stopped
step at site $i$ by $d_i^{\rm tr}$, evaluated at each public record and
averaged over the preceding copied bits; we call $d_i^{\rm tr}$ the
\emph{stopped-trace divergence}.
\item Reveal the remaining bits of $W$ in increasing $u_i$ order. Write
$D_i^\sigma$ for their next-bit divergence at each fixed cut, averaged
over its preceding words.
\end{enumerate}

\begin{lemma}[Paired divergence chain]\label{lem:c1-paired-kl}
With the notation above,
\begin{equation}\label{eq:paired-kl}
 D(\Law(W_V)\Vert P_X)+\mathcal M+\sum_i J_\theta(m_i,\bar v_i)
 =\sum_i\E\big[d_i^{\rm tr}+J_\theta(m_i,\zeta_i)+r\langle D_i^\sigma\rangle_i\big].
\end{equation}
\end{lemma}
\begin{proof}
The unconditional-mask reference
\[
 P_X(w)\prod_i P(M_i=b_i\mid W_i=w_i)
\]
has divergence $D(\Law(W_V)\Vert P_X)+\mathcal M$. Changing it to $P^\sigma$
subtracts $\sum_i I(M_i;M_{J_i}\mid W_i)$ at each fixed $u$. Independence of
the masks turns each term into $I(M_i;W_i\mid M_{J_i})-I(M_i;W_i)$. Its mean
is the difference of the $R_\theta$ terms with late means $m_i^2+\zeta_i$
and $m_i^2+\bar v_i$. Since $\E\zeta_i=\bar v_i$, the linear variance term
of $J_\theta$ is unchanged. Finally apply the divergence chain rule in the
stated revelation order. The late ordering is precisely the late priority
order.
\end{proof}

\subsection{The paired score and the paired identity}
\label{sec:c1-paired-score}

Let
\[
 \Phi(x)=0.50(0.09-x)_+,\qquad \epsilon=0.000072,\qquad d=0.00145 .
\]
The two contributions at one public record are
\begin{align*}
 E_i^A={}&\theta[\Delta_i^A+B\mathcal R_i^A+\epsilon]
       + Ld_i^{\rm tr}+\theta\langle\E_X\Phi(m_i^C)\rangle_i,\\
 Y_i^L={}&\Big\langle\Delta_i-\frac{\theta}{r}\E_X\Phi(m_i^C)
                        +B\mathcal R_i+L(g_i^W+D_i^\sigma)\Big\rangle_i
          +\frac Lr J_\theta(m_i,\zeta_i)\\
        &+\sum_{j=2}^3w_j\Big[\frac{\theta}{r}P_{j,i}^A+\langle P_{j,i}\rangle_i\Big],
\end{align*}
and the \emph{paired score} is
\[
 P_i^{\rm pair}=Y_i^L+d+E_i^A/r.
\]
The inner $\E_X$ averages over the uniform member $X$ at the fixed cut. The
placement of the early pooled receiving term $P_{j,i}^A$ in $Y_i^L$ is only
a convention: it enters the paired sum with its weight $\theta$ unchanged. The
hinge terms, that is, the terms containing $\Phi$, cancel upon addition.

\begin{proposition}[Exact paired identity]\label{prop:c1-paired}
We have
\begin{equation}\label{eq:paired}
 0=(C_0-\theta\epsilon-rd)n+\mathcal X_E^*+r\sum_{i\in V}\E P_i^{\rm pair}.
\end{equation}
\end{proposition}
\begin{proof}
We combine \eqref{eq:unpaired} and \eqref{eq:paired-kl}. Write
\[
 \mathcal T_i=\Delta_i+B\mathcal R_i+Lg_i^W+\sum_jw_jP_{j,i}
\]
for the site term in \eqref{eq:unpaired}; the symbol $\mathcal T_i$ is local
to this proof. Then
\[
 \Avg_{i\in V}\mathcal T_i
 =\sum_{i\in V}\E\big[\theta\mathcal T_i^A+r\langle\mathcal T_i\rangle_i\big],
\]
where $\E$ is the expectation over the public record of the site $i$, that
is, over the $u$ vector and the mask bits $M_{J_i}$. Indeed, $M_i$ is
independent of the public record, and $\Pr(M_i=1)=\theta$. On $\{M_i=1\}$
the predecessor set of $i$ is $P_i^A$, and every term of $\mathcal T_i$
depends only on this set (recall that $g_i^W=0$ on an early read). On
$\{M_i=0\}$ the predecessor set is $P_i^L$, and $\langle\cdot\rangle_i$
averages over the remaining mask. The expectation $\E$ in \eqref{eq:paired}
is likewise taken over the public record. Insert this formula and
\eqref{eq:paired-kl} into \eqref{eq:unpaired}, and compare the result with
the definitions of $E_i^A$, $Y_i^L$ and $P_i^{\rm pair}$. The terms
containing $\Phi$ cancel. The terms $\theta\epsilon$ (in $E_i^A$) and $rd$
are present in $rP_i^{\rm pair}=rY_i^L+rd+E_i^A$ but not in
\eqref{eq:unpaired}; they are compensated by the term
$-(\theta\epsilon+rd)n$ of the constant in \eqref{eq:paired}. No scalar
inequality is used in this derivation, so the identity is exact.
\end{proof}

Appendix~\ref{app:log} gives
\[
 C_0-\theta\epsilon-rd>0.0000364 .
\]

\section{The certified estimates and the proof of the main theorem}
\label{sec:signs}

\subsection{The three estimates}\label{sec:c1-estimates}

The following estimates close \eqref{eq:paired}. The exterior estimate and
the local estimates are statements about the same deletion and the same
sampling experiments. The
directed comparisons establish inequalities on the entire indicated regions,
including their shared endpoints. Appendix~\ref{app:details} gives the proof
reductions and the finite arithmetic parameters.

\begin{estimate}[Exterior]\label{cond:ext}
The exterior quantity $\mathcal X_E^*$ is nonnegative on the experiment of
Sections~\ref{sec:deletion} and \ref{sec:experiments}. This follows from
Proposition~\ref{prop:c2-certext} and Corollary~\ref{cor:c2-extsign}, whose
inputs are proved in
Appendices~\ref{app:full-exterior}--\ref{app:exterior-reassembly}.
\end{estimate}

For a paired late predecessor set define
\[
 m=m_i,\qquad e=\E h(Q_i(P_i^L)),\qquad q=A_0^{-1}(e/m),
\]
where $q$ is the fit of Lemma~\ref{lem:fit}. Estimates~\ref{cond:outer} and
\ref{cond:bands} are stated in terms of $m$, $e$ and $q$, with the forecasts
taken under the uniform law on $\F$, at the same public record as
$P_i^{\rm pair}$.

\begin{estimate}[Positivity outside a bounded range]\label{cond:outer}
For every supported public record, $E_i^A\ge0$. The paired score
$P_i^{\rm pair}$ is nonnegative unless $0.629<q<0.870$ and $s\le m<0.640$.
The ranges of $(m,q)$ on which positivity is proved directly are listed in
Appendix~\ref{app:outer-domain}.
\end{estimate}

\begin{estimate}[Three local comparisons]\label{cond:bands}
For $s\le m\le 0.640$ and $e>0.295$, the paired score $P_i^{\rm pair}$ is
nonnegative in each of the following ranges:
\begin{center}
\begin{tabular}{ll}
\toprule
Range of the fitted rate $q$ & Additional premise\\
\midrule
$[0.629,0.800]$ & $m\le q$\\
$[0.800,0.844]\ \cup\ [0.85635,0.870)$ & the record is a late paired record (see below)\\
$[0.844,0.85635]$ & $\psi_i(P_i^L)\le 0.158$\\
\bottomrule
\end{tabular}
\end{center}
In the second row the premise is that the record is a late paired record of
the experiment of Sections~\ref{sec:deletion}--\ref{sec:pair} (so that
Estimate~\ref{cond:outer} applies when $q\ge0.864$).
For the lower, adjacent and final intervals use
Appendices~\ref{app:lower-bands}, \ref{app:adjacent-bands} and
\ref{app:last-band}, respectively.
\end{estimate}

\subsection{Proof of the main theorem}\label{sec:r1-main-proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The single-member case is immediate. Suppose that $N\ge2$ and that every
site occurs in at most $0.38880N$ members, and use the deletion experiment
of Sections~\ref{sec:deletion} and \ref{sec:experiments}.
Lemma~\ref{lem:fit} gives $q\ge m$. The hypothesis $e>0.295$ of Estimate~\ref{cond:bands} is the first inequality in \eqref{eq:feature}, applied to the late predecessor set $P_i^L$.
In the last interval in Estimate~\ref{cond:bands}, monotonicity of $A_0$
gives
\[
 e=m A_0(q)\le 0.640 A_0(0.844)<0.350
\]
by Appendix~\ref{app:log}. Thus \eqref{eq:feature} supplies the additional
premise there. Estimates~\ref{cond:outer} and \ref{cond:bands} now give
$P_i^{\rm pair}\ge0$ everywhere. Estimate~\ref{cond:ext} gives
$\mathcal X_E^*\ge0$. The first term on the right of \eqref{eq:paired} is
strictly positive, since $n>0$ by Lemma~\ref{lem:c1-nonempty}. This is a
contradiction.
\end{proof}

\section{Analytic parts of the certified estimates}\label{sec:analytic}

This section contains the analytic arguments that enter the certified estimates of Section~\ref{sec:signs}. Section~\ref{sec:c2-orientation} bounds the orientation term $\mathcal K_j$ of the exterior term $\mathcal X_E^*$ from below in terms of a dependence $\Gamma_j$ between the returns (Lemma~\ref{lem:held}), and records a constraint on the receipt reserve $\lambda$. Section~\ref{sec:c2-dominated} treats the dominated exterior sites $D_*$: it gives the sitewise bound \eqref{eq:dominated}, the cross-entropy identity \eqref{eq:dom-cross}, and an explicit transfer estimate. Section~\ref{sec:c2-certext} relates the exact exterior term $\mathcal X_E^*$ of \eqref{eq:paired} to the quantity evaluated in the certified exterior estimate, in the form \eqref{eq:cert-exterior}. Section~\ref{sec:c2-early} proves a uniform estimate for the stopped step (Lemma~\ref{lem:stop}) and reduces the early contribution $E_i^A$ to the sign of one bracket. Section~\ref{sec:c2-count} separates the count term of the late contribution, giving the expression \eqref{eq:delta-simple}, the functional \eqref{eq:functional} and the count reserve of Lemma~\ref{lem:countreserve}. Section~\ref{sec:c2-common} gives a rank shift and a lower bound for the common cell (Lemma~\ref{lem:common}). Section~\ref{sec:c2-finite} reduces the comparison in the last interval to laws of finite support on a grid, with the closed form \eqref{eq:four-weights} for the vertex weights.

\subsection{A bound for the orientation term}\label{sec:c2-orientation}

For a fixed arity $j$, let $H_b=(X^b_V,Y^b_V)$ be the high ordered pair in return $b$. Put
\[
 \Gamma_j=\sum_{b=1}^j H(H_b\mid K)-H(H_1,\ldots,H_j\mid K).
\]
The following comparison isolates a cost arising from the common full receipt.

\begin{lemma}\label{lem:held}
For the returns of Section~\ref{sec:experiments},
\[
 \TC(U_j\mid K)\le\frac{A_j}{j}\big[j(2\TC(X_V)-\TC(K))+\Gamma_j\big].
\]
In particular $\mathcal K_j\ge-(A_j/j)\Gamma_j$.
\end{lemma}
\begin{proof}
\emph{Step 1: the pools and the reference.}
Let $k_0=2^j$ and $b_0=k_0 h(1/k_0)/\ln k_0$. Conditional on a fixed count word, there are $k_0$ pools corresponding to all choices of one arm per return. A \emph{split site} is a site with $K_i=1$; at the other sites the pool bit is determined by $K_i$. At each split site exactly one choice omits the site. The reference selects that choice uniformly and independently at each split site.

\medskip\noindent\emph{Step 2: the one-site inequality.}
For a probability vector $(x_1,\ldots,x_{k_0})$ on the orientation choices and the uniform vector $u_0$, the one-site inequality is
\begin{equation}\label{eq:orientation}
 \sum_{a=1}^{k_0}\KLb(x_a\Vert 1/k_0)\le b_0D(x\Vert u_0).
\end{equation}
To prove it, we subtract the left side from the right side. The result is $\sum_a f_0(x_a)$, where
\[
 f_0(t)=(b_0-1)t\ln t-(1-t)\ln(1-t).
\]
This sum is zero at the uniform vector and at a vertex. Also $k_0/(k_0-1)<b_0<2$, using
\[
 b_0=1+\frac{(k_0-1)\ln(k_0/(k_0-1))}{\ln k_0}
\]
and bounding the logarithm by integration. For the lower bound we use $(k_0-1)^2/k_0>\ln k_0$ for $k_0\ge4$, which follows by differentiation from its value at $4$.

At a boundary minimum other than a vertex, moving a little mass from an interior coordinate to a zero coordinate decreases the sum, because $f_0'(0+)=-\infty$. At an interior minimum there is at most one coordinate above $(b_0-1)/b_0$, since $f_0''$ is negative there. All the other coordinates are equal, by strict monotonicity of $f_0'$ below that level and stationarity. In the nonuniform case we write the vector as $(t,v,\ldots,v)$ with $v=(1-t)/(k_0-1)$ and $t>1/k_0$. The derivative of the sum along this curve is
\[
 (b_0-1)\ln(t/v)+\ln\frac{k_0-1}{t/v+k_0-2}.
\]
As a function of $t/v\ge1$ it starts at zero, first increases, then decreases to $-\infty$, as follows by differentiating with respect to $t/v$. The sum is therefore minimized at one of the endpoints of the curve, where it is zero. This proves \eqref{eq:orientation}.

\medskip\noindent\emph{Step 3: the chain rule.}
We apply the divergence chain rule to the binary word in each pool, using the product reference. The divergence of the pool word is at most the sum obtained by supplying all preceding orientation choices, by convexity of Bernoulli divergence. We apply \eqref{eq:orientation} to the orientation vector at each site with those choices supplied, and then sum over sites. The comparison is against the divergence of the orientation word of the returns from its independent uniform reference. Arm swaps of the returns make all the pool divergences equal. The reference marginals in each pool agree with the singleton marginals of the pool word given $K$, so the divergence averaged over $K$ is $\TC(U_j\mid K)$. The full orientation divergence averaged over $K$ equals
\[
 j\Big[\sum_i H((X_i,Y_i)\mid K_i)-H((X_V,Y_V)\mid K)\Big]+\Gamma_j
   =j(2\TC(X_V)-\TC(K))+\Gamma_j.
\]
Here the ordered high pairs correspond bijectively to their orientations at fixed $K$, and each such pair has the marginal law of $(X_V,Y_V)$ under the uniform law on $\F$. The multiplier is $b_0/k_0=h(a_j)/(j\ln2)=A_j/j$, as required.
\end{proof}

\begin{remark}\label{rem:c2-held}
Lemma~\ref{lem:held} bounds only the terms $\mathcal K_j$ of $\mathcal X_E^*$; the fibre terms $C_j$ and $C_W$ remain. In the proof of Estimate~\ref{cond:ext} the term $-(T+\sigma)\mathcal A_E$ of $\mathcal X_E^*$ has to be compensated by the remaining terms of $\mathcal X_E^*$; this is done in Section~\ref{sec:c2-certext}.
\end{remark}

The use of the receipt reserve $\lambda$ of Section~\ref{sec:c1-exterior-terms} is constrained by the following identity.

\begin{lemma}[Receipt reserve]\label{lem:c2-reserve}
We have
\[
 \lambda-I((X_V,Y_V);Z_E\mid K)
   = H(Z_E\mid X_V,Y_V)-L_E\ge0 .
\]
\end{lemma}
\begin{proof}
By definition $\lambda=H(Z_E\mid K)-L_E$, and $K$ is a function of $(X_V,Y_V)$, so that
$H(Z_E\mid K)-I((X_V,Y_V);Z_E\mid K)=H(Z_E\mid X_V,Y_V)$. This gives the equality.
The last inequality follows from the chain rule and supplying the two full predecessor histories in each exterior read.
\end{proof}

Thus $\lambda\ge I((X_V,Y_V);Z_E\mid K)\ge0$. Every use of the receipt, whether in an exterior estimate or in a pooled term, is charged to this one quantity $\lambda$; the charges are added up in the proof of Proposition~\ref{prop:c2-certext}.

\subsection{The contribution of dominated exterior sites}\label{sec:c2-dominated}

\paragraph{Set-up and notation.}
At the read of a site $i$ write
\[
 p_i=1-m_i,\qquad D_i=2m_ie_i-u_i,\qquad Q_i^{m}=2(m_i-s)e_i .
\]
For $i\in D_*$ let $A_i$ be the event that the fibre $\F_{P,X_P}$ over $X_P$, defined below as in Section~\ref{sec:c1-fibres}, contains a member containing $i$, and set $\alpha_i^*=\Pr(A_i)$ and $v_i=\alpha_i^*-p_i$. The superscript distinguishes $\alpha_i^*$ from the count information $\alpha_i$ used on $V$. Put $z=1-p_i/\alpha_i^*$ and $e'=\E[h(Q_i)\mid A_i]$. Let $u'$ be the mean product entropy of independent forecasts from the conditional law on $A_i$.

\begin{lemma}[Dominated sites]\label{lem:c2-dominated}
Let $i\in D_*$. Then $0<p_i\le\alpha_i^*\le 0.38880$,
\[
 m_i=1-\alpha_i^*+\alpha_i^* z,\qquad e_i=\alpha_i^* e',\qquad
 u_i=(\alpha_i^*)^2u'+2\alpha_i^*(1-\alpha_i^*)e',
\]
and
\begin{equation}\label{eq:dominated}
 D_i=(\alpha_i^*)^2(2ze'-u')\le v_i e_i,
 \qquad e_i\le\alpha_i^*h(z).
\end{equation}
\end{lemma}
\begin{proof}
We have $0<p_i\le\alpha_i^*\le 0.38880$ because a retained maximal representative must be present for $i$ to be available. In the reverse read on $D_*$, the predecessors of $i$ include all of $P$, and the omission forecast of $i$ equals one off $A_i$. This gives the three displayed identities for $m_i$, $e_i$ and $u_i$. Concavity gives $h(xy)\ge xh(y)$ and $e'\le h(z)$. Therefore \eqref{eq:dominated} holds.
\end{proof}

Note that the probability $\alpha_i^*$ of the availability event $A_i$ may be strictly larger than $p_i=\Pr(X_i=1)$; the estimates of Lemma~\ref{lem:c2-dominated} involve both.

For a supported word $x$ on $P$, that is, a word in the support of $X_P$, write $\F_{P,x}=\{F\in\F:F_P=x\}$ for the fibre over $x$, and let $S(x)$ be the set of sites in $D_*$ present in some member of $\F_{P,x}$. Define
\[
 \Omega_D:=\E\ln|\F_{P,Z_P}|-2\sum_{i\in D_*}(1-\alpha_i^*) e_i .
\]

\begin{lemma}[Fibres over the union]\label{lem:c2-omega}
For supported words $x,y$ on $P$,
\[
 \ln|\F_{P,x\cup y}|
 \ge H(X_{D_*\setminus S(y)}\mid X_P=x)
     +H(Y_{D_*\setminus S(x)}\mid Y_P=y).
\]
In particular $\Omega_D\ge0$.
\end{lemma}
\begin{proof}
At fixed $X_P=x$, $Y_P=y$, the union on $D_*\setminus S(y)$ reveals the first arm there, and its restriction to $D_*\setminus S(x)$ reveals the second arm there. Given $x,y$, these two revealed words are independent. The support of the union is within the fibre over $x\cup y$, which gives the displayed inequality.

For each word on the right, its ordered entropy is at least the sum of the entropies obtained by supplying every earlier site of $D_*$, since this enlarges the conditioning set. Averaging over the other independent $P$-word gives the factor $1-\alpha_i^*$ on the summand for $i$. In particular $\Omega_D\ge0$.
\end{proof}

Let $R_0=P\setminus V$. Let $C_R$ be the cross entropy of $Z_{R_0}$ against the conditional law of $X_{R_0}$ given $X_V=Z_V$ under the uniform law on $\F$, minus $\sum_{i\in R_0}u_i$. Let $C_D$ be the corresponding cross entropy at $Z_{D_*}$ given $X_P=Z_P$, minus $\sum_{i\in D_*}u_i$. Set
\[
 B_D=2\sum_{i\in D_*}(0.38880-\alpha_i^*)e_i .
\]

\begin{proposition}[Cross entropy on the dominated sites]\label{prop:c2-domcross}
Both $C_R$ and $C_D$ are nonnegative,
\[
 C_R+C_D=\ln N-H(G)-D(\Law(G)\Vert P_X)-L_E=\lambda+\Xi_E+I_0,
\]
and
\begin{equation}\label{eq:dom-cross}
 C_D=B_D+\Omega_D+\sum_{i\in D_*}(D_i-Q_i^m).
\end{equation}
\end{proposition}
\begin{proof}
Both $C_R$ and $C_D$ are nonnegative by the divergence decomposition of cross entropy and conditioning the joined entropy chain on the two predecessor words of $X$ and $Y$. Adding the two cross entropies before subtracting $L_E$ gives the displayed identity for $C_R+C_D$.

Uniformity identifies the cross entropy in $C_D$ with $\E\ln|\F_{P,Z_P}|$. The definitions of $D_i$ and $Q_i^m$ now give \eqref{eq:dom-cross}. Indeed
\[
 2(1-\alpha_i^*)e_i-u_i=D_i-2v_ie_i,
 \qquad
 Q_i^m=2(0.38880-\alpha_i^*)e_i+2v_ie_i .
\]
\end{proof}

We now transfer a coefficient $w=0.84950838$ from the term $B(\lambda+\Xi_E+I_0)$ of the exterior term $\mathcal X_E^*$, using \eqref{eq:dom-cross}. Since $\mathcal A_E=\sum_{i\in E}(D_i-Q_i^m)$, the left side of the following bound is the part of $\mathcal X_E^*$ which combines the terms of the dominated sites with this transfer.

\begin{lemma}[Transfer for dominated sites]\label{lem:c2-transfer}
Let $w=0.84950838$. Then
\begin{align*}
 &w(C_R+C_D)+\sum_{i\in D_*}[-(T+\sigma)D_i+(T+\sigma+\bar a)Q_i^m]\\
 &\qquad\ge w(C_R+\Omega_D)+(T+\sigma+\bar a)B_D
          +(T+\sigma+2\bar a-w)\sum_{i\in D_*}v_i e_i\ge0.
\end{align*}
\end{lemma}
\begin{proof}
The transfer uses \eqref{eq:dom-cross} for $C_D$, and the dominated site terms are those of $\mathcal A_E=\sum_{i\in E}(D_i-Q_i^m)$ in the exterior term $\mathcal X_E^*$. Substituting \eqref{eq:dom-cross} and $\sum_{i\in D_*}Q_i^m=B_D+2\sum_{i\in D_*}v_ie_i$, the left side equals
\[
 w(C_R+\Omega_D)+(T+\sigma+\bar a)B_D
 +\sum_{i\in D_*}\bigl[2(T+\sigma+\bar a-w)v_ie_i-(T+\sigma-w)D_i\bigr].
\]
Since $T+\sigma>w$ and $D_i\le v_ie_i$ by \eqref{eq:dominated}, each summand is at least $(T+\sigma+2\bar a-w)v_ie_i$, which is the first inequality. The second inequality holds because $C_R\ge0$, $\Omega_D\ge0$, $B_D\ge0$ (as $\alpha_i^*\le0.38880$), $v_i\ge0$ and $T+\sigma+2\bar a>w$.
\end{proof}

\begin{remark}\label{rem:c2-transfer}
Lemma~\ref{lem:c2-transfer} concerns only the terms of $\mathcal X_E^*$ that belong to the sites of $D_*$. The terms that belong to the sites of $R_0=P\setminus V$, and the pool and common-trace terms $C_j$ and $C_W$, are not covered by it; they enter Estimate~\ref{cond:ext} through Section~\ref{sec:c2-certext}.

Proposition~\ref{prop:c2-domcross} and Lemma~\ref{lem:c2-transfer} are not used in the proof of Corollary~\ref{cor:c2-extsign} or elsewhere in Sections~\ref{sec:c1-setup}--\ref{sec:analytic}. They are the counterparts, in the notation of the main text, of the identity \eqref{eq:c4-1} of Appendix~\ref{app:max-first} and of the terms belonging to $D_*$ in the reassembly \eqref{eq:c4-B} of Appendix~\ref{app:exterior-reassembly}. In those appendices $\alpha_i^*$, $R_0$, $C_R$, $C_D$ and $\F_{P,x}$ are written $\alpha_i$, $R$, $C_R^{\rm rec}$, $C_D^{\rm rec}$ and $F_z$.
\end{remark}

\subsection{How the certified exterior estimate enters the exact balance}\label{sec:c2-certext}

We relate the exact exterior term $\mathcal X_E^*$ in \eqref{eq:paired} to the quantity evaluated in the certified exterior estimate.

\paragraph{Set-up and notation.}
This subsection uses several quantities whose full definitions are given in Appendices~\ref{app:exact-receipt} and~\ref{app:full-exterior} and in the supplementary records cited there. We list them here; $i$ denotes an exterior read, and $D_i$, $Q_i^m$ are as in Section~\ref{sec:c2-dominated}.
\begin{itemize}
\item $D_{U,j}=D(\Law(U_j)\Vert P_X)$, and $J_{{\rm pre},j}$, $\mathscr S_j$, $D_{{\rm bit},j}$ are the local history quantities of Appendix~\ref{app:exact-receipt}.
\item The \emph{common continuation} is the extension of the two completions through $E$ in Section~\ref{sec:c1-common-trace}, with the joint transitions (the \emph{gates}) chosen as in Appendix~\ref{app:full-exterior}.
\item $P_i^+$ is the \emph{gate score} of the exterior read $i$. It is defined in the supplementary records cited in Appendix~\ref{app:full-exterior}; the sum of the gate scores over $E$ is a lower bound for the conditional entropy of the exterior union under the common continuation.
\item $J_i$ is the \emph{local endpoint score} of the read $i$, defined in the paragraph ``Exterior reads'' of Appendix~\ref{app:full-exterior}.
\item $X_i^{\rm mark}$ and $c_i^{\rm mark}$ are the \emph{stock} and the \emph{price} selected at the read $i$ from the menu of marks of Appendix~\ref{app:full-exterior}, and $C_{\max}$ is the constant fixed there; it is an upper bound for the prices $c_i^{\rm mark}$. The \emph{mark allocation} is Step~2 of the proof of Proposition~\ref{prop:c3-ext}; it concerns the pool of three returns, which has weight $w_3=0.97$.
\item $\nu_i$ is the \emph{future information} of the read $i$, a conditional mutual information defined in the paragraph ``Exterior reads'' of Appendix~\ref{app:full-exterior}.
\item $\mathcal D_{\rm disp}$ is the nonnegative \emph{orientation dispersion}; it is written $\mathcal D_E$ in Appendices~\ref{app:full-exterior}--\ref{app:exterior-reassembly}. $D_{\rm refund}$ is the \emph{endpoint divergence refund}; it is a sum of relative entropies with nonnegative weights, hence nonnegative.
\end{itemize}
Put
\[
 S_i(T)=(T+\sigma+\bar a)Q_i^m+LP_i^+-(T+\sigma)D_i+\bar a J_i .
\]
Some of these letters have other meanings elsewhere in the paper: $J_i$ is unrelated to the index set $J_i=\{j:u_j>u_i\}$ of Definition~\ref{def:c1-pairing}, $\nu_i$ is unrelated to the constants $\nu$ and $\nu_j$ of Sections~\ref{sec:c1-setup} and~\ref{sec:identity}, and $S_i(T)$ is unrelated to the site term $S_i$ of Section~\ref{sec:c1-site-terms}.

\begin{proposition}[The exterior term after the mark allocation]\label{prop:c2-certext}
With $X_i^{\rm mark}$, $c_i^{\rm mark}$ and $\nu_i$ as in Appendix~\ref{app:full-exterior}, the exterior term satisfies
\begin{align}
 \mathcal X_E^*\ge{}& B(\Xi_E+I_0)
  +\sum_{i\in E}[S_i(T)+0.97X_i^{\rm mark}] +(B-2.47)\lambda\notag\\
 &\quad-0.97\sum_{i\in E}c_i^{\rm mark}\nu_i
        +\mathcal D_{\rm disp}+D_{\rm refund}.\label{eq:cert-exterior}
\end{align}
\end{proposition}
\begin{proof}
The pooled entropy identity in Appendix~\ref{app:exact-receipt}, and $H(U_j)+D_{U,j}=\ln N-C_j$, give
\begin{align*}
 C_j={}&(1-a_j)L_E+a_j\mathcal D_E-(j-1)\lambda+\Gamma_j\\
       &+(1-2a_j/j)J_{{\rm pre},j}+a_j\mathscr S_j+\tfrac12D_{{\rm bit},j}.
\end{align*}
Inserting Lemma~\ref{lem:held} leaves the coefficient $1-A_j/j$ on $\Gamma_j$. For each arity, the endpoint comparison of Appendix~\ref{app:full-exterior} bounds $\mathscr S_j$ from below by an expression from which the quantity
\[
 2[(j-1)\lambda-\Gamma_j-(1-1/j)J_{{\rm pre},j}]
\]
is subtracted. Thus the remaining coefficients of $\Gamma_j$ and $J_{{\rm pre},j}$ become $1-A_j/j+2a_j$ and $1+2a_j-4a_j/j$, both positive. The total coefficient charged to $\lambda$ is
\[
 \sum_{j=2}^3w_j(j-1)(1+2a_j)=0.03(1.5)+0.97(2.5)=2.47 .
\]
Under the common continuation, the sum of the gate scores $P_i^+$ is at most the conditional entropy of the exterior union, and hence at most $C_W$, because the union is a member of the fibre over its high word (Section~\ref{sec:c1-exterior-terms}). With this bound on the gate scores and the endpoint and dispersion quantities of Appendix~\ref{app:full-exterior} and the records cited there, the mark allocation gives \eqref{eq:cert-exterior}. These last steps are carried out in Steps~1 and~2 of the proof of Proposition~\ref{prop:c3-ext} in Appendix~\ref{app:full-exterior}, which complete the present proof.
\end{proof}

By the \emph{maximal-first order} we mean the deletion and reading order of Definition~\ref{def:c1-deletion}, in which $D_*$ is deleted first. The \emph{entropy tiers} $E_1$, $E_2$ and $E_F$ of the exterior are defined in Appendices~\ref{app:full-exterior} and~\ref{app:max-first}; the last tier is $E_F$.

\begin{corollary}[The exterior estimate on the maximal-first order]\label{cor:c2-extsign}
The right side of \eqref{eq:cert-exterior} is nonnegative. Consequently the exterior estimate, Estimate~\ref{cond:ext}, holds on the maximal-first order.
\end{corollary}
\begin{proof}
The sum identity $\sum_i\nu_i=\lambda-\iota$, with $\iota=I((X_V,Y_V);Z_E\mid K)$, turns the receipt part of \eqref{eq:cert-exterior} into
\[
 (B-2.47-0.97C_{\max})\lambda+0.97C_{\max}\iota
 +0.97\sum_i(C_{\max}-c_i^{\rm mark})\nu_i .
\]
The price bound in Appendix~\ref{app:full-exterior} gives $B-2.47-0.97C_{\max}>0.84950838$. Each of the other terms in this receipt part is nonnegative. The endpoint and gate comparisons of Appendix~\ref{app:full-exterior} give $S_i(T)+0.97X_i^{\rm mark}\ge0$ in each entropy tier; in the last tier $E_F$ they use the feature condition $\psi_i>0.158$ of the second-pass deletion. The comparisons are sitewise in the predecessor laws, so the assignment of the exterior reads of the maximal-first order to the tiers in Appendix~\ref{app:max-first} (Proposition~\ref{prop:c4-transfer}) is valid. Finally, $\Xi_E$ is the exterior part of the independent union divergence from the uniform law, and $I_0$ is nonnegative mutual information. This proves the exterior estimate on the maximal-first order.
\end{proof}

\subsection{The early contribution}\label{sec:c2-early}

\paragraph{Set-up and notation.}
Fix a public record, set $m=m_i$, and let $p$ be the omission forecast on $P_i^A$, that is, the early forecast (it is written $Q_i^A$ in Appendix~\ref{app:outer-domain}). Put
\[
 t^A=h(m)-\E_Xh(p),\qquad d_*=m(1-m)-\zeta_i .
\]
Under the law of $(W_V,M)$, the three probabilities at the stopped step of Section~\ref{sec:c1-reference-law} are $(r,\theta p,\theta(1-p))$. We write $\xi$ for the reference omission probability before the current mask bit is exposed.

\begin{lemma}[The stopped step under the reference law]\label{lem:c2-stopped}
Under the reference law of Section~\ref{sec:pair}, the three probabilities at the stopped step are
\begin{equation}\label{eq:stopped}
\begin{gathered}
 \big(1-a'\xi-b'(1-\xi),\ a'\xi,\ b'(1-\xi)\big),\\
 a'=\frac{\theta m}{m-rd_*},\qquad
 b'=\frac{\theta(1-m)}{1-m+rd_*}.
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
This follows by Bayes' rule from the two conditional omission means.
\end{proof}

\begin{lemma}[A lower bound for $d_*$]\label{lem:c2-dstar}
We have $d_*\ge 0.08676(1-0.08676)$.
\end{lemma}
\begin{proof}
The deficit $m(1-m)-v_i^C$ at a fixed remaining mask is $\E_X B_C(1-B_C)$, where $B_C$ is the omission forecast on the other copied sites, that is, $B_C=m_i^C$. The function of $x(1-x)$ given by $h(x)$ is increasing and concave. Indeed, putting $u=|1-2x|$, its derivative at $x(1-x)$ is $2\operatorname{atanh}(u)/u$, which is increasing in $u$ by its positive series, hence decreasing in $x(1-x)$. The entropy floor $0.295$ and $h(0.08676)<0.295$ yield the claim by Jensen, and then by averaging over the remaining mask.
\end{proof}

\begin{lemma}[A uniform estimate for the stopped step]\label{lem:stop}
For the parameters in Section~\ref{sec:pair}, with $m=m_i$ and $d_*$ as in the set-up, so that $s\le m<0.91324$ and $0.08676(1-0.08676)\le d_*\le m(1-m)$, the divergence of the stopped-step law $(r,\theta p,\theta(1-p))$ from the reference law \eqref{eq:stopped} is at least
\[
 (0.018\theta/L)\,\KLb(p\Vert m)
\]
for every $p,\xi\in[0,1]$. In particular, $Ld_i^{\rm tr}\ge 0.018\theta t^A$.
\end{lemma}
\begin{proof}
Fix $m$ and $t=rd_*$, so that the quantities $a'$, $b'$ of \eqref{eq:stopped} are
\[
 a'=\frac{\theta m}{m-t},\qquad b'=\frac{\theta(1-m)}{1-m+t},\qquad\text{and put}\qquad g=a'-b'>0 .
\]
The entropy floor implies $s\le m<0.91324$, since $h(m)>0.295>h(0.91324)$; the lower bound for $d_*$ is Lemma~\ref{lem:c2-dstar}, and $d_*\le m(1-m)$ because $\zeta_i\ge0$. Put $a=(1-b')/g$ and $b=r/\theta$. The letters $t$, $g$, $a$, $b$, $A_*$, $F$, $G$, $c$ and $t_0$ are local to this proof.

\medskip\noindent\emph{Step 1: the inequality $a>1+b=1/\theta$.}
We have $g=\theta t/[(m-t)(1-m+t)]$, so it suffices to prove
\[
 (r(1-m)+t)(m-t)>t.
\]
The difference is $rm(1-m)-(1+r)(1-m)t-t^2$, which is decreasing in $t\ge0$. At $t=rm(1-m)$ it equals $rm(1-m)[m-r(1-m^2)]>0$, since $m\ge s$ and $r<0.483$. The variance bound gives $t\le rm(1-m)$.

\medskip\noindent\emph{Step 2: the minimizing $\xi$.}
Write $F(p)$ for the minimum over $\xi$ of the three-outcome divergence. For $0<p<1$ the minimum is interior. Differentiation in $\xi$ gives the equation
\[
 p=\xi+\frac{b\xi(1-\xi)}{a-\xi}.
\]
The right side is strictly increasing from $0$ to $1$. Its derivative is
\[
 1+b-\frac{ba(a-1)}{(a-\xi)^2}\ge 1-\frac{b}{a-1}>0 .
\]
The same parametrization gives $\xi=0$ at $p=0$ and $\xi=1$ at $p=1$ by continuity. At $p=m$ the two three-outcome laws agree when $\xi=m-t$, so $F(m)=F'(m)=0$.

\medskip\noindent\emph{Step 3: the curvature ratio.}
Differentiating at the minimum gives $F'(p)=\theta\ln[pb'(1-\xi)/((1-p)a'\xi)]$. Differentiating again, and using the equation for $\xi$, gives
\[
 \frac{p(1-p)F''(p)}{\theta}
 =\frac{b\xi(1-\xi)}{(a-\xi)^2-r a(a-1)}.
\]
The denominator is positive. With $A_*=a^2-r a(a-1)$, the derivative of this ratio in $\xi$ has the sign of $A_*(1-2\xi)+(2a-1)\xi^2$. This polynomial decreases on $[0,1]$, since $A_*>2a-1$, and has opposite signs at the endpoints. Thus the ratio has exactly one maximum.

\medskip\noindent\emph{Step 4: reduction to the endpoints.}
It suffices to check $F(p)\ge c\theta\KLb(p\Vert m)$ at $p=0,1$ for a desired constant $c$. To see this, let $G=F-c\theta\KLb(\cdot\Vert m)$. The ratio of curvatures just computed must be at least $c$ at $p=m$. Otherwise one entire interval from $m$ towards an endpoint would have ratio below $c$, and $G(m)=G'(m)=0$ would imply a negative value of $G$ at that endpoint. The interval of nonnegative curvature of $G$ therefore contains $m$. On this interval $G\ge0$ by convexity and $G'(m)=0$. Outside it, concavity of $G$ and the endpoint bounds give the claim.

\medskip\noindent\emph{Step 5: the endpoint calculations.}
Put $t_0=r\cdot0.08676(1-0.08676)$, so $0.038<t_0<0.039$. The endpoints are $F(0)=\KLb(\theta\Vert b')$ and $F(1)=\KLb(\theta\Vert a')$. The bound $\KLb(u\Vert v)\ge2(u-v)^2$ follows from the curvature $1/[u(1-u)]\ge4$ in the first argument. Using $t\ge t_0$, which holds by Lemma~\ref{lem:c2-dstar}, therefore gives
\begin{align*}
 \frac{F(0)}{\theta\KLb(0\Vert m)}&\ge
 \frac{2\theta t_0^2}{(1-m+t_0)^2[-\ln(1-m)]},\\
 \frac{F(1)}{\theta\KLb(1\Vert m)}&\ge
 \frac{2\theta t_0^2}{(m-t_0)^2(-\ln m)} .
\end{align*}
In the first denominator, $(z+t_0)^2(-\ln z)$ increases on $0.08676\le z\le0.3888$. Its derivative is $(z+t_0)[2(-\ln z)-1-t_0/z]>0$, since $-\ln0.3888>0.94$ and $t_0/z<0.45$. Its value at $0.3888$ is below $0.174$, using $-\ln0.3888<0.945$. In the second denominator we use $(m-t_0)^2\le(1-t_0)^2m^2$ and $m^2(-\ln m)\le1/(2\exp(1))$ to get a bound below $0.171$. Finally $\theta>0.517$, $L>2.12$, and
\[
 2(0.517)(0.038)^2(2.12)/0.174>0.018 .
\]
This establishes both endpoint bounds with $c=0.018/L$. The logarithm bounds used here follow from Appendix~\ref{app:log}.

\medskip\noindent\emph{Step 6: the averaged bound.}
Averaging the pointwise inequality gives the last assertion, since $\E_X\KLb(p\Vert m)=h(m)-\E_X h(p)$.
\end{proof}

\begin{proposition}[Reduction of the early contribution]\label{prop:c2-early}
For an arbitrary constant $\rho$,
\begin{align*}
E_i^A={}&\theta[\Delta_i^A+\rho t^A+\E_X\Phi(p)+\epsilon+B\mathcal R_i^A]
          +(Ld_i^{\rm tr}-\theta\rho t^A)\\
        &+\theta[\langle\E_X\Phi(m_i^C)\rangle_i-\E_X\Phi(p)].
\end{align*}
The final bracket is nonnegative. With $\rho=0.01746$, the preceding term $Ld_i^{\rm tr}-\theta\rho t^A$ is at least $0.00054\theta t^A$.
\end{proposition}
\begin{proof}
The displayed expression is obtained by inserting the constant $\rho$ into $E_i^A$. The final bracket is nonnegative by convexity and $P_i^A\subseteq C$. With $\rho=0.01746$, Lemma~\ref{lem:stop} proves that the preceding term is at least $0.00054\theta t^A$.
\end{proof}

Thus the calculation of $E_i^A$ reduces to the sign of the first bracket, which involves the early conditional omission law. This sign is established in Step~1 of the proof of Proposition~\ref{prop:c5-outer} in Appendix~\ref{app:outer-domain}, where $p$, $\rho$ and $t^A$ are written $Q_i^A$, $\rho_A$ and $t_i^A$. That step uses a computed coefficient $0.017471089536$ in the place of the coefficient $0.018$ of Lemma~\ref{lem:stop}; both exceed $\rho=0.01746$, so either may be used.

\subsection{Separating the count term}\label{sec:c2-count}

\paragraph{Set-up and notation.}
At the late read we write $m=m_i$ and $e=e_i=\E h(Q_i(P_i^L))$, as in Section~\ref{sec:c1-estimates}. We use the independent forecasts $Q,Q'$ and put
\[
 p=QQ',\qquad t=Q+Q'-2QQ'.
\]
Let $J=K_{<i}$, $\hat p=\E[p\mid J]$ and $\hat t=\E[t\mid J]$. We call $(p,t)$ the fine pair and $(\hat p,\hat t)$ the coarse pair. Define
\begin{equation}\label{eq:count-kernel}
 K_0(p,t)=\sum_jw_j h(p+a_jt)-A(1-p)h(t/(1-p)).
\end{equation}
At $p=1$, $t=0$ the product term is interpreted as zero. Write $\beta=B+L-(2A-1)$.

\begin{proposition}[The late local term]\label{prop:c2-delta}
Before averaging over the remaining mask, the late local term has the direct expression
\begin{align}
 \Delta_i={}&-(B+L)d_0+L[R_\theta(m)-R_\theta(s)]-f(s)
             -2A m(1-m)\ln2-\beta e\notag\\
 &+(B-A)(u_i+g_i)+\E K_0(\hat p,\hat t)+L(u_i^C-kv_i^C).\label{eq:delta-simple}
\end{align}
\end{proposition}
\begin{proof}
We have $h(m^2)+\alpha_i=H(K_i)-H(K_i\mid G_i,J)$, and $H(K_i)=2h(m)-2m(1-m)\ln2$. Given $G_i=1$ the count distinguishes precisely a split from a double presence, giving the second term of \eqref{eq:count-kernel}. The first term of that kernel comes from $h(m^2+2a_jm(1-m))-D_{j,i}$. Substitution in $\Delta_i$ proves \eqref{eq:delta-simple} without replacing either conditional distribution.
\end{proof}

For any real $\lambda_0$, define
\begin{align*}
 W_{\lambda_0}(p,t)&=K_0(p,t)-\lambda_0t,\\
 \phi_{\lambda_0}(p)&=\min_{2\sqrt p(1-\sqrt p)\le t\le 1-p} W_{\lambda_0}(p,t),\\
 \mathcal C_{\lambda_0}&=(B-A)g_i+
         \E[W_{\lambda_0}(\hat p,\hat t)-\phi_{\lambda_0}(p)].
\end{align*}

\begin{lemma}[Range of the fine pair]\label{lem:c2-finepair}
The fine pair satisfies $2\sqrt p(1-\sqrt p)\le t\le 1-p$.
\end{lemma}
\begin{proof}
The interval holds for the fine pair by AM--GM and by $\Pr(X_i=1,Y_i=1\mid\text{two histories})\ge0$.
\end{proof}

\begin{remark}\label{rem:c2-coarse}
For the coarse pair $(\hat p,\hat t)$ the lower bound $2\sqrt{\hat p}(1-\sqrt{\hat p})\le\hat t$ need not hold. For this reason $\mathcal C_{\lambda_0}$ is defined with $W_{\lambda_0}$ evaluated at the coarse pair and $\phi_{\lambda_0}$ evaluated at the fine product $p$. We call $\mathcal C_{\lambda_0}$ the \emph{count reserve}.
\end{remark}

With
\begin{align*}
 C_{\lambda_0}(m)={}&-(B+L)d_0+L[R_\theta(m)-R_\theta(s)]-f(s)+d\\
                 &+2m(1-m)(\lambda_0-A\ln2),
\end{align*}
the late score can be written through the expression
\begin{equation}\label{eq:functional}
\begin{split}
 &C_{\lambda_0}(m)-\beta e
  + \E[(B-A)h(QQ')+\phi_{\lambda_0}(QQ')]
  +\langle\mathcal C_{\lambda_0}\rangle_i\\
 &\qquad+L\left\langle u_i^C-kv_i^C-\frac{\theta}{rL}\E_X\Phi(m_i^C)\right\rangle_i .
\end{split}
\end{equation}

\begin{proposition}[The late score and the functional]\label{prop:c2-functional}
The quantity $Y_i^L+d$ equals \eqref{eq:functional} plus the exact rank term $(L/r)J_\theta(m,\zeta_i)$ and the independent, common, and pooled receiving terms in $Y_i^L$.
\end{proposition}
\begin{proof}
This follows from $\E\hat t=2m(1-m)$ and the displayed definitions.
\end{proof}

\begin{remark}\label{rem:c2-functional}
The rank term and the receiving terms in Proposition~\ref{prop:c2-functional} are evaluated at the same public record as \eqref{eq:functional}. They may therefore be bounded together with \eqref{eq:functional} rather than separately.
\end{remark}

\begin{lemma}[Count reserve at the observed histories]\label{lem:countreserve}
Let $D_a=A-\bar a$. For $0.58\le\lambda_0\le0.80$, let $v_*(p)$ be the minimizing value of $t/(1-p)$ in $\phi_{\lambda_0}(p)$. Define
\[
 O_{\lambda_0}=\E(1-\hat p)\left[\frac{\hat t}{1-\hat p}-v_*(\hat p)\right]^2,
\]
with zero contribution at $\hat p=1$. Then
\[
 \mathcal C_{\lambda_0}\ge 8.14g_i+2D_a O_{\lambda_0}.
\]
\end{lemma}
\begin{proof}
\emph{Step 1: curvature in $t$.}
Write $v=t/(1-p)$ and $z_j=p+a_jt$. Differentiation and the bounds $z_j\ge a_j v$ and $1-z_j\ge(1-p)(1-v)$ give
\[
 \partial_{tt}W_{\lambda_0}(p,t)
 \ge \frac{D_a}{(1-p)v(1-v)}\ge\frac{4D_a}{1-p} .
\]

\medskip\noindent\emph{Step 2: location of the minimizer.}
On the lower edge $t=2u(1-u)$, $u=\sqrt p$, the derivative of $K_0$ in $t$ is
\[
 d(u)=D_a\ln\frac{u}{1-u}+A\ln2+
       \sum_j w_ja_j\ln\frac{1+(1-2a_j)u}{2a_j+(1-2a_j)u}.
\]
The last sum has derivative at least $-\bar a/u$. As $D_a>\bar a$, the edge derivative increases strictly. The elementary values satisfy $d(0.55)<0.58$ and $d(0.70)>0.80$. Thus the minimum is interior until the unique crossing of $d(u)=\lambda_0$, and it then follows the lower edge. The upper edge cannot minimize at $p<1$, since the positive entropy derivative tends to $+\infty$ as $v\to1$.

\medskip\noindent\emph{Step 3: concavity of the envelope.}
The envelope $\phi_{\lambda_0}$ is concave. For any slope $b$ the second directional derivative of $W_{\lambda_0}$ along $(1,b)$ is
\[
 -\sum_j w_j\frac{(1+a_j b)^2}{z_j(1-z_j)}
 +\frac{A(b+v)^2}{(1-p)v(1-v)}.
\]
In the interior, the envelope's second derivative is the minimum of this expression over $b$, by differentiation of the minimizing equation. Taking $b=-v$ makes the positive summand zero. On the edge we take $b=1/u-2$. After multiplication by $p(1-p)$ the positive term is $A(1-u)/(2u)$, whereas the magnitude of the negative term is at least $(3/4)^2\,2u/(1+u)$. Here $1+a_jb\ge3/4$, $1-z_j\le1-p$, and $p/z_j\ge2u/(1+u)$. The negative term dominates for $u\ge0.55$, using $A<0.552$ and monotonicity of both bounds in $u$. The edge adds the term $(d(u)-\lambda_0)(-1/(2u^3))\le0$. The first derivative agrees at the crossing because $\partial_tW_{\lambda_0}=0$ there. This proves concavity, including the endpoints by continuity.

\medskip\noindent\emph{Step 4: the displacement below the fine-pair edge.}
Fix a history $J$ with $x=\hat p\in(0,1)$. The displacement of $\hat t$ below the fine-pair edge is at most $2(\sqrt{x}-\E[\sqrt p\mid J])$, since $\hat t\ge2\E[\sqrt p-p\mid J]$. For $0\le y\le1$,
\[
 2\left(\sqrt{x}+\frac{y-x}{2\sqrt{x}}-\sqrt y\right)
 \le \frac{\sqrt x}{-\ln(1-x)}\KLb(y\Vert x).
\]
To obtain the constant, we compare the second derivatives of $-2\sqrt y$ and $-h(y)$. Their ratio $(1-y)/(2\sqrt y)$ decreases. When integrating twice from $x$ towards $0$, the ratio of the tangent remainders therefore increases as the endpoint moves down. This follows by writing the ratio of the first integrals as a weighted average and repeating for the second integrals. Towards $1$ the ratio is at most its limiting value at $x$. The largest ratio is consequently the one at $y=0$, the coefficient displayed. Averaging in the cell gives the displacement bound with $\sqrt x/[-\ln(1-x)]$ times the conditional Bernoulli divergence.

\medskip\noindent\emph{Step 5: the slope at the constrained minimizer.}
The positive slope at the constrained minimizer is zero in the interior and $d(u)-\lambda_0$ on the active edge. It is at most $D_a[-\ln(1-u)]$ because $A\ln2+\bar a\ln4<0.58\le\lambda_0$. On the active edge $u>0.55$ and
\[
 \frac{u[-\ln(1-u)]}{-\ln(1-u^2)}\le\frac43 .
\]
Indeed the function $f_1(u)=(1-3u/4)(-\ln(1-u))-\ln(1+u)$ has $f_1(0.55)>0.030$ and $f_1'(0.55)>0.060$. Its second derivative has numerator $3u^3+8u^2-9u+2$ over $4(1-u^2)^2$. The numerator increases for $u\ge0.55$. On $[0.55,0.60]$ the second derivative exceeds $-0.019$, by the numerator at $0.55$ and the lower denominator at $0.60$. From $0.60$ onwards the numerator is positive. Hence $f_1>0$.

\medskip\noindent\emph{Step 6: conclusion.}
We apply the supporting quadratic of $W_{\lambda_0}(x,t)$ at its minimizer, using the curvature bound of Step~1. Its linear loss is at most $(4D_a/3)$ times the conditional divergence in the cell. Its quadratic gain is at least $2D_a$ times the contribution to $O_{\lambda_0}$. The cells $x=0,1$ have zero displacement and can be treated by continuity. We average over $J$ and use concavity to obtain $\E\phi_{\lambda_0}(\hat p)\ge\E\phi_{\lambda_0}(p)$. The mean conditional divergence is $g_i$. Finally, $(4/3)D_a<0.565$ and $B-A-0.565>8.14$. The elementary logarithm comparisons here follow by the rational bounds of Appendix~\ref{app:log}. This proves the claimed reserve.
\end{proof}

\subsection{A rank shift and a bound for the common cell}\label{sec:c2-common}

For $0\le b\le k$, put
\[
 d_s(b)=\max_{0\le v\le s(1-s)}[b v-J_\theta(s,v)/r].
\]

\begin{lemma}[Rank shift]\label{lem:c2-rankshift}
Let $0\le b\le k$. The quantity
\[
 J_\theta(m,v)/r-bv+d_s(b)
\]
is nonnegative for $m\ge s$ and $0\le v\le m(1-m)$.
\end{lemma}
\begin{proof}
With $y=m^2+v$ and $z=\theta m+ry$, the derivative in $m$ of $h'(z)-h'(y)$ at fixed $v$ has the sign of
\[
 2m^2(1-m)+2mr(m-y)^2-y(1-y).
\]
For $1/2\le m\le1/\sqrt2$ this is nonnegative, since the first term is at least $1/4$. For $m\ge1/\sqrt2$, we use $y(1-y)\le m^2(1-m^2)$. Integrating the resulting monotonicity of $\partial_v J_\theta(m,v)$ from $0$ to $v$, we obtain $J_\theta(m,v)\ge J_\theta(s,v)$. The definition of $d_s$ proves nonnegativity.
\end{proof}

\begin{remark}\label{rem:c2-rankshift}
Lemma~\ref{lem:c2-rankshift} is used as follows. Write the rank term of Proposition~\ref{prop:c2-functional} as
\[
 \frac Lr J_\theta(m,\zeta_i)=L\Big[\frac{J_\theta(m,\zeta_i)}{r}-b\zeta_i+d_s(b)\Big]+Lb\zeta_i-Ld_s(b).
\]
The bracket is nonnegative by Lemma~\ref{lem:c2-rankshift}. Since $\zeta_i=\langle v_i^C\rangle_i$, adding the term $Lb\zeta_i$ to \eqref{eq:functional} replaces $k$ by $k_b=k-b$ in the last term of \eqref{eq:functional}. Thus the sum of \eqref{eq:functional} and the rank term is bounded below by \eqref{eq:functional} with $k_b$ in place of $k$ in its last term, minus $Ld_s(b)$. The variance here is $\zeta_i$, the average of $v_i^C$ over the remaining mask, and not the variance of a fitted law.
\end{remark}

\begin{lemma}[A common-cell bound]\label{lem:common}
Let $F_0(p)=h(p)-k_b p$ for $k_b\ge0$. Given a common label $C'$, let $Q_1,Q_2$ be independent draws from the conditional omission law given $C'$, and put $m_{C'}=\E[Q_1\mid C']$, $m=\E Q_1$, $v=\Var(m_{C'})$ and $u=\E h(Q_1Q_2)$. For $0<t^2\le\max F_0$ let $z_t$ be the largest $x$ with $F_0(x^2)\ge t^2$, and put
\[
 L_t(x)=\begin{cases}2t\sqrt{F_0(x^2)}-t^2,&x\le z_t,\\F_0(x^2),&x\ge z_t.\end{cases}
\]
For $\delta\ge0$, $0<b_h<1$, and $\delta b_h<t_+^2\le\max F_0$, put $t_-^2=t_+^2-\delta b_h$. Then
\begin{align*}
 u-k_bv-\delta\E(b_h-m_{C'})_+
 \ge{}& k_bm^2-t_+^2\\
 &+\E \min\{L_{t_+}(Q_1)+t_+^2,\
            L_{t_-}(Q_1)+t_-^2+\delta Q_1\}.
\end{align*}
\end{lemma}
\begin{proof}
\emph{Step 1: a two-point inequality.}
We first show that $\E F_0(Q_1Q_2)\ge\E L_t(Q_1)$ for each $t$. For $x\le z_t$ put $r_t(x)=|\sqrt{F_0(x^2)}-t|$, and use $r_t(x)=0$ for $x>z_t$. Thus $L_t(x)=F_0(x^2)-r_t(x)^2$. For $x,y\le z_t$, concavity of the logarithm of $w\mapsto F_0(\exp(-w))$ on its positive domain gives $F_0(xy)\ge\sqrt{F_0(x^2)F_0(y^2)}$. That concavity follows from the expansion
\[
 \exp(w) F_0(\exp(-w))=1-k_b+w-\sum_{j\ge1}\frac{\exp(-jw)}{j(j+1)}.
\]
The expression on the right is concave, and its logarithm is concave where positive. Boundary cases follow by continuity. Consequently
\[
 D(x,y):=F_0(x^2)+F_0(y^2)-2F_0(xy)\le (r_t(x)+r_t(y))^2 .
\]
This also holds if some rate exceeds $z_t$. For $x\le y$ and $y$ beyond the square root of the maximizer of $F_0$, the derivative of $D(x,y)$ in $y$ is nonpositive. It is $2[y^2 F'_0(y^2)-xy F'_0(xy)]/y$. The function $pF'_0(p)$ is nonnegative before the maximizer, and decreases on and after the maximizer. For $x\le z_t<y$ we compare with $D(x,z_t)$, and for $z_t\le x\le y$ we compare with $D(x,x)=0$.

\medskip\noindent\emph{Step 2: one cell.}
In a cell of fixed mean $m_{C'}$, the expected $F_0$ of the product is concave in the probabilities on its finite support. Indeed its formula is
\[
 (1-k_b)m_{C'}^2-2m_{C'}\E[Q_1\ln Q_1\mid C']-
 \sum_{j\ge2}\frac{(\E[Q_1^j\mid C'])^2}{j(j-1)}.
\]
Subtracting $\E L_t(Q_1)$ leaves a concave objective. At an extreme law there are at most two support points, since only mass and mean are fixed. For masses $a$ and $1-a$ at $x$ and $y$, the difference is bounded below by $(a r_t(x)-(1-a)r_t(y))^2$, by the preceding bound on $D(x,y)$. This proves the first assertion cell by cell.

\medskip\noindent\emph{Step 3: the two levels.}
Finally we use $t_+$ if $m_{C'}\ge b_h$ and $t_-$ otherwise, and use $\E[Q_1Q_2]=m^2+v$. The two resulting affine expectations in the law of $Q_1$ each dominate the expectation of their pointwise minimum. This yields the stated common-cell bound.
\end{proof}

\begin{remark}\label{rem:c2-common}
In the application $b_h=0.09$ and $\delta=0.50\theta/(rL)$. Lemma~\ref{lem:common} bounds the common-cell term from below by the expectation of an explicit function of the single draw $Q_1$. It does not treat the count reserve, the product kernel or the constraints on $e$ and $\psi$; these are combined with it in the appendices in which the lemma is applied.
\end{remark}

\subsection{The finite-support reduction in the last interval}\label{sec:c2-finite}

In this subsection the comparison in the last interval of Estimate~\ref{cond:bands} is reduced to laws of finite support on a grid. The reduction does not assume that the omission forecast takes only two values.

\begin{lemma}[Support of the vertices]\label{lem:c2-vertex}
Consider the probability laws on a fixed finite grid which have specified mass and mean, and entropy and feature moments in closed intervals. Every vertex of this polytope has support of size at most four. Thus a concave lower bound on this polytope can be checked at its one-, two-, three- and four-point vertices.
\end{lemma}
\begin{proof}
There are two equality constraints and at most two independent active moment boundaries. A vector supported on more grid points has a nonzero perturbation preserving the active equalities, and sufficiently small perturbations in both directions preserve the slack inequalities and nonnegativity.
\end{proof}

\begin{remark}\label{rem:c2-vertex}
Lemma~\ref{lem:c2-vertex} reduces the verification of such a lower bound to finitely many vertices. The bound still has to be evaluated at these vertices; this is done in Appendix~\ref{app:last-band}.
\end{remark}

\paragraph{Rounding to a grid.}
One may transfer a continuous forecast to such a grid by rounding to neighbouring points with the same conditional mean. For a cell $[a,b]$ write $\operatorname{ch}_{[a,b]} f$ for the chord of $f$.

\begin{lemma}[Rounding error]\label{lem:c2-rounding}
The rounding reduces the entropy moment by at most $\sup_{[a,b]}(h-\operatorname{ch}_{[a,b]}h)$ and increases the feature moment by at most
\[
 \frac{0.09 b}{1-0.91 b}\,\sup_{[a,b]}(h-\operatorname{ch}_{[a,b]}h).
\]
\end{lemma}
\begin{proof}
We have $\chi''\le[0.09b/(1-0.91b)](-h'')$ on the cell. The inequality for their chord gaps follows by comparing functions with zero values at both endpoints.
\end{proof}

Applying this rounding inside each common cell preserves the mean of that cell, and hence preserves the relevant variance. The product and conditional count terms are compared under this rounding in Appendix~\ref{app:last-band}, including the rounding error and evaluation at the finite vertices.

\paragraph{Vertex weights.}
The vertex weights on a prescribed grid have a closed form. Choose the two outermost rates $a<b$ in the support of a vertex. With only these rates present, the masses giving mean $m$ are
\[
 w_a^0=\frac{b-m}{b-a},\qquad w_b^0=\frac{m-a}{b-a}.
\]
Let $\ell_h$ and $\ell_\chi$ be the affine chords of $h$ and $\chi$ on $[a,b]$. For an interior rate $x$ put
\[
 H_x=h(x)-\ell_h(x)>0,\qquad F_x=\ell_\chi(x)-\chi(x)>0.
\]

\begin{proposition}[Vertex weights]\label{prop:c2-weights}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Inserting mass $w_x$ at an interior rate $x$ increases the entropy by $w_x H_x$ and decreases the feature by $w_x F_x$.
\item For one interior rate, an active entropy boundary $e_*$ fixes $w_x=(e_*-\ell_h(m))/H_x$. An active feature boundary $f_*$ fixes $w_x=(\ell_\chi(m)-f_*)/F_x$.
\item When both boundaries are active and the two interior rates are $x<y$, put $E_*=e_*-\ell_h(m)$, $F_*=\ell_\chi(m)-f_*$ and $r_x=F_x/H_x$, $r_y=F_y/H_y$. Then
\begin{equation}\label{eq:four-weights}
 w_x=\frac{r_y E_*-F_*}{(r_y-r_x)H_x},\qquad
 w_y=\frac{F_*-r_x E_*}{(r_y-r_x)H_y}.
\end{equation}
\item The final outer weights are the initial outer weights minus the two interpolating contributions. A vertex is feasible precisely when all the resulting weights are nonnegative and its unused moment constraints are satisfied. Endpoints where a weight vanishes are included in the smaller support cases.
\end{enumerate}
\end{proposition}
\begin{proof}
Inserting mass $w_x$ at an interior rate $x$ replaces $w_x(b-x)/(b-a)$ at $a$ and $w_x(x-a)/(b-a)$ at $b$. It therefore increases the entropy by $w_xH_x$ and decreases the feature by $w_xF_x$. This gives the first two assertions. In the third, solving the two equations gives \eqref{eq:four-weights}; the denominator is nonzero by Lemma~\ref{lem:c2-ratio} below. The fourth assertion follows from the first.
\end{proof}

\begin{lemma}[Positivity of the denominator]\label{lem:c2-ratio}
For interior rates $x<y$ we have $r_y>r_x$. In particular the denominator in \eqref{eq:four-weights} is strictly positive.
\end{lemma}
\begin{proof}
The chord gaps have integral representations with kernel
\[
 G(x,t)=\begin{cases}(b-x)(t-a)/(b-a),&t\le x,\\
                     (x-a)(b-t)/(b-a),&t\ge x.
        \end{cases}
\]
Thus $r_x$ is the mean of the increasing function $\chi''(t)/[-h''(t)]$ under the measure with density proportional to $G(x,t)(-h''(t))$. For $x<y$, the ratio $G(y,t)/G(x,t)$ is nondecreasing in $t$ and strictly increasing on $(x,y)$. Taking covariance under the measure for $x$ proves that $r_y>r_x$. The integral representations remain valid for the endpoint grid cells by continuity.
\end{proof}

Lemma~\ref{lem:c2-vertex}, Proposition~\ref{prop:c2-weights} and Lemma~\ref{lem:c2-ratio} prove the stated vertex enumeration without any assumption about the number of atoms in the forecast before rounding.

\paragraph{Concave kernels.}
For completeness, we record two concavity statements.

\begin{lemma}[Concavity of a product kernel]\label{lem:c2-kernel}
A product kernel of the form
\[
 K(p)=c_0+c_1p-c_\ell p\ln p-\sum_{k\ge2}c_kp^k,
 \qquad c_\ell,c_k\ge0,\qquad \sum_{k\ge2}c_k<\infty,
\]
is concave on $[0,1]$. At fixed mean $m$ its expectation on two independent copies of one law is also concave in that law.
\end{lemma}
\begin{proof}
The logarithmic part contributes $-2c_\ell m\E[Q\ln Q]$, which is linear in the law, and the remaining nonlinear terms are $-c_k(\E Q^k)^2$.
\end{proof}

Consequently a lower bound which is the sum of the expectation of such a product kernel on two independent copies of a law and of a term that is affine in the law is concave in the law at fixed mean, and can therefore be checked at the vertices of Lemma~\ref{lem:c2-vertex}. If one keeps an additional quadratic term on a grid, one can use the following general concave lower envelope.

\begin{lemma}[Concave envelope for a grid kernel]\label{lem:c2-envelope}
Let $K_g$ be the symmetric matrix of the values of the resulting kernel at the pairs of grid points, let $P_0$ project orthogonally off the constant vector and the vector of grid rates, and write $P_0K_gP_0=G_+-G_-$ with $G_+,G_-$ its positive and negative spectral parts. For a probability vector $w$ of prescribed mean, $v_0=(I-P_0)w$ is fixed. For any anchor $a_0$,
\begin{align*}
 w^{\mathsf T}K_gw\ge{}&-w^{\mathsf T}G_-w
       +2w^{\mathsf T}(K_gv_0+G_+a_0)\\
       &-v_0^{\mathsf T}K_gv_0-a_0^{\mathsf T}G_+a_0 .
\end{align*}
The right side is concave in $w$.
\end{lemma}
\begin{proof}
Expand $w=P_0w+v_0$ and use $(w-a_0)^{\mathsf T}G_+(w-a_0)\ge0$.
\end{proof}

Since the right side is concave in $w$, it admits the same vertex reduction. The directed lower bounds for the resulting objectives are evaluated in Appendix~\ref{app:last-band}.

\appendix
\sloppy
\section{Elementary logarithm bounds}\label{app:log}

The logarithm comparisons invoked in the preceding sections follow from the rational enclosures of this section.

\begin{lemma}[Rational enclosure of the logarithm]\label{lem:c2-log}
For $1\le v\le2$ set $z=(v-1)/(v+1)$ and
\[
 L_j(v)=2\sum_{k=0}^{j-1}\frac{z^{2k+1}}{2k+1},\qquad
 U_j(v)=L_j(v)+\frac{2z^{2j+1}}{(2j+1)(1-z^2)}.
\]
Then $L_j(v)\le\ln v\le U_j(v)$.
\end{lemma}
\begin{proof}
Integrating the geometric series for $(1-z^2)^{-1}$ gives $L_j(v)\le\ln v\le U_j(v)$.
\end{proof}

For a positive rational $x=2^b v$ with $1\le v\le2$, we use the same bounds for $\ln2$, reversing endpoints when multiplying by a negative integer $b$.

\begin{proposition}[Certified enclosures]\label{prop:c2-enclosures}
Substituting $j=12$ in the rational expressions of Lemma~\ref{lem:c2-log}, with the reduction to $1\le v\le2$ described after it, gives the following enclosures: each quantity is strictly greater than its lower bound and strictly less than its upper bound. The enclosures use only the constant definitions of Section~\ref{sec:c1-setup}, the function $A_0(x)=h(x)/x$ and $h(x)=-x\ln x-(1-x)\ln(1-x)$; rows 9--12 refer to the functions $d$ and $f_1$ defined in Steps~2 and~5 of the proof of Lemma~\ref{lem:countreserve}.
\begin{center}
\begin{tabular}{rlrr}
\toprule
No. & Quantity & Lower bound & Upper bound\\
\midrule
1 & $s h(0.82)-0.350(0.82)$ & $0.001$ & $0.003$\\
2 & $s h(0.82^2)-0.82h(0.82)$ & $0.000020$ & $0.000021$\\
3 & $0.640 A_0(0.844)$ & $0.3283$ & $0.3284$\\
4 & $h(0.08676)$ & $0.2949$ & $0.295$\\
5 & $C_0-\theta\epsilon-rd$ & $0.0000364$ & $0.0000365$\\
6 & $-\ln(0.3888)$ & $0.940$ & $0.945$\\
7 & $A=\sum_j w_jh(a_j)/\ln2$ & $0.551$ & $0.552$\\
8 & $A\ln2+\bar a\ln4$ & $0.55$ & $0.58$\\
9 & $d(0.55)$ in Step~2 of the proof of Lemma~\ref{lem:countreserve} & $0.55$ & $0.58$\\
10 & $d(0.70)$ in Step~2 of the proof of Lemma~\ref{lem:countreserve} & $0.80$ & $0.86$\\
11 & $f_1(0.55)$ in Step~5 of the proof of Lemma~\ref{lem:countreserve} & $0.030$ & $0.032$\\
12 & $f_1'(0.55)$ in Step~5 of the proof of Lemma~\ref{lem:countreserve} & $0.060$ & $0.063$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\section{Details of the certified estimates}\label{app:details}

Each subsection of this appendix proves one ingredient of Estimates~\ref{cond:ext},
\ref{cond:outer} and \ref{cond:bands}; Appendix~\ref{app:exterior-reassembly} also records the
analogous identity \eqref{eq:c4-D} for a separate experiment at frequency bound $0.39$. Every
subsection states its own set-up, and its notation is local to it. Equations are numbered
consecutively through the appendix. References of the form [S$n$] point to the list of
supplementary records in Appendix~\ref{app:records}; the full statements and proofs of those
records are indexed in \code{anc/proof/records.json}. To run individual checks from
this appendix or from those records, prepare the calculation directory as
described in Section~\ref{sec:c10-replay}.

\paragraph{Correspondence with the main text.}
The records below are written in the notation in which they were first proved, which differs in a
few places from that of Sections~\ref{sec:deletion}--\ref{sec:signs}. The dictionary is as follows.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Main text & Appendix~\ref{app:details}\\
\midrule
$E_i^A$, $Y_i^L$ (Section~\ref{sec:pair}) & $\mathcal E_i^A$, $\mathcal Y_i^L$ (defined in Appendix~\ref{app:outer-domain})\\
$P_i^{\rm pair}=Y_i^L+d+E_i^A/r$ & $P_i^{\rm pair}=\mathcal Y_i^L+0.00145+\mathcal E_i^A/r$\\
$\sum_jw_j\bigl[\tfrac{\theta}{r}P_{j,i}^A+\langle P_{j,i}\rangle_i\bigr]$ & $P_i^{\rm rec}$\\
$J_\theta$, $g_i$, $\epsilon$ & $j_\theta$, $g_i^K$, $\epsilon_A$\\
$w_j$, $\bar a$, $f$, $\nu$ & $\omega_j$ (or $w_j$), $a$ (or $a_*$), $f_*$, $\nu_*$\\
$C_0$ & $C_0(T)$ at $T=9.55$\\
$\mathcal D_{\rm disp}$ (Section~\ref{sec:analytic}) & $\mathcal D_E$ (orientation dispersion)\\
\bottomrule
\end{tabular}
\end{center}
Some letters are used with different meanings in different subsections. The following
correspondences concern the symbols for which a confusion is most likely.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Main text & Appendix~\ref{app:details} & Where\\
\midrule
$\mathcal D_E$ (exterior debit, Section~\ref{sec:c1-exterior-terms}) & $D_E$ & \ref{app:exact-receipt}\\
$u_i$, $P_X$, $A_j/j$ & $A_i^{\rm iid}$, $P$, $t_j$ & \ref{app:exact-receipt}\\
$1-m_i=\Pr(X_i=1)$ & $p_i$ & \ref{app:exact-receipt}\\
$\langle\cdot\rangle_i$, public record & $\E_i^L$, $\mathcal H_i$ & \ref{app:full-exterior}\\
$\alpha_i^*$, $R_0$, $\F_{P,x}$ (Section~\ref{sec:c2-dominated}) & $\alpha_i$, $R$, $F_z$ & \ref{app:max-first}, \ref{app:exterior-reassembly}\\
$C_R$, $C_D$ (Section~\ref{sec:c2-dominated}) & $C_R^{\rm rec}$, $C_D^{\rm rec}$ & \ref{app:max-first}, \ref{app:exterior-reassembly}\\
$p$, $\rho$, $t^A$ (Section~\ref{sec:c2-early}) & $Q_i^A$, $\rho_A$, $t_i^A$ & \ref{app:outer-domain}\\
$\lambda_0$ (Section~\ref{sec:c2-count}) & $\ell$ & \ref{app:lower-bands}\\
$\lambda_0$ (Section~\ref{sec:c2-count}) & $\lambda$ & \ref{app:adjacent-bands}\\
\bottomrule
\end{tabular}
\end{center}
In particular, the letter $\mathcal D_E$ denotes the exterior debit in the main text and the
orientation dispersion in Appendices~\ref{app:full-exterior}--\ref{app:exterior-reassembly}; the
letter $\lambda$ denotes the receipt reserve in the main text and in
Appendices~\ref{app:exact-receipt}--\ref{app:exterior-reassembly}, and a slope in
Appendix~\ref{app:adjacent-bands}; and $p_i$ denotes $1-m_i^2$ in the menu of marks of
Appendix~\ref{app:full-exterior}.

The exterior term $\mathcal X_E^*$ of the main text enters the appendix through the quantity
$\mathcal W_{\rm ad}(T)+B(\Xi_E+I_0)$, where $\mathcal W_{\rm ad}(T)$ is defined in
Appendix~\ref{app:full-exterior}: the right side of \eqref{eq:cert-exterior} is exactly
$B(\Xi_E+I_0)+\mathcal W_{\rm ad}(T)$, so that Proposition~\ref{prop:c2-certext} reads
$\mathcal X_E^*\ge\mathcal W_{\rm ad}(T)+B(\Xi_E+I_0)$. Moreover the site term of
Appendix~\ref{app:full-exterior} satisfies
$\mathcal E_i^A+r\mathcal Y_i^L=Y_i(T)+rP_i^{\rm rec}+\theta\epsilon_A$. Hence, at $T=9.55$ and on the order of Section~\ref{sec:deletion}
(Proposition~\ref{prop:c4-transfer}), the comparison \eqref{eq:c3-ext-1} is the paired identity
\eqref{eq:paired} in which $\mathcal X_E^*$ has been replaced by this lower bound.

\paragraph{How the three estimates are obtained.}
\begin{itemize}
\item \emph{Estimate~\ref{cond:ext}.} By Proposition~\ref{prop:c2-certext} it suffices to show that
 $\mathcal W_{\rm ad}(T)+B(\Xi_E+I_0)\ge0$ at $T=9.55$; this is the content of
 Corollary~\ref{cor:c2-extsign}, whose inputs are the following. Proposition~\ref{prop:c3-ext}
 bounds the payment $\mathcal W_{\rm ad}(T)$ from below by a sum of nonnegative terms on the
 deletion order. Proposition~\ref{prop:c4-transfer} shows that this remains true when the sites
 outside a set $P$ of representatives of the maximal incidence classes are deleted first, which is
 the order fixed in Section~\ref{sec:deletion}. Proposition~\ref{prop:c4-reassembly} then writes
 $\mathcal W_{\rm ad}+B(\Xi_E+I_0)$ as the sum \eqref{eq:c4-B} of nonnegative groups. The pooled
 entropy identity of Proposition~\ref{prop:c3-receipt-identity} is the input to
 Proposition~\ref{prop:c2-certext}.
\item \emph{Estimate~\ref{cond:outer}.} This is
 Proposition~\ref{prop:c5-outer}\ref{it:c5-outer-i} and~\ref{it:c5-outer-iii}, applied on the
 order of Section~\ref{sec:deletion}, as it is in
 Appendices~\ref{app:lower-bands}--\ref{app:last-band}; see
 Proposition~\ref{prop:c4-transfer}(iii) for the records that hold unchanged on that order. The
 early payment is nonnegative, and the shifted late score $\mathcal Y_i^L+d$ is nonnegative off an
 event $\mathcal U_i$ on which $0.629<q_i<0.870$ and $m_i<0.640$. The paid range $q_i\le0.629$
 rests on Proposition~\ref{prop:c5-low-scalar}. The same remark about the order applies to the
 intermediate statements of Appendices~\ref{app:very-low}--\ref{app:inner-band}.
\item \emph{Estimate~\ref{cond:bands}, first range.} This is
 Proposition~\ref{prop:c8-main}\ref{it:c8-pair}, with the scalar bound of
 Proposition~\ref{prop:c8-main}\ref{it:c8-scalar}.
\item \emph{Estimate~\ref{cond:bands}, second range.} This is
 Proposition~\ref{prop:c7b-pair}\ref{it:c7b-tests} and~\ref{it:c7b-empty}: on $\mathcal U_i$ the
 positive rows of the table cover every record with $0.800\le q_i\le0.844$ or
 $0.85635\le q_i<0.870$, and off $\mathcal U_i$ the claim is Estimate~\ref{cond:outer}.
\item \emph{Estimate~\ref{cond:bands}, third range.} This is Proposition~\ref{prop:c9-main}. The
 premise $\psi_i\le0.158$ is supplied by \eqref{eq:feature}; see also
 Proposition~\ref{prop:c7b-pair}\ref{it:c7b-feature}.
\end{itemize}

\paragraph{Where the lemmas of Section~\ref{sec:analytic} are used.}
The analytic statements of Section~\ref{sec:analytic} correspond to the following steps of the
records below.
\begin{itemize}
\item Lemma~\ref{lem:stop} and Proposition~\ref{prop:c2-early} correspond to
 Proposition~\ref{prop:c5-outer}\ref{it:c5-outer-i} (Step~1 of its proof), where the early payment
 $\mathcal E_i^A$ is shown to be nonnegative.
\item Lemma~\ref{lem:countreserve} corresponds to the terms $8.14g+2D_aO$ in \eqref{eq:c8-1}
 (Step~4 of the proof of Proposition~\ref{prop:c8-main}) and to the count reserve
 $8.14g+2D_aO_\lambda$ behind \eqref{eq:c7b-1} (Step~2 of the proof in
 Appendix~\ref{app:adjacent-bands}).
\item Lemma~\ref{lem:common} corresponds to Lemma~\ref{lem:c8-common}.
\item Lemma~\ref{lem:c2-rankshift} corresponds to the nonnegativity of the rank reserve, which is written
 $Q(b)$ in Appendix~\ref{app:adjacent-bands} and $Q_i^{\rm rank}(b)$ in
 Appendix~\ref{app:last-band}.
\item The finite-support reduction of Section~\ref{sec:c2-finite} is carried out in
 Appendix~\ref{app:last-band}.
\end{itemize}
In these places the records cite supplementary records for the corresponding statements.

\paragraph{The signed form of the conclusion.}
The records also state the conclusion in a signed form, which gives a second reading of the end of
the proof in Section~\ref{sec:signs}. Proposition~\ref{prop:c5-outer}\ref{it:c5-outer-ii} confines
the negative part of the shifted late score $\mathcal Y_i^L+d$ (hence, as $\mathcal E_i^A\ge0$, of
the paired score $P_i^{\rm pair}$) to the event $\mathcal U_i$; the comparison \eqref{eq:c8-2}
confines it to an event $\mathcal J_i\subseteq\mathcal U_i$, obtained by intersecting
$\mathcal U_i$ with $\{0.800<q_i<0.870\}$ and removing the events paid in Propositions~\ref{prop:c6-fitted}, \ref{prop:c6-separated}
and~\ref{prop:c7a-main}; and
Proposition~\ref{prop:c7b-signed} confines it to the event
$\mathcal J'_i\subseteq\mathcal J_i\cap\{0.844<q_i<0.85635\}$, giving
\[
 r\sum_{i\in V}\E\bigl[\ind_{\mathcal J'_i}(-P_i^{\rm pair})_+\bigr]
 \ \ge\ [C_0-\theta\epsilon-rd]\,n+\mathcal X_E+r\sum_{i\in V}\E(P_i^{\rm pair})_+ ,
\]
which is \eqref{eq:c7b-2}; here $\mathcal X_E=\mathcal W_{\rm ad}+B(\Xi_E+I_0)\ge0$. Every point of
$\mathcal J'_i$ has $s\le m_i<0.640$, $e_i>0.295$ and $0.844<q_i<0.85635$, so
$P_i^{\rm pair}>0$ there by Proposition~\ref{prop:c9-main}. The left side therefore vanishes, while
the right side is at least $0.00003644104\,n>0$. This is the same contradiction as in
Section~\ref{sec:signs}.

\subsection{Entropy of the pooled high word}\label{app:exact-receipt}
\recordnote{9df1eb8b6a871da9}

This subsection gives an exact formula for the entropy of the pooled high word of $j$ returns
(Proposition~\ref{prop:c3-receipt-identity}) and derives from it a comparison under a frequency
bound (Proposition~\ref{prop:c3-receipt-cap}). The pooled entropy identity is used in
Section~\ref{sec:analytic}.

\paragraph{Set-up and notation.}
We write $h$ for the binary entropy, $H$ for Shannon entropy, $D$ for relative entropy, and $\Law$
for the law of a random variable.
Let $\F$ be a finite union-closed family of $N\ge2$ distinct sets with finite nonempty support $U$,
and let $V\subseteq U$ be a nonempty set of sites, with exterior $E=U\setminus V$. We use two
independent uniform members $X,Y$, their union $Z=X\cup Y$, their coordinatewise multiplicity $K$
on $V$, and the exterior order after $V$ from \rec{197e50a5e76a59c0}. For each integer $j\ge2$ we
use $j$ ordered returns that are independent given the same receipt $(K,Z\cap E)$. Write
$P=\Law(X\cap V)$, $U_j$ for the first opposing high pool, $a_j=2^{-j}$, $r_j=1-a_j$, and
$t_j=h(a_j)/\ln(2^j)$. Let $\Gamma_j$, $J_{{\rm pre},j}$, $J_{{\rm or},j}$, $D_{{\rm bit},j}$ be the
quantities of \rec{197e50a5e76a59c0} for these returns and this exterior. We also use the common
quantity $\lambda=H(Z\cap E\mid K)-L_E$, where $L_E$ is the independent supplied-history exterior
entropy.

At any site $i$ write $p_i=\Pr(i\in X)$, $Q_i$ for its omission forecast given its predecessor set
at a fixed order, and $Q'_i$ for the corresponding independent forecast for $Y$. Put
$e_i=\E h(Q_i)$ and $A_i^{\rm iid}=\E h(Q_i Q'_i)$, so that $L_E=\sum_{i\in E} A_i^{\rm iid}$, and
define the exterior debit
\[
 D_E=\sum_{i\in E}[2(1-p_i)e_i-A_i^{\rm iid}].
\]

\begin{proposition}[Entropy of the pooled high word]\label{prop:c3-receipt-identity}
For every integer $j\ge2$ there is a quantity $\mathscr S_j\ge0$, which is a sum of nonnegative
local terms along the same exterior order, such that
\begin{equation}\label{eq:c3-receipt-1}
 \frac{J_{{\rm or},j}}{2}
 =a_j\left[D_E-(j-1)\lambda+\Gamma_j+(1-2/j)J_{{\rm pre},j}+\mathscr S_j\right].
\end{equation}
Consequently the entropy of the pooled high word is exactly
\begin{equation}\label{eq:c3-receipt-2}
\begin{split}
 H(U_j)={}&\ln N-r_j L_E-a_jD_E+(j-1)\lambda-\Gamma_j
  -(1-2a_j/j)J_{{\rm pre},j}\\
  &-a_j\mathscr S_j-\tfrac12D_{{\rm bit},j}-D(\Law(U_j)\Vert P).
\end{split}
\end{equation}
\end{proposition}

\paragraph{Notation for the comparison under a frequency bound.}
Suppose that $0<p_0<c\le2/5$, that $p_i\le c$ at every site, and that $p_i\ge p_0$ on $V$. Let
\begin{gather*}
 n=|V|,\qquad s=1-c,\qquad \gamma=2s-1,\qquad g=\ln2-h(s),\\
 d_0=h(s^2)-h(s),\qquad b=-d_0-\gamma g .
\end{gather*}
Put
\begin{gather*}
 C=\TC(X\cap V),\qquad M=\sum_{i\in V}(c-p_i),\qquad D_K=\TC(K),\qquad
 H_E=H(X\cap E\mid X\cap V),\\
 \ell=\ln N-\sum_{i\in U}A_i^{\rm iid},\qquad
 S_H=\sum_{i\in V}(A_i^{\rm iid}-e_i-d_0),\qquad
 \mathcal E=(1+\gamma)H_E-L_E .
\end{gather*}
Here total correlation is the sum of singleton entropies minus the vector entropy. Averages over any
independent public random order of $V$ are allowed for $\ell$ and $S_H$, with the same exterior
order kept. Fix finitely many arities $j\ge2$ with nonnegative weights $\theta_j$ summing to one, and
let a bar denote the weighted average. Let $f_j(c)$, $m_*$, $\kappa$ be the numbers of
\rec{3af70b561935669b} for these arities and for $p_0$, $c$, and write $\delta=(1+\gamma)\bar r-1$
and $e'=\overline{j-1}$. Define
\begin{align*}
 \mathcal D'=\sum_j\theta_j\Bigl[&(1-t_j)\Gamma_j+(1-2a_j/j)J_{{\rm pre},j}+a_j\mathscr S_j
 +\tfrac12D_{{\rm bit},j}\\
 &+D(\Law(U_j)\Vert P)+(j-1)(\ell-\lambda)\Bigr].
\end{align*}

\begin{proposition}[Comparison under a frequency bound]\label{prop:c3-receipt-cap}
Under the hypotheses and with the notation of the preceding paragraph, $\mathcal D'\ge0$, and on the
same family
\begin{equation}\label{eq:c3-receipt-3}
\begin{split}
 &[\overline{f_j(c)}+\delta(g+b/\gamma)]\,n
 +m_*M+\mathcal D'+2(1-\bar r)\sum_{i\in E}(c-p_i)e_i\\
 &\qquad\le
 [\overline{2j t_j-1}]\,C+\kappa D_K+\delta S_H/\gamma
 +\frac{(1-\bar r)(1-\gamma)}{\gamma}\mathcal E
 +(e'+\delta/\gamma)\ell.
\end{split}
\end{equation}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:c3-receipt-identity}]
We write $I$ for mutual information, and we use the returns and the entropy identities of
\rec{197e50a5e76a59c0}.

\medskip\noindent\emph{Step 1: A lower bound for the pool bit entropies at one exterior site.}
Fix an exterior site $i$ and an arity $j$. Put $k=1/a_j$, let $T=Z_i$ be the union presence bit, let
$R_i=(K,Z\cap E_{<i})$ be the shared receipt before this exterior site, and let $C_b$ consist of $K$
and the ordered predecessor pair of return $b$, $1\le b\le j$. Write $C_*$ for $K$ and all $j$
ordered predecessor pairs. Both $C_*$ and each $C_b$ determine $R_i$. Write
$B_b=(B_{b,1},B_{b,2})$ for the two presence bits in return $b$ at $i$. Each $B_b$ has OR $T$. Each
pair with its receipt has the law of $(X,Y)$ with its receipt, so given $C_b$ its next bits are two
independent Bernoulli variables with the forecasts of the uniform law on $\F$.

At a fixed value of $C_*$, put $u=\Pr(T=0\mid C_*)$ and
$v_\sigma=\Pr(T=1,\ W_{\sigma,i}=0\mid C_*)$, where $W_{\sigma,i}$ is the presence bit in the pool
indexed by the vector $\sigma$ of one arm choice in each return. On $T=0$ all $k$ pools omit the
bit. On $T=1$ at most one does, since all returns have OR one. For any return $b$ split the
orientations into the two groups by the selected arm $l$ of that return, and let
$v_{b,l}=\sum_{\sigma:\sigma_b=l}v_\sigma$. The disjoint omission events in that group imply that
arm $l$ omits. Thus
\[
 u\le u+v_{b,l}\le\Pr(B_{b,l}=0\mid C_*).
\]
The sum of the group entropies is at least $(k/2-1)h(u)+h(u+v_{b,l})$ by concavity of $h$: the
vector of increments at the group's coordinates is a convex combination of vectors putting its
entire sum at one coordinate. Also
\[
 h(u+v_{b,l})\ge\min\{H(T\mid C_*=c_*),\,H(B_{b,l}\mid C_*=c_*)\}
\]
at this fixed value $c_*$, by concavity on the interval between the displayed endpoints. Both
entropies in the minimum are at least $H(T\mid B_{b,3-l},C_*=c_*)$. For the arm entropy, on
$B_{b,3-l}=0$ the conditional OR equals the selected bit and on $B_{b,3-l}=1$ it is pinned, so the
OR conditional entropy is bounded by the conditional selected-bit entropy and then by its marginal
entropy.

Therefore the conditional quantity
\[
 G_i=\sum_\sigma h(u+v_\sigma)-(k-1)h(u)
\]
is at least
\[
 H(T\mid B_{b,1},C_*=c_*)+H(T\mid B_{b,2},C_*=c_*)-H(T\mid C_*=c_*)
\]
for each $b$. By the arm-swap symmetry from \rec{197e50a5e76a59c0} the $k$ integrated conditional
pool bit entropies are equal, with their exact associated predecessor records. Thus
$\E G_i=kJ_{{\rm or},j,i}/2$, where the last subscript denotes the contribution from $i$. Let
$S_{i,0}\ge0$ be the difference between $\E G_i$ and the average of the proved bounds over $b$.

\medskip\noindent\emph{Step 2: Evaluation of the bounds; proof of \eqref{eq:c3-receipt-1}.}
Put $d_i=2(1-p_i)e_i-A_i^{\rm iid}$ and $z_i=A_i^{\rm iid}-H(T\mid C_*)\ge0$. The conditional
independence under the law of $(X,Y)$ and the independence of the predecessors of the two members
give, for every $b$,
\[
 H(T\mid B_{b,1},C_b)+H(T\mid B_{b,2},C_b)-H(T\mid C_b)=d_i .
\]
Indeed the conditional OR entropy after supplying one bit is the conditional entropy of the other
bit times the probability that the supplied bit omits. Averaging over the independent predecessors
yields $(1-p_i)e_i$ for each term with an arm supplied. We have $H(T\mid C_b)=A_i^{\rm iid}$. Define
$t_{b,l}=I(B_{b,l};C_*\mid C_b,T)$ and $u_{b,l}=I(B_{b,l};C_*\mid C_b)$. The mutual information
chain rule gives
\[
 H(T\mid B_{b,l},C_b)-H(T\mid B_{b,l},C_*)=
 I(T;C_*\mid B_{b,l},C_b)=z_i+t_{b,l}-u_{b,l}.
\]
Hence
\[
 \E G_i=d_i-z_i-j^{-1}\sum_{b,l}t_{b,l}+j^{-1}\sum_{b,l}u_{b,l}+S_{i,0}.
\]
The increment in $J_{{\rm pre},j}$, which we denote by $J_{{\rm pre},j,i}$, equals
\[
 \sum_b I(B_b;C_*\mid C_b,T)+\TC((B_b)_b\mid C_*,T)
\]
by expanding the two conditional total correlations at $R_{i+1}=(R_i,T)$ in its definition. Each
$t_{b,l}\le I(B_b;C_*\mid C_b,T)$ by data processing. Thus a nonnegative local residual is
\[
 \mathscr S_{j,i}=S_{i,0}+\frac{2J_{{\rm pre},j,i}-\sum_{b,l}t_{b,l}+\sum_{b,l}u_{b,l}}{j} .
\]
We have proved
\[
 kJ_{{\rm or},j,i}/2=d_i-z_i-2J_{{\rm pre},j,i}/j+\mathscr S_{j,i}.
\]
We sum over $i$ and use the exact prefix identity~(6) of the proof of \rec{197e50a5e76a59c0}, which
gives
\[
 \sum_i z_i=(j-1)\lambda-\Gamma_j-J_{{\rm pre},j}.
\]
This proves \eqref{eq:c3-receipt-1} with $\mathscr S_j=\sum_i\mathscr S_{j,i}$.

\medskip\noindent\emph{Step 3: Proof of \eqref{eq:c3-receipt-2}.}
The count from \rec{197e50a5e76a59c0} gives
\[
 \E\ln(NP(U_j))= r_j L_E-r_j(j-1)\lambda+r_j\Gamma_j
  +r_jJ_{{\rm pre},j}+\tfrac12J_{{\rm or},j}+\tfrac12D_{{\rm bit},j}.
\]
It is the expected logarithm of the fibre count in $\F$, with the factor $1/2$ from the two opposing
pool counts, which are equal in expectation. Substitution of \eqref{eq:c3-receipt-1} and
$r_j+a_j=1$ gives the count corresponding to \eqref{eq:c3-receipt-2}. The pool word lies in the
support of $P$ by union closure. Thus its entropy is
$\ln N-\E\ln(NP(U_j))-D(\Law(U_j)\Vert P)$, which proves \eqref{eq:c3-receipt-2}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:c3-receipt-cap}]
For \eqref{eq:c3-receipt-3}, subtract \eqref{eq:c3-receipt-2} from $\sum_{i\in V}h(w_j(p_i))$ to
write $\TC(U_j)$, where $w_j(u)=u^2+2r_ju(1-u)$ as in \rec{3af70b561935669b}. Use
$\ln N=\sum_{i\in V}h(p_i)-C+H_E$. Bound this same total correlation above by inequality~(2) of
\rec{3af70b561935669b}. On $p_i\in[p_0,c]$, the chord bound for $h(w_j(u))-h(u)$ and the one-site
correction for the $\xi_{r_j}(u)$ contraction are precisely those of the proof of~(4) there. They
contribute the same $m_*$ and $\kappa$ after weighting. Rewrite
$(j-1)\lambda=(j-1)\ell-(j-1)(\ell-\lambda)$ and keep the second term in the residual. This gives
\[
 \overline{f_j(c)}\, n+m_*M+\mathcal D'
 \le [\overline{2j t_j-1}]C+\kappa D_K+H_E-\bar r L_E-(1-\bar r)D_E+e'\ell.
\]
All terms of $\mathcal D'$ are nonnegative, using $t_j<1$ and $\lambda\le\ell$ from
\rec{3af70b561935669b}.

Finally $D_E=\mathcal E+2\sum_{i\in E}(c-p_i)e_i$, since $1+\gamma=2s$. The exact entropy balance
of the independent pair is
\[
 \ell+L_E-H_E+S_H+nd_0=0,
\]
by the entropy chain for the uniform member. It implies
$\gamma(H_E-gn)=bn+\mathcal E-\ell-S_H$. Thus $H_E-\bar r L_E= -\delta H_E+\bar r\mathcal E$;
substitute the exact balance and subtract $(1-\bar r)D_E$. The coefficient of $\mathcal E$ becomes
\[
 \bar r-\delta/\gamma-(1-\bar r)=(1-\bar r)(1-\gamma)/\gamma .
\]
This is \eqref{eq:c3-receipt-3}. For a randomized order of $V$ the balance holds after averaging,
the exterior and receipt quantities stay unchanged, and $\lambda\le\ell$ continues to hold by
\rec{3af70b561935669b}. This proves the claimed version with averages, with the same definition of
$\mathcal D'$.
\end{proof}

\subsection{Exterior sign on the deletion order}\label{app:full-exterior}
\recordnote{a12ddb93e7e0e8c0}

This subsection is the first part of the proof of Estimate~\ref{cond:ext}. On the deletion order it
proves a comparison, \eqref{eq:c3-ext-1}, in which the exterior enters through a payment
$\mathcal W_{\rm ad}(T)$, and a lower bound \eqref{eq:c3-ext-2} for that payment.

\paragraph{Set-up and notation: the experiment.}
We write $h$ for the binary entropy and $H$, $I$, $D$, $\Law$ for entropy, mutual information,
relative entropy and law. Let $\F$ be a finite union-closed family of at least two distinct finite
sets on nonempty support, in which every site has occurrence probability at most $0.38880$ under the
uniform law on $\F$. We use the deletion and receiving experiment of \rec{e5ab67859117e4ab}. We
exhaust the complementary entropy deletions at $0.09$ and then at $0.295$, which gives the tiers
$E_1,E_2$. We then either stop or exhaust the additional test $e\le0.350$, $\psi>0.158$, which gives
the tier $E_F$; here $\psi=\E\chi(Q)/\E Q$, where $Q$ is the one-arm omission forecast and
\[
 \chi(x)=h(0.91x)/0.91-h(x)+x\ln(0.91).
\]
Write $V$ for the final retained set, which is nonempty, $n=|V|$, and $E$ for the exterior in
reverse deletion order. We use the same independent uniform pair $X,Y$, their union $Z$, and
complete ordered returns given the receipt $R=(K,Z_E)$, where $K$ is the presence multiplicity on
$V$. We use the common receiver with its deterministic maximizing gates and thresholds on $E$. Write
\begin{gather*}
 \omega_2=0.03,\qquad \omega_3=0.97,\qquad a_j=2^{-j},\qquad
 a=\sum_{j=2}^3\omega_j a_j=0.12875,\\
 s=0.61120,\qquad \gamma=2s-1,\qquad \sigma=a(1-\gamma)/\gamma,\qquad
 \nu_*=[1-(1-a)(1+\gamma)]/\gamma .
\end{gather*}
Take any $T\in[9.55,9.66]$ and use
\[
 \theta=(1/2-s^2)/(s-s^2)-0.014,\qquad r=1-\theta,\qquad B=T+\nu_*,\qquad L=T\gamma .
\]

\paragraph{Exterior reads.}
On each exterior read let $\mu_i$ be the law, under the uniform law on $\F$, of its omission
forecast given its predecessor sites, and put
\[
 m_i=\int x\,d\mu_i(x),\qquad e_i=\int h\,d\mu_i,\qquad
 u_i=\iint h(xy)\,d\mu_i(x)\,d\mu_i(y),\qquad D_i=2m_ie_i-u_i ;
\]
let $P_i^+$ be its optimized common gate score. Let $J_i$ be the expectation of
$J_2^\sharp(Q(x,y))$ from \rec{9fbf034490260c4d} on independent $x,y\sim\mu_i$, where $Q(x,y)$ is
the product presence law with omission rates $x,y$. Put $J_i=0$ on $E_1$. Write $\mathcal D_E$ and
$D_{\rm refund}$ for the weighted orientation dispersion and the endpoint divergence refund of
\rec{e5ab67859117e4ab}. Denote by $\nu_i=I(B_{i,1};R\mid C_i^1,T_i)$ the future information of
\rec{94ac32dd4d325635} for that read, where $B_{i,1}$ is the next presence pair, $C_i^1$ its own
full predecessors and $T_i$ the union-presence bit. We use
\begin{gather*}
 \lambda=H(Z_E\mid K)-\sum_{i\in E}u_i,\qquad \iota=I((X_V,Y_V);Z_E\mid K),\qquad
 I_0=I(K;Z_E\mid Z_V),\\
 \Xi_E=\ln|\F|-H(Z)-D(\Law(Z_V)\Vert\Law(X_V)).
\end{gather*}

\paragraph{The menu of marks.}
In this paragraph $U$, $C$ and $N$ are parameters of the menu; they do not denote the ground set, a total correlation or the size of the family.
For a menu entry $(\epsilon,C,N)$, put $U=0.925$, $p_i=1-m_i^2$,
\begin{gather*}
 q_i^{\epsilon}=\int_{(\epsilon,U]}x\,d\mu_i,\qquad
 \ell_i^\epsilon=\int_{[0,\epsilon]}(1-x)\,d\mu_i,\qquad
 v_i^\epsilon=\int_{[0,\epsilon]}x\,d\mu_i,\\
 \eta_i=2q_i^\epsilon\ell_i^\epsilon,\qquad \xi_i=2q_i^\epsilon v_i^\epsilon,\qquad
 r_\epsilon=(U+\epsilon-2U\epsilon)/(1-U\epsilon).
\end{gather*}
Define
\[
 H_N(x)=\sum_{k=1}^N[1-(1-2x)^{2k}]/[2k(2k-1)],\qquad d_N=2\sum_{k=1}^N(2k-1)^{-1},\qquad
 b_N=H_N(C^3)/C^3,
\]
and $x_+=\max(0,x)$. The stock and the price of that entry on the read are
\begin{align*}
 X_i(\epsilon,C,N)&=\tfrac18[b_N\eta_i^3/p_i^2-d_N\xi_i]_+,\\
 c(\epsilon,C,N)&=\tfrac18(d_N+b_N)\left(C+\tfrac{(1-C)^2}{3}\right)
 \left(\frac{U(1-U)}{2(C-U)}+\frac{r_\epsilon(1-r_\epsilon)}{C-r_\epsilon}\right).
\end{align*}
The menu consists of the following four entries, in this order.
\begin{center}
\begin{tabular}{cccc}
\toprule
Entry & $\epsilon$ & $C$ & $N$\\
\midrule
1 & $0.020$ & $0.9342$ & $8$\\
2 & $0.005$ & $0.9350$ & $8$\\
3 & $0.034$ & $0.9330$ & $3$\\
4 & $0.055$ & $0.9328$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
Let $E_{2,l},E_{F,l}$ be the sites of $E_2,E_F$, respectively, with $m_i<0.61230$, and let
$E_{2,h},E_{F,h}$ be the respective complements in those tiers. We use the first entry on $E_{2,l}$,
and on $E_{F,l}$ we choose an entry with maximum stock, breaking ties by the listed order. Denote
the selected stock and price by $X_i^{\rm mark},c_i^{\rm mark}$. Both are zero on the other reads.
With $C_{\max}=6.121807717454$, set
\begin{align*}
 S_i(T)&=2(T+\sigma+a)(m_i-s)e_i+T\gamma P_i^+-(T+\sigma)D_i+aJ_i,\\
 \mathcal W_{\rm ad}(T)&=\sum_{i\in E}[S_i(T)+0.97X_i^{\rm mark}]
 + (B-2.47)\lambda-0.97\sum_{i\in E}c_i^{\rm mark}\nu_i+\mathcal D_E+D_{\rm refund}.
\end{align*}

\paragraph{Quantities on the retained set.}
On the paired-priority record $\mathcal H_i$ of \rec{9cf2ef61bccf261d} we use the early and late
predecessor sets $P_i^A,P_i^L$, the high-mask bit $M_i$, the stopped trace divergence
$d_i^{\rm tr}$, the late earlier-mask reference divergence $D_i^\sigma$, and the exact conditional
rank $j_\theta(m_i,\zeta_i)$, with $\zeta_i=\E[v_i^C\mid\mathcal H_i,M_i=0]$. Here the superscript
on $D_i^\sigma$ denotes the reference order. Let $\E_i^L$ be conditional expectation given
$\mathcal H_i$ and $M_i=0$. We use the quantities $\Delta_i$, $\mathcal R_i$, $g_i^W$, $f_*$, $d_0$,
$\mu_\theta$ of \rec{96ddf1f74717d7f7}, which are parametrized by the frequency bound, evaluated
with these parameters, with $D_{j,i}=I(\ind_{\{i\in U_j\}};K_{<i})$ in $\Delta_i$. A superscript
$A$ gives the early evaluation, and the undecorated quantities under $\E_i^L$ use the late read. Let
$P_i^{\rm rec}\ge0$ be the additional two pooled receiving terms of \rec{e5ab67859117e4ab}, at the
same arities and prefixes. Explicitly,
$P_i^{\rm rec}=\sum_j w_j[(\theta/r)P_{j,i}^A+\langle P_{j,i}\rangle_i]$ in the notation of
Section~\ref{sec:pair}. Put
\begin{align*}
 C_0(T)&=f_*(s)+\nu_*d_0+T[d_0+\gamma(h(\mu_\theta)-h(s))],\\
 Y_i(T)&=\theta(\Delta_i^A+B\mathcal R_i^A)
  +r\E_i^L[\Delta_i+B\mathcal R_i+L(g_i^W+D_i^\sigma)]\\
 &\quad+L[d_i^{\rm tr}+j_\theta(m_i,\zeta_i)].
\end{align*}

\begin{proposition}[Exterior comparison and exterior payment]\label{prop:c3-ext}
With the set-up and notation above, the following hold for every $T\in[9.55,9.66]$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Both deletion choices, that is, with or without the additional test, obey the comparison
\begin{equation}\label{eq:c3-ext-1}
 0\ge C_0(T)n + \sum_{i\in V}\E[Y_i(T)+rP_i^{\rm rec}]
 + B(\Xi_E+I_0)+\mathcal W_{\rm ad}(T).
\end{equation}
\item The exterior payment satisfies
\begin{equation}\label{eq:c3-ext-2}
\begin{split}
\mathcal W_{\rm ad}(T)\ \ge\;&0.0000040593|E_{2,l}|+0.00001237|E_{F,l}|
 +0.20388892\sum_{E_1}P_i^+\\
&+ 0.00397453\sum_{E_{2,h}}P_i^++ 0.00480046\sum_{E_{F,h}}P_i^+\\
&+[0.84950838+T-9.55]\lambda+0.97C_{\max}\iota\\
&+0.97\sum_{i\in E}(C_{\max}-c_i^{\rm mark})\nu_i +\mathcal D_E+D_{\rm refund}.
\end{split}
\end{equation}
\end{enumerate}
The three-pass deletion uses the test $\psi>0.158$ at the deletion and no further assumption on the
rate law.
\end{proposition}

\begin{proof}
\medskip\noindent\emph{Step 1: Reduction on the deletion order.}
The predecessor sites of a reverse exterior read are precisely the conditioning sites at its
deletion. For the additional tier the entropy is strictly above $0.295$, by the preceding exhaustion
and by entropy monotonicity under removing conditioning sites. Nonemptiness of $V$ is the support
argument of \rec{e5ab67859117e4ab}, which is independent of $T$: all deletion entropies are at most
$0.350$, and at positive entropy the independent product fit of \rec{65788b31efa44571} gives
$u_i>e_i$ at $m_i\ge0.61120$ (the checked fit at $0.82$ in \rec{e5ab67859117e4ab} gives this). An
empty retained set would give $H(Z)\ge\sum u_i>\sum e_i=\ln|\F|$. At every site $m_i<1$, because the
site belongs to the support. The law of a single predecessor pair before revealing the receipt is
that of the product pair, because the two members are independent and the observed high
multiplicity is a function of their high words; thus the full receipt and every return in
\eqref{eq:c3-ext-1} are the ones of \rec{e5ab67859117e4ab}. Along either retained set the
second-pass exhaustion gives $e>0.295$ on every prefix of retained sites. On the three-pass retained
set, the same prefixes satisfy $e>0.350$ or $\psi\le0.158$: the refinement from that prefix to the
data of all other retained sites lowers $e$ and raises $\E\chi(Q)$ by conditional Jensen for the
convex function $\chi$, as $\chi'(x)=\ln[(1-0.91x)/(1-x)]$ is increasing.

We use the signed counting derivation before the common reference in \rec{e5ab67859117e4ab}, namely
(2) and~(3) from \rec{96ddf1f74717d7f7} at these inputs, parametrized by the frequency bound. The
dependence on $T$ is linear in those inequalities, prior to any paid high allowances or conjugate
tests. We use~(3) of \rec{9fbf034490260c4d} on each arity and predecessor product law. Its
$2I_{*,j}$ allocation supplies the full expected $J_2^\sharp$, the dispersion, the omitted-pool
term and the indicated unused endpoint-divergence refund, simultaneously. We discard its nonnegative
endpoint value on $E_1$ and the omitted-pool term on the two-return arm. The two positive remainder
coefficients on $\Gamma_j,J_{{\rm pre},j}$ after this allocation are
\[
 1-A_j/j+2a_j\qquad\text{and}\qquad 1+2a_j-4a_j/j,\qquad\text{with } A_j=h(a_j)/\ln2;
\]
the coefficient charged to $\lambda$ is $(j-1)(1+2a_j)$. Their weighted charge is exactly
$2.47\lambda$. Applying the same count and independent prefix chain gives $S_i(T)$ before the
omitted-pool mark and leaves $(B-2.47)\lambda$ and $B(\Xi_E+I_0)$, just as in the proof of~(A) of
\rec{e5ab67859117e4ab}. In particular this expansion adds the early and late independent receiving
divergences at $B$, and the two paired pooled receiving charges separately by the interleaved
identity used there. No numerical lower bound on a high score is needed for these steps. The rank
and common joint relative-entropy splitting in \rec{c21ce954db3834f5}, as applied to~(P1) in
\rec{9cf2ef61bccf261d}, splits the common contribution into the exact $j_\theta(m_i,\zeta_i)$, the
stopped trace $d_i^{\rm tr}$, and the late $D_i^\sigma$. The unshifted high comparison is therefore
\eqref{eq:c3-ext-1} with $Y_i(T)$ as displayed, before replacing the omitted-pool stock and its
future receipt price. This retains the earlier-mask reference and all mask charges at $L$, without a
linear rank replacement.

\medskip\noindent\emph{Step 2: The marked omitted pool.}
Fix an exterior read and one menu entry. Mark a return when exactly one predecessor rate is in the
low band $[0,\epsilon]$ and the other is in $(\epsilon,U]$. On the single predecessor pair
integrated over the rate law, the marked high-sole omission and marked union omission masses are
$\eta_i,\xi_i$. On a marked own-predecessor union-presence cell, the product-law high-sole omission
and split references are at most $U,r_\epsilon$: for high rate $x$ and low rate $y$ the respective
probabilities are $x(1-y)/(1-xy)\le x$ and $(x+y-2xy)/(1-xy)$, the latter increasing in each rate.
Both upper references are in $[1/2,C)$ for each menu entry.

At a full predecessor cell $C_i$ with all three marks, write $u=\Pr(T_i=0\mid C_i)$. For a fixed
return $b$ use its high-rate arm in the summand of $\mathcal L_i$ in \rec{3cebc45c19022ec0}. Its
increment $v$ equals the conditional probability of union presence, sole omission in that arm, and a
split in each other return, since a split in all returns determines the unique omitting pool. The
summand is nonnegative and at least $[h(u+v)-h(u)]_+$. The entropy expansion into the polynomials
defining $H_N$ is obtained from the log power series at $1/2$ and extends to the endpoints by
continuity. The polynomial differences all have the same sign according to the change in $|1-2u|$,
so this positive part dominates $H_N(u+v)-H_N(u)$. The polynomial is concave with $|H_N'|\le d_N$.
Set $v'=\min(v,C^3(1-u))$. Concavity first gives
\[
 H_N(u+v')\ge (1-u)H_N(v'/(1-u))\ge b_N v',
\]
using $H_N(1)=0$ and the chord on $[0,C^3]$, with the same conclusion when $u=1$. Now
$H_N(u)\le d_Nu$ and $H_N(u+v)\ge H_N(u+v')-d_N(v-v')$. Thus the summand is at least
\[
 b_Nv-d_Nu-(d_N+b_N)(v-C^3(1-u))_+ .
\]
We use zero as the lower bound for the stock outside the three-mark cells.

The mean of marked $u$ is at most $\xi_i$ by inclusion in the single-return mark. Conditional on
$R$, the three returns are independent with equal single-return law. On $T_i=1$, let $t(R),z(R)$ be
the probabilities of a single return being marked and, respectively, having high-sole omission or a
split. The expectation of the marked $v$ is the integral of $t(R)z(R)^2$ on the union-presence
subprobability measure. Here $z(R)\ge t(R)$, the measure has mass $p_i$, and $\int t(R)=\eta_i$, so
Jensen supplies $\eta_i^3/p_i^2$.

For the overflow, conditional on $R$ and all three predecessor histories the marked increment on
$T_i=1$ uses a product of three posteriors given $R$ and their respective own predecessors. Those
histories are separate functions of the three returns, so the product formula persists under this
conditioning. Convexity of the positive part bounds the overflow $(v-C^3(1-u))_+$ conditional on
$C_i$ by the expectation of the product excess on $T_i=1$. If the three factors are in $[0,1]$,
raise each to at least $C$ and write its excess as $d_b\in[0,1-C]$. Expanding gives the bound
$[C+(1-C)^2/3]\sum_b d_b$: the pair products sum to at most $(1-C)\sum_b d_b$, and the triple
product is at most $(1-C)^2\sum_b d_b/3$. A posterior $t>C$ with reference $r_0\le r_*<C$ and
$r_*\ge1/2$ satisfies
\[
 \KLb(t\Vert r_0)\ge \KLb(t\Vert r_*)\ge \frac{(t-r_*)^2}{2r_*(1-r_*)}
 \ge\frac{2(C-r_*)(t-C)}{r_*(1-r_*)}.
\]
The first step is reference monotonicity, the second integrates the curvature of the Bernoulli
relative entropy on $[r_*,t]$, and the last subtracts the square $(t+r_*-2C)^2$. For the three
factors use $r_*=U,r_\epsilon,r_\epsilon$, respectively. Apply data processing to the next-pair law
given its own predecessor and the union bit, with the posterior additionally conditioned on $R$. The
indicator for the high-rate arm is determined by the own predecessor. Each integrated binary
relative entropy is bounded by $\nu_i$, after dropping the all-three-marks restriction on this
nonnegative divergence and averaging the other returns. This proves
\[
 \tfrac18\mathcal L_i+c(\epsilon,C,N)\nu_i\ge X_i(\epsilon,C,N),
\]
including the positive part since the left side is nonnegative. The calculation is unchanged after
averaging over the three choices of fixed return $b$. The deterministic selection depends only on
$\mu_i$. Thus multiplying by $0.97$, adding along the exterior order and retaining
$\mathcal D_E,D_{\rm refund}$ proves \eqref{eq:c3-ext-1} with the displayed $\mathcal W_{\rm ad}$.
The exact sum in \rec{94ac32dd4d325635} is $\sum_i\nu_i=\lambda-\iota$. Therefore the receipt part
is exactly
\begin{equation}\label{eq:c3-ext-3}
 (B-2.47-0.97C_{\max})\lambda+0.97C_{\max}\iota+0.97\sum_i(C_{\max}-c_i^{\rm mark})\nu_i.
\end{equation}

\medskip\noindent\emph{Step 3: Two lower supports to the same endpoint.}
Define $f(x)=\sqrt{2xh(x)-h(x^2)}$, $g(x)=\sqrt{h(x^2)}$, and $V(x,y)=(1-y)h(x)+(1-x)h(y)$. The
kernel
\[
 xh(y)+yh(x)-h(xy)=xy\sum_{k\ge1}(1-x^k)(1-y^k)/(k(k+1))
\]
follows by expanding the binary entropy and cancelling its logarithmic terms, and extends
continuously at both ends. The Gram formula gives $D_i\le (\int f\,d\mu_i)^2$, $0\le f(x)\le x$, and
$f(x)/x$ decreasing on $(0,1]$ with limit $1$ at zero.
By \rec{37879e3cd2c812d6} and $J_2^\sharp\ge J^{\rm pair}$, on each read outside the first tier
\[
 J_i\ge (D_i-0.1898P_i^+)/0.1259,
\]
using the common gate's independent square from \rec{57c347e0d7243c88} and Jensen.

For a second support let $w$ be the step function of the rate $x$ taking the successive values
$0$, $0.20$, $0.32$, $0.43$, $0.50$, $0.75$, $0.90$, $1$, separated by the cutoffs $0.50$, $0.55$,
$0.59$, $0.62$, $0.66$, $0.69$, $0.708$, each cutoff being included in the upper interval:
\begin{center}
\begin{tabular}{lc}
\toprule
Range of $x$ & $w(x)$\\
\midrule
$x<0.50$ & $0$\\
$0.50\le x<0.55$ & $0.20$\\
$0.55\le x<0.59$ & $0.32$\\
$0.59\le x<0.62$ & $0.43$\\
$0.62\le x<0.66$ & $0.50$\\
$0.66\le x<0.69$ & $0.75$\\
$0.69\le x<0.708$ & $0.90$\\
$x\ge0.708$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
Write $j(x)=w(x)\sqrt{(1-x)h(x)}$. We use the B/B assignment from \rec{76100a9c505644df}, whose
uncharged value is $V(x,y)$. Its largest switch moment is $1$ when $xy\ge1/2$, and
$(xy)^2+3(1-xy)^2$ when $xy<1/2$, because either single switch has excess at most
$(1-xy)(1-2xy)_+$. On the compact band rectangles with both weights positive and $xy<1/2$, the
directed interval computation checks
\[
 (1-w(x)w(y))V(x,y)\ge \ln[(xy)^2+3(1-xy)^2].
\]
It encloses $V$ by outward entropy bounds on rectangles and bounds the cost at the lowest product on
each rectangle, since the quadratic decreases up to $1/2$. On the remaining tail, exchange $x,y$ if
needed to get $y\ge0.99$. If $xy<1/2$, then $0.50\le x<0.50/0.99<0.55$, so the cost is at most
$2(1-2xy)(1-xy)\le1.01(1-y)$. The undiscounted part is at least
\[
 0.80(1-0.50/0.99)\ln(100)(1-y)\ge1.01(1-y).
\]
If a weight vanishes or a rate is deterministic the proposed product lower bound is zero, supplied
by nonnegativity. This proves that the B/B bound and the zero choice give
$J_2^\sharp(Q(x,y))\ge2j(x)j(y)$ by the arithmetic-geometric mean, and integrating proves
$J_i\ge2(\int j\,d\mu_i)^2$. This and the affine bound are supports to one endpoint.

\medskip\noindent\emph{Step 4: Finite supporting-plane enclosure.}
Fix $T_0=9.55$, $B_E=T_0+\sigma-a/0.1259$, $G_E=T_0\gamma-a(0.1898)/0.1259$, and
\[
 F_0=\int f\,d\mu_i,\qquad q_0=\int_{(0.02,0.925]}x\,d\mu_i .
\]
For the two low-mean tiers these lie in $[0,0.61230]$. We use a closed moment rectangle
$[F_l,F_r]\times[q_l,q_r]$ and $d_F=(F_l+F_r)F_0-F_lF_r\ge F_0^2$. For a mark we use lower and upper
bounds $Q_l,Q_r$ on $q_i^\epsilon$ given by
\begin{itemize}
\item $[q_l,q_r]$ if $\epsilon=0.02$,
\item $[q_l,\min(0.61230,q_r+0.02)]$ if $\epsilon<0.02$, and
\item $[\max(0,q_l-\epsilon),\min(0.61230,q_r)]$ if $\epsilon>0.02$.
\end{itemize}
Each follows by bounding the integrand of the moved band by its upper rate. Define
\begin{gather*}
 \rho=G_E/B_E,\qquad\tau=2(T_0+\sigma+a)(0.09)/B_E,\\
 \delta_D=a/(0.1259 B_E),\qquad\delta_G=0.1898\delta_D,\qquad\delta_J=2a/B_E.
\end{gather*}
Using $e_i\ge0.09$, $m_i\ge s$, the two supports, and $D_i\le d_F$, the local normalized score
$[S_i(T_0)+0.97 X_i^{\rm mark}]/B_E$ is at least
\begin{equation}\label{eq:c3-ext-4}
\begin{split}
 &\rho P_i^+-d_F+\tau(m_i-s)
 +\bigl[\delta_G P_i^+-\delta_D d_F+\delta_J\bigl(\textstyle\int j\,d\mu_i\bigr)^2\bigr]_+\\
 &\qquad+\max\bigl\{0,\max_{\rm allowed\ marks}
   \bigl(k Q_l^3(\ell_i^\epsilon)^3-d Q_r v_i^\epsilon\bigr)\bigr\},
\end{split}
\end{equation}
where $k=0.97 b_N/[B_E(1-s^2)^2]$ and $d=2(0.97)a_3d_N/B_E$ depend on the mark. This follows by
expanding the affine endpoint price in $S_i$, then using the positive part of the difference from
the quadratic endpoint support. The mark bound uses $1-m_i^2\le1-s^2$. We use outward rational lower
roundings for $\rho,\tau,\delta_G,\delta_J,k$ and upper roundings for $\delta_D,d$; each multiplies
a quantity of the appropriate sign before applying tangents.

For a rate threshold $t$, the common optimizer supplies
\[
 P_i^+\ge G_+^2+G_-^2/(1-a_t),
\]
with $G_\pm$ the integrals of $g$ at or above $t$ and below $t$, and
$a_t=\int_{[t,1]} x\,d\mu_i$. This is the independent calibrated gate at fixed threshold in
\rec{57c347e0d7243c88} and Jensen over the common trace for the square and perspective. With the
limiting zero-ratio convention at $a_t=1$, the square inequalities give its lower affine support
\[
 2bG_++2cG_-+c^2 a_t-b^2-c^2
\]
for nonnegative anchors $b,c$. We use the square tangent $2J_0\int j\,d\mu_i-J_0^2$ and the mark
cubic tangent $3L_0^2\ell_i^\epsilon-2L_0^3$ for anchors in $[0,1]$. The endpoint tangent weights
sum to $W_J\le1$, and all mark tangent weights sum to at most $1$. The gate weights sum to at most
$\rho+\delta_G W_J$. These inequalities lower-bound \eqref{eq:c3-ext-4} since the gate is
nonnegative and the last term is a maximum with zero. We append nonnegative multiples of each
nonpositive moment deviation from $s\le m_i\le0.61230$, $0.09\le e_i\le 0.295$ or $0.350$, and the
moment rectangle. On the feature tier we also append a nonnegative multiple of
$0.158 m_i-\int\chi\,d\mu_i\le0$. This is the only feature condition used. Thus each rational dual
plane is a lower bound for \eqref{eq:c3-ext-4} on its closed rectangle. Its integrand on each rate
band is affine in
\[
 x,\quad h(x),\quad f(x),\quad g(x),\quad \sqrt{(1-x)h(x)},\quad \chi(x).
\]
The coefficients are precisely the algebraic substitutions of these tangents and moment
multipliers, with the respective indicator band conventions.

\begin{computation}
The finite certificate is checked by running the following commands from the calculation directory
with assertions enabled.
\begin{itemize}\raggedright
\item \code{python computation/sub53_four_state_exterior_038880.py check computation/sub53_four_state_exterior_038880_mixed.json}
\item \code{python computation/sub53_mixed_adaptive_exterior_038880.py check computation/sub53_mixed_adaptive_038880_original_feature.json}
\item \code{python computation/sub53_mixed_adaptive_exterior_038880.py prices}
\end{itemize}
\end{computation}

The two JSON files in \code{computation/} supply rational witnesses only. The program checks each
coefficient sign and weight bound, and it checks full rectangle coverage by cutting the entire
moment square at every rectangle endpoint and testing a containing rectangle for each resulting
closed cell. For each plane it checks the integrand at each breakpoint and on the closed
subintervals with the continuous extension of each intervening band's formula. The enclosures use
outward logarithms and square roots on a $2^{-104}$ scale as in \rec{49a8652993727c8f}. The monotone
ratio $f(x)/x$ and the monotone $\chi(x)$ give their endpoint bounds, and the entropy extrema bound
the other expressions. Where an interval test is insufficient, the program uses the derivative on
the interior, or a center plus the enclosed derivative times displacement, or bisects. The needed
derivatives are
\begin{gather*}
 h'(x)=\ln((1-x)/x),\qquad f'(x)=[h(x)+x\ln(x/(1+x))]/f(x),\qquad g'(x)=x h'(x^2)/g(x),\\
 (\sqrt{(1-x)h(x)})'=[(1-x)h'(x)-h(x)]/(2\sqrt{(1-x)h(x)}),
\end{gather*}
and the stated $\chi'$. Closed endpoint cells use direct interval bounds without a singular
derivative.

The endpoint band test accepts $39$ compact boxes. The second-tier check verifies $135$ rational
planes with $8833$ rate cells and breakpoints, and a normalized lower bound at least
$0.000000452169$. The feature-tier file has roof $0.350$ and floor $0.158$, and its $135$ rational
planes verify $5389$ rate cells and breakpoints, giving an unnormalized lower bound at least
$0.000012375161$. The price computation gives $B_E\ge8.977524857000$ (so the first unnormalized
margin exceeds $0.0000040593$), the following upper bounds for the four prices,
\begin{center}
\begin{tabular}{ccc}
\toprule
Entry & $(\epsilon,C,N)$ & $c(\epsilon,C,N)$ is at most\\
\midrule
1 & $(0.020,0.9342,8)$ & $6.121807717454$\\
2 & $(0.005,0.9350,8)$ & $5.597803213560$\\
3 & $(0.034,0.9330,3)$ & $5.503908474799$\\
4 & $(0.055,0.9328,1)$ & $3.800556820648$\\
\bottomrule
\end{tabular}
\end{center}
and $9.55+\nu_*-2.47-0.97C_{\max}>0.84950838$. These numerical claims are finite rational interval
comparisons. They prove the two low-mean contributions and the receipt coefficient of
\eqref{eq:c3-ext-2} at $T_0$.

\medskip\noindent\emph{Step 5: All remaining means and $T$.}
For the first tier we use $D_i\le0.192P_i^+$ from \rec{7c9abda048a8f406} at $m_i\ge s>0.61$,
$e_i\le0.09$. For the second tier with $m_i\ge0.61135$ we use $D_i\le0.21576P_i^+$ from the scalar
proof of \rec{96ddf1f74717d7f7} with the fixed entropy roof $0.295$. For the feature tier at
$m_i\ge0.61128$, we use $D_i\le0.215668P_i^+$ from \rec{90d4abc9c62df523}. In each case the
optimized common gate dominates its required square or perspective by Jensen as above. Below the
source mean floor $m_0$ append mass at $1$, retaining the fraction $l=(1-m_0)/(1-m_i)$ of the law
$\mu_i$. The kernel vanishes with one argument at $1$; thus the debit scales by $l^2$, the entropy
by $l$, and the fixed-threshold square or perspective increases relative to its old value by at
most a factor $l$, because the numerators scale by $l^2$ and the denominator by $l$. Here
$\chi(x)/x$ is increasing by convexity and $\chi(0)=0$, hence the feature size-biased average cannot
decrease after adding mass at $1$. This proves global second and third class bounds with
coefficients
\[
 0.21576(0.38880/0.38865)\qquad\text{and}\qquad 0.215668(0.38880/0.38872),
\]
respectively. Both are less than $\gamma$, as is $0.192$, so every $S_i(T)$ has nonnegative
derivative $2(m_i-s)e_i+\gamma P_i^+-D_i$. The selected mark is independent of $T$.

At large mean we use $P_i^+\le2e_i$ as in \rec{e5ab67859117e4ab}: on each common cell every diagonal
gate entropy is at most $2h(x)$, and Cauchy--Schwarz bounds the lower-band square divided by
$1-a_t$ because the lower-band mass is at most $1-a_t$. The upper-band square also obeys the
corresponding entropy bound. Hence for $m_i\ge0.61230$ the affine endpoint gives coefficient at
least
\[
 (T_0+\sigma+a)(0.00110)+G_E-B_E\omega
\]
on $P_i^+$, with $\omega=0.21576$ or $0.215668$, respectively. For the first tier the coefficient is
$T_0\gamma-(T_0+\sigma)0.192$. The same price computation encloses these three coefficients from
below by $0.003974534748$, $0.004800467035$ and $0.203888920863$. Together with
\eqref{eq:c3-ext-3}, the two arbitrary low-mean margins, and monotonicity in $T$, this proves
\eqref{eq:c3-ext-2} on the full stated interval.
\end{proof}

\subsection{Transfer to maximal incidences first}\label{app:max-first}
\recordnote{b33a940a95dd6a01}

The deletion of Section~\ref{sec:deletion} begins with the sites outside a set $P$ of
representatives of the inclusion-maximal incidence classes. This subsection shows that the
comparisons of Appendix~\ref{app:full-exterior} hold unchanged on such an order, and it derives the
exact exterior identity \eqref{eq:c4-1} that is available on it. The result enters the proof of
Estimate~\ref{cond:ext}, and the experiment fixed here is the one used in
Appendices~\ref{app:exterior-reassembly}, \ref{app:adjacent-bands}, \ref{app:lower-bands} and
\ref{app:last-band}.

\paragraph{Set-up and notation.}
We write $H$ for Shannon entropy, $h$ for the binary entropy, $D$ for relative entropy, and $\Law$
for the law of a random variable.
Let $\F$ be a finite union-closed family of $N\ge2$ distinct sets on a nonempty finite support $U$,
in which every site has occurrence probability at most $a_{\rm cap}=0.38880$ under the uniform law
on $\F$. Let $X,Y$ be independent uniform members and $Z=X\cup Y$; a set subscript restricts the
member, and a site subscript gives its presence bit. Let $P$ consist of one representative of each
inclusion-maximal incidence class, equal incidences being identified, and put $D_*=U\setminus P$.

We exhaust a single pass of legal complementary conditional-entropy deletions at threshold $0.295$.
It is possible to delete all of $D_*$ first, in any specified order, and then to continue within
$P$; this is part of Proposition~\ref{prop:c4-transfer}. After exhaustion we either stop, or we
exhaust the additional feature test $e\le0.350$, $\psi>0.158$ of Appendix~\ref{app:full-exterior}.
Let $V$ be the resulting retained set, $n=|V|>0$ (also part of
Proposition~\ref{prop:c4-transfer}), $R=P\setminus V$, and $E=U\setminus V$. (In this subsection $R$ denotes this set of sites, not the receipt.) We read $V$ with the
same independent uniform priority experiment as in Appendix~\ref{app:full-exterior}, and then $E$ in
reverse deletion order. At an exterior read $i$ let $A_i$ denote its predecessor set, and put
\[
 e_i=H(X_i\mid X_{A_i}),\qquad u_i=H(Z_i\mid X_{A_i},Y_{A_i}),\qquad m_i=\Pr(X_i=0),\qquad
 D_i=2m_ie_i-u_i ;
\]
let $\psi_i$ be the feature of that forecast when it is used. Define
\[
 E_1=\{i\in E:e_i\le 0.09\},\qquad E_2=\{i\in E:0.09<e_i\le 0.295\},\qquad
 E_F=\{i\in E:e_i>0.295\}.
\]
These classes assign the exterior prices; the read order is left fixed. Sums written $\sum_E$,
$\sum_{D_*}$ run over the sites of the indicated set.

\begin{proposition}[Transfer of the comparisons]\label{prop:c4-transfer}
For every experiment of the above kind, that is, a single pass with or without the feature test, the
following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All of $D_*$ can be deleted first, in any specified order, before the pass is continued
 within $P$; and the retained set $V$ is nonempty.
\item The mixed comparison \eqref{eq:c3-ext-1}--\eqref{eq:c3-ext-2} of Appendix~\ref{app:full-exterior} at $T=9.55$, the retained
 pool comparison (2) of \rec{5d445cdfc89fc606}, and the whole-family residual maximum (2) of
 Appendix~\ref{app:inner-band} hold with their definitions unchanged on the retained set $V$ of the
 present experiment, using the entropy classes $E_1,E_2,E_F$.
\item The exterior menu, its scores, the two arities and weights, and the high mask and
 paired-priority records remain the ones defined in those statements. In particular, the
 whole-family residual maximum continues to apply after the designated order that deletes $D_*$
 first.
\end{enumerate}
\end{proposition}

\begin{proof}
\medskip\noindent\emph{Step 1: Scope of the mixed deletion path.}
For any $i\in D_*$ choose $j\in P$ such that the incidence of $i$ is contained in the incidence of
$j$. Then
\[
 H(X_i\mid X_j)=\Pr(X_j=1)\,h\bigl(\Pr(X_i=1)/\Pr(X_j=1)\bigr)\le 0.38880\ln2<0.295 .
\]
Retaining $P$ thus permits the deletion of every $i\in D_*$ in any order, before we continue the
exhausted $0.295$ path within $P$ and then apply the optional feature test within $P$. Every reverse
exterior read uses exactly the conditioning set of its deletion. For any exhausted $0.295$ path the
reads from that pass have $e_i\le 0.295$. For a read in the optional feature pass, exhaustion before
that pass and monotonicity of conditional entropy give $0.295<e_i$, and its deletion supplies
$e_i\le0.350$, $\psi_i>0.158$. All retained sites have conditional entropy above $0.295$ given the
rest of the final retained set. If the feature test was used, its final exhaustion further gives the
disjunction $e>0.350$ or $\psi\le 0.158$ on the entire complementary high word of each retained
site. The proof of Appendix~\ref{app:full-exterior} passes this disjunction to every prefix of a
retained site: refinement lowers $e$ and increases the expectation of the convex function $\chi$
defining $\psi$, with the omission mean fixed.

Nonemptiness is the support calculation in \rec{e5ab67859117e4ab}, which uses only the exterior
entropy ceiling $0.350$ and the omission mean at least $0.61120$. By its fitted independent bound
from \rec{65788b31efa44571}, every positive-entropy exterior read has $u_i>e_i$, and at zero entropy
$u_i\ge0$. An empty retained set would then yield $H(Z)\ge\sum_Eu_i>\ln N$, contradicting closure.

\medskip\noindent\emph{Step 2: Inputs to the signed estimates on this path.}
We list the inputs to the signed estimates. In the first tier of Appendix~\ref{app:full-exterior}
the only scalar premise at a given read is $e_i\le 0.09$ and the appropriate omission floor; the
coefficient $0.192$ and the decision to discard the nonnegative endpoint at such a read are valid
exactly there. The exterior supports and rational planes of the second tier in its proof use the two
moment bands of the forecast and $0.09\le e_i\le0.295$, together with their indicated mean ranges.
Its feature tier uses $0.09\le e_i\le0.350$ in those supports, and the constraint
$0.158m_i-\int\chi\,d\mu_i\le0$, supplied by the feature deletion. The other feature scalar ranges
in that proof have $0.295<e_i\le0.350$ and the same feature. Every gate comparison is a one-read
unconditional bound for the uniform law on $\F$, followed by averaging through the common-trace
optimizer; changing the temporal names of the classes does not change those laws. The two
independent configurations and the count pools of that proof are defined after all of the high
sites, with the exterior predecessor sets at every read. Its marked three-return identity and the
future price $\nu_i$ of the indicated site depend only on these receipts and predecessor sets. The
exterior summation uses the full chain $\sum_E\nu_i=\lambda-\iota$; no contiguity of the reads
assigned a price is used. This transfers both the exact signed sum and the exterior estimates in
\eqref{eq:c3-ext-1}--\eqref{eq:c3-ext-2} of Appendix~\ref{app:full-exterior}.

The high derivation of Appendix~\ref{app:full-exterior} uses the same priorities, high forecasts,
mask and entropy floor on the retained sites, and the exact common rank/trace decomposition on this
same receiver. The high-only derivations in \rec{c7f54d39f52fc926} and \rec{5d445cdfc89fc606} use
those high records and the signed comparison just transferred.
The local separated, fitted and inner entries collected in Appendix~\ref{app:inner-band} have only
the high scalar premises from the paired-priority experiment, including the same feature disjunction
when it is invoked on the retained set of the feature pass. Their proof combines these on that
experiment with the same $\mathcal W_{\rm ad}+B(\Xi_E+I_0)$. Thus both of its necessary comparisons
hold on the new path with no changes to their terms.
\end{proof}

\paragraph{Notation for the designated order.}
For the designated order, which deletes $D_*$ first, let $F_z=\{x\in\F:x_P=z\}$ on supported
$P$-words $z$, and for $i\in D_*$ let $\alpha_i=\Pr(\exists x\in F_{X_P}:i\in x)$. Write
\begin{align*}
 C_R^{\rm rec}&=\E\bigl[-\ln\Pr(X_R=Z_R\mid X_V=Z_V)\bigr]-\sum_{i\in R}u_i,\\
 C_D^{\rm rec}&=\E\bigl[-\ln\Pr(X_{D_*}=Z_{D_*}\mid X_P=Z_P)\bigr]-\sum_{i\in D_*}u_i,
\end{align*}
where the conditional probabilities are those of the law of $X$, evaluated at the union $Z$. Define
\[
 B_D=2\sum_{i\in D_*}(a_{\rm cap}-\alpha_i)e_i,\qquad
 \Omega_D=\E\ln|F_{Z_P}|-2\sum_{i\in D_*}(1-\alpha_i)e_i .
\]
In what follows $\mathcal D_E$ denotes the orientation dispersion of Appendix~\ref{app:full-exterior} (written $\mathcal D_{\rm disp}$ in Section~\ref{sec:analytic}), and $a$ is the constant $\bar a$ of the main text.
We use the unchanged $s=0.61120$, $\gamma=2s-1$, $a=0.12875$, and
\[
 \sigma,\ B,\ L,\ \lambda,\ \iota,\ I_0,\ \Xi_E,\ P_i^+,\ J_i,\ S_i(T),\ X_i^{\rm mark},\
 c_i^{\rm mark},\ C_{\max},\ \nu_i,\ \mathcal D_E,\ D_{\rm refund},\ \mathcal W_{\rm ad}
\]
of Appendix~\ref{app:full-exterior} at $T=9.55$, and we put $w=0.84950838$ and
$Q_i^m=2(m_i-s)e_i$.

\begin{proposition}[Joint exterior identity on the designated order]\label{prop:c4-joint}
On the designated order the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The four quantities $C_R^{\rm rec}$, $C_D^{\rm rec}$, $B_D$ and $\Omega_D$ are nonnegative.
\item There is the exact joint exterior identity
\begin{align}
\mathcal W_{\rm ad}+B(\Xi_E+I_0)
={}&\sum_{i\in E}\left[S_i(T)+0.97X_i^{\rm mark}
                     +w\ind_{\{i\in D_*\}}(D_i-Q_i^m)\right]\notag\\
 &+w(C_R^{\rm rec}+B_D+\Omega_D)
 +(B-w)(\Xi_E+I_0)\notag\\
 &+(B-2.47-0.97C_{\max}-w)\lambda
 +0.97C_{\max}\iota\notag\\
 &+0.97\sum_{i\in E}(C_{\max}-c_i^{\rm mark})\nu_i+
        \mathcal D_E+D_{\rm refund}.\label{eq:c4-1}
\end{align}
 Every group shown on the right is nonnegative, including each summand of the site sum.
\item For $i\in D_*$ the summand of the site sum in \eqref{eq:c4-1} is at least
\begin{equation}\label{eq:c4-2}
 0.1288P_i^+ +(T+\sigma+a-w)Q_i^m+aJ_i+0.97X_i^{\rm mark}.
\end{equation}
 Thus the comparisons of Proposition~\ref{prop:c4-transfer} on this same retained set
 simultaneously retain the lower price $0.1288\sum_{D_*}P_i^++w(C_R^{\rm rec}+B_D+\Omega_D)$,
 together with all the other explicit terms in \eqref{eq:c4-1} and \eqref{eq:c4-2}.
\item In particular, writing $t,N_0,N_1,F_i$ as in \rec{5d445cdfc89fc606} and
 \rec{c7f54d39f52fc926}, and averaging $F_i$ over the priorities, one necessarily has
\begin{align}
 t>{}&0.000316n+0.20N_0+0.094N_1+3.91\,\Avg_{i\in V}F_i\notag\\
 &+0.0527\sum_{i\in D_*}P_i^+ + 0.348(C_R^{\rm rec}+B_D+\Omega_D).\label{eq:c4-3}
\end{align}
 The fitted replacement (4) of \rec{5d445cdfc89fc606} may still be made in \eqref{eq:c4-3}.
\item The exterior entropy over the protected maximal set $P$ obeys
 $H(X_{D_*}\mid X_P)<0.05H(X_P)$, and if $V=P$ the full protected-pivot comparison of
 \rec{a1e6651d3d0763bd} holds on exactly the same retained set and exterior order as
 \eqref{eq:c4-1}.
\end{enumerate}
\end{proposition}

\begin{proof}
\medskip\noindent\emph{Step 1: Dominated-fibre receiving split.}
We delete $D_*$ first, as specified. In the reverse order all of $R$ is read before $D_*$, so the
$D_*$-read entropies condition on $P$ and the preceding sites of $D_*$. This is the order of
\rec{a1e6651d3d0763bd} on the set of sites $P$. The fibre injection (1) of that record, averaged
over the independent $X_P,Y_P$, gives $\Omega_D\ge0$, since the absence of $i$ from all members of a
donor fibre has probability $1-\alpha_i$. The marginal of $X$ implies
$\alpha_i\le\Pr(X_j=1)\le a_{\rm cap}$, which yields $B_D\ge0$. Conditional on $X_P=z$ the
$D_*$-word of $X$ is uniform on $F_z$, so its receiving cross entropy at the union is exactly
$\E\ln|F_{Z_P}|$. Put $H_D=H(X_{D_*}\mid X_P)=\sum_{i\in D_*}e_i$; the definitions give
\[
 C_D^{\rm rec}=(1+\gamma)H_D-\sum_{i\in D_*}u_i+B_D+\Omega_D
              =\sum_{i\in D_*}(D_i-Q_i^m)+B_D+\Omega_D .
\]
For each of $R$ and $D_*$, the conditional cross entropy against the law of $X$ is the conditional
entropy of the union plus a conditional relative entropy. The first of these entropies is at least
its fine independent sum, because the full two-arm prefixes determine the union prefixes. This
proves $C_R^{\rm rec},C_D^{\rm rec}\ge0$ even for empty blocks, with the empty conditional costs
taken as zero. By the entropy chain, their sum is the entire exterior conditional cross entropy
against the law of $X$, evaluated at $Z$, minus $\sum_Eu_i$. By uniformity, this exterior cross
entropy is $\ln N-H(Z_V)-D(\Law(Z_V)\Vert\Law(X_V))$; hence its difference from $\sum_Eu_i$ is
exactly $\Xi_E+I_0+\lambda$, by the definitions of Appendix~\ref{app:full-exterior}. This
calculation is also the independent identity of \rec{5b56a02ef4cb5c21}.

\medskip\noindent\emph{Step 2: The identity \eqref{eq:c4-1} and the bound \eqref{eq:c4-2}.}
The exact equation \eqref{eq:c3-ext-3} in the proof of Appendix~\ref{app:full-exterior} gives the receipt group
\[
 (B-2.47-0.97C_{\max})\lambda+0.97C_{\max}\iota+0.97\sum_E(C_{\max}-c_i^{\rm mark})\nu_i .
\]
Its arithmetic gives $B-2.47-0.97C_{\max}\ge w$ at $T=9.55$. Replace the fraction
$w(\Xi_E+I_0+\lambda)$ in this full exterior expression by $w(C_R^{\rm rec}+C_D^{\rm rec})$, and
then use the previous equality for $C_D^{\rm rec}$. This is \eqref{eq:c4-1}, with $B>w$.
For each $i\notin D_*$ the site sign $S_i+0.97X_i^{\rm mark}\ge0$ is exactly the one transferred in
Proposition~\ref{prop:c4-transfer}, before any sums. For $i\in D_*$ we have $e_i\le0.295$ and
$m_i\ge0.61120>0.61$. The $(0.30,0.218)$ one-read scalar comparison in the proof of
\rec{4342b4591f820d89} applies with the conditioned optimizing common gate, by the same
square/perspective averaging on the trace. Thus $D_i\le 0.218P_i^+$. Since $T+\sigma-w>0$, the
contribution of $i$ in \eqref{eq:c4-1} is at least
\[
 [L-0.218(T+\sigma-w)]P_i^+ +(T+\sigma+a-w)Q_i^m+aJ_i+0.97X_i^{\rm mark}.
\]
Here $L=2.12392$, $\sigma=0.100116/0.2224<0.451$ and $w>0.8495$, so
$2.12392-0.218(9.55+0.451-0.8495)>0.1288$. This gives \eqref{eq:c4-2}, and the remaining charges
are nonnegative by their respective definitions and the transferred exterior coefficient bound.

\medskip\noindent\emph{Step 3: The inequality \eqref{eq:c4-3} and the remaining claims.}
Both members of the maximum \eqref{eq:c7a-2} of Appendix~\ref{app:inner-band} use the full
$\mathcal W_{\rm ad}+B(\Xi_E+I_0)$, so inserting \eqref{eq:c4-1} and keeping \eqref{eq:c4-2} is
valid in each. For \eqref{eq:c4-3}, take the same fitted lower member of the pool charge as in the
proof of (3) of \rec{5d445cdfc89fc606}. The positive denominator there is less than $2.44$. All
whole-family exterior charges had previously been dropped in that numerical conclusion, so retaining
\eqref{eq:c4-1}--\eqref{eq:c4-2} gives the two additional lower coefficients $0.0527$ and $0.348$,
by $0.1288>2.44(0.0527)$ and $0.84950838>2.44(0.348)$. The fitted replacement concerns only the
$F_i$ sum, which is separate in this inequality.

Finally, (5) of \rec{a1e6651d3d0763bd} gives
\[
 (1-2a_{\rm cap})H_D\le[1-\varphi(1-a_{\rm cap})]H(X_P),\qquad \varphi=(1+\sqrt5)/2 .
\]
From $\varphi>1.61803$ we obtain $1-\varphi(0.61120)<0.011060064<0.05(0.2224)$, which proves the
asserted strict bound since $H(X_P)>0$. The strict lower bound on $H(X_P)$ comes from
$V\ne\varnothing$ and the nonconstant supported occurrences. If $V=P$, the dominated-site pivot
condition and the order coincide with those for all terms of the protected-pivot comparison.
\end{proof}

\subsection{Exterior reassembly with all receiving terms}\label{app:exterior-reassembly}
\recordnote{9990280f8326d08c}

This subsection rewrites the exterior term $\mathcal W_{\rm ad}+B(\Xi_E+I_0)$ of
Appendix~\ref{app:max-first} as an exact sum of nonnegative groups in which the receiving terms of
the sites of $D_*$ are all kept; this is the identity \eqref{eq:c4-B}. It belongs to the proof of
Estimate~\ref{cond:ext}, and the right-hand side of \eqref{eq:c4-B} is the form of the exterior term
used in Appendices~\ref{app:adjacent-bands} and \ref{app:lower-bands}. The analogous identity
\eqref{eq:c4-D} for a separate experiment at frequency bound $0.39$ is recorded as well.

\paragraph{Set-up and notation.}
We write $H$ and $h$ for Shannon and binary entropy, $I$ for conditional mutual information, $D$ for
relative entropy, and $\Law$ for the law of a random variable. Let $\F$ be a finite union-closed
family of $N\ge2$ distinct sets on a nonempty finite support $U$, let $X,Y$ be independent uniform
members, and let $Z=X\cup Y$. Subscripts denote restrictions or single membership bits. Let $P$
contain one representative from each inclusion-maximal incidence class, equal incidences being
identified. We delete $D_*=U\setminus P$ first, and then exhaust the pass in one of two ways:
\begin{itemize}
\item as in Appendix~\ref{app:max-first}, at frequency bound $a_{\rm cap}=0.38880$, at threshold
 $0.295$, and with or without the stated feature continuation; or
\item as in \rec{adc8acd7e3660a36}, at frequency bound $a_{\rm cap}=0.39$, at the single threshold
 $0.30$.
\end{itemize}
We call the first the $0.38880$ experiment, or the mixed experiment, and the second the $0.39$
experiment, or the $0.39$ pass.

Write $V\subseteq P$ for the nonempty retained set, $n=|V|$, $R=P\setminus V$, and
$E=R\sqcup D_*$ for the exterior, which is read in reverse deletion order after the high priorities.
We keep each experiment's own quantities
\[
 e_i,\quad u_i,\quad m_i,\quad D_i=2m_ie_i-u_i,\quad P_i^+,\quad B_D,\quad \Omega_D,\quad
 C_R^{\rm rec},\quad C_D^{\rm rec},
\]
where $e_i,u_i$ are the one-arm and two-arm product entropies at the predecessor sets. Put
$p_i=1-m_i$, $s=1-a_{\rm cap}$, $Q_i^m=2(m_i-s)e_i$, and for $i\in D_*$ let $\alpha_i$ be the
probability that the fibre with label $X_P$ contains some member containing $i$. Set
\[
 v_i=\alpha_i-p_i,\quad \mathcal H_D^{\rm gap}=\sum_{i\in D_*}v_ie_i,\quad
 \mathcal U_D=\sum_{i\in D_*}(v_ie_i-D_i),\qquad P_D^+=\sum_{i\in D_*}P_i^+ .
\]
Define $D_P=D(\Law(Z_P)\Vert\Law(X_P))$, and let $G_P$ be the average over the high priorities of
the sum of $I(Z_i;X_{<i},Y_{<i}\mid Z_{<i})$ on $P$, read as $V$ followed by the $R$ order. Write
$D_Z$ and $G_V$ for the analogous quantities on $V$; thus $G_V$ is $G_Z$ in the mixed experiment and
$G_H$ in the $0.39$ experiment. Sums written $\sum_R$, $\sum_D$ run over the sites of $R$ and of
$D_*$, respectively, and a read at a site of $D_*$ is called a dominated read.

\begin{proposition}[Dominated reads and the receiving split]\label{prop:c4-avail}
In either experiment the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $i\in D_*$, $D_i\le v_ie_i$ and $e_i\le\alpha_i h(v_i/\alpha_i)$, with the right
 side zero if $\alpha_i=0$. In particular $\mathcal U_D\ge0$, and
\begin{equation}\label{eq:c4-A}
 C_D^{\rm rec}=\Omega_D-\mathcal H_D^{\rm gap}-\mathcal U_D .
\end{equation}
\item $D_P+G_P=D_Z+G_V+C_R^{\rm rec}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\medskip\noindent\emph{Step 1: The availability event.}
Every read in $D_*$ conditions on all of $P$. For such a site let $A_i$ denote the event that the
fibre with label $X_P$ contains a member containing $i$. The presence event is contained in $A_i$,
and $A_i$ requires the presence of its retained maximal representative. Thus
$0<p_i\le\alpha_i\le a_{\rm cap}$. If $Q$ is the omission forecast at the read, then $Q=1$ off
$A_i$. Write $z=1-p_i/\alpha_i$, $e'=\E[h(Q)\mid A_i]$, and $u'=\E h(Q_1Q_2)$ for independent draws
$Q_1,Q_2$ of the conditional forecast law on $A_i$. Then
\[
 m_i=1-\alpha_i+\alpha_i z,\qquad e_i=\alpha_i e',\qquad
 u_i=2\alpha_i(1-\alpha_i)e'+\alpha_i^2 u'.
\]
For $x,y\in[0,1]$, concavity of the binary entropy and $h(0)=0$ give $h(xy)\ge x h(y)$. Thus
$u'\ge z e'$. Substituting the last three identities in $D_i$ gives
\[
 D_i=\alpha_i^2(2ze'-u')\le\alpha_i^2 z e'=v_i e_i .
\]
The entropy bound follows from $e'\le h(z)$. The conditional cross-entropy identity of
Appendix~\ref{app:max-first} and \rec{adc8acd7e3660a36} is
$C_D^{\rm rec}=B_D+\Omega_D+\sum_D(D_i-Q_i^m)$. For each $i\in D_*$ set
$B_i=2(a_{\rm cap}-\alpha_i)e_i$. Then $Q_i^m=B_i+2v_i e_i$, and summing before cancellation gives
\eqref{eq:c4-A}.

\medskip\noindent\emph{Step 2: The chain identity on $R$.}
The chain rule for relative entropy on the read order gives
\[
 D_P-D_Z=\E_{Z_V}D\bigl(\Law(Z_R\mid Z_V)\Vert\Law(X_R\mid X_V=Z_V)\bigr).
\]
The fine histories on $R$ give $G_P-G_V=H(Z_R\mid Z_V)-\sum_Ru_i$, since their union histories run
through all of $V$ before $R$. Thus the sum of the two differences is the defining conditional cross
entropy minus the fine entropy on $R$, namely $C_R^{\rm rec}$. The identities hold at each fixed
high order before averaging.
\end{proof}

\paragraph{Notation for the $0.38880$ experiment.}
For the $0.38880$ experiment we use its own
\begin{gather*}
 T=9.55,\quad \gamma=0.2224,\quad L=T\gamma,\quad B=257363/27800,\\
 a=0.12875,\quad \sigma=a(1-\gamma)/\gamma,\quad w=0.84950838,
\end{gather*}
and $\Xi_E$, $I_0$, $\lambda$, $\iota$, $S_i(T)$, $J_i$, $X_i^{\rm mark}$, $c_i^{\rm mark}$,
$C_{\max}$, $\nu_i$, $\mathcal D_E$, $D_{\rm refund}$, $\mathcal W_{\rm ad}$ as in
Appendices~\ref{app:full-exterior} and \ref{app:max-first}. Define
\[
 J_D=\sum_{i\in D_*}J_i,\quad \mathcal A=I((X_V,Y_V);Z_E\mid Z_V),\quad
 \mathcal G_{D\mid P}=H(Z_{D_*}\mid X_P,Y_P)-\sum_{i\in D_*}u_i .
\]
We write $\mathfrak D_{D\mid P}$ for the sum of the omitted-donor erasures $\mathfrak D_i(P)$ of
\rec{33e24e5cc16469b3}, restricted to $i\in D_*$.

\begin{proposition}[Reassembly in the $0.38880$ experiment]\label{prop:c4-reassembly}
In the $0.38880$ experiment the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every $i\in D_*$ has $X_i^{\rm mark}=c_i^{\rm mark}=0$, and
 $\sum_{i\in D_*}\nu_i=\mathcal G_{D\mid P}\ge\mathfrak D_{D\mid P}$.
\item There is an exact nonnegative reassembly
\begin{equation}\label{eq:c4-B}
\begin{aligned}
\mathcal W_{\rm ad}+B(\Xi_E+I_0)={}&
 L P_D^+ +(T+\sigma+a) B_D+(T+\sigma+2a-w)\mathcal H_D^{\rm gap}\\
&+ (T+\sigma-w)\mathcal U_D+a J_D
 +w(C_R^{\rm rec}+\Omega_D)\\
&+0.97C_{\max}(\mathcal A+\mathcal G_{D\mid P})+\mathcal E_{\rm rem}, \\
\mathcal E_{\rm rem}={}&\sum_{i\in R}(S_i(T)+0.97 X_i^{\rm mark})
 +(B-w)\Xi_E +(B-w-0.97C_{\max})I_0\\
&+(B-2.47-0.97C_{\max}-w)\lambda
 +0.97\sum_{i\in R}(C_{\max}-c_i^{\rm mark})\nu_i\\
&+\mathcal D_E+D_{\rm refund}.
\end{aligned}
\end{equation}
 Each group displayed on the right of the first identity in \eqref{eq:c4-B} and in
 $\mathcal E_{\rm rem}$ is nonnegative.
\item The same equation holds with $\mathcal A$ decomposed as
\[
 I(Z_R;(X_V,Y_V)\mid Z_V)+I(Z_{D_*};(X_V,Y_V)\mid Z_P).
\]
 For any fixed $A\subseteq V$, each term in that decomposition dominates the corresponding
 conditional information with only $(X_A,Y_A)$ supplied.
\item In both members of the maximum \eqref{eq:c7a-2} of Appendix~\ref{app:inner-band} one may use the right
 side of \eqref{eq:c4-B} in place of the full exterior term. In the global member one can
 simultaneously replace the combined $B(D_Z+G_V)+w C_R^{\rm rec}$ by
 $w(D_P+G_P)+(B-w)(D_Z+G_V)$.
\item In the notation of \rec{5d445cdfc89fc606} and \rec{c7f54d39f52fc926}, this yields in
 particular the necessary inequality
\begin{align}
t>{}& 0.000316n+0.20N_0+0.094N_1+3.91\,\Avg_{i\in V}F_i\notag\\
 &+0.8704 P_D^++4.15B_D+3.85\mathcal H_D^{\rm gap}+0.348\Omega_D\notag\\
 &+0.348(D_P+G_P)+3.44(D_Z+G_V)+2.43(\mathcal A+\mathcal G_{D\mid P}).\label{eq:c4-C}
\end{align}
 The fitted replacement (4) of \rec{5d445cdfc89fc606} remains valid in this inequality, and the
 local late region of Appendix~\ref{app:inner-band} continues to have its complete early, late and
 pooled receiving terms.
\end{enumerate}
\end{proposition}

\begin{proof}
\medskip\noindent\emph{Step 1: Marks and future information at $0.38880$.}
A dominated read has $e_i\le a_{\rm cap}\ln 2<0.295$ by the entropy bound of
Proposition~\ref{prop:c4-avail}, so only the first two tiers are possible. If its omission mean is
less than $0.61230$, then $v_i\le a_{\rm cap}-p_i<0.00110$. In that case
\[
 h(v_i)\le 0.00110\bigl(1+\ln(1/0.00110)\bigr)<0.011,
\]
by monotonicity at these arguments and $-(1-x)\ln(1-x)\le x$. Also $e_i\le h(v_i)$, since its bit
equals the availability bit except on an event of probability $v_i$, the availability bit is
measurable at the predecessor set, and a binary bit is determined by that bit and the error. Thus
these reads belong to the first tier. The menu of Appendix~\ref{app:full-exterior} has zero mark
stock and price at first-tier reads and at reads in the second tier with omission mean at least
$0.61230$. This proves the vanishing claim.

To identify the suffix future information, we use the marginal law of one returned ordered pair and
its receipt, which is the same as that of the independent ordered pair $(X,Y)$ of uniform members
and its receipt. Write the full receipt as $R^{\rm lit}=(K,Z_E)$, the current pair as
$B_i'=(X_i,Y_i)$, its union bit as $T_i'$, and the two fine predecessors with count as
$C_i'=(K,X_P,Y_P,X_{D_{<i}},Y_{D_{<i}})$ for $i\in D_*$. By the definition in
\rec{94ac32dd4d325635},
\begin{align*}
\nu_i&=I(B_i';R^{\rm lit}\mid C_i',T_i')\\
 &=H(B_i'\mid C_i')-H(T_i'\mid C_i')-H(B_i'\mid C_i',R^{\rm lit}) .
\end{align*}
Here $T_i'$ is a function of the pair and also of the receipt, so both entropy manipulations hold
exactly. Given the full two $P$-words, $K$ and $Z_R$ are determined. The first and third entropy
sums on $D_*$ telescope to
\[
 I((X_{D_*},Y_{D_*});Z_{D_*}\mid X_P,Y_P)=H(Z_{D_*}\mid X_P,Y_P).
\]
The second sum is $\sum_Du_i$. This proves $\sum_D\nu_i=\mathcal G_{D\mid P}$. Conditional on the
two $P$-words, the union histories on $D_*$ are determined by the corresponding finer two source
histories. Giving the donor full history at each read and retaining $P$ gives exactly the
single-read lower bound in the proof of \rec{33e24e5cc16469b3} for $\mathfrak D_i(P)$. After summing
over $D_*$ its coarse term is $H(Z_{D_*}\mid X_P,Y_P)$ and its fine term is $\sum_Du_i$. This proves
the stated inequality for $\mathfrak D_{D\mid P}$, with no replacement of the receipt or of its
returns.

\medskip\noindent\emph{Step 2: Reassembly on the mixed path.}
At each dominated read, expand its site summand in \eqref{eq:c4-1} of Appendix~\ref{app:max-first},
using the vanishing of the mark, as
\begin{align*}
&L P_i^+-(T+\sigma-w)D_i+(T+\sigma+a-w)Q_i^m+aJ_i\\
&\quad=L P_i^++(T+\sigma+a-w)B_i+(T+\sigma+2a-w)v_ie_i
 +(T+\sigma-w)(v_ie_i-D_i)+aJ_i .
\end{align*}
Thus summing the $B_i$ terms with $wB_D$ gives the new coefficient $T+\sigma+a$, while the existing
$w(C_R^{\rm rec}+\Omega_D)$ stays once. The information chain gives
\[
 I_0+\iota=I((X_V,Y_V);Z_E\mid Z_V)=\mathcal A,
\]
since $K$ is a function of the pair $(X,Y)$ and determines $Z_V$. Move $0.97C_{\max} I_0$ into the
already present $0.97C_{\max}\iota$ term. For dominated reads
$0.97(C_{\max}-c_i^{\rm mark})\nu_i=0.97C_{\max}\nu_i$ by the vanishing proved in Step~1. Combining
these operations in the exact identity \eqref{eq:c4-1} of Appendix~\ref{app:max-first} gives
\eqref{eq:c4-B}. The residual coefficient satisfies
$B-w-0.97C_{\max}>9.25-0.85-0.97(6.122)>0$; the coefficient of $\lambda$ is nonnegative by
Appendix~\ref{app:max-first}, as are the other residual groups there. Also $\sigma>0.45$,
$T+\sigma-w>0$, and each new quantity is nonnegative by its definition or by the bounds proved
above. The claimed split of $\mathcal A$ follows from the information chain in $(Z_R,Z_{D_*})$
conditional on $Z_V$;
the corresponding version with only $(X_A,Y_A)$ supplied follows from data processing, because
$(X_A,Y_A)$ is a function of $(X_V,Y_V)$.

\medskip\noindent\emph{Step 3: The maximum of Appendix~\ref{app:inner-band} and the inequality \eqref{eq:c4-C}.}
The same exact exterior term occurs in both members of the maximum (2) of
Appendix~\ref{app:inner-band}. Its global member contains $B(D_Z+G_V)$ separately, so the asserted
high/removed-maximal reassembly is exactly the identity for $D_P+G_P$ proved in
Proposition~\ref{prop:c4-avail}. The proof of (3) of \rec{5d445cdfc89fc606} bounds the pool maximum
below by its fitted member and uses a positive denominator strictly less than $2.44$. Taking the
same operation as in that proof, all of the independent high history and exterior terms were
dropped there, so all the groups in \eqref{eq:c4-C} can be kept once. In exact fractions,
\begin{gather*}
 L=2.12392>2.44(0.8704),\qquad T+\sigma+a>9.55+0.45+0.12875>2.44(4.15),\\
 T+\sigma+2a-w>9.55+0.45+0.25750-0.85>2.44(3.85),\qquad w>2.44(0.348).
\end{gather*}
Also $B-w>9.25-0.85>2.44(3.44)$, and $0.97C_{\max}>0.97(6.12)>2.44(2.43)$. This proves
\eqref{eq:c4-C}. The replacement of $\sum_iF_i$ in (4) of \rec{5d445cdfc89fc606} only reduces that
term using the same fitted deficits, so it needs no modification. The local late region uses the
same priorities, receiver and arities, and \eqref{eq:c4-B} replaces a term that contains no local
high pieces.
\end{proof}

\paragraph{Notation for the $0.39$ pass.}
For the separate $0.39$ pass we use its own
\begin{gather*}
 T=6,\quad \gamma=0.22,\quad L=33/25,\quad B=281/44,\quad a=1/4,\quad \sigma=39/44,\\
 A=h(1/4)/\ln2,\quad \eta=31/40,\quad k_\lambda=215/44-1-A,
\end{gather*}
and the exterior quantities of \rec{19c769c5a02dd719}, \rec{adc8acd7e3660a36} and
\rec{ce83d723af6ef425}. Write $\mathcal A_i^+$ for the exterior site term $\mathcal A_i^J$ of
\rec{19c769c5a02dd719} evaluated with the fixed-cut gate $P_i^+$, and write $\mathcal W_0$ for that
full exterior expression. Set
\begin{align*}
 \mathcal E_{39}&=\mathcal W_0-k_\lambda\lambda-\sum_{i\in E}\mathcal A_i^+,\\
 \mathcal M_D&=\sum_{i\in D_*}
 \big[a(J_i+\mathcal L_i)+\ind_{\{i\in E_m\}}(0.750972\nu_i+\lambda_i)\big],
\end{align*}
where $E_m$ is the moderate-entropy class of \rec{adc8acd7e3660a36}.

\begin{proposition}[Reassembly in the $0.39$ pass]\label{prop:c4-pass39}
In the $0.39$ pass the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathcal E_{39}\ge0$ and $\mathcal M_D\ge0$.
\item The entire independent high and exterior term of (3) of \rec{ce83d723af6ef425} has the exact
 expression
\begin{equation}\label{eq:c4-D}
\begin{aligned}
&B D_Z+(B-A+\eta)G_V+B(\Xi_E+I_0)+\mathcal W_0\\
&\quad={}k_\lambda(D_P+G_P)+(B-k_\lambda)D_Z+(B-A+\eta-k_\lambda)G_V\\
&\qquad+L P_D^+ +(T+\sigma+a)B_D+(T+\sigma+2a-k_\lambda)\mathcal H_D^{\rm gap}\\
&\qquad+(T+\sigma-k_\lambda)\mathcal U_D+k_\lambda\Omega_D+\mathcal M_D\\
&\qquad+\sum_{i\in R}\mathcal A_i^+ +(B-k_\lambda)(\Xi_E+I_0)+\mathcal E_{39}.
\end{aligned}
\end{equation}
 All groups on the right inherit nonnegative signs.
\item The common high and exterior terms and all pool receiving charges of (3) of
 \rec{ce83d723af6ef425} retain their values.
\end{enumerate}
\end{proposition}

\begin{proof}
The fixed-cut $\mathcal W_0$ in \rec{ce83d723af6ef425} is the explicit exterior expression in
\rec{19c769c5a02dd719}, with $P_i^J$ replaced by the fixed-cut $P_i^+$. After subtracting
$k_\lambda\lambda$ and the stated site terms, its remaining terms have nonnegative signs in that
expression, as transferred to this pass in \rec{adc8acd7e3660a36}. Their sum is $\mathcal E_{39}$.
Likewise $\mathcal M_D$ collects only nonnegative endpoint, omitted-pool and moderate-term
quantities of that expression.

Substitute $k_\lambda(C_R^{\rm rec}+C_D^{\rm rec})=k_\lambda(\Xi_E+I_0+\lambda)$ in the independent
exterior group. The raw dominated site term plus $k_\lambda(D_i-Q_i^m)$ has the same expansion as
the site algebra displayed in Step~2 of the proof of Proposition~\ref{prop:c4-reassembly}, with $w$
replaced by $k_\lambda$ and with its own endpoint and moderate terms. The outside $k_\lambda B_D$
then completes the coefficient $T+\sigma+a$ on $B_D$. The high terms and $k_\lambda C_R^{\rm rec}$
give the first line of the right-hand side of \eqref{eq:c4-D}, by the same exact chains for relative
entropy and entropy as in Proposition~\ref{prop:c4-avail}. Since $0<A<1$, the number $k_\lambda$
lies in $(215/44-2,\,215/44-1)$, which supplies the positivity of $B-k_\lambda$,
$B-A+\eta-k_\lambda$ and $T+\sigma-k_\lambda$ at the stated $0.39$ constants. The term on $R$ uses
its read class and the nonnegative sign supplied by \rec{19c769c5a02dd719} and
\rec{adc8acd7e3660a36}. This proves \eqref{eq:c4-D} without changing the common experiment or the
pooled receiving charges.
\end{proof}

\subsection{Positivity outside the remaining late domain}\label{app:outer-domain}
\recordnote{2d8dfd346dccde3f}

This subsection gives the paired allocation and the paid outer ranges behind
Estimate~\ref{cond:outer}. We show that the early payment is nonnegative on every supported public
record, and that the late score, shifted by $d$, is nonnegative outside an event on which
$0.629<q_i<0.870$ and $m_i<0.64$. We also record a sharper lower bound for the late score on a tight
stripe inside that event.

\paragraph{Set-up and notation.}
We work with either of the two mixed deletion and receiving experiments of
Appendix~\ref{app:full-exterior} under the frequency bound $0.38880$, on its nonempty retained set $V$
of size $n$, at $T=9.55$. We keep $s=0.61120$, $T$, $B$, $L$, $\theta$, $r$, $\mathcal W_{\rm ad}(T)$,
$\Xi_E$, $I_0$, $C_0(T)$ as in that appendix, and the same two separate pool arities with the weights
$(0.03,0.97)$. On each supported public record $\mathcal H_i$ of the paired priorities we use the
predecessor sets $P_i^A$, $P_i^L$, the mask bit $M_i$, and the quantities
$\mathcal R_i$, $\Delta_i$, $g_i^W$, $D_i^\sigma$, $g_i^K$, $d_i^{\rm tr}$, $\zeta_i$,
$j_\theta(m_i,\zeta_i)$, $P_i^{\rm rec}$ of Appendix~\ref{app:full-exterior} and
\rec{9cf2ef61bccf261d}. We write $\langle\cdot\rangle_i=\E[\cdot\mid\mathcal H_i,M_i=0]$, and a
superscript $A$ denotes the early evaluation. The entropy defect on the early prefix is
$t_i^A=h(m_i)-\E_X h(Q_i^A)$, where $m_i$ is the omission mean, $Q_i^A$ is the early omission
forecast, $h$ is the binary entropy and $\E_X$ is the expectation over the uniform member $X$ at
fixed cut and priorities. Let $m_i^C$ be the common-cell omission mean, with common cut $C$, and
$x_+=\max(0,x)$. Put
\[
 \Phi(x)=0.50(0.09-x)_+,\qquad \epsilon_A=0.000072,\qquad \rho_A=0.01746,
\]
and define the exact early payment and the exact late score on the record $\mathcal H_i$ by
\begin{align*}
\mathcal E_i^A={}&\theta[\Delta_i^A+\rho_A t_i^A+\E_X\Phi(Q_i^A)+\epsilon_A+B\mathcal R_i^A]
 +L d_i^{\rm tr}-\theta\rho_A t_i^A\\
 &+\theta[\langle\E_X\Phi(m_i^C)\rangle_i-\E_X\Phi(Q_i^A)],\\
\mathcal Y_i^L={}&\langle\Delta_i-(\theta/r)\E_X\Phi(m_i^C)+B\mathcal R_i+L(g_i^W+D_i^\sigma)\rangle_i\\
 &+(L/r)j_\theta(m_i,\zeta_i)+P_i^{\rm rec}.
\end{align*}
Let $\mu_i^L$ be the law of the omission forecast on $P_i^L$, let $e_i=\int h\,d\mu_i^L$, let $q_i$
be the unique fit satisfying $h(q_i)/q_i=e_i/m_i$, and let $\psi_i$ be the feature of this law as in
Appendix~\ref{app:full-exterior}. Set $d=0.00145$. Let $\mathcal U_i$ be the event on the public
record that \emph{none} of the following paid conditions holds:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{it:c5-paid-1} $q_i\le0.629$;
\item\label{it:c5-paid-2} $m_i=s$, $0.629\le q_i\le0.732$, and
 $\mu_i^L=(1-s/q_i)\delta_0+(s/q_i)\delta_{q_i}$;
\item\label{it:c5-paid-3} $q_i\le0.850,\ m_i\ge0.622$, or $0.850\le q_i\le0.856,\ m_i\ge0.625$, or
 $0.850\le q_i<0.91324,\ m_i\ge0.64$;
\item\label{it:c5-paid-4} $0.850\le q_i\le0.85225,\ m_i\ge0.622$, or
 $0.856\le q_i\le0.8595,\ m_i\ge0.625$.
\end{enumerate}

\begin{proposition}[Early payment, paid late ranges and residual inequality]\label{prop:c5-outer}
In the setting above the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:c5-outer-i} $\mathcal E_i^A\ge0$ everywhere, and $\mathcal Y_i^L+d\ge0$ off
 $\mathcal U_i$.
\item\label{it:c5-outer-ii} Under the frequency bound, the comparison of the experiment requires the
 exact residual inequality
 \begin{equation}\label{eq:c5-outer-1}
 \begin{aligned}
 r\sum_{i\in V}\E\big[\ind_{\mathcal U_i}(-\mathcal Y_i^L-d)_+\big]\ \ge\;&
 [C_0(T)-\theta\epsilon_A-rd]n+\mathcal W_{\rm ad}(T)+B(\Xi_E+I_0)\\
 &+\sum_{i\in V}\E\mathcal E_i^A+r\sum_{i\in V}\E(\mathcal Y_i^L+d)_+ .
 \end{aligned}
 \end{equation}
 Here $C_0(T)-\theta\epsilon_A-rd>0.00003644104$.
\item\label{it:c5-outer-iii} Every point of $\mathcal U_i$ has $0.629<q_i<0.870$ and $m_i<0.64$.
 The feature stop of the three-pass deletion still gives $e_i>0.350$ or $\psi_i\le0.158$ on that
 event.
\end{enumerate}
\end{proposition}

\paragraph{The tight stripe.}
There is a further bound on the tight stripe
\[
 s\le m_i\le0.625,\qquad 0.85248\le q_i\le0.8556,\qquad 0.094\le\psi_i\le0.158 .
\]
Let $\kappa=0.014$,
\[
 d_s(\kappa)=\max_{0\le v\le s(1-s)}[\kappa v-j_\theta(s,v)/r],\qquad
 d_{\rm ref}=0.001+Ld_s(\kappa).
\]
Set $c=8.26$ and
\begin{gather}
 \mathcal I_i^L=\langle g_i^K+\mathcal R_i\rangle_i,\notag\\
 \mathcal Q_i(c)=c\mathcal I_i^L+(B-c)\langle\mathcal R_i\rangle_i
 +L\langle g_i^W+D_i^\sigma\rangle_i+P_i^{\rm rec}.\label{eq:c5-outer-Q}
\end{gather}
Let $\tau_i=0.0018$ on the part of the tight stripe with $\psi_i\le0.113$, and $\tau_i=0.007$
elsewhere in the tight stripe. Write $d_{\max}=(C_0(T)-\theta\epsilon_A)/r$.

\begin{proposition}[Late score on the tight stripe]\label{prop:c5-stripe}
On the tight stripe,
\begin{equation}\label{eq:c5-outer-2}
 \mathcal Y_i^L>\mathcal Q_i(c)-d_{\rm ref}-\tau_i,
 \qquad
 (-\mathcal Y_i^L-d)_+\le[d_{\rm ref}+\tau_i-d-\mathcal Q_i(c)]_+ .
\end{equation}
Consequently the condition $c\mathcal I_i^L>d_{\rm ref}+\tau_i-d_{\max}$ ensures
$\mathcal Y_i^L>-d_{\max}$ on this stripe. Sufficient full-forecast divergences $\mathcal I_i^L$ for
this test are $0.00016507000$ and $0.00079460995$ on the two respective parts. The divergence
$\mathcal I_i^L$ is evaluated on the prefixes of the experiment.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:c5-outer} and~\ref{prop:c5-stripe}]
\medskip\noindent\emph{Step 1: Early payment.}
The symbolic early score and stopped-step calculations of \rec{e5ab67859117e4ab} and
\rec{9cf2ef61bccf261d} apply on the same record.

\begin{computation}
From the calculation directory, run the following two commands.
\begin{itemize}
\item \code{python computation/max2_38870_mixed_budget_sensitivity.py early .38880 9.55 .014 .01746 .000072}
\item \code{python computation/max2_38870_mixed_budget_sensitivity.py trace .38880 9.55 .014 .01735 .000072}
\end{itemize}
\end{computation}

The first command tests, at the present allocation, the fitted early score
$\Delta_i^A+\rho_A t_i^A+\E_X\Phi(Q_i^A)+\epsilon_A$. In the ranges split at fit $0.8524$ it uses
$1137$ and $177$ closed rectangles. It checks that the lower fit range has $e>0.30$, as required for
the optional early orientation price, and verifies respective lower margins above $0.000000006269$
and $0.000555851730$. The second command evaluates the uniform stopped-channel bound on the
three-outcome step. Its computed uniform coefficient is independent of the $0.01735$ allocation
parameter and is greater than $0.017471089536$. Thus
\[
 Ld_i^{\rm tr}\ge 0.017471089536\,\theta t_i^A\ge\rho_A\theta t_i^A .
\]
The same inequality $Ld_i^{\rm tr}\ge\rho_A\theta t_i^A$ also follows from the analytic estimate of
Lemma~\ref{lem:stop}, which has the coefficient $0.018$ in the place of the computed coefficient
(see Proposition~\ref{prop:c2-early}).
On each late cut the early predecessor set is contained in the common copied cut, so $Q_i^A$ is the
conditional expectation of $m_i^C$ on the early trace. Jensen's inequality gives nonnegativity of
the last difference in $\mathcal E_i^A$. The remaining early independent relative entropy is
nonnegative. This proves $\mathcal E_i^A\ge0$.

\medskip\noindent\emph{Step 2: Exact late accounting.}
Direct addition of the two scores gives
\[
 \mathcal E_i^A+r\mathcal Y_i^L=Y_i(T)+rP_i^{\rm rec}+\theta\epsilon_A .
\]
To check the exact rank allocation, let $v_i^C$ be the variance of $m_i^C$ on a fixed late cut.
Write
\[
 K_i^+=L[j_\theta(m_i,\zeta_i)/r-\kappa\zeta_i+d_s(\kappa)],\qquad
 \mathcal A_i^L=\Delta_i+L\kappa v_i^C+0.001-(\theta/r)\E_X\Phi(m_i^C).
\]
For a real $c'\in[0,B]$ define $\mathcal Q_i(c')$ by formula \eqref{eq:c5-outer-Q} with $c'$ in
place of $c$. Since $\zeta_i=\langle v_i^C\rangle_i$,
\begin{equation}\label{eq:c5-outer-3}
 \mathcal Y_i^L=\langle\mathcal A_i^L-c'g_i^K\rangle_i+K_i^+-d_{\rm ref}+\mathcal Q_i(c').
\end{equation}
The independent term $\mathcal I_i^L$ equals the expectation of
$\KLb(QQ'\Vert Q(Z_{P_i^L}))$ at the late record, by the Bernoulli divergence chain given $K_{<i}$.
The target $Q(Z_{P_i^L})$ is measurable on that prefix since $K_{<i}$ gives the union prefix, and
the intervening conditional posterior is $\E[QQ'\mid K_{<i}]$. This shows directly that no receiving
cost is counted twice. Each term of $\mathcal Q_i(c')$ is nonnegative. By \rec{551e6481e090b404} we
have $K_i^+\ge0$ and $j_\theta(m,v)\ge j_\theta(s,v)\ge0$, the latter because the rank at $s$ is
convex in $v$ with value and derivative zero at zero, as in the proof of
Appendix~\ref{app:very-low}. Thus the unshifted score contains the rank, the stopped and late mask
relative entropies, both independent prefix relative entropies and the pooled receiving terms, each
at its allocation in the experiment.

\medskip\noindent\emph{Step 3: The paid late ranges.}
The result of Appendix~\ref{app:very-low} for arbitrary forecasts at low fit gives
\[
 \langle\Delta_i-(\theta/r)\E_X\Phi(m_i^C)\rangle_i>-0.00145\qquad\text{for } q_i\le0.629 .
\]
It applies to each unresolved mask choice because its history law is that of the experiment and
$P_i^L$ is known on the public record. For the exact two-rate case of
condition~\ref{it:c5-paid-2}, \rec{384a04efca96a307} gives the same conclusion with $0.00142$,
minimizing over the two labels at the same multipliers and weights. Since the rank and receiving
charges are nonnegative, $\mathcal Y_i^L+d\ge0$ in these cases.

For the outer ranges we use the binomial contraction of \rec{a063ba0d0b14cc2f} and the symbolic
fitted formula~(1) of \rec{242106edc16e98a7}. The unused coefficient on $g_i^K$ is
$B-A+\xi_*(m)$, with
\[
 A=\sum_j\omega_j h(a_j)/\ln2,\qquad \xi_j(m)=\frac{\ln(m^2+2a_jm(1-m))}{\ln(m^2)},\qquad \xi_*(m)=\sum_j\omega_j\xi_j(m) .
\]
Indeed the exact channel is $1,a_j,0$, as required by that lemma. The quotient
\[
 2\xi_j(m)-1=\frac{\ln[2a_j+(1-2a_j)m]}{\ln m}
\]
averages $(1-2a_j)t/[2a_j+(1-2a_j)t]$ on $[m,1]$ against $dt/t$. Hence
\[
 \xi_*(m)\ge[1+(1-2a_*)s]/2>0.72,
\]
where $a_*$ is the weighted $a_j$. Also
\[
 A<0.03+0.97(0.375+0.1875)<0.58,
\]
using $-(1-x)\ln(1-x)\le x$ at $x=1/8$, $\ln2>2/3$, and $h(1/4)\le\ln2$. Thus $B$ can be reserved
on $g_i^K$ in every outer check. The directed positive lower formula is for
$\mathcal A_i^L-Bg_i^K$, using the common label, $k-0.014$ and hinge strength $0.50$ at $0.09$. It
applies before averaging over the late cut.

The symbolic tests are those justified in \rec{242106edc16e98a7} and replayed with a smaller
rate-tail threshold in \rec{b615ad847f75685c}. At the lower comparison mean $m_0$ for each fit
tile, the proof uses both common roots with the hinge and the size-biased entropy coordinate. It
appends a nonpositive reciprocal-constraint price. The independent product series is concave as a
function of the size-biased law at fixed entropy moment, hence it is enough to check one or two
positive rates. The compact checker bounds their weight by the entropy-fit interval and checks it
over closed rate cells, using outward site and mixed-kernel comparisons; the rate tail down to zero
is bounded by the same analytic tail inequalities with cutoff $1/512$. The normalized mean
derivative, checked for the floor $0.295$ and the fit roof $0.91324$, justifies moving from $m_0$ to
the mean $m_i$ of the record. Fit existence and the roof follow from $e_i>0.295$, $m_i\le q_i$ and
$h(0.91324)<0.295$.

For each row of the table below, run the command labelled K1 in the list at the end of this
subsection, from the calculation directory and with assertions enabled, with the last six arguments
listed in that row. The profile files use frequency bound $0.38880$, multiplier $9.55$, arity-three
weight $0.97$, cut displacement $0.014$, slope $0.014$, and strength $0.50$ at $0.09$. The data
files are \code{sub53_mixed_038880_9.55_.001_outer_profile.json} for the first four rows and
\code{sub53_mixed_038880_9.55_.00136_outer_profile.json} for the last two, in \code{computation/}.
The latter file can also be reproduced by the command labelled K2.
\begin{center}
\begin{tabular}{lllrlll}
\toprule
allowance & $q_l$ & $q_h$ & tiles & root factor & reciprocal price & mean floor\\
\midrule
$0.001$   & $0.622$ & $0.850$   & $48$ & $1.04$ & $0.002$ & $0.622$\\
$0.001$   & $0.850$ & $0.856$   & $16$ & $1.04$ & $0.002$ & $0.625$\\
$0.001$   & $0.850$ & $0.902$   & $34$ & $1.04$ & $0.002$ & $0.64$\\
$0.001$   & $0.902$ & $0.91324$ & $24$ & $1.00$ & $0.015$ & $0.64$\\
$0.00136$ & $0.850$ & $0.85225$ & $6$  & $1.04$ & $0.002$ & $0.622$\\
$0.00136$ & $0.856$ & $0.8595$  & $5$  & $1.01$ & $0.006$ & $0.625$\\
\bottomrule
\end{tabular}
\end{center}
The replays certify positive compact and tail comparisons in all tiles of these six rows, with the
normalized mean derivative times $m^3$ exceeding $0.29524$ in the first four and $0.29516$ in the
final two. Thus for the allowance $0.00136$ we reintroduce the late allowance loss $0.00036$ in
\eqref{eq:c5-outer-3}, and for the allowance $0.001$ we use \eqref{eq:c5-outer-3} immediately with
$c'=B$. In either case
\[
 \mathcal Y_i^L\ge-0.00136-Ld_s(0.014)>-d,
\]
since $L d_s(0.014)<0.00009$. The budget replay in Step~5 supplies this last enclosure. This proves
all paid outer cases.

\medskip\noindent\emph{Step 4: Exact rank on the tight stripe.}
We use equations~(1) and~(2) of \rec{b218523cf7f889a8}, which are parametric in the frequency
bound, with receiving reserve $a=8.26$ in the notation of that record. These use the weighted
channel polynomial there with reference $0.61150$ and include the common-cell mean in the hinge.
The slope on each public record can be selected by its fit and feature. For the slope $\ell$ of a
parameter row the normalized bound is evaluated with $k_0=k-\ell$, where
$k=h'(s^2)-h'(\theta s+rs^2)$. The exact identity in \rec{b218523cf7f889a8} charges
$L[d_s(\ell)-d_s(0.014)]$ once after the variance is averaged on the public record. Its validity
uses $j_\theta(m,\zeta)\ge j_\theta(s,\zeta)$ and the definition of the conjugate, with no change
to either receiving rate.
The two common roots for the shifted score are $m\tau$, where $\tau$ is the root factor of the parameter row, and $\sqrt{(m\tau)^2-0.09\delta}$ with
$\delta=0.50\theta/(rL)$. In the scalar reduction we use the negative Gram and feature quadratic of
\rec{b218523cf7f889a8} with directed norm upper bound $0.015095317$. The appended reciprocal price
and feature-quadratic endpoint correction are nonpositive on their respective constraints and
preserve concavity after the Gram bound. Hence the row checks reduce to one or two rates, indexed
by the entropy-coordinate weights of that proof.

\begin{computation}
Run the following three commands.
\begin{itemize}
\item \code{python computation/sub53_mixed_038880_high_checks.py middle 9.55 setup}
\item \code{python computation/sub53_mixed_038880_high_checks.py middle 9.55 tight-new -.007 1 2 3 4 5 6 7}
\item \code{python computation/sub53_mixed_038880_high_checks.py middle 9.55 tight-new -.0018 1}
\end{itemize}
\end{computation}

The configured reserve is $8.26$. The setup evaluates the polynomial lower bound, the independent
history curvature slack at that reserve, which is above $0.02322016$, the Gram norm, and the
normalized mean derivative numerator, which is above $3.71854$. The finite check uses the seven
consecutive feature intervals cut at
\[
 0.094,\ 0.113,\ 0.122,\ 0.131,\ 0.140,\ 0.148,\ 0.153,\ 0.158
\]
and the exact slope, common-root and reciprocal/feature parameters stated in the \code{tight-new}
row data. It bounds each conjugate by outward derivative bisection for $j_\theta(s,v)/r$, checks
the roots and the upper crossing premises as in \rec{b218523cf7f889a8}, and verifies both fitted
endpoints and singleton joins with the mean floor $\max(s,0.295/A_0(q_l))$ rounded down, where
$A_0(q)=h(q)/q$. As in \rec{b218523cf7f889a8}, the right side of the normalized comparison is
concave in the fitted entropy coordinate after adding the affine entropy terms, so both endpoints
together with the singleton joins suffice. The compact interval checks use the feature-penalized
Gram and the analytic small-rate tail of the same proof. The rank compensation is added to each
row target before checking. A negative net target $b\ge-0.007$ costs at most $-2b\le0.014$ in the
derivative numerator of the comparison after division by $m^2$, since the exact conjugate
difference at the listed slopes is nonnegative. Thus the strictly positive mean derivative after
threshold subtraction still permits moving to the mean $m_i$ of the record. The seven row replays
and the sharper first row all give strictly positive excess at the comparison mean. This
establishes
\[
 \langle\mathcal A_i^L-8.26g_i^K\rangle_i+K_i^+>-0.007,
\]
with $-0.0018$ on the first feature interval. Substitution in \eqref{eq:c5-outer-3} proves
\eqref{eq:c5-outer-2}, keeping the mask and receiver charges unchanged.

\medskip\noindent\emph{Step 5: Residual and numerical shortfall.}
The budget commands, run with assertions enabled, are those labelled K3 and K4 in the list at the
end of this subsection. The first uses the directed conjugate bound by derivative bisection at $s$
and brackets $rLd_s(0.014)$ in
\[
 [0.000042936782,\ 0.000042936789].
\]
Its required receipts $(d_{\rm ref}+\tau_i-d_{\max})/8.26$ are at most $0.000165069997$ and
$0.000794609949$, respectively. The second evaluates the raw intercept with $B$, $L$ as above, and
encloses $C_0(T)-\theta\epsilon_A-rd$ in
\[
 [0.000036441047,\ 0.000036441048].
\]
These are finite outward arithmetic comparisons. The entropy roof $0.64 A_0(0.870)<0.295$ verified
in \rec{b615ad847f75685c} forces $m_i>0.64$ for all fits $q_i\ge0.870$. Any mean at least $0.64$ is
covered by the first or the third alternative of condition~\ref{it:c5-paid-3}, and
condition~\ref{it:c5-paid-1} covers $q_i\le0.629$. The feature stop of the third pass is part of
Appendix~\ref{app:full-exterior}.
In the exact comparison~\eqref{eq:c3-ext-1} of Appendix~\ref{app:full-exterior} we use the identity of Step~2 for
$\mathcal E_i^A+r\mathcal Y_i^L$, which subtracts $\theta\epsilon_A n$ from the intercept. We add
$d$ to the late scores and subtract $rdn$ from that same intercept. We split the resulting
$\mathcal Y_i^L+d$ into its positive and negative parts. The negative part vanishes off
$\mathcal U_i$, giving \eqref{eq:c5-outer-1} with the rank, mask and both receiving sources still
on the records of the experiment.
\end{proof}

\begin{computation}
The commands referred to in the proof by the labels K1--K4 are the following; the labels are local
to this subsection. In K1, \code{PROFILE} stands for the profile file of the row, as named in the proof.
\begin{itemize}
\item[K1] \code{python computation/max2_388704_outer_smaller_tail.py 512 --file PROFILE}
\item[K2] \code{python computation/sub53_mixed_038880_high_checks.py check 9.55 .00136 outer prepare}
\item[K3] \code{python computation/sub53_mixed_038880_high_checks.py budget}
\item[K4] \code{python computation/max2_38880_mixed_total_correlation.py}
\end{itemize}
\end{computation}

\subsection{Arbitrary forecasts at the lowest fitted rates}\label{app:very-low}
\recordnote{d04de3fac2162677}

This subsection proves a lower bound for the mixed late score that holds for arbitrary forecast
laws whose entropy fit is at most $0.629$, and uses it to remove the low-fit records from the
signed condition of the mixed experiment. The scalar bound is the one invoked in
Appendix~\ref{app:outer-domain} for the paid range $q_i\le0.629$.

\paragraph{Set-up and notation.}
We use the finite history model of \rec{9b347c5eb991cf24}, with one-arm forecasts $Q,Q'$
independent with the same law, a one-arm common label $C$, and any two-arm history label as there.
Write $m=\E Q$, $e=\E h(Q)$ for the binary entropy $h$, and $q$ for the entropy fit
$h(q)/q=e/m$. We use the pool channels with omission probabilities $1,2^{-j},0$ at presence
multiplicities $0,1,2$, with the separate weights $0.03,0.97$ for $j=2,3$. At
\[
 s=0.61120,\qquad T=9.55,\qquad \gamma=2s-1,\qquad
 \theta=(1/2-s^2)/(s-s^2)-0.014,\qquad r=1-\theta,
\]
let
\[
 \widetilde{\mathcal A}(C)=\Delta+\ 0.00145 -(\theta/r)\E\bigl[0.50(0.09-m^C)_+\bigr]
\]
be the exact mixed late score of \rec{96ddf1f74717d7f7}, which is parametric in the frequency
bound, with local rank slope zero. Here $\Delta$ and $m^C=\E[Q\mid C]$ are evaluated on these
labelled histories at the stated parameters, and $x_+=\max(x,0)$.

\begin{proposition}[Late score at low fit]\label{prop:c5-low-scalar}
If $s\le m\le q\le0.629$ and $e>0.295$, then $\widetilde{\mathcal A}(C)>0$.
\end{proposition}

For the mixed experiment of \rec{e5ab67859117e4ab} with frequency bound $0.38880$ at $T=9.55$, we
use its exact residual $U_T^-$, its nonnegative quantity $\mathcal P_T$, its priorities, its paired
score $\mathcal S_i^h$, the number $n=|V|$ of retained sites, and the late fit $q_i$ on $P_i^L$.

\begin{proposition}[Signed condition without the low-fit records]\label{prop:c5-low-signed}
The signed condition with fair priorities on the same retained set improves to
\begin{equation}\label{eq:c5-low-1}
 r\sum_{i\in V}\E\big[\ind_{\{q_i>0.629\}}(-\mathcal S_i^h)_+\big]+U_T^-
 >0.00000639\,n+\mathcal P_T .
\end{equation}
\end{proposition}

Both conclusions use the common label entropy, the two-arm history and the receiving terms of the
cited experiment, without modification.

\begin{proof}[Proof of Propositions~\ref{prop:c5-low-scalar} and~\ref{prop:c5-low-signed}]
\medskip\noindent\emph{Step 1: Reduction and parameters.}
We use the symbolic kernel reduction of \rec{9b347c5eb991cf24} and its retuning procedure in the
proof of \rec{e4e43983b8c9eca6}. Here $M_0=B-A_*$, with $B=9.55+\nu_*$, the shifted
$k=h'(s^2)-h'(\theta s+rs^2)$, $L=9.55\gamma$ and the hinge coefficient $0.50\theta/(rL)$ in the
reduced common score. The auxiliary polynomial reference is $\sigma_0=0.61160$, distinct from the
exterior parameter. Its two polynomial coefficient vectors, from degree zero upward, are
\begin{align*}
F={}&(-0.3030050278887938432,\ 1.5447806312126960,\ -1.607644351759,\ -1.3862748119160,\\
 &\ \ 0.996946416599,\ 0.432523054443,\ 0.258652926850,\ -0.817905726769),\\
G={}&(0.082253478458,\ -0.209040534007,\ 0,\ -0.270000000000).
\end{align*}
The adaptive square coefficient is $0.30$, with zero trimming or reciprocal debit. The independent
pair substitutes the same $p=QQ'$, $R=(1-Q)(1-Q')-\rho(1-p)$, $\rho=(1-\sigma_0)/(1+\sigma_0)$, and
$S_m=(Q-m)(Q'-m)/m$ of \rec{9b347c5eb991cf24}. These data use the exact weights $0.03,0.97$
independently in the binary channels.

The conditional Jensen argument of \rec{9b347c5eb991cf24} applies once the channel polynomial
minorants, the joint history Hessian, the appropriate normalized Gram diagonals and the operand
fit checks are positive. The fit on the common cell, from \rec{d2c6346d3e14dfbc} as used in
\rec{9b347c5eb991cf24}, substitutes the present $k$ and the present hinge coefficient while
retaining each conditional one-arm mean and entropy. The two independent fit operations use the
identical entropy-coordinate defect criterion with the present mean domain $[0.61120,0.629]$. After
them the size-biased one-arm law retains its exact entropy coordinate $h(q)/q$ and its reciprocal
constraint. The normalized objective is the same as in the proof of \rec{e4e43983b8c9eca6} with its
scalar allowance replaced by $0.00145$, its reference pair polynomials by $F,G$ above and its
common term by the shifted $k,\theta$. The positive normalized mean derivative allows replacement
of the mean by the directed lower endpoint, and the positive Gram check makes the remaining
quadratic price concave as a functional minimized over the size-biased fit line, with the
reciprocal price already zero. Thus the one- and two-atom reductions of \rec{9b347c5eb991cf24}
apply at these parameters without changing the common or two-arm history.

\medskip\noindent\emph{Step 2: The finite checks.}

\begin{computation}
All checks are run with assertions enabled from the calculation directory.
\begin{itemize}
\item \code{python computation/max2_38880_low_fit_probe.py channel low .00145 0.037 0.0}
\item \code{python computation/max2_38880_low_fit_probe.py joint low .00145 0.037 0.0}
\item \code{python computation/max2_38880_low_fit_probe.py fit low .00145 0.037 0.0 38840_raw_low 0 130}
\item \code{python computation/max2_38880_low_fit_probe.py band low .00145 0.037 0.0 0 18}
\end{itemize}
\end{computation}

The setup writes the above rational vector by subtracting
\[
 0.037\,[x^5-5(0.374)^4x+4(0.374)^5]
\]
from its stored initial polynomial.
All substantive quantities are rechecked at the present multiplier $T$. The channel mode checks
$133$ directed product tiles with minimum polynomial slack above $0.000017847276$, and positive
slack at product one. The joint mode checks the history Hessian on the whole allowed mean interval
and the finite Gram pivots, with least lower bounds above $8.13157$ and $0.00278024$ respectively.
The fit mode, which carries out the operand fit checks, examines $6261$ tiles with minimum defect gap above $0.00002415547$. In the band,
the rational dual root rows computed for the earlier frequency bound $0.38872$ are used, with the
first interval extended down to $0.61120$, and no sign is inferred from that earlier frequency
bound. The code checks all $18$ closed fit intervals covering $[0.61120,0.629]$, including both
boundaries of each tile's compact and analytic small-rate tail and its intervening singleton fits.
The direct check of the normalized mean-transfer derivative is positive, and every compact, tail
and singleton check in the replay has a strictly positive lower endpoint. The checker's arithmetic
uses the outward entropy enclosures of \rec{49a8652993727c8f}. The pair of centered polynomials is
essential to the Gram positivity at the present parameters. This proves
Proposition~\ref{prop:c5-low-scalar} at every allowed labelled history with $m\le q\le0.629$.

\medskip\noindent\emph{Step 3: The comparison for the experiment.}
We use \rec{e5ab67859117e4ab} at the lower multiplier. Its paired record determines the late
predecessor set, hence $m_i$, $e_i$, $q_i$. At each low-fit record the scalar result applies on
each unresolved cut conditional on that record: $e_i>0.295$, $m_i\ge s$ and
$m_i\le q_i\le0.629$. The last inequality $m_i\le q_i$ follows from Jensen's inequality for $h$
and the monotonic decrease of $h(q)/q$. The reserve $8.70g_i^K$ in $C_i$ cancels the displayed
subtraction in $\mathcal S_i^h$; all the other pieces of $C_i$ are nonnegative except for the
trace debit already grouped with its proved positive trace excess.
With $K_i^+$, $\mathcal A_i^L$, $\kappa$ and $d_s(\kappa)$ as in Appendix~\ref{app:outer-domain},
the paid local rank combines exactly as
\begin{multline*}
 K_i^++\E[\mathcal A_i^L\mid\mathcal H_i,M_i=0]\\
 =\E[\widetilde{\mathcal A}(C)\mid\mathcal H_i,M_i=0]
 -0.00045+L\,j_\theta(m_i,\zeta_i)/r+L\,d_s(\kappa).
\end{multline*}
Here $\zeta_i=\E[v_i^C\mid\mathcal H_i,M_i=0]$, so the two linear slopes cancel. The nonlinear rank
is itself nonnegative: $j_\theta(m,v)\ge j_\theta(s,v)$ by \rec{551e6481e090b404}, and
$j_\theta(s,v)$ is convex in $v$ with derivative zero at $v=0$. For the convexity, writing
$u=\theta s+ry$, the second derivative in $y$ of $h(u)-\theta h(s)-r h(y)$ is
\[
 r\left[\frac{1}{y(1-y)}-\frac{r}{u(1-u)}\right],
\]
which is nonnegative since concavity of $t(1-t)$ gives $u(1-u)\ge r y(1-y)+\theta s(1-s)$. Its
first derivative at $y=s^2$ is $-rk$, as needed for the slope cancellation. Endpoints follow by
continuity.

It follows that a low-fit record has
\[
 (-\mathcal S_i^h)_+\le [0.00045-Ld_s(\kappa)]_+ .
\]
The receiving charge in that score stays nonnegative. Over all paired records the removed low-fit
cost is at most $r n[0.00045-Ld_s(\kappa)]_+$. We deduct it from the right intercept of~(C) in
\rec{e5ab67859117e4ab}. The result per retained site is the minimum of the quantity $\mathscr I_T$
of that record and
\[
 f_*(s)+\nu_*d_0+T[d_0+\gamma(h(\mu_\theta)-h(s))]-0.00013\theta-0.00145r .
\]
The quantity $\mathscr I_T$ of that record satisfies $\mathscr I_T>0.000180$. The other quantity is
above $0.000006393880$ by the directed script labelled K1 below, which checks that bare expression
with no rank debit since the rank terms have cancelled in the low-fit cost. This proves
\eqref{eq:c5-low-1}.
\end{proof}

\begin{computation}
The command referred to in the proof by the label K1 is the following; the label is local to this
subsection.
\begin{itemize}
\item[K1] \code{python computation/max2_38880_literal_anchor_budget.py}
\end{itemize}
\end{computation}

\subsection{Fitted-product and count-history bound}\label{app:product-defect}
\recordnote{cc308c51adbf096c}

This subsection bounds the late score $\mathcal Y_i^L+d$ from below, for fitted rates $0.800\le q_i\le0.870$, by a fitted-product term, a moment-variance term, and the count-history and rank charges. The event $\mathcal B_i$ and the resulting ceilings are used in Appendices~\ref{app:separated-law}, \ref{app:inner-band} and~\ref{app:lower-bands}.

\paragraph{Set-up and notation.}
We work in either of the mixed experiments with frequency bound $0.38880$ at $T=9.55$ of Appendix~\ref{app:outer-domain}. We keep its retained set $V$ of size $n$, its public records of the paired priorities, the quantities $s=0.61120$, $\theta$, $r$, $B$, $L$, $C_0(T)$, $\epsilon_A$, $\mathcal E_i^A$, $\mathcal Y_i^L$, $\mathcal U_i$, $\mathcal W_{\mathrm{ad}}$, $\Xi_E$, $I_0$, and the uniform late debit $d=0.00145$. At a supported late public record we write $m_i$, $e_i$, $q_i$, $\zeta_i$, $\langle\cdot\rangle_i$ for its mean, entropy, fit, averaged common variance and conditional average, as in Appendix~\ref{app:outer-domain}. Let $\mu_i$ be the law of the one-arm omission forecast on its late predecessor set, and let $\nu_i$ be the size-biased probability law of $\mu_i$ on $(0,1]$, defined by $d\nu_i(x)=x\,d\mu_i(x)/m_i$. Write $h$ for the binary entropy and set
\[
 \delta_i=\iint h(xy)\,d\mu_i(x)\,d\mu_i(y)-m_i^2h(q_i^2)/q_i^2 .
\]
We keep the independent full forecast divergence $\mathcal I_i^L=\langle g_i^K+\mathcal R_i\rangle_i$, its conditional charge at $c=8.26$,
\[
 \mathcal Q_i(c)=c\mathcal I_i^L+(B-c)\langle\mathcal R_i\rangle_i
   +L\langle g_i^W+D_i^\sigma\rangle_i+P_i^{\mathrm{rec}},
\]
and the conditional rank $j_\theta(m_i,\zeta_i)$ of Appendix~\ref{app:outer-domain}. The term $P_i^{\mathrm{rec}}$ includes both pool arities.

Set $A=(0.03h(1/4)+0.97h(1/8))/\ln2$, $\bar a=0.12875$ and $M_0=B-A$. For $p=0,\ldots,10$ let $f_p$ be the real number listed in the following table, and let $f_p=0$ for integers $p>10$.
\begin{center}
\begin{tabular}{rr@{\qquad\quad}rr@{\qquad\quad}rr}
\toprule
$p$ & $f_p$ & $p$ & $f_p$ & $p$ & $f_p$\\
\midrule
$0$ & $-0.27940238638$ & $4$ & $0.48023993360$ & $8$ & $0.10290855720$\\
$1$ & $0.78112610634$ & $5$ & $0.28814396016$ & $9$ & $0.08003998893$\\
$2$ & $-2.37168666714$ & $6$ & $-0.79878555858$ & $10$ & $0.06403199115$\\
$3$ & $0.96047986720$ & $7$ & $-0.14427793971$ & & \\
\bottomrule
\end{tabular}
\end{center}
For $p\ge2$ put $c_p=(M_0+1-\bar a)/[p(p-1)]-f_p>0$ and define the nonnegative moment-variance term
\[
 \mathcal V_i=m_i^2\sum_{p\ge2}c_p\,\Var_{x\sim\nu_i}(x^{p-1}).
\]
Define $b(q)$ and $k_{\mathrm{fit}}(q)$ by the following rows, using the first row containing $q$ at any shared endpoint.
\begin{center}
\begin{tabular}{clr}
\toprule
$q$ & $b(q)$ & $k_{\mathrm{fit}}(q)$\\
\midrule
$[0.800,0.830]$ & $0.0105$ & $36$\\
$[0.830,0.850]$ & $0.014$ & $50$\\
$[0.850,0.870]$ & $0.016$ & $60$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proposition}[Fitted-product bound]\label{prop:c6-fitted}
At every supported late record with $s\le m_i\le0.640$ and $0.800\le q_i\le0.870$,
\begin{equation}\label{eq:c6-pd-1}
 \mathcal Y_i^L+d>
 b(q_i)+5.7(m_i-s)-k_{\mathrm{fit}}(q_i)\delta_i
 +\mathcal V_i+\mathcal Q_i(c)+(L/r)j_\theta(m_i,\zeta_i).
\end{equation}
\end{proposition}

The symbol $J_i$ defined next denotes a score; it is not the set $J_i$ of Section~\ref{sec:pair}.
Let $\mathcal B_i$ be the event that $s\le m_i\le0.640$, $0.800\le q_i\le0.870$ and
\[
 b(q_i)+5.7(m_i-s)-k_{\mathrm{fit}}(q_i)\delta_i\ge 0.001 .
\]
Let $J_i=\mathcal V_i+\mathcal Q_i(c)+(L/r)j_\theta(m_i,\zeta_i)$ on $\mathcal B_i$ and $J_i=0$ off $\mathcal B_i$. Write $a_+=\max(a,0)$ for real $a$, and define
\begin{align*}
\mathfrak L_{\mathrm{fit}}={}&[C_0(T)-\theta\epsilon_A-rd]n+\mathcal W_{\mathrm{ad}}+B(\Xi_E+I_0)
   +\sum_{i\in V}\E\mathcal E_i^A\\
 &+r\sum_{i\in V}\E\left[\ind_{\mathcal B_i}(0.001+J_i)
     +\ind_{\mathcal B_i^c}(\mathcal Y_i^L+d)_+\right]\\
 &-r\sum_{i\in V}\E\left[\ind_{\mathcal U_i\setminus\mathcal B_i}(-\mathcal Y_i^L-d)_+\right].
\end{align*}
For the global bound we keep $t$, $M_s$, $D_Z$, $G_Z$, $D_W$, $F_\theta$, $\Omega_W$, $\mathcal P$, $F_i$ and the average over the priorities, denoted by a bar, as in \rec{c7f54d39f52fc926}. Thus
\begin{align*}
\mathfrak G={}&C_0(T)n+M_s+B\Bigl(D_Z+G_Z+\Xi_E+I_0+\Avg_{i\in V}F_i\Bigr)\\
 &+L(D_W+F_\theta+\Omega_W)+\mathcal P+\mathcal W_{\mathrm{ad}}
 +r\sum_{i\in V}\E P_i^{\mathrm{rec}}-(L+1-0.009B)t .
\end{align*}

\begin{proposition}[Local and global ceilings]\label{prop:c6-ceilings}
With the notation above, the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The event $\mathcal B_i$ includes every supported late record with $s\le m_i\le0.640$, $0.800\le q_i\le0.870$ and $\delta_i\le0.00025$, for all supported receiving distributions.
\item The comparison under the frequency bound $0.38880$ requires $\max(\mathfrak G,\mathfrak L_{\mathrm{fit}})\le0$.
\end{enumerate}
The exact common decomposition of $\Omega_W$ in \rec{90adf00be8c4e207} can be used in this same $\mathfrak G$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:c6-fitted} and~\ref{prop:c6-ceilings}]
\medskip\noindent\emph{Step 1: Independent count history.}
Fix the public record and then a late cut conditional on it. We abbreviate $m_i$, $e_i$, $q_i$, $\mu_i$, $\nu_i$ by $m$, $e$, $q$, $\mu$, $\nu$. Let $Q,Q'$ be independent one-arm omission forecasts on the fixed late predecessor set, and set $p=QQ'$, $b=(1-Q)(1-Q')$. The supplied conditional probabilities of $K_i$ are $(p,1-p-b,b)$, and $J=K_{<i}$ is the label. Let $u^C$ be the product entropy averaged over the common cells at this cut, $m_C$ their omission mean, and $v^C=\Var(m_C)$. Set $k=h'(s^2)-h'(\theta s+rs^2)>0$, $d_0=h(s^2)-h(s)$, $d_{\mathrm h}=0.50\theta/(rL)$, and $R_\theta(m)=h(\theta m+rm^2)-\theta h(m)-rh(m^2)$. Denote the two weights by $\omega_j$ and the channel probabilities by $a_j=2^{-j}$, $j=2,3$. Put $y_j(m)=m^2+2a_jm(1-m)$ and $f_*(m)=\sum_j\omega_jh(y_j(m))-h(m)$; the unconditional count law is $(m^2,2m(1-m),(1-m)^2)$.

We use the fixed reference of \rec{f2728246056eebff} at $s_0=0.61150$, $z_0=s_0^2$, $\rho=(1-s_0)/(1+s_0)$ and the exact mixed constant $A$ of the set-up. Thus
\begin{align*}
w_j(p,z)&=1-(1-p)(1-a_j+a_j z),\\
\mathscr H(p,z)&=A(1-p)\KLb(z\Vert\rho)
 -\sum_j\omega_j\KLb(w_j(p,z)\Vert y_j(s_0)),\\
F_0(p)&=-(1-\bar a)(1-p)\ln(1-p)+\sum_{\ell=0}^{10}f_\ell p^\ell ,
\end{align*}
where $\KLb$ is the Bernoulli relative entropy. We apply \rec{f2728246056eebff} with $F=F_0$, constant $G=g_0=-0.15$, square coefficient identically zero, and $M=M_0-c$, $D=A-\bar a$ in the notation of that record. The proof of \rec{b2047026324a8951} verifies
\[
 F_0(p)\le\min_{0\le z\le (1-\sqrt p)/(1+\sqrt p)}\bigl[\mathscr H(p,z)-g_0(1-p)(z-\rho)\bigr]
\]
and that the displacement is at most $D$, for this same reference and mixed channel. These checks depend only on $a_j$, $\omega_j$, $A$, $s_0$, $g_0$, $F_0$. The independent-history set-up replay in Appendix~\ref{app:outer-domain} at $T=9.55$, $c=8.26$ repeats these conditions and checks
\[
 M_0-c-D-\sup_{0<p<1}p(1-p)F_0''(p)>0.02322016 .
\]
\begin{computation}
The set-up replay is the following command, run from the calculation directory with assertions enabled.
\begin{itemize}
\item \code{python computation/sub53_mixed_038880_high_checks.py middle 9.55 setup}
\end{itemize}
\end{computation}
The term with $g_0$ is affine on the probability triangle. This verifies the hypotheses of \rec{f2728246056eebff} at the stated constants. Its conclusion, with $\alpha=I(K_i;J\mid \ind_{\{K_i>0\}})$, $g=g_i^K$, the Shannon conditional mutual information $I$, and the pooled bits $U_{j,i}$, is
\begin{equation}\label{eq:c6-pd-2}
\begin{aligned}
 &A\alpha+(M_0-c)g-\sum_j\omega_j I(U_{j,i};J)\\
 &\qquad\ge \E F_0(p)+g_0[(1-m)^2-\rho(1-m^2)]
       -\mathscr H(m^2,(1-m)/(1+m)).
\end{aligned}
\end{equation}
Indeed, each $U_{j,i}$ is given by the channel $1,a_j,0$ applied to $K_i$, and is independent of $J$ conditional on $K_i$.

Subtract $\mathcal Q_i(c)$ and the rank term $(L/r)j_\theta(m,\zeta_i)$ from $\mathcal Y_i^L+d$, using their definitions in Appendix~\ref{app:outer-domain}. The remainder is the conditional average of $\Delta_i-cg_i^K-(\theta/r)\E\Phi(m_C)+d$, where $\Phi(x)=0.50(0.09-x)_+$. Expand the definition of $\Delta_i$, parametrized by the frequency bound, from \rec{96ddf1f74717d7f7} with the constants of Appendix~\ref{app:full-exterior}. Combining $B\E h(p)$ from the union gain and $-A\E h(p)$ from the product-defect correction, and inserting \eqref{eq:c6-pd-2}, we find that the remainder before averaging is bounded below by
\begin{equation}\label{eq:c6-pd-3}
 C(m)-\beta m A_0(q) + \E[M_0 h(p)+F_0(p)]
 + L\bigl[u^C-kv^C-d_{\mathrm h}\E(0.09-m_C)_+\bigr],
\end{equation}
where $A_0(x)=h(x)/x$, $\beta=B+L-(2A-1)$, and
\begin{equation}\label{eq:c6-pd-4}
\begin{aligned}
C(m)={}&-(B+L)d_0 + L(R_\theta(m)-R_\theta(s))-f_*(s)+d\\
&+\sum_j\omega_j[-y_j(m)\ln y_j(s_0)-(1-y_j(m))\ln(1-y_j(s_0))]\\
&+A[(1-m)^2\ln\rho+2m(1-m)\ln((1-\rho)/2)]
 +g_0[(1-m)^2-\rho(1-m^2)] .
\end{aligned}
\end{equation}
For the simplification in \eqref{eq:c6-pd-4}, $h(y)+\KLb(y\Vert y_j(s_0))$ is the corresponding cross entropy in its second line. Also
\[
 h(m^2)+(1-m^2)h((1-m)/(1+m))=2h(m)-2m(1-m)\ln2 ,
\]
by conditioning the two independent singleton bits on their count, with fair orientation when the count is one. The $2Ah(m)$ term from this identity cancels $-(2A-1)h(m)$ and the $-h(m)$ in $f_*(m)$. The coefficient of $e=mA_0(q)$ is $-\beta$.

\medskip\noindent\emph{Step 2: Exact moment variances.}
Define
\begin{gather*}
 V_0(x)=-(1-x)\ln(1-x)/x,\\
 \Gamma(x)=[M_0h(x)+F_0(x)-f_0]/x
 =M_0 A_0(x)+(1-\bar a)V_0(x)+\sum_{\ell=1}^{10}f_\ell x^{\ell-1}
\end{gather*}
on $(0,1]$, with continuous values at $1$. The expansion $V_0(x)=1-\sum_{\ell\ge2}x^{\ell-1}/[\ell(\ell-1)]$ gives
\[
 \Gamma(x)=-M_0\ln x+(M_0+1-\bar a)+f_1-\sum_{\ell\ge2}c_\ell x^{\ell-1}.
\]
The series converges at $1$, and the size-biased law is finitely supported in $(0,1]$. The size-bias identity, $\E_{\nu\times\nu}\ln(xy)=2\int\ln x\,d\nu(x)$, and $\E_{\nu\times\nu}(xy)^{\ell-1}=(\int x^{\ell-1}\,d\nu(x))^2$ give the exact decomposition
\begin{equation}\label{eq:c6-pd-5}
 \E[M_0h(p)+F_0(p)]=f_0+m^2\int\Gamma(x^2)\,d\nu(x)+\mathcal V_i .
\end{equation}

\medskip\noindent\emph{Step 3: Common score and mean transfer.}
Select $\tau=0.70,0.60,0.535$ in the three respective fit rows. Put $F(u)=h(u)-ku$ and $t_+(m)=m\tau$, $t_-(m)=\sqrt{t_+(m)^2-0.09d_{\mathrm h}}$. The replay verifies $t_-(s)>0$ and $F(0.39),F(0.75^2)>(0.640\tau)^2$. Thus \rec{3ae47d8df89ebab1} applies for all $s\le m\le0.640$ with $k$, $d_{\mathrm h}$, $0.09$, $t_+(m)$. Its two operands at the fixed cut are the two independent draws in each common cell, with one-arm average marginal $\mu$. Let $d_+(m),d_-(m)$ be the upper $x$-crossings of $F(x^2)=t_+(m)^2,t_-(m)^2$; we have $d_-\ge d_+>0.75$. On $d_+\le x\le d_-$, the second arm of the minimum in equation~(2) of \rec{3ae47d8df89ebab1} minus the first is
\[
 d_{\mathrm h}(x-0.09)-(\sqrt{F(x^2)}-t_-)^2\ge d_{\mathrm h}(x-0.18)>0,
\]
since $(t_+-t_-)^2\le 0.09d_{\mathrm h}$. Beyond $d_-$ the difference is $d_{\mathrm h}(x-0.09)$. Therefore, after size bias, the conclusion of \rec{3ae47d8df89ebab1} is
\[
 u^C-kv^C-d_{\mathrm h}\E(0.09-m_C)_+
 \ge m^2\left[k-\tau^2+\int S_m(x)\,d\nu(x)\right],
\]
where $D(x)=A_0(x^2)-k$ and
\begin{equation}\label{eq:c6-pd-6}
 S_m(x)=
\begin{cases}
2\tau\sqrt{D(x)}+m^{-1}\min\bigl(0,d_{\mathrm h}-2(t_+(m)-t_-(m))\sqrt{D(x)}\bigr),&0<x\le d_+(m),\\[2pt]
[x^2D(x)+t_+(m)^2]/(m x),&d_+(m)\le x\le1 .
\end{cases}
\end{equation}
At the upper crossing the hinge is inactive by the difference test, and the expressions agree. In the first region the correction inside the minimum is nondecreasing in $m$, since $t_+-t_-=0.09d_{\mathrm h}/(t_++t_-)$ decreases. A nonpositive, nondecreasing numerator divided by $m$ is also nondecreasing. In the second region the $m$-derivative is $[\tau^2-F(x^2)/m^2]/x\ge0$ by the upper crossing condition. The upper crossing decreases as $m$ increases, so these monotonicities and the agreement on the boundary imply $S_m(x)\ge S_s(x)$ for every $x$.

Define $W_\tau(x)=\Gamma(x^2)+L S_s(x)$ on $(0,1]$. The normalized independent constant in \eqref{eq:c6-pd-3} and \eqref{eq:c6-pd-5} is $N(m,q)=[C(m)+f_0]/m^2-\beta A_0(q)/m$. Its $m$-derivative times $m^3$ is $\beta m A_0(q)+m C'(m)-2[C(m)+f_0]$. The directed check below encloses it above $3.5$ for $q\le 0.870$, $s\le m\le0.640$. Integration gives
\begin{equation}\label{eq:c6-pd-7}
 m^2[N(m,q)-N(s,q)]\ge \tfrac{3.5}{2}\bigl[(m/s)^2-1\bigr]\ge5.7(m-s).
\end{equation}

\medskip\noindent\emph{Step 4: Supporting function at the fitted rate.}
Define
\[
 R_q(x)=\frac{\ln(1-qx)}{q\ln(1-x)},\qquad
 J_q(x)=A_0(qx)-A_0(q^2)-R_q(q)[A_0(x)-A_0(q)] .
\]
By \rec{65788b31efa44571}, $m^2\int J_q(x)\,d\nu(x)\le\delta_i$. The two directed inequalities for each row of the table are
\begin{equation}\label{eq:c6-pd-8}
\begin{aligned}
C(s)+f_0-\beta s A_0(q)+Ls^2(k-\tau^2)+s^2 W_\tau(q)&>b(q),\\
W_\tau(x)-W_\tau(q)-b_\tau(q)[A_0(x)-A_0(q)]+k_{\mathrm{fit}}(q)J_q(x)&\ge0,
\end{aligned}
\end{equation}
where $b_\tau(q)=W_\tau'(q)/A_0'(q)$. They hold for $q$ in the closed interval of the row with the constants of that row, and the second holds for $0<x\le1$. By the exact fit, $\int A_0\,d\nu=A_0(q)$. Integrating the second line costs at most $k_{\mathrm{fit}}(q)\delta_i$ after multiplication by $m^2$. The first line scaled by $m^2/s^2$ is still strictly above $b(q)>0$. Now \eqref{eq:c6-pd-3}, \eqref{eq:c6-pd-5}, \eqref{eq:c6-pd-6} and \eqref{eq:c6-pd-7} prove \eqref{eq:c6-pd-1} by restoring $\mathcal Q_i(c)$ and the rank. This computation uses the quantities $m$, $q$, $\nu$, $\delta_i$ of the late predecessor set, which is determined by the public record. It therefore applies throughout the conditional averaging over unresolved masks without changing those quantities.

\medskip\noindent\emph{Step 5: Directed scalar proofs.}
\begin{computation}
The scalar inequalities of Steps~3 and~4 are verified by the following command, run from the calculation directory with assertions enabled.
\begin{itemize}
\item \code{python computation/max2_38880_fitted_radius.py}
\end{itemize}
\end{computation}
The program uses the outward interval arithmetic already used in Appendix~\ref{app:outer-domain} and the same entropy and logarithm routines as \rec{ef9395c4a47ae9eb}. It verifies positivity of the coefficients $c_p$ through degree $10$, with the exact positive tail beyond that degree. It verifies the common peak and the positive roots above. For \eqref{eq:c6-pd-7} it checks $q=0.870$ and $128$ uniform $m$-tiles, which suffices since $A_0$ decreases and $\beta>0$. For the baseline in \eqref{eq:c6-pd-8} it covers the fitted interval by bisection and uses the midpoint value with the first derivative on each entire tile.

For the contact band $x\in[q_l-0.010,q_h+0.010]$ of a row $[q_l,q_h]$, the program encloses $F(x^2)>(0.640\tau)^2$ and $d_{\mathrm h}>2(t_+(s)-t_-(s))\sqrt{D(x)}$, so $S_s(x)=2\tau\sqrt{D(x)}$ there. It verifies
\[
 (W_\tau'/A_0')'(x)+k_{\mathrm{fit}}\partial_x R_q(x)<0
\]
on $320$ equal closed $x$-tiles and $32$ equal closed $q$-tiles. The derivative formulas use $A_0'(x)=\ln(1-x)/x^2$, $A_0''(x)=-(1-x)^{-1}x^{-2}-2\ln(1-x)/x^3$, and direct differentiation of $W_\tau$, $R_q$. As $J_q'/A_0'=R_q(x)-R_q(q)$ and $A_0'<0$, this proves convexity of $W_\tau+k_{\mathrm{fit}}J_q$ in the coordinate $A_0(x)$. Its tangent at $x=q$, where $J_q=J_q'=0$, proves the second line of \eqref{eq:c6-pd-8} on this band.

For $x\le 0.020$, use $A_0(x)=-\ln x+V_0(x)$. The coefficient of $-\ln x$ in \eqref{eq:c6-pd-8} is $2M_0-b_\tau(q)+k_{\mathrm{fit}}(1-R_q(q))>0$. Use the bounds $-\ln x\ge-\ln 0.020$, $V_0(x^2)\ge1-(0.020)^2$, $V_0(qx)\ge1-q(0.020)$, and $V_0(x)\le1$, which follow from $-\ln(1-y)\in[y,y/(1-y)]$. The coefficient of $V_0(x)$ is $-b_\tau(q)-k_{\mathrm{fit}}R_q(q)<0$. The common term is nonnegative, since it is the minimum of $2\tau\sqrt{D(x)}$ and $[d_{\mathrm h}+2t_-(s)\sqrt{D(x)}]/s$. Enclose the polynomial in $\Gamma(x^2)$ on $x^2\in[0,(0.020)^2]$. The program verifies the stated coefficient signs and the positive resulting lower bound on $128$ uniform $q$-tiles.

For the two remaining compact $x$-ranges let $E(x,q)$ be the left side of the second line in \eqref{eq:c6-pd-8}. The program bisects closed boxes in $x,q$, using direct interval values in $x$ at the $q$-midpoint plus a derivative enclosure in $q$. Cancellation of $W_\tau'(q)=b_\tau(q)A_0'(q)$ and $R_q(q)A_0'(q)=qA_0'(q^2)$ gives
\begin{align*}
 \partial_q E={}& -[b_\tau'(q)+k_{\mathrm{fit}}(d/dq)R_q(q)](A_0(x)-A_0(q))\\
              &+k_{\mathrm{fit}}[xA_0'(qx)-qA_0'(q^2)] .
\end{align*}
If that estimate is inconclusive and $x<1$ throughout the box, the program can instead use the midpoint value in both variables with this $q$-derivative and
\[
 \partial_x E=W_\tau'(x)+k_{\mathrm{fit}}q A_0'(qx)-(b_\tau(q)+k_{\mathrm{fit}}R_q(q))A_0'(x).
\]
It uses both expressions in \eqref{eq:c6-pd-6} on the appropriate sides of the enclosed upper crossing, and both arms of the first expression if the hinge can switch. The function is continuous and piecewise differentiable, so the closed hull of its derivatives bounds its change across such a switch. The $x=1$ tiles use direct interval values in $x$ and the endpoint $V_0(1)=0$. To bound $V_0$ tightly on each interval the program uses $V_0'=\ln(1-x)/x^2+1/x\le0$. These checks exhaust the full compact complement with positive margins.

\medskip\noindent\emph{Step 6: The comparison.}
The rank and each charge in $\mathcal Q_i(c)$ are nonnegative by Appendix~\ref{app:outer-domain}. The nonnegative $\mathcal V_i$ is kept once through \eqref{eq:c6-pd-5}. On the event $\mathcal B_i$, \eqref{eq:c6-pd-1} gives $\mathcal Y_i^L+d>0.001+J_i$; the minimum of the three values $b(q)-0.00025k_{\mathrm{fit}}(q)$ is $0.001$. Split the exact residual of Appendix~\ref{app:outer-domain} on this event to get $\mathfrak L_{\mathrm{fit}}\le0$. By \rec{c7f54d39f52fc926}, $\mathfrak G\le0$ with the orientation and count-history information in its pool maximum. The common decomposition from \rec{90adf00be8c4e207} uses the same $\Omega_W$. The maximum of the local and global ceilings uses each of these two necessary inequalities without adding their receiving terms.
\end{proof}

\subsection{Separated-support bound}\label{app:separated-law}
\recordnote{119d590888c1e7ee}

This subsection proves a strict lower bound for the late score $\mathcal Y_i^L+d$ on the event $\mathcal S_i$ that the one-arm late omission law is supported in three narrow bands, and adds the resulting credit to the ceiling of Appendix~\ref{app:product-defect}. The bound and its notation are used in Appendices~\ref{app:inner-band} and~\ref{app:lower-bands}.

\paragraph{Set-up and notation.}
We work in either of the mixed experiments with frequency bound $0.38880$ at $T=9.55$ of Appendix~\ref{app:product-defect}. We keep its full late score $\mathcal Y_i^L$, the debit $d=0.00145$, the public record, the omission mean $m_i$, the fit $q_i$, the one-arm late omission law $\mu_i$, the charge $\mathcal Q_i(c)$ at $c=8.26$, the averaged common variance $\zeta_i$, the cut parameter $\theta$, and $r$, $L$, $s=0.61120$. Let $\ell=0.114$ and define, using the exact rank $j_\theta$,
\[
 d_s(\ell)=\max_{0\le v\le s(1-s)}[\ell v-j_\theta(s,v)/r],\qquad
 K_i^\ell=L[j_\theta(m_i,\zeta_i)/r-\ell\zeta_i+d_s(\ell)] .
\]
For each supported late public record let $\mathcal S_i$ be the event
\begin{gather*}
 s\le m_i\le0.625,\qquad 0.85248\le q_i\le0.8556,\\
 \operatorname{supp}\mu_i\subset
 [0,0.00002]\ \cup\ [0.7625,0.7655]\ \cup\ [0.9350,0.9374].
\end{gather*}

\begin{proposition}[Separated-support bound]\label{prop:c6-separated}
On $\mathcal S_i$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $K_i^\ell\ge0$.
\item The strict lower bound
\begin{equation}\label{eq:c6-sep-1}
 \mathcal Y_i^L+d>0.00025+5.7(m_i-s)+\mathcal Q_i(c)+K_i^\ell
\end{equation}
holds, for every receiving distribution in the comparison.
\end{enumerate}
In particular, any one-arm law supported on $\{0,0.76394,0.93622\}$ in the displayed fit and mean range satisfies \eqref{eq:c6-sep-1}.
\end{proposition}

We keep $V$, $n$, $C_0(T)$, $\epsilon_A$, $\mathcal W_{\mathrm{ad}}$, $B$, $\Xi_E$, $I_0$, $\mathcal E_i^A$, $\mathcal U_i$, $\mathcal B_i$, $J_i$, $\mathfrak G$ from Appendix~\ref{app:product-defect}, and write $a_+=\max(a,0)$ for real $a$. At each public record define the positive credit by a maximum,
\[
 \mathcal A_i=
 \max\left\{
 \begin{aligned}
 &\ind_{\mathcal B_i}(0.001+J_i),\\
 &\ind_{\mathcal S_i}(0.00025+5.7(m_i-s)+\mathcal Q_i(c)+K_i^\ell),\\
 &\ind_{(\mathcal B_i\cup\mathcal S_i)^c}(\mathcal Y_i^L+d)_+
 \end{aligned}
 \right\}.
\]
Each indicated term is set to zero off its specified event.

\begin{proposition}[Ceiling with the separated-support credit]\label{prop:c6-credit}
The comparison under the frequency bound $0.38880$ requires
\begin{equation}\label{eq:c6-sep-2}
\begin{aligned}
 \max\Bigl\{\mathfrak G,\ &[C_0(T)-\theta\epsilon_A-rd]n+\mathcal W_{\mathrm{ad}}+B(\Xi_E+I_0)
 +\sum_{i\in V}\E\mathcal E_i^A
 +r\sum_{i\in V}\E\mathcal A_i\\
 &-r\sum_{i\in V}\E\bigl[\ind_{\mathcal U_i\setminus(\mathcal B_i\cup\mathcal S_i)}(-\mathcal Y_i^L-d)_+\bigr]
 \Bigr\}\le0 .
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:c6-separated} and~\ref{prop:c6-credit}]
\medskip\noindent\emph{Step 1: Exact use of the rank.}
Fix the public record and a late mask compatible with it. Write $m$, $e$, $q$ for its mean, entropy and fit. Let $Q,Q'$ be independent one-arm omission forecasts on its late predecessor set. Write $u^C$ for the conditional product entropy on the common cells at this cut, $m_C$ for their mean, $v^C=\Var(m_C)$, and $d_{\mathrm h}=0.50\theta/(rL)$. Use $k=h'(s^2)-h'(\theta s+rs^2)$, $k_0=k-\ell$, $A_0(x)=h(x)/x$, and the binary entropy $h$. The exact definitions in Appendix~\ref{app:outer-domain} give
\begin{equation}\label{eq:c6-sep-3}
\begin{aligned}
 \mathcal Y_i^L+d={}&
 \mathcal Q_i(c)+K_i^\ell-Ld_s(\ell)\\
 &+\left\langle \Delta_i-cg_i^K-(\theta/r)\E\Phi(m_C)+d+L\ell v^C\right\rangle_i .
\end{aligned}
\end{equation}
Indeed $L\ell\langle v^C\rangle_i=L\ell\zeta_i$, while $K_i^\ell-Ld_s(\ell)= (L/r)j_\theta(m,\zeta_i)-L\ell\zeta_i$. By \rec{551e6481e090b404}, as used in Appendix~\ref{app:outer-domain}, $j_\theta(m,v)\ge j_\theta(s,v)$ at $m\ge s$. Also $0\le\zeta_i\le m(1-m)\le s(1-s)$, since $\zeta_i$ is an average of variances of conditional means of a Bernoulli bit. The definition of $d_s(\ell)$ proves $K_i^\ell\ge0$ and $d_s(\ell)\ge0$.

\medskip\noindent\emph{Step 2: Bound for the remaining score.}
Use $F_0(p)=-(1-\bar a)(1-p)\ln(1-p)+\sum_{j=0}^{10}f_j p^j$ with the exact coefficients $f_j$ of Appendix~\ref{app:product-defect} and its $A$, $\bar a$, $M_0=B-A$, and write
\[
 V_0(x)=-(1-x)\ln(1-x)/x,\qquad
 \Gamma(x)=M_0 A_0(x)+(1-\bar a)V_0(x)+\sum_{j=1}^{10}f_jx^{j-1}
\]
on $(0,1]$. All expressions at $1$ use continuous values. As in the proof of Appendix~\ref{app:product-defect}, apply \rec{f2728246056eebff} with the count label, $c=8.26$, the unchanged weights $0.03,0.97$, its $F=F_0$ and constant $G=-0.15$. Its verified hypotheses and the conditional law of $K_i$ are unchanged by the rank allocation: $L\ell v^C$ alters only the common term. The same expansion \eqref{eq:c6-pd-3}--\eqref{eq:c6-pd-4} of that proof gives, before the average in \eqref{eq:c6-sep-3}, the lower bound
\begin{equation}\label{eq:c6-sep-4}
 C(m)-\beta mA_0(q)+f_0+m^2\E_{\nu\times\nu}\Gamma(XY)
 +L\bigl[u^C-k_0v^C-d_{\mathrm h}\E(0.09-m_C)_+\bigr],
\end{equation}
where $\nu$ is the size-biased law $x\,d\mu_i(x)/m$ on $(0,1]$, and $X,Y$ are independent with law $\nu$. For precision, $\beta=B+L-(2A-1)$, and $C(m)$ is
\begin{align*}
 &-(B+L)[h(s^2)-h(s)]+L(R_\theta(m)-R_\theta(s))-f_*(s)+d\\
 &+\sum_j\omega_j[-y_j(m)\ln y_j(s_0)-(1-y_j(m))\ln(1-y_j(s_0))]\\
 &+A[(1-m)^2\ln\rho+2m(1-m)\ln((1-\rho)/2)]
 -0.15[(1-m)^2-\rho(1-m^2)] ,
\end{align*}
with $s_0=0.61150$, $\rho=(1-s_0)/(1+s_0)$, $\omega_2=0.03$, $\omega_3=0.97$, $a_j=2^{-j}$ for $j=2,3$, $y_j(m)=m^2+2a_jm(1-m)$, $f_*(m)=\sum_j\omega_jh(y_j(m))-h(m)$, and $R_\theta(m)=h(\theta m+rm^2)-\theta h(m)-rh(m^2)$. The expectation term of \eqref{eq:c6-sep-4} is exactly the supplied product contribution $\E[M_0h(QQ')+F_0(QQ')]-f_0$, by size bias.

Set $\tau=0.6545$, $F(u)=h(u)-k_0u$, $t_+(m)=m\tau$, $t_-(m)=\sqrt{t_+(m)^2-0.09d_{\mathrm h}}$, and let $b_+(m)$ be the upper crossing of $F(x^2)=t_+(m)^2$. The replay below checks $k_0>0$, $t_-(s)>0$ and $F(0.39),F(0.75^2)>(0.625\tau)^2$, so the hypotheses of \rec{3ae47d8df89ebab1} hold inside every common cell with these constants, and $b_+(m)>0.75$. As in the proof of Appendix~\ref{app:product-defect}, equation~(2) of \rec{3ae47d8df89ebab1} gives
\begin{equation}\label{eq:c6-sep-5}
 u^C-k_0v^C-d_{\mathrm h}\E(0.09-m_C)_+
 \ge m^2[k_0-\tau^2+\E_\nu S_m(X)]
\end{equation}
with
\[
 S_m(x)=
\begin{cases}
2\tau\sqrt{A_0(x^2)-k_0}\\
\quad{}+m^{-1}\min\bigl\{0,d_{\mathrm h}-2(t_+(m)-t_-(m))\sqrt{A_0(x^2)-k_0}\bigr\}, & x\le b_+(m),\\[2pt]
[F(x^2)+t_+(m)^2]/(m x), & x\ge b_+(m).
\end{cases}
\]
Indeed, between the two upper crossings the difference of the second and first hinge arms is at least $d_{\mathrm h}(x-0.18)>0$, using $(t_+-t_-)^2\le 0.09d_{\mathrm h}$. Beyond both crossings it is $d_{\mathrm h}(x-0.09)>0$.
The same calculation as in the proof of Appendix~\ref{app:product-defect} proves $S_m(x)\ge S_s(x)$: on the first branch $t_+-t_-$ decreases with $m$, and on the second the derivative is $[\tau^2-F(x^2)/m^2]/x\ge0$. The branches agree at their upper crossing.

Put $\eta=0.0015$. Add the term $m^2\eta(m\int x^{-1}\,d\nu(x)-1)$ to the lower bound; it is nonpositive because $m\int x^{-1}\,d\nu(x)=\Pr(Q>0)$. Divide the resulting lower bound for \eqref{eq:c6-sep-4} minus $Ld_s(\ell)$ by $m^2$, and fix $\nu,q$ while moving the comparison mean down to $s$. The $C(m)+f_0-\beta m A_0(q)$ portion supplies the extra $5.7(m-s)$ in the unnormalized lower bound, by \eqref{eq:c6-pd-7} in the proof of Appendix~\ref{app:product-defect}. Its coefficient calculation used $q\le0.870$ and $s\le m\le0.640$, which hold here. The normalized constant $-Ld_s(\ell)/m^2$ and the normalized reciprocal term are nondecreasing in $m$, and \eqref{eq:c6-sep-5} has the same property. Thus it suffices to prove
\begin{equation}\label{eq:c6-sep-6}
\begin{aligned}
 &C(s)+f_0-\beta s A_0(q)-Ld_s(\ell)\\
 &\quad+s^2\bigl\{\E_{\nu\times\nu}\Gamma(XY)
 +L[k_0-\tau^2+\E_\nu S_s(X)]
 +\eta(s\E_\nu[1/X]-1)\bigr\}>0.00025 .
\end{aligned}
\end{equation}
Multiplying that normalized lower bound by $m^2$ preserves the strict floor, since $m\ge s$.

\medskip\noindent\emph{Step 3: Reduction and directed comparisons.}
By the series in Appendix~\ref{app:product-defect},
\[
 \E_{\nu\times\nu}\Gamma(XY)
 =-2M_0\E_\nu\ln X+(M_0+1-\bar a)+f_1
 -\sum_{j\ge2}c_j(\E_\nu X^{j-1})^2,\qquad c_j>0 .
\]
So \eqref{eq:c6-sep-6} is concave in the finitely many law weights at fixed $q$, with the other terms affine. On the simplex cut by $\E_\nu A_0(X)=A_0(q)$, a minimum is attained at a vertex. If at least three distinct rates have positive weights, there is a nonzero perturbation of those weights preserving total mass and this moment, in each direction for small magnitude. Such a point is not a vertex. Since $A_0$ strictly decreases, each possible vertex has one rate $x$ in $(0,0.00002]$ or $[0.7625,0.7655]$ and one rate $y$ in $[0.9350,0.9374]$. There can be no singleton, because the fit interval is between the bands. The weight of $x$ is $w=[A_0(q)-A_0(y)]/[A_0(x)-A_0(y)]$. At fixed $x,y$, the expression remains concave in $w$ when the other displayed dependence on $q$ is written as the affine value $A_0(q)=w A_0(x)+(1-w)A_0(y)$. Thus it suffices to check the two fit endpoints $0.85248$ and $0.8556$.

\begin{computation}
The endpoint comparisons are verified by the following command, run from the calculation directory with assertions enabled.
\begin{itemize}
\item \code{python computation/max2_38880_separated_rank.py}
\end{itemize}
\end{computation}
The program uses the directed interval and entropy routines of Appendix~\ref{app:product-defect} and \rec{ef9395c4a47ae9eb}. For $J(v)=j_\theta(s,v)/r$, the derivative is $h'(\theta s+r(s^2+v))-h'(s^2+v)+k$, and the second derivative is at least $4-r/[s(1-s)]>0$ on $[0,s(1-s)]$, as checked in \rec{b218523cf7f889a8}. The program brackets the unique solution of $J'(v)=\ell$ in $(0,0.10)$ by derivative signs and $47$ bisections, then uses its bracket in $d_s(\ell)=\ell v-J(v)$. This gives $d_s(\ell)\in[0.002854038308,0.002854038309]$.

In the middle band the program verifies $F(x^2)>(0.625\tau)^2$ and $d_{\mathrm h}>2(t_+(s)-t_-(s))\sqrt{A_0(x^2)-k_0}$, so $S_s(x)=2\tau\sqrt{A_0(x^2)-k_0}$. In the high band it verifies $F(y^2)<t_+(s)^2$ above $0.75$, so $S_s(y)=(F(y^2)+t_+(s)^2)/(sy)$. It evaluates the exact two-point expectation
\[
 w^2\Gamma(x^2)+2w(1-w)\Gamma(xy)+(1-w)^2\Gamma(y^2)
\]
with these common terms and the reciprocal term. Closed boxes use direct interval values or midpoint values with interval derivatives throughout the box. The weight derivatives are $-w A_0'(x)/[A_0(x)-A_0(y)]$ and $-(1-w) A_0'(y)/[A_0(x)-A_0(y)]$. These checks cover the two respective fit endpoints with $4$ and $16$ boxes and lower enclosures above $0.00033674$ and $0.00057596$.

For the low band put $\epsilon=0.00002$, $\Delta=A_0(q)-A_0(y)>0$, and $w_{\max}=\Delta/[A_0(\epsilon)-A_0(y)]$. Then $w\le w_{\max}<1$ and $w/x=\Delta/[h(x)-x A_0(y)]\ge \Delta/h(\epsilon)$. Define $D_0(z)=(M_0+1-\bar a)V_0(z)+\sum_{j=1}^{10}f_j z^{j-1}$, so that $\Gamma(z)=-M_0\ln z+D_0(z)$. For $z\le\epsilon$ a lower bound $D_{\mathrm{low}}$ follows from $V_0(z)\ge1-\epsilon$ and enclosing the polynomial on $[0,\epsilon]$. Use $\E_\nu[-\ln X]=A_0(q)-\E_\nu V_0(X)$ and $V_0(x)\le1$. Then the combined two-point product and common site term is bounded below by
\[
 \Gamma(y^2)+2M_0\Delta+L S_s(y)
 +w\bigl[(2-w)(D_{\mathrm{low}}-D_0(y^2))-2M_0(1-V_0(y))-L S_s(y)\bigr] .
\]
This follows by bounding both low-containing products by $D_{\mathrm{low}}$ in the remainder and keeping the high-high remainder exact. The low common site term is nonnegative by its two square-root arms. The replay checks $D_{\mathrm{low}}-D_0(y^2)>0$, positivity of the bracket with $2-w_{\max}$, and then \eqref{eq:c6-sep-6} after adding the reciprocal lower bound
\[
 s(w/x+(1-w)/y)\ge s[\Delta/h(\epsilon)+(1-w_{\max})/y].
\]
At the two fit endpoints, $80$ equal closed high-rate tiles give lower enclosures above $0.14714$ and $0.13841$. This proves \eqref{eq:c6-sep-6} for all admissible positive rates in the low band down to zero; an atom of the one-arm law at rate zero has no size-biased mass.

\medskip\noindent\emph{Step 4: Conclusion.}
Thus the lower bound survives every compatible late mask, and no receiving charge is used in proving \eqref{eq:c6-sep-6}. Equation \eqref{eq:c6-sep-3} and averaging prove \eqref{eq:c6-sep-1}. By \eqref{eq:c6-sep-1} and Appendix~\ref{app:product-defect}, the negative late part is absent on $\mathcal S_i\cup\mathcal B_i$; the retained positive part is at least the stated maximum.
Substituting into the exact local residual \eqref{eq:c5-outer-1} of Appendix~\ref{app:outer-domain}, and combining by a maximum with the global lower bound $\mathfrak G$, proves \eqref{eq:c6-sep-2}.
\end{proof}

\subsection{Intermediate-rate bound and paired maximum}\label{app:inner-band}
\recordnote{ed8516a160d90478}

This subsection shows that an intermediate band of late mean and fit, the event $\mathcal D_i$ defined below, pays the late debit, and it combines this band with the events of Appendices~\ref{app:product-defect} and~\ref{app:separated-law} in a single comparison. The pointwise bound~\eqref{eq:c7a-1} is used in Appendix~\ref{app:lower-bands}, and the comparison involving~\eqref{eq:c7a-2} is used in Appendix~\ref{app:max-first}.

\paragraph{Set-up and notation.}
We work with either of the mixed comparisons at $T=9.55$ of Appendix~\ref{app:separated-law} under the frequency bound $0.38880$. We keep its public records, its nonempty retained set $V$ of size $n$, the exact quantity $\mathcal Y_i^L$, the constants $d=0.00145$, $c=8.26$ and $s=0.61120$, the quantity $\mathcal Q_i(c)$, and the late mean and fit $m_i,q_i$. We also keep the late entropy $e_i$ and the feature $\psi_i$ of Appendix~\ref{app:outer-domain}. Let $\mathcal D_i$ be the event of a supported late public record with
\begin{gather*}
 s\le m_i\le0.622,\qquad 0.8118125\le q_i\le0.830,\\
 e_i>0.295,\qquad e_i>0.350\ \text{or}\ \psi_i\le0.158 ,
\end{gather*}
where the last disjunction is an additional condition.

We keep $\mathcal B_i$, $J_i$, $\mathcal S_i$, $K_i^\ell$, $C_0(T)$, $\theta$, $\epsilon_A$, $r$, $\mathcal W_{\rm ad}$, $B$, $\Xi_E$, $I_0$, $\mathcal E_i^A$ and $\mathcal U_i$ from Appendix~\ref{app:separated-law}. Let $\mathfrak G_{\rm joint}$ be the right side of inequality (2) of \rec{5d445cdfc89fc606} minus its left side, with the same priority order, pool charges and common decomposition as there. We write $x_+=\max(x,0)$ for real $x$ and define
\[
\begin{aligned}
\mathcal T_i=\max\{&\ind_{\mathcal B_i}(0.001+J_i),\
\ind_{\mathcal S_i}(0.00025+5.7(m_i-s)+\mathcal Q_i(c)+K_i^\ell),\\
&\ind_{\mathcal D_i}\mathcal Q_i(c),\
\ind_{(\mathcal B_i\cup\mathcal S_i\cup\mathcal D_i)^c}(\mathcal Y_i^L+d)_+\},
\end{aligned}
\]
with each term set to zero off its indicated event.

\begin{proposition}[Intermediate band and paired maximum]\label{prop:c7a-main}
In the set-up above, the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:c7a-band} Every supported late public record in $\mathcal D_i$ satisfies
\begin{equation}\label{eq:c7a-1}
 \mathcal Y_i^L+d>\mathcal Q_i(c)\ge0 .
\end{equation}
Consequently, on the three-pass retained set this entire band of mean and fit pays the late debit, with the independent and common receiving prices and both arity charges in $\mathcal Q_i(c)$ retained.
\item\label{it:c7a-max} The comparison under the frequency bound $0.38880$ requires the maximum of $\mathfrak G_{\rm joint}$ and
\begin{equation}\label{eq:c7a-2}
\begin{aligned}
&[C_0(T)-\theta\epsilon_A-rd]n+\mathcal W_{\rm ad}+B(\Xi_E+I_0)+\sum_{i\in V}\E\mathcal E_i^A
+r\sum_{i\in V}\E\mathcal T_i\\
&\hspace{8mm}-r\sum_{i\in V}\E\!\left[\ind_{\mathcal U_i\setminus(\mathcal B_i\cup\mathcal S_i\cup\mathcal D_i)}(-\mathcal Y_i^L-d)_+\right]
\end{aligned}
\end{equation}
to be at most zero.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: The feature domain.}
Fix a late public record in $\mathcal D_i$, and write $m,e,q,\psi$ for its forecast mean, entropy, fit and feature. By the supporting function for the feature in the proof of \rec{b218523cf7f889a8}, we have $\psi\ge\phi(q)$, where
\[
 \phi(x)=h(0.91x)/(0.91x)-h(x)/x+\ln(0.91)
\]
is increasing and $\phi(0.8118125)>0.074$. This calculation depends on the fit and the same fixed feature $0.91$, and it holds for the source law under the frequency bound $0.38880$. If $e\le0.350$, then $\psi\le0.158$ by the assumed disjunction. For $e>0.350$, the same one-arm tangent majorant at $0.253$ and $1$ in the proof of \rec{b218523cf7f889a8} gives $\psi<0.180$, using only $m\le0.622$ and $e>0.350$. If $q\ge0.825$, then $e=m h(q)/q\le0.622 h(0.825)/0.825<0.350$. The feature domain is therefore covered by six consecutive intervals with endpoints $0.074$, $0.102$, $0.116$, $0.130$, $0.144$, $0.158$, $0.180$ on the three fit intervals from $0.8118125$ to $0.825$ with cuts $0.816$ and $0.8205$, and by the first five of these feature intervals on $[0.825,0.830]$. Three-pass survivor records satisfy the entropy and feature disjunction by Appendix~\ref{app:full-exterior} and the premise for the late prefix in Appendix~\ref{app:outer-domain}. For either retained set, the claim uses the stated conditions on the record.

\medskip\noindent\emph{Step 2: The same rank and count history.}
Let $\Phi(u)=0.50(0.09-u)_+$, $\kappa=0.014$, $J_m(v)=j_\theta(m,v)/r$, and
\[
 d_s(u)=\max_{v\in[0,s(1-s)]}[uv-J_s(v)]\qquad\text{for } u\ge0 .
\]
For the slope $\ell$ of a parameter row and the common variance $v^C$ at a fixed compatible late mask, set
\[
 \mathcal E_\ell=\Delta_i+L\ell v^C+0.001-(\theta/r)\E\Phi(m_i^C)-cg_i^K .
\]
By the definitions in Appendix~\ref{app:outer-domain}, linearity over the mask gives the exact identity
\begin{equation}\label{eq:c7a-3}
 \mathcal Y_i^L+d
 =\mathcal Q_i(c)+d-0.001+\langle\mathcal E_\ell\rangle_i+
  L[J_m(\zeta_i)-\ell\zeta_i] .
\end{equation}
The slope is chosen by the fit and feature tile, which remain fixed under that conditional average. The rank monotonicity of \rec{551e6481e090b404} gives $J_m(\zeta_i)\ge J_s(\zeta_i)$, and the variance obeys $0\le\zeta_i\le m(1-m)\le s(1-s)$. Thus $J_m(\zeta_i)-\ell\zeta_i\ge-d_s(\ell)$.

We use the independent history inequality \eqref{eq:c6-pd-2} in the proof of Appendix~\ref{app:product-defect}, which is the conclusion of \rec{f2728246056eebff} for $s_0=0.61150$, $g_0=-0.15$, the same arity weights and $c=8.26$, $\bar a=0.12875$, $M_0=B-A$ and exactly its $F_0$. The current late slope changes the effective common kernel from $h(p)-kp$ to $h(p)-(k-\ell)p$, while retaining the channel $1,a_j,0$ and the count label.
In particular, the independent history price of that proof, after expansion of the score, is the exact lower expression in (2) in the proof of \rec{b218523cf7f889a8}, with $a$ there replaced by $8.26$ and all parameters at the current value of the multiplier $T$. The common-cell expectation in that expression uses $k_0=k-\ell$, with $k=h'(s^2)-h'(\theta s+rs^2)$, and the unchanged $\Phi$ hinge. The set-up replay at $T=9.55$ described below certifies this application, including the positivity of
\[
 M_0-c-(A-\bar a)-\sup_{0<x<1}x(1-x)F_0''(x) .
\]

\medskip\noindent\emph{Step 3: Finite comparisons.}
The reduction in the proof of \rec{b218523cf7f889a8} applies with the current constants. For clarity, its common bound is (2) of \rec{3ae47d8df89ebab1} for $h(p)-k_0p$ at the roots $m\tau$ and $\sqrt{(m\tau)^2-0.09(0.50\theta/(rL))}$, where $\tau$ is the positive root parameter for the feature tile. The replay certifies the root hypotheses and the upper crossing beyond the fitted upper endpoint.
The common bound, normalized by $m^2$ and written in the size-biased law $x\,d\mu(x)/m$, is nondecreasing in $m$ as in Appendix~\ref{app:product-defect}. At fixed size-biased law and fit, the independent constant plus product kernel has the normalized mean derivative numerator from \rec{b218523cf7f889a8}. The set-up encloses it above $3.70$ on the needed mean interval up to $0.625$ and fits through $0.860$, using the larger feasible upper fit to bound the decreasing $h(q)/q$. The comparison mean for each fitted interval $[q_l,q_h]$ is the lower outward enclosure of $\max(s,0.295 q_l/h(q_l))$, which is at most the mean $m$ of the record. The shift from this mean is valid even for the negative target $-0.00036+L[d_s(\ell)-d_s(\kappa)]$. For the record, if a score divided by $m^2$ has derivative at least $D/m^3$ with $D>3.70$, then its lower bound at $m$ relative to a bound $b$ at $m_0$ is
\[
 b+(b+D/2)[(m/m_0)^2-1];
\]
here $b\ge-0.00036$, since $\ell>\kappa$ in all rows.

At the comparison mean the signed product kernel has the negative squares of the positive-rate moments of the size-biased law, with coefficients $c_p>0$ as in Appendix~\ref{app:product-defect}. We apply the reciprocal and feature penalties of \rec{b218523cf7f889a8}. They are nonpositive on the reciprocal and feature constraints of the record. The quadratic feature penalty preserves concavity by its weighted Cauchy--Schwarz comparison against the negative moment squares. The exact new norm bound is below $0.015095317$, as checked in the set-up, with weights $(1-0.91^{p-1})/[p(p-1)]$ and $c_p$ from the current product polynomial. Hence it suffices to check one and two positive rates in the size-biased law at the entropy fit of the record, without restricting the rate support. The feasible two-rate weight is affine in $h(q)/q$, so at fixed rates one tests the two fit endpoints and singleton joins as in \rec{b218523cf7f889a8}. Its compact and small-rate tail rules apply with the current row parameters.

\begin{computation}
The following commands are run from the calculation directory with the default \code{python} wrapper.
\begin{itemize}
\item \code{python computation/sub53_mixed_038880_high_checks.py middle 9.55 setup}
\item \code{python computation/sub53_mixed_038880_high_checks.py middle 9.55 inner -.00036 1 2 3 4 5 6}
\item \code{python computation/sub53_mixed_038880_high_checks.py middle 9.55 inner -.00036 7 8 9 10 11 12 13 14 15 16 17 18 19 20 21 22 23}
\end{itemize}
\end{computation}

The feature tiles, slopes, common roots, reciprocal prices and affine feature prices are the exact \code{INNER_ROWS} data of \code{computation/sub54_mixed_038870_inner_bridge.py}, with all twenty-three net targets replaced by $-0.00036$. Each replay adds the outward upper enclosure of $L[d_s(\ell)-d_s(0.014)]$ to its pre-rank target. The conjugates are bracketed by the derivative of $J_s$ as in Appendix~\ref{app:outer-domain}, with the same cut. The set-up checks the history curvature at $c=8.26$, the positive feature norm and the independent mean transfer. The two row runs give positive enclosures on all twenty-three tiles, with the smallest displayed lower enclosure after normalization back to the comparison mean exceeding $0.000000000868$. By the preceding reduction, these runs cover all supported laws and compatible late masks in the displayed domain. Therefore
\[
 \langle\mathcal E_\ell\rangle_i>-0.00036+L[d_s(\ell)-d_s(\kappa)] .
\]

\medskip\noindent\emph{Step 4: Conclusion.}
We insert this bound in \eqref{eq:c7a-3}. The bound $L d_s(0.014)<0.00009$ from Appendix~\ref{app:outer-domain} gives
\[
 \mathcal Y_i^L+d>\mathcal Q_i(c)+d-0.001-0.00036-Ld_s(0.014)>\mathcal Q_i(c).
\]
This proves \eqref{eq:c7a-1}. The late positive part dominates $\mathcal T_i$, and the negative part vanishes on its three paid events by \eqref{eq:c7a-1}, Appendix~\ref{app:product-defect}, and Appendix~\ref{app:separated-law}.
We apply the residual \eqref{eq:c5-outer-1} of Appendix~\ref{app:outer-domain} to the remaining negative part, and take the maximum with $\mathfrak G_{\rm joint}\le0$ of \rec{5d445cdfc89fc606}. This proves the assertion on \eqref{eq:c7a-2}, with the receipt terms kept in their own comparisons.
\end{proof}

\subsection{The arbitrary-law lower fitted interval}\label{app:lower-bands}
\recordnote{1a0eb4e14413facd}

This subsection proves a strict lower bound for a scalar $\mathscr S$ over arbitrary pairs of one-arm laws with fit $0.629\le q\le0.800$, and deduces that the paired score $P_i^{\rm pair}$ defined below is positive on every paired record with fit in that interval. This is the first range of Estimate~\ref{cond:bands}. The residual comparison~\eqref{eq:c8-2} and the event $\mathcal J_i$ are used in Appendix~\ref{app:adjacent-bands}.

\paragraph{Set-up and notation: the scalar.}
Let $h$ be the binary entropy, with its continuous endpoint values. Set
\begin{gather*}
s=0.61120,\quad T=9.55,\quad L=T(2s-1),\quad d=0.00145,\\
\theta=\frac{1/2-s^2}{s-s^2}-0.014,\quad r=1-\theta,\quad B=257363/27800,\\
(w_2,w_3)=(0.03,0.97),\quad a_j=2^{-j},\quad \bar a=\sum_{j=2}^3w_ja_j,\\
A=\sum_{j=2}^3w_j h(a_j)/\ln2,\quad M=B-A,\quad D_a=A-\bar a,\\
A_0(x)=h(x)/x\quad(0<x\le1),\quad d_0=h(s^2)-h(s),\\
R_\theta(m)=h(\theta m+rm^2)-\theta h(m)-rh(m^2),\\
k=h'(s^2)-h'(\theta s+rs^2),\quad d_h=0.50\theta/(rL),\\
F_0^c(p)=h(p)-kp,\quad \beta=B+L-(2A-1),\\
f_*(s)=\sum_{j=2}^3w_j[h(s^2+2a_js(1-s))-h(s)].
\end{gather*}
For $0.629\le q\le0.800$, $s\le m\le\min(q,0.640)$, and $0\le p\le1$, let
\begin{gather*}
d_e(p)=2\sqrt p(1-\sqrt p),\qquad
K_0(p,t)=\sum_{j=2}^3w_j h(p+a_jt)-A(1-p)h(t/(1-p)),\\
t_0=2mq/(m+q),\quad \ell=\partial_t K_0(0,t_0),\quad W_\ell(p,t)=K_0(p,t)-\ell t,\\
\phi_\ell(p)=\min_{d_e(p)\le t\le1-p}W_\ell(p,t),\quad
v_*(p)=\operatorname*{argmin}_{d_e(p)\le t\le1-p}W_\ell(p,t)/(1-p)\quad (p<1).
\end{gather*}
In the last formula the minimizing value of $t$ is divided by $1-p$. Set $K_0(1,0)=\phi_\ell(1)=0$ and $v_*(1)=1$. Define $\tau=\sqrt{A_0(q^2)-k}$, $t_+=m\tau$, $t_-=\sqrt{t_+^2-0.09d_h}$. For $t$ equal to $t_+$ or $t_-$, set $b_t=\max\{x\in[0,1]:F_0^c(x^2)\ge t^2\}$ and let $L_t(x)=2t\sqrt{F_0^c(x^2)}-t^2$ on $[0,b_t]$, and $L_t(x)=F_0^c(x^2)$ on $[b_t,1]$. Put
\begin{align*}
\mathcal C_{m,q}(x)&=\min\{L_{t_+}(x)+t_+^2,\ L_{t_-}(x)+t_-^2+d_hx\},\\
C_\ell(m)&=-(B+L)d_0+L[R_\theta(m)-R_\theta(s)]-f_*(s)+d
                  +2m(1-m)(\ell-A\ln2).
\end{align*}
Let $\mu_1,\mu_2$ be any finitely supported probability laws on $[0,1]$ with the same mean $m$ and binary entropy moment $mA_0(q)$. Write $\nu_a(dx)=x\mu_a(dx)/m$ on $(0,1]$ for their size-biased laws, for $a=1,2$. For independent $x\sim\mu_1$, $y\sim\mu_2$, set
\begin{align*}
\mathscr S(m,q;\nu_1,\nu_2)={}&C_\ell(m)-\beta m A_0(q)+\E[Mh(xy)+\phi_\ell(xy)]\\
 &+L\left[km^2-t_+^2+\frac12\sum_{a=1}^2\int\mathcal C_{m,q}\,d\mu_a\right].
\end{align*}

\paragraph{Set-up and notation: the paired record.}
Let $\F$ be a finite union-closed family of distinct finite sets with nonempty union and with every frequency under the uniform law on $\F$ at most $0.38880$. We use either maximal-first experiment of Appendix~\ref{app:max-first} at $T=9.55$, with or without the optional feature continuation. We use the retained set $V$ of size $n>0$, its paired public records, the average $\langle\cdot\rangle_i=\E[\cdot\mid\mathcal H_i,M_i=0]$, the omission mean $m_i$, the late one-arm law $\mu_i$ with size-biased law $\nu_i$, the fit $q_i$, and the quantities
\[
\mathcal E_i^A,\ \mathcal Y_i^L,\ \mathcal U_i,\ g_i^K,\ \zeta_i,\ j_\theta,\ \mathcal R_i,\ g_i^W,\ D_i^\sigma,\ P_i^{\rm rec},\ C_0(T),\ \epsilon_A
\]
of Appendix~\ref{app:outer-domain}. In particular $P_i^{\rm rec}$ is the early/late paired price of both pool arities conditional on the full receipt. Define the receiving group and the paired score by
\[
\mathcal R_i^{\rm all}=B\langle\mathcal R_i\rangle_i+L\langle g_i^W+D_i^\sigma\rangle_i+P_i^{\rm rec},
\qquad
P_i^{\rm pair}=\mathcal Y_i^L+d+\mathcal E_i^A/r .
\]

On a paired record with $0.629\le q_i\le0.800$ and $s\le m_i\le\min(q_i,0.640)$, we use $m=m_i$, $q=q_i$ in the preceding scalar definitions. Let $Q,Q'$ be the two independent omission forecasts on the late predecessor set and put $p=QQ'$, $t=Q+Q'-2p$. Let $J=K_{<i}$ be the late count prefix, and $(\widehat p,\widehat t)=\E[(p,t)\mid J]$. Let $v_f=t/(1-p)$ and $\widehat v=\widehat t/(1-\widehat p)$, with vanishing weighted endpoint contributions. With the Bernoulli relative entropy $\KLb$, define
\begin{gather*}
g=g_i^K,\qquad O=\E(1-\widehat p)(\widehat v-v_*(\widehat p))^2,\\
T_{\rm spl}=\E(1-p)(v_f-v_*(p))^2,\qquad X_{\rm spl}=\E(1-p)\KLb(v_f\Vert\widehat v).
\end{gather*}
On each copied cut $C$, write $u_i^C$ for the common product entropy, $v_i^C$ for the variance of the common omission mean $m_i^C$, and $\E_X$ for the expectation over the uniform member $X$. Put $x_+=\max(0,x)$ and define
\[
C_i^{\rm com}=L\left[\left\langle u_i^C-kv_i^C-d_h\E_X(0.09-m_i^C)_+\right\rangle_i
       -\left(km_i^2-t_+^2+\int\mathcal C_{m_i,q_i}\,d\mu_i\right)\right].
\]
Put also $\mathcal I_i^L=g+\langle\mathcal R_i\rangle_i$ and $\eta=1-\bar a-A$.

Let $\mathcal B_i,\mathcal S_i,\mathcal D_i$ be the upper-fit events already paid in Appendix~\ref{app:product-defect}, Appendix~\ref{app:separated-law}, and Appendix~\ref{app:inner-band}, respectively, evaluated on the same record. In particular $\mathcal D_i$ has the feature disjunction required there even if the optional feature pass is omitted. Put
\[
\mathcal J_i=\mathcal U_i\cap\{0.800<q_i<0.870\}\setminus(\mathcal B_i\cup\mathcal S_i\cup\mathcal D_i).
\]
Let $\mathcal X_E=\mathcal W_{\rm ad}+B(\Xi_E+I_0)$, with its complete nonnegative right-hand side \eqref{eq:c4-B} of Appendix~\ref{app:exterior-reassembly}, on this same maximal-first exterior.

\begin{proposition}[Lower fitted interval]\label{prop:c8-main}
With the set-up and notation above, the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:c8-scalar} For $0.629\le q\le0.800$, $s\le m\le\min(q,0.640)$, and all laws $\mu_1,\mu_2$ as in the set-up of the scalar,
\[
\mathscr S(m,q;\nu_1,\nu_2)> 0.000000017+2.30m^2(m-s).
\]
\item\label{it:c8-pair} On a paired record with $0.629\le q_i\le0.800$ and $s\le m_i\le\min(q_i,0.640)$ we have $C_i^{\rm com}\ge0$, and on the record
\begin{equation}\label{eq:c8-1}
\begin{aligned}
P_i^{\rm pair}\ \ge{}&\ \mathscr S(m_i,q_i;\nu_i,\nu_i)+ C_i^{\rm com}+\mathcal R_i^{\rm all}
 +(L/r)j_\theta(m_i,\zeta_i)\\
 &+8.14g+2D_aO+\mathcal E_i^A/r>0.
\end{aligned}
\end{equation}
The same bound also holds upon moving $8.14\langle\mathcal R_i\rangle_i$ from $\mathcal R_i^{\rm all}$ into the count group and replacing that combined group by
\[
\max\{8.14\mathcal I_i^L+2D_aO,\ 0.486T_{\rm spl}-\eta X_{\rm spl}\}.
\]
\item\label{it:c8-residual} The comparison under the frequency bound $0.38880$ requires
\begin{equation}\label{eq:c8-2}
\begin{gathered}
r\sum_{i\in V}\E[\ind_{\mathcal J_i}(-P_i^{\rm pair})_+]
\ \ge\ [C_0(T)-\theta\epsilon_A-rd]n+\mathcal X_E
       +r\sum_{i\in V}\E(P_i^{\rm pair})_+,\\
C_0(T)-\theta\epsilon_A-rd>0.00003644104.
\end{gathered}
\end{equation}
The already priced global member, including the upper stripe and the joint exterior replacement, still applies with its own charges as in Appendix~\ref{app:exterior-reassembly} and \rec{5d445cdfc89fc606}.
\end{enumerate}
\end{proposition}

The proof occupies the rest of this subsection. We first establish six lemmas on the scalar; the proof of Proposition~\ref{prop:c8-main} is given at the end. Throughout, we write $F=F_0^c$ and use continuous endpoint values for entropies and products. All computations described below use closed intervals; the commands K1--K9 cited in the proofs are listed at the end of the subsection. The comparisons at the labels of the experiment use \rec{96ddf1f74717d7f7} with the definitions of Appendix~\ref{app:full-exterior}, which are parametrized by the frequency bound, and Appendix~\ref{app:outer-domain} for the paid allocations.

\paragraph{The count envelope and the common support.}

\begin{lemma}[Count envelope]\label{lem:c8-envelope}
Let $m,q,\ell$ be as in the set-up of the scalar, and write $W=W_\ell$, $v=t/(1-p)$ and $z_j=p+a_jt$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:c8-env-a} For a fine product of two rates, that is, for $p=xy$ and $t=x+y-2p$ with two rates $x,y$, we have $d_e(p)\le t\le1-p$, and on this range
\[
W_{tt}\ge D_a/[(1-p)v(1-v)]\ge4D_a/(1-p)>0.
\]
\item\label{it:c8-env-b} On the edge $t=d_e(p)$ write $u=\sqrt p$ and $b_j=1-2a_j$. There the slope in the count direction is
\[
d(u)=\partial_t K_0(u^2,d_e(u^2))
 =D_a\ln\frac{u}{1-u}+A\ln2+\sum_jw_ja_j\ln\frac{1+b_ju}{2a_j+b_ju},
\]
and $d$ is strictly increasing.
\item\label{it:c8-env-c} We have $0.58300659<\ell<0.79053862$, $d(0.55)<0.58$, $d(0.70)>0.80$, $d(q)-\ell>0.07053$, and $t_+^2-0.09d_h>0.17047915$. On each calibrated envelope the minimizer is interior before the unique join $d(u)=\ell$ and is on the edge after the join. At $p=0$ the minimizer is $t_0$. At $p=q^2$ it is $d_e(q^2)$.
\item\label{it:c8-env-d} The function $\phi_\ell$ is concave. The same holds throughout $0.58\le\ell\le0.80$.
\item\label{it:c8-env-e} The function $v_*$ is nondecreasing on the interior, and $0\le v_*'(p)\le(1-v)/D_a<0.93$ there. On the edge, $v_*(p)=2u/(1+u)$ and $v_*'(p)=1/[u(1+u)^2]<0.76$. The two definitions agree at the join. These claims also apply to comparison calibrations $0.58\le\ell\le0.80$.
\item\label{it:c8-env-f} With $G_\ell(p)=[\phi_\ell(p)-\phi_\ell(0)]/p$,
\begin{equation}\label{eq:c8-4}
\partial_\ell G_\ell(p)=\frac{t_0-(1-p)v_*(p)}p
 =v_*(p)-\frac{v_*(p)-t_0}{p}\in[-1,1].
\end{equation}
Here $t_0=v_*(0)$ for the calibration being varied.
\item\label{it:c8-env-g} At fixed $q$, we have $0<\partial_m\ell<1.8$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Parts \ref{it:c8-env-a}--\ref{it:c8-env-c}.}
For a fine product of two rates, $p=xy$ and $t=x+y-2p$ satisfy $d_e(p)\le t\le1-p$, by the arithmetic--geometric mean inequality and $(1-x)(1-y)\ge0$. Since $z_j\ge a_jv$ and $1-z_j=(1-p)(1-a_jv)\ge(1-p)(1-v)$, differentiation gives
\[
W_{tt}\ge D_a/[(1-p)v(1-v)]\ge4D_a/(1-p)>0.
\]
On the edge, with $u=\sqrt p$ and $b_j=1-2a_j$, the slope in the count direction is
\[
d(u)=\partial_t K_0(u^2,d_e(u^2))
 =D_a\ln\frac{u}{1-u}+A\ln2+\sum_jw_ja_j\ln\frac{1+b_ju}{2a_j+b_ju}.
\]
The last sum has derivative at least $-\bar a/u$ since $b_j/(2a_j+b_ju)\le1/u$. Thus $d$ increases strictly by $D_a>\bar a$. The replay K1 encloses $0.58300659<\ell<0.79053862$, $d(0.55)<0.58$, $d(0.70)>0.80$, $d(q)-\ell>0.07053$, and $t_+^2-0.09d_h>0.17047915$. The bound on $d(q)-\ell$ uses that $\ell$ is increasing in $m$, with $m$ raised to $0.640$. These finite interval tests use the displayed formula for $d$, the derivative $\partial_tK_0=\sum_jw_ja_jh'(p+a_jt)-Ah'(v)$, and the formula defining $t_+$. On each calibrated envelope the minimizer is interior before the unique join $d(u)=\ell$ and is on the edge after the join. At $p=0$ the minimizer is $t_0$. At $p=q^2$ it is $d_e(q^2)$.

\medskip\noindent\emph{Part \ref{it:c8-env-d}.}
The Hessian of $W_\ell$ along $(1,b)$ is
\begin{equation}\label{eq:c8-3}
-\sum_j w_j\frac{(1+a_jb)^2}{z_j(1-z_j)}
    + A\frac{(b+v)^2}{(1-p)v(1-v)} .
\end{equation}
In the interior the envelope second derivative is the minimum of \eqref{eq:c8-3} over $b$, because $W_{tt}>0$. Taking $b=-v$ shows that it is nonpositive. On the edge take $b=d_e'(p)=1/u-2$. After multiplication by $p(1-p)$ the positive term is $A(1-u)/(2u)$. The negative term has magnitude at least $0.75^2\cdot2u/(1+u)$, since $1+a_jb\ge0.75$, $1-z_j\le1-p$, and $p/z_j\ge 2u/(1+u)$ by $a_j\le1/4$. For $u\ge0.55$ this strict comparison follows by monotonicity of the two expressions and $A<0.552$. The extra term $(d(u)-\ell)d_e''(p)$ is nonpositive. At the join the first derivatives agree because $W_t=0$. This proves concavity of $\phi_\ell$. The same proof works throughout $0.58\le\ell\le0.80$.

\medskip\noindent\emph{Parts \ref{it:c8-env-e} and \ref{it:c8-env-f}.}
At fixed $v$, the mixed derivative in the implicit optimizer equation is
\[
\partial_p K_{0,t}(p,(1-p)v)=-\sum_j w_ja_j/[(1-p)(p+a_j(1-p)v)].
\]
Thus $v_*(p)$ is nondecreasing on the interior. There $p<0.49$, $v\ge t_0>0.61$, and $(1-p)(p+a_j(1-p)v)\ge a_jv$ follows from $1-p\ge a_jv(2-p)$. The implicit derivative then gives $0\le v_*'(p)\le(1-v)/D_a<0.93$. On the edge $v_*(p)=2u/(1+u)$ and $v_*'(p)=1/[u(1+u)^2]<0.76$ since $u>0.55$. The two definitions agree at the join.
These claims also apply to comparison calibrations $0.58\le\ell\le0.80$ since the replay of the supports (the script of the commands K3--K5) checks $K_{0,t}(0,0.61)<0.58$. With $G_\ell(p)=[\phi_\ell(p)-\phi_\ell(0)]/p$, differentiation of the minimum gives \eqref{eq:c8-4}, where $t_0=v_*(0)$ for the calibration being varied. The identity follows on either branch directly and at the join by matching the derivatives. The Lipschitz bound persists at the endpoint by limits.

\medskip\noindent\emph{Part \ref{it:c8-env-g}.}
At fixed $q$,
\[
0<\partial_m\ell=K_{0,tt}(0,t_0)\,2q^2/(m+q)^2<1.8,
\]
since $0.61<t_0<0.712$, $A<0.552$, $K_{0,tt}(0,t_0)\le A/[t_0(1-t_0)]$, and $2q^2/(m+q)^2<0.644$. These inequalities follow from the displayed formulas and parameter endpoints, with $A<0.552$ also enclosed by the arithmetic in the two-rate replay used in the proof of Lemma~\ref{lem:c8-transfer} below.
\end{proof}

\begin{lemma}[Common kernel]\label{lem:c8-common}
Let $m,q$ be as in the set-up of the scalar. For $x>0$, abbreviate $S_{m,q}(x)=\mathcal C_{m,q}(x)/(mx)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:c8-com-a} Both $t_+$ and $t_-$ are admissible in the two-branch affine expectation of \rec{3ae47d8df89ebab1}, applied with $F=h-kp$, $b_h=0.09$, and hinge coefficient $d_h$. In the set-up of the paired record, $C_i^{\rm com}\ge0$, even after averaging over unresolved public mask bits.
\item\label{it:c8-com-b} At fixed $q$, the quantity $S_{m,q}(x)$ is nondecreasing in $m$.
\item\label{it:c8-com-c} We have $q\le b_{t_+}$ and $S_{m,q}(q)=2\tau^2$.
\item\label{it:c8-com-d} For the zero/live law $\mu_2^*=(1-m/q)\delta_0+(m/q)\delta_q$ the common bound is an equality on a constant common label: its common product entropy is $m^2A_0(q^2)$, and the hinge and variance both vanish.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part \ref{it:c8-com-a}.}
The supported common kernel is the two-branch affine expectation in \rec{3ae47d8df89ebab1}, applied with $F=h-kp$, $b_h=0.09$, and hinge coefficient $d_h$. Both $t_\pm$ are admissible since $0<t_-^2<t_+^2\le F(q^2)\le\max F$. The common term in a fixed cell is precisely the one in that record: conditional independence given the copied word gives the conditional product mean $(m_i^C)^2$. In particular $C_i^{\rm com}\ge0$ even after averaging over unresolved public mask bits.

\medskip\noindent\emph{Parts \ref{it:c8-com-b}--\ref{it:c8-com-d}.}
For $x\le b_{t_+}$ both roots are active and
\[
S_{m,q}(x)=2\tau\sqrt{A_0(x^2)-k}+
  \frac1m\min\{0,d_h-2(t_+-t_-)\sqrt{A_0(x^2)-k}\}.
\]
At fixed $q$ the numerator of the second term is nonpositive and nondecreasing in $m$, because $t_+-t_-=0.09d_h/(t_++t_-)$ decreases. For $b_{t_+}\le x\le b_{t_-}$ the second arm minus the first before division is
\[
d_h(x-0.09)-(\sqrt{F(x^2)}-t_-)^2\ge d_h(x-0.18)>0
\]
by $(t_+-t_-)^2\le0.09d_h$ and $b_{t_+}\ge\sqrt{1/(1+\exp k)}>0.60$. Beyond both crossings the difference is $d_h(x-0.09)>0$. In this upper region the first arm after division has derivative $[\tau^2-F(x^2)/m^2]/x\ge0$. The two expressions coincide at the switches, proving that $S_{m,q}(x)$ is nondecreasing in $m$. Also $q\le b_{t_+}$ and at $q$ the second arm's normalized hinge addition is positive, because $2(t_+-t_-)\tau\le 0.18d_h/m<d_h$. Consequently $S_{m,q}(q)=2\tau^2$. For the zero/live law $\mu_2^*=(1-m/q)\delta_0+(m/q)\delta_q$ the common bound is an equality on a constant common label: its common product entropy is $m^2A_0(q^2)$, and the hinge and variance both vanish.
\end{proof}

\paragraph{The scalar and its transfer to the lowest mean.}

\begin{lemma}[Transfer to the lowest mean]\label{lem:c8-transfer}
Let $m,q$ and $\mu_1,\mu_2$ be as in the set-up of the scalar. Write $p_0=q^2$, $\Gamma_\ell(p)=MA_0(p)+G_\ell(p)$ and $S_2(m,q)=\mathscr S(m,q;\delta_q,\delta_q)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:c8-tr-a} We have
\begin{equation}\label{eq:c8-5}
\begin{aligned}
\frac{\mathscr S}{m^2}={}&\frac{S_2(m,q)}{m^2}
 +\iint[\Gamma_\ell(xy)-\Gamma_\ell(p_0)]\,d\nu_1(x)\,d\nu_2(y)\\
 &+\frac L2\sum_a\left[\int S_{m,q}\,d\nu_a-S_{m,q}(q)\right].
\end{aligned}
\end{equation}
\item\label{it:c8-tr-b} Let $b=(m/q)^2$, $e=mA_0(q)$, $u=b h(q^2)$, $t_e=2q(1-q)$, and
\[
\alpha_2=(1-m^2)h(2m/(1+m))-b(1-q^2)h(2q/(1+q))-(1-b)h(t_0).
\]
Then
\begin{equation}\label{eq:c8-6}
\begin{aligned}
S_2(m,q)={}&(B+L)(u-e-d_0)+(1-2A)(h(m)-e)+A(h(m^2)-u+\alpha_2)\\
 &+\sum_j w_j\big[b h(q^2+a_jt_e)+(1-b)h(a_jt_0)-h(m)
                    -h(s^2+2a_js(1-s))+h(s)\big]\\
 &+L[R_\theta(m)-R_\theta(s)]+d ,
\end{aligned}
\end{equation}
including at $m=q$.
\item\label{it:c8-tr-c} The baseline satisfies $S_2(s,q)>0.000030894641$, and the derivative of $S_2/m^2$ in $m$ is greater than $5.90174328$.
\item\label{it:c8-tr-d} Both laws remain feasible at mean $s$, and
\begin{equation}\label{eq:c8-7}
\mathscr S(m,q;\nu_1,\nu_2)/m^2
\ge\mathscr S(s,q;\nu_1,\nu_2)/s^2+2.30(m-s).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The law $\mu_a$ is reconstructed from $\nu_a$ by $\mu_a|_{(0,1]}=m\nu_a(dx)/x$, with the remaining mass at zero. Thus $\int A_0\,d\nu_a=A_0(q)$, $m\int x^{-1}d\nu_a\le1$, and \eqref{eq:c8-5} holds. Indeed the constant $\phi_\ell(0)$ survives the full product expectation, and the positive-product contribution of the difference from that constant has weight $m^2\,d\nu_1d\nu_2$.

For reproducibility, the two-rate formula used in the scripts is \eqref{eq:c8-6}.
It follows from the two exact count contacts (the minimizers at $p=0$ and $p=q^2$ in Lemma~\ref{lem:c8-envelope}\ref{it:c8-env-c}) and the constant-label common value of Lemma~\ref{lem:c8-common}\ref{it:c8-com-d}, or by substituting them into $\mathscr S$. In the zero product cell under $\mu_2^*$, the conditional probability of count one is
\[
2(m/q)(1-m/q)q/[1-(m/q)^2]=t_0
\]
when that cell has positive probability. The cancellation extends \eqref{eq:c8-6} through $m=q$.

The replay K2 encloses the baseline $S_2(s,q)>0.000030894641$ on $114$ closed intervals by midpoint values and the first derivative of \eqref{eq:c8-6}. The replay K3 encloses the derivative of $S_2/m^2$ in $m$ above $5.90174328$ on eight closed rectangles. The tested expression is $[\partial_m S_2-2S_2/m]/m^2$, and the only pruned rectangles have lower $m$ greater than upper $q$. In \eqref{eq:c8-5} the independent term can lose at most $2(1.8)(m-s)$ by \eqref{eq:c8-4}. The common term is nondecreasing. Both laws remain feasible at mean $s$ because their reciprocal bounds only loosen. Therefore \eqref{eq:c8-7} holds.
\end{proof}

\paragraph{Two supports and comparison of cross and diagonal energies.}

\begin{lemma}[Two supports]\label{lem:c8-supports}
At mean $s$, put $D(p)=1+(1-p)\ln(1-p)/p=\sum_{j\ge1}p^j/[j(j+1)]$, with continuous endpoints, and $G_0=G_\ell(p_0)$, $G_1=G_\ell'(p_0)$, $z=p-p_0$. Define the following supports, each used at its own calibration $q$:
\begin{equation}\label{eq:c8-8}
G_H(p)=\begin{cases}
G_0+G_1z-Cz^2,&0.629\le q\le0.700,\\
G_0+G_1z-\lambda[D(p)-D(p_0)-D'(p_0)z],&0.700\le q\le0.800,
\end{cases}
\end{equation}
where $C=0.25+6.5(q-0.629)$ in the first branch and $\lambda=0.505+2.25(q-0.700)$ in the second. Either choice at the overlap is valid.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:c8-sup-a} We have $G_H\le G_\ell$ for $0<p\le1$. In particular the lower energy $Mh(p)+\phi_\ell(0)+pG_H(p)$ agrees with the energy $Mh(p)+\phi_\ell(0)+pG_\ell(p)$ that it replaces at both $p=0$ and $p=p_0$.
\item\label{it:c8-sup-b} We have $M/2-G_1-2Cp_0>5.50886$ in the quadratic branch and $(M+\lambda)/2-G_1-\lambda D'(p_0)>5.82079$ in the entropy-series branch.
\item\label{it:c8-sup-c} The lower energy is concave in $p$. Its diagonal expectation for a rate law $\mu$ of fixed mean $s$ is concave in $\mu$. For two laws of mean $s$, the cross expectation of the supported energy is at least the average of the diagonal expectations. The same conclusion holds after adding the linear averages of the common kernels and entropy terms in $\mathscr S$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part \ref{it:c8-sup-a}.}
The two replays K4 and K5 verify $G_H\le G_\ell$ for $0<p\le1$. Here is why their tests suffice. In $384$ closed fit intervals per branch, they enclose $G_0,G_1,\ell$ by their midpoint values and the first derivatives of the edge expressions in $q$. On the band $|p-p_0|\le0.055$ the slope test puts the envelope on the edge throughout; the checks on closed subintervals of $p$ give $(G_\ell-G_H)''>0$ using \eqref{eq:c8-3} and the term $(d(\sqrt p)-\ell)d_e''(p)$. Since the values and derivatives agree at $p_0$, integration proves the bound there. On the remaining boxes the right endpoint bounds $G_\ell$ below by concavity of $\phi_\ell$; the displacement in $\ell$ from its midpoint is subtracted by \eqref{eq:c8-4}. For a point $p<1$, if the directed edge slope decides the constraint, the checks evaluate the value on the edge. Otherwise they evaluate at a trial $t$ and subtract $(1-p)|W_t|^2/(8D_a)$. This is a lower bound on the minimum by the global strong convexity in $t$; the floating-point search only selects the trial point. To bound $\phi_\ell(0)$ above in the divided difference the trial value there is a feasible upper bound. At $p=1$ the endpoint is exact. The checks compare this lower divided difference with the interval upper value of \eqref{eq:c8-8}, on $34{,}588$ and $112{,}891$ closed boxes in the two respective branches. In particular the lower energy $Mh(p)+\phi_\ell(0)+pG_H(p)$ agrees with the energy that it replaces at both $p=0$ and $p=p_0$.

\medskip\noindent\emph{Parts \ref{it:c8-sup-b} and \ref{it:c8-sup-c}.}
The same directed checks give $M/2-G_1-2Cp_0>5.50886$ in the quadratic branch and $(M+\lambda)/2-G_1-\lambda D'(p_0)>5.82079$ in the entropy-series branch. Since $h(p)=p(1-\ln p-D(p))$, after a constant, a linear term and $-Mp\ln p$, the energy has only nonpositive coefficients of powers $p^j$, $j\ge2$. It is concave in $p$. Its diagonal expectation for a rate law $\mu$ of fixed mean $s$ is concave in $\mu$: each power has expectation $(\int x^j d\mu)^2$, and $\E[p\ln p]=2s\int x\ln x\,d\mu$ is linear. In a cross expectation for two laws of mean $s$ the difference from the average diagonal is one half the sum of the negative-coefficient magnitudes times the squared differences of the corresponding moments. The logarithmic and affine terms give zero difference. The series is absolutely summable at the endpoints. Thus the cross expectation of the supported energy is at least the average of the diagonal expectations. The same conclusion holds after adding the linear averages of the common kernels and entropy terms in $\mathscr S$.
\end{proof}

\paragraph{Reciprocal price up to $0.700$.}

\begin{lemma}[Fits up to $0.700$]\label{lem:c8-low}
For $0.629\le q\le0.700$ and all laws $\mu_1,\mu_2$ as in the set-up of the scalar with mean $s$,
\[
\mathscr S(s,q;\nu_1,\nu_2)>0.000000017 .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: Reduction to a pointwise inequality.}
For the first branch of \eqref{eq:c8-8}, write $\Gamma_H(p)=MA_0(p)+G_H(p)=\mathrm{constant}-M\ln p-H(p)$. Here
\[
H(p)=MD(p)-(G_1+2Cp_0)p+Cp^2=\sum_{j\ge1}b_jp^j,\qquad b_j\ge0.
\]
Let $w=1/s-1/q$, $f(x)=A_0(x)-A_0(q)$, $z(x)=f(x)/A_0'(q)$, and
\begin{align*}
R(x)&=1/x-1/q+z(x)/q^2,\\
\rho&=[2q\Gamma_H'(p_0)+2Lq A_0'(p_0)]/A_0'(q),\\
U(x)&=2[\Gamma_H(qx)-\Gamma_H(p_0)]+L[S_{s,q}(x)-S_{s,q}(q)]-\rho f(x),\\
V(x)&=\sum_{j\ge1}b_j[x^j-q^j-jq^{j-1}z(x)]^2.
\end{align*}
In the decreasing entropy coordinate $A_0(x)$, the derivative of $1/x$ is $1/[-\ln(1-x)]$, a strictly increasing function of the entropy coordinate. Thus $R$ is its strict tangent gap, positive except at $q$. The reciprocal bound and the entropy fit give $\int R\,d\nu\le w$, $\int z\,d\nu=0$. The supported diagonal in \eqref{eq:c8-5} is exactly
\[
S_2(s,q)/s^2+\int U\,d\nu-\sum_j b_j\left(\int(x^j-q^j)\,d\nu\right)^2.
\]
This follows by expanding the square of each moment of $x^j$ about $q^j$; the logarithmic part is additive across arms. The Cauchy--Schwarz inequality with weight $R$ bounds the subtracted sum by $w\int V/R\,d\nu$. The quotient at $q$ is zero by its continuous limit. With $\epsilon=0.000010$, the replays below give
\begin{equation}\label{eq:c8-9}
S_2(s,q)/s^2-\epsilon w+U(x)-wV(x)/R(x)+\epsilon R(x)\ge4.7323\cdot10^{-8}.
\end{equation}
Since $\epsilon(\int R-w)\le0$, the same number is a lower bound for the normalized supported diagonal.

\medskip\noindent\emph{Step 2: The contact band.}
The replay K6 bounds the first square-root common branch as the minimum on the full band $|x-q|\le0.012$. For each fit interval it bounds $U''$ and $R''$ below by $u_2,d_2$, respectively, with $d_2>0$, and bounds the squared $\ell^2(b_j)$ norm of the second derivatives of $x^j-q^j-jq^{j-1}z(x)$ above by $v_2$. The check uses the first $23$ squared components, and majorizes the remaining components by $(a-b)^2\le2a^2+2b^2$ and geometric sums. It gives $u_2-wv_2/d_2>0.14910$. The centered quantities vanish together with their first derivatives at contact. Taylor's formula therefore gives $U-wV/R\ge(u_2-wv_2/d_2)(x-q)^2/2$. The intercept is greater than $0.000075$ by the two-rate baseline and the bound $\epsilon w<0.000003$.

\medskip\noindent\emph{Step 3: The small tail.}
For the small tail $0<x\le2^{-28}$, let $t=-\ln x$. The same contact replay verifies $0<\rho<22$, $2M-\rho>-6$, $2M\ln q>-9$, $2L\tau^2<10$, $H(1)<14$, $H'(p_0)+p_0H''(p_0)<50$, and $w<1$. Here $-A_0'(q)>2$, which follows from $-\ln(1-x)\ge2x^2$ by differentiating their difference, and $0\le f(x)\le1+t$. Thus $R(x)\ge1/(2x)$ using $q\ge0.629$ and $|z(x)|\le(1+t)/2$. For instance the subtracted bound $2+(1+t)/(2(0.629)^2)$ is smaller than $e^t/2$ at $t=28\ln2$, and the exponential has larger derivative thereafter. By the norm triangle inequality, $V\le (\sqrt{14}+\sqrt{50}(1+t)/2)^2\le60(1+t)^2$. At these small rates the common branches are nonnegative, and $H(qx)\le H(p_0)$. Writing $A_0(x)=1+t-D(x)$ yields $U\ge-6t-41$. The term $\epsilon/(2x)$ exceeds $1300$ at $t=28\ln2<20$, and dominates $6t+41+120e^{-t}(1+t)^2$ there and farther down the tail, by the derivative comparison. This proves \eqref{eq:c8-9} on the tail.

\medskip\noindent\emph{Step 4: The compact complement.}
On the compact complement the command K7 and the same command with the arguments \code{--compact 8 16}, \code{--compact 16 24}, and \code{--compact 24 32} test \eqref{eq:c8-9} on closed boxes. These begin with $32$ consecutive fit tiles, powers-of-two rate intervals from $2^{-28}$ to $1/4$, and the two rate intervals from $1/4$ up to the contact band and from the contact band to $1$. They bisect unless the trial formula certifies positivity or the box is already inside the proven contact band. In direct form they enclose
\begin{align*}
V(x)={}&H(x^2)-2H(qx)+H(p_0)-2z[xH'(qx)-qH'(p_0)]\\
 &+z^2[H'(p_0)+p_0H''(p_0)].
\end{align*}
In the centered form one extracts $(x-q)^2$ from $R,U$ and $(x-q)^4$ from $V$. The second divided differences of monomials satisfy $D_1=0$, $D_{j+1}=xD_j+jq^{j-1}$, and $|D_j|\le j(j-1)\max(x,q)^{j-2}/2$. This and the geometric series give the directed truncation of the power series; the logarithm is evaluated directly away from zero displacement and by its divided alternating series with a bounded remainder near zero displacement. For the common term the centered calculation uses that an upper branch is at least its own square-root expression where defined, since their difference is a square. It checks that the first square-root expression is the smaller there and adds the first arm's nonnegative upper-branch remainder when that branch is certified. The formula for the divided common difference uses $2\tau(\sqrt a-\tau)=a-\tau^2-(\sqrt a-\tau)^2$, with $a=A_0(x^2)-k$. The minimum of the four directed bounds is greater than $4.7323\cdot10^{-8}$. The baseline used in the code is the larger of the verified $0.000075$ reserve and the enclosure from \eqref{eq:c8-6} and its interval derivative with respect to $q$. Thus all retained boxes, as well as the analytic contact and tail bounds, give \eqref{eq:c8-9}.

\medskip\noindent\emph{Step 5: Conclusion.}
Comparison of cross and diagonal energies at the same calibration (Lemma~\ref{lem:c8-supports}) and multiplication by $s^2$ establish $\mathscr S(s,q;\nu_1,\nu_2)>0.000000017$ for $0.629\le q\le0.700$.
\end{proof}

\paragraph{Rounding with the moving calibration above $0.700$.}

\begin{lemma}[Fits above $0.700$]\label{lem:c8-high}
For $0.700\le q\le0.800$ and all laws $\mu_1,\mu_2$ as in the set-up of the scalar with mean $s$, the strict lower bound of Proposition~\ref{prop:c8-main}\ref{it:c8-scalar} holds at $m=s$, that is,
\[
\mathscr S(s,q;\nu_1,\nu_2)>0.000000017 .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: The supported scalar at a frozen calibration.}
Fix a closed fit tile $[q_l,q_h]$ and its midpoint $q_0$. At mean $s$, freeze both envelope calibrations at $q_0$, keeping the entropy $e=sA_0(q)$ at the fit $q$ of the laws. At this calibration, for a diagonal law of mean $s$ the supported scalar is
\begin{equation}\label{eq:c8-10}
\begin{aligned}
S_2(s,q_0)&+\E[Mh(p)+p(G_H(p)-G_0)]-s^2MA_0(q_0^2)\\
 &+L[\E\mathcal C_{s,q_0}(x)-2s^2\tau(q_0)^2]-\beta[e-sA_0(q_0)] .
\end{aligned}
\end{equation}
This is \eqref{eq:c8-5} in raw units with its entropy term at the fit $q$ restored. It also holds in cross form, with product expectation across the two laws and the average of the two common expectations. The product kernel is concave in $p$ by \eqref{eq:c8-8}. Both arms of the common kernel are concave as functions of $x$. On a root branch the sign of its second derivative is the sign of $F'(p)[F(p)-pF'(p)]-2F(p)/(1-p)$ with $p=x^2$. If $F'\ge0$, then $F'\le F/p$ and $F-pF'=-\ln(1-p)\le p/(1-p)$; if $F'<0$, both terms have nonpositive sign. On an upper branch, $F'\le0$ and the second derivative of $F(x^2)$ is $2F'(p)+4pF''(p)<0$. Values and derivatives match at the switch. The pointwise minimum, including the linear addition to the second arm, stays concave. Endpoints follow by continuity.

\medskip\noindent\emph{Step 2: Rounding to a grid.}
Independently round each rate to its two adjacent grid nodes with conditional mean equal to the rate. The grid has left nodes $\lfloor 2^{104}j^2/(2\cdot72^2)\rfloor/2^{104}$, $0\le j\le72$, and their reflections about $1/2$. The rounded law $\mu^\#$ has the same mean, and the conditional mean of the rounded product is the unrounded product. Neglecting the entropy term, \eqref{eq:c8-10} can only decrease after rounding, by Jensen's inequality. For the entropy term let $\varepsilon$ bound the maximal difference between $h$ and its same-node chord over each closed interval. This controls the loss of one-arm entropy. Thus \eqref{eq:c8-10} is at least the rounded evaluation using the rounded entropy, minus $\beta\varepsilon$. The rounded entropy is in $[sA_0(q_h)-\varepsilon,sA_0(q_l)]$.

\medskip\noindent\emph{Step 3: Moving the calibration.}
The raw exact (unminorized) scalar, including the cross case, changes by less than $4|q-q_0|$ when the calibration moves and the two laws and their entropy moment are fixed. For the count contribution its calibration derivative is $[2s(1-s)-\E\{(1-p)v_*(p)\}]\ell_q$. Indeed $\partial_\ell\phi_\ell(p)=-(1-p)v_*(p)$. Since $\E p=s^2$ in the cross and diagonal cases, the expected optimizer numerator lies between $(1-s^2)t_0$ and $1-s^2$. For the common contribution the dependence on $\tau$ is through $\mathcal C_{s,q}-s^2\tau^2$. In the first root its derivative is $2s\sqrt{F(x^2)}-2s^2\tau$; in the second it is $2s^2\tau\sqrt{F(x^2)}/t_- -2s^2\tau$. The replay K8 checks $\sqrt{\max F}<0.70$ and $t_->0.35$, so both derivatives are in $[-2s^2\tau,2s^2\tau]$. The derivatives in the upper branches vanish after the subtraction. At a root switch or a hinge switch the functions are continuous and have the same Lipschitz bound. Using $\ell_q=K_{0,tt}(0,t_0)2s^2/(s+q)^2$ and $|\tau_q|=q(-A_0'(q^2))/\tau$, that replay gives a uniform derivative bound less than $3.308514$. This argument fixes the entropy term of the laws throughout. Apply this motion comparison to the exact cross scalar first, replace its product kernel by the midpoint support, then bound the midpoint supported cross from below by the average of the two midpoint supported diagonals. Thus it is enough to check \eqref{eq:c8-10} for each diagonal law with its own fit anywhere in the tile, using the full $4|q-q_0|$ allowance.

\medskip\noindent\emph{Step 4: The finite minimization.}
In K9 the one-arm entropy loss enclosure is less than $0.000095136804$. On each of $144$ closed grid intervals the code bounds the difference between the tangent at a chosen interior point and the endpoint chord, which is an upper bound on the whole entropy-chord gap. Minimize the rounded diagonal score over grid probabilities of mean $s$ and entropy in the closed interval just given. The score is concave in these probabilities by the power series following \eqref{eq:c8-8}. Every minimum can be realized at a vertex, and a vertex has at most two rates unless an entropy boundary is active, in which case it has at most three. This follows because more positive coordinates would give a nonzero two-sided perturbation preserving every active equality. No grid point equals $s$. For three rates $x_i<x_j<x_k$, let $h_{ik}$ be the affine chord between the outer rates. At boundary entropy $e_b$, the middle weight has the unique value $[e_b-h_{ik}(s)]/[h(x_j)-h_{ik}(x_j)]$ since the denominator is strictly positive. The other weights are fixed by mass and mean. The replay evaluates these triples at both outward-enclosed endpoints and all feasible two-rate vertices. It discards a feasibility interval only if it excludes the required weights in $[0,1]$ or the entropy range. Intervals for entropies and coefficients use outward fixed-point arithmetic; the finite array arithmetic uses directed next-representable binary64 values on both sides of each elementary operation. This checks $46{,}254{,}706$ feasible or possibly feasible vertices over $200$ closed fit tiles. The constant subtracted includes both $\beta\varepsilon$ and four times the tile's maximum midpoint displacement. The resulting directed lower bound exceeds $0.0003275323$. This proves the required strict raw lower bound at mean $s$ above $0.700$.
\end{proof}

\paragraph{Application to the count labels, receivers, and signed residual.}

\begin{proof}[Proof of Proposition~\ref{prop:c8-main}]
\emph{Step 1: The scalar bound \ref{it:c8-scalar}.}
Lemmas~\ref{lem:c8-low} and~\ref{lem:c8-high} give the strict lower bound at mean $s$ for every $0.629\le q\le0.800$. Now \eqref{eq:c8-7} gives the claimed strict bound at the mean $m$.

\medskip\noindent\emph{Step 2: Count probabilities at the receipt.}
For the two arms, conditional on $J=K_{<i}$ the probabilities of counts zero and one are exactly $\widehat p,\widehat t$. Given the full receipt $(K,Z_E)$, exchangeability of the pair gives the first-arm omission probability at the site as $1$, $1/2$, or $0$ at its three counts. The $j$ conditional returns are independent given that receipt. Their singleton pooled omission therefore has exactly the probabilities $1,a_j,0$ given the focal count; conditional on $J$ its probability is $\widehat p+a_j\widehat t$. This uses the pooled singleton of the experiment and does not change either pooled receiving term.

\medskip\noindent\emph{Step 3: The exact identity.}
Expand the exact $\Delta_i$ in \rec{96ddf1f74717d7f7} with the parameters of Appendix~\ref{app:full-exterior}. In the late score before rank and receiving, the common term is $L\langle u_i^C-kv_i^C-d_h\E_X(0.09-m_i^C)_+\rangle_i$. The independent product coefficient is $B-A=M$, and the forecast entropy coefficient is $-\beta$. For the count part, the term $\alpha_i$ is $H(K_i\mid\ind_{K_i>0})-\E(1-\widehat p)h(\widehat t/(1-\widehat p))$. The unconditional ternary entropy is $2h(m)-2m(1-m)\ln2$, since the two independent presence bits have one lost orientation exactly on count one. Also $h(m^2+2a_jm(1-m))-I(U_{j,i};J)=\E h(\widehat p+a_j\widehat t)$. In the expansion the coefficients of $h(m)$ are $-(2A-1)+2A-1=0$, and those of the unconditional count-zero entropy cancel. The linear calibration is returned using $\E\widehat t=2m(1-m)$. Consequently, with the rank and receiving terms kept, the exact identity is
\begin{equation}\label{eq:c8-11}
\begin{aligned}
\mathcal Y_i^L+d ={}&\mathscr S(m,q;\nu_i,\nu_i)+C_i^{\rm com}+\mathcal R_i^{\rm all}+(L/r)j_\theta(m,\zeta_i)\\
&+Mg+\E[W_\ell(\widehat p,\widehat t)-\phi_\ell(p)] .
\end{aligned}
\end{equation}
All independent-law expectations here are at the known late predecessor set. Thus they are constant over unresolved public mask bits, while the common and receiving averages use precisely the experiment.

\medskip\noindent\emph{Step 4: The count remainder.}
To bound the last line of \eqref{eq:c8-11}, the possible displacement below the fine lower edge is at most $2(\sqrt{\widehat p}-\E[\sqrt p\mid J])$. This follows by averaging $t\ge d_e(p)$.
Equation (2) in the proof of \rec{f2728246056eebff} bounds it at $\widehat p=u^2$ by $u/[-\ln(1-u^2)]$ times the conditional divergence $\E[\KLb(p\Vert\widehat p)\mid J]$; its hypotheses are the independent finite histories and Bernoulli forecasts as here. The positive slope at the constrained minimum in the count direction is $[d(u)-\ell]_+$ on the edge and zero in the interior. Since $A\ln2+\bar a\ln4<0.58\le\ell$, the slope on the edge is at most $D_a[-\ln(1-u)]$ and vanishes below $0.55$. For $u\ge0.55$ the ratio $u[-\ln(1-u)]/[-\ln(1-u^2)]$ is at most $4/3$. Indeed $f(u)=(1-3u/4)[-\ln(1-u)]-\ln(1+u)$ has $f(0.55)>0.030$, $f'(0.55)>0.060$. Its second derivative has numerator $3u^3+8u^2-9u+2$ over $4(1-u^2)^2$, giving $f''>-0.019$ through $0.60$ and $f''>0$ thereafter. Thus $f>0$. The directed calibration constants give $(4/3)D_a<0.565$ and $M-0.565>8.14$. Supporting $W_\ell$ at its minimizer therefore loses at most $0.565g$ in the linear term and gains $2D_aO$ from strong convexity. Concavity gives $\E\phi_\ell(\widehat p)\ge\E\phi_\ell(p)$. The endpoint cells have zero displacement and zero Jensen loss, with the strong convexity estimate still available at $\widehat p=0$. It follows that the last line of \eqref{eq:c8-11} is at least $8.14g+2D_aO$.

\medskip\noindent\emph{Step 5: The optional fine split.}
For the optional fine split, $u\mapsto v_*(u^2)$ is $2$-Lipschitz on $[0,1]$ by the interior bound $0.93$ on its derivative in $p$ used with $u<0.70$, and the edge derivative $2/(1+u)^2$. In the weighted $L^2$ space with measure factor $1-p$, the conditional mean of $v_f$ given $J$ is $\widehat v$. The squared distance of $v_f$ from $v_*(\widehat p)$ in that space is therefore at most $O+X_{\rm spl}/2$, by binary Pinsker on the conditional split. The squared distance of $v_*(p)$ from $v_*(\widehat p)$ in that space is at most $4g$, by the squared Hellinger lower bound on binary relative entropy. These comparisons give
\[
\sqrt{T_{\rm spl}}\le \sqrt{O+X_{\rm spl}/2}+2\sqrt g .
\]
The binary chain identifies $X_{\rm spl}=\Xi_i-g$ in \rec{c7f54d39f52fc926}. Since $\mathcal I_i^L\ge g$ and $D_a\ge\eta>0$, the weighted Cauchy--Schwarz inequality gives
\[
8.14\mathcal I_i^L+2D_aO+\eta X_{\rm spl}\ge
 [(2\eta)^{-1}+4/8.14]^{-1}T_{\rm spl}\ge 0.486T_{\rm spl}.
\]
The last constant is enclosed in the count calibration replay. This uses the combined group once. The native conditional receiving and count charges in \eqref{eq:c8-11} coexist with the global orientation member in \rec{c7f54d39f52fc926}; they are prices in separate necessary comparisons.

\medskip\noindent\emph{Step 6: The moment variance is retained.}
For precision about the fitted loss in the balance on the retained set, the exact scalar in \eqref{eq:c8-5} has retained the moment variance of Appendix~\ref{app:product-defect}. To see this on the diagonal, let $F_0(p)=-(1-\bar a)(1-p)\ln(1-p)+\sum_{j=0}^{10}f_jp^j$ with the coefficients of that appendix, and put $\Gamma_0(p)=[Mh(p)+F_0(p)-F_0(0)]/p$. On replacing $\Gamma_\ell$ by $\Gamma_0+(\Gamma_\ell-\Gamma_0)$ in the product expectation, its $\Gamma_0$ part equals $m^2\int\Gamma_0(x^2)\,d\nu_i+\mathcal V_i$. Indeed the constant and logarithmic terms agree, and for its coefficient $-c_j$ on $p^{j-1}$ the difference is $c_jm^2[\int x^{2j-2}d\nu_i-(\int x^{j-1}d\nu_i)^2]$. Hence the signed cross scalar uses the exact moment variance within the kernel.

\medskip\noindent\emph{Step 7: Conclusion of \ref{it:c8-pair} and \ref{it:c8-residual}.}
Finally add $\mathcal E_i^A/r$, which is nonnegative by Appendix~\ref{app:outer-domain}. That appendix also gives nonnegativity of the rank term and of every receiving term in \eqref{eq:c8-11}. Together with $C_i^{\rm com}\ge0$ from Lemma~\ref{lem:c8-common}\ref{it:c8-com-a}, this proves \eqref{eq:c8-1}. On the maximal-first order, Appendix~\ref{app:max-first} gives the same high score identity, without changing the high priorities or the underlying law. The identity in Appendix~\ref{app:outer-domain} is $\mathcal E_i^A+r\mathcal Y_i^L=Y_i(T)+rP_i^{\rm rec}+\theta\epsilon_A$.
Insert it into the inequality of Appendix~\ref{app:full-exterior} that holds under the frequency bound, valid for this order by Appendix~\ref{app:max-first}. With $\mathcal X_E$ exactly as in \eqref{eq:c4-B} of Appendix~\ref{app:exterior-reassembly} this gives
\[
[C_0(T)-\theta\epsilon_A-rd]n+\mathcal X_E+r\sum_i\E P_i^{\rm pair}\le0 .
\]
The intercept is bounded by Appendix~\ref{app:outer-domain}. That appendix also excludes negative pairs off $\mathcal U_i$, and forces $0.629<q_i<0.870$ and $m_i<0.640$ on the residual. Jensen's inequality gives $m_i\le q_i$, since $e_i\le h(m_i)$ and $A_0$ is decreasing. Thus \eqref{eq:c8-1} removes all $q_i\le0.800$ from the negative support. The three already priced events have $\mathcal Y_i^L+d\ge0$ by Appendix~\ref{app:product-defect}, Appendix~\ref{app:separated-law}, and Appendix~\ref{app:inner-band}, respectively. Their feature condition is kept when required. A negative paired score is therefore supported on $\mathcal J_i$. Splitting the signs after pairing proves \eqref{eq:c8-2} and keeps the independent receiving, common receiving with the earlier-mask reference, and both pooled receiving terms at their weights in the experiment. The unchanged global inequality is the one guaranteed on these retained sets by Appendix~\ref{app:max-first} with the replacement in Appendix~\ref{app:exterior-reassembly}.
\end{proof}

\begin{computation}
The commands cited above by the labels K1--K9 are the following, run from the calculation directory with the default \code{python} wrapper; the labels are local to this subsection.
\begin{itemize}\raggedright
\item[K1] \code{python computation/sub49_exact_count_source_calibration_038880.py}
\item[K2] \code{python computation/sub49_wide_two_rate_038880.py}
\item[K3] \code{python computation/sub49_hermite_038880.py --mean}
\item[K4] \code{python computation/sub49_hermite_038880.py}
\item[K5] \code{python computation/sub49_hermite_038880.py --entropy}
\item[K6] \code{python computation/sub49_weighted_score_038880.py --contact}
\item[K7] \code{python computation/sub49_weighted_score_038880.py --compact 0 8}
\item[K8] \code{python computation/sub49_hermite_038880.py --motion}
\item[K9] \code{python computation/sub49_rounded_score_038880.py}
\end{itemize}
\end{computation}

\subsection{The intervals adjacent to the final band}\label{app:adjacent-bands}
\recordnote{5aa781f12529e60c}

This subsection proves the second comparison of Estimate~\ref{cond:bands}, in which the fitted rate lies in $[0.800,0.844]$ or in $[0.85635,0.870)$, and it confines the negative support of the paired score to the final interval $0.844<q_i<0.85635$, which is the subject of Appendix~\ref{app:last-band}.

\paragraph{Set-up and notation.}
We use the binary entropy $h$ and the maximal-first experiment of Appendix~\ref{app:max-first} under the frequency bound $0.38880$, with either choice about the final feature continuation, on a finite union-closed family of distinct finite sets with nonempty support and all occurrences at most $0.38880$. We keep
\[
 V,\ n,\ \theta,\ r,\ s=0.61120,\ T=9.55,\ L=2.12392,\ B=257363/27800,\ d=0.00145,
\]
together with $\epsilon_A$, $C_0(T)$, $\mathcal E_i^A$, $\mathcal Y_i^L$, $\mathcal U_i$, $m_i$, $q_i$, $e_i$, $\psi_i$ and the public-record conditional expectation $\langle\cdot\rangle_i$ of Appendix~\ref{app:outer-domain} on that experiment. We keep its conditional rank $j_\theta(m_i,\zeta_i)$, its independent count-history gap $g_i^K$, its independent receiving term $R_i^L=\langle\mathcal R_i\rangle_i$, its common receiving term $H_i^L=\langle g_i^W+D_i^\sigma\rangle_i$, and its paired pool price $P_i^{\rm rec}$ with both arities. Let
\[
 P_i^{\rm pair}=\mathcal Y_i^L+d+\mathcal E_i^A/r,\qquad \mathcal I_i^L=g_i^K+R_i^L .
\]
Put $A=\sum_{j=2}^3 w_jh(a_j)/\ln2$, $D_a=A-0.12875$, $w_2=0.03$, $w_3=0.97$, $a_j=2^{-j}$, and $A_0(x)=h(x)/x$ for $0<x\le1$. We write $x_+=\max(x,0)$.

\paragraph{The parameter rows.}
The following table specifies closed fit intervals and exact real constants $b$, $t_+$, $b_0$ at the starting mean of each row. A record may use any row containing its fit. The first sixteen rows have $b_0>0$ and are called the positive rows; the last six rows have $b_0<0$ and are called the negative-constant rows.

\begin{center}
\begin{tabular}{llll}
\toprule
Fit interval & $b$ & $t_+$ & $b_0$\\
\midrule
$[0.800,0.816]$ & $0.071$ & $0.447$ & $\phantom{-}0.00828120$\\
$[0.816,0.830]$ & $0.093$ & $0.430$ & $\phantom{-}0.00683652$\\
$[0.830,0.838]$ & $0.127$ & $0.433$ & $\phantom{-}0.00106965$\\
$[0.838,0.840]$ & $0.145$ & $0.443$ & $\phantom{-}0.00229022$\\
$[0.840,0.841]$ & $0.151$ & $0.446$ & $\phantom{-}0.00159873$\\
$[0.841,0.842]$ & $0.160$ & $0.450$ & $\phantom{-}0.00127258$\\
$[0.842,0.843]$ & $0.171$ & $0.450$ & $\phantom{-}0.00065628$\\
$[0.843,0.8438]$ & $0.178$ & $0.452$ & $\phantom{-}0.00037803$\\
$[0.8438,0.844]$ & $0.184$ & $0.453$ & $\phantom{-}0.00024148$\\
$[0.85635,0.8565]$ & $0.254$ & $0.467$ & $\phantom{-}0.00143527$\\
$[0.8565,0.85665]$ & $0.252$ & $0.467$ & $\phantom{-}0.00443638$\\
$[0.85665,0.857]$ & $0.252$ & $0.467$ & $\phantom{-}0.00742099$\\
$[0.857,0.858]$ & $0.249$ & $0.469$ & $\phantom{-}0.01277543$\\
$[0.858,0.8595]$ & $0.242$ & $0.470$ & $\phantom{-}0.03420782$\\
$[0.8595,0.861]$ & $0.230$ & $0.469$ & $\phantom{-}0.06840667$\\
$[0.861,0.864]$ & $0.225$ & $0.466$ & $\phantom{-}0.09948914$\\
\addlinespace
$[0.843,0.846]$ & $0.181$ & $0.455$ & $-0.004640$\\
$[0.846,0.850]$ & $0.207$ & $0.463$ & $-0.009552$\\
$[0.850,0.85248]$ & $0.238$ & $0.467$ & $-0.012157$\\
$[0.85248,0.8556]$ & $0.256$ & $0.467$ & $-0.017458$\\
$[0.8556,0.8562]$ & $0.255$ & $0.466$ & $-0.017731$\\
$[0.8562,0.857]$ & $0.252$ & $0.466$ & $-0.004809$\\
\bottomrule
\end{tabular}
\end{center}

For a row with left endpoint $q_l$, set $m_0=\max(s,0.295/A_0(q_l))$ and define
\begin{gather*}
 Q(b)=L[j_\theta(m_i,\zeta_i)/r-b\zeta_i+d_s(b)],\\
 d_s(b)=\max_{0\le v\le s(1-s)}[b v-j_\theta(s,v)/r] .
\end{gather*}
Here $v$ ranges over real values, and $Q(b)$ is nonnegative (see Step~3 of the proof below).

\paragraph{The observed count variance.}
In the observed count variance we use the fixed auxiliary slope
\[
 \lambda=2^{-104}\lfloor 2^{104}(0.745)\rfloor ,
\]
where the floor is taken exactly. At the late prefix the independent forecasts are $Q,Q'$, the count label is $J=K_{<i}$, and
\[
 \widehat p=\E[QQ'\mid J],\qquad \widehat t=\E[Q+Q'-2QQ'\mid J].
\]
Let $v_\lambda(p)$ be the count-one minimizer divided by $1-p$ for $p<1$, where the minimized function is
\[
 \sum_{j=2}^3 w_jh(p+a_jt)-A(1-p)h(t/(1-p))-\lambda t,
 \qquad 2\sqrt p(1-\sqrt p)\le t\le 1-p.
\]
Set $v_\lambda(1)=1$ and
\[
 O_\lambda=\E(1-\widehat p)[\widehat t/(1-\widehat p)-v_\lambda(\widehat p)]^2,
\]
with zero weight when $\widehat p=1$.

\begin{proposition}[Paired score on the adjacent intervals]\label{prop:c7b-pair}
In the set-up above, the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:c7b-bound} On every late paired record with $s\le m_i\le 0.640$, $e_i>0.295$, and $q_i$ in a row of the table,
\begin{equation}\label{eq:c7b-1}
\begin{aligned}
P_i^{\rm pair}>{}&b_0+(b_0+1.7592)[(m_i/m_0)^2-1]+Q(b)+2D_a O_\lambda\\
&+8.14\mathcal I_i^L+(B-8.14)R_i^L+LH_i^L+P_i^{\rm rec}+\mathcal E_i^A/r .
\end{aligned}
\end{equation}
\item\label{it:c7b-tests} In particular, $P_i^{\rm pair}>0$ on the first sixteen rows. On a negative-constant row, each of the two conditions
\[
 \mathcal I_i^L\ge -b_0/8.14
 \qquad\text{and}\qquad
 m_i\ge m_0\sqrt{1-b_0/(b_0+1.7592)}
\]
suffices individually for strict positivity.
\item\label{it:c7b-empty} On $\mathcal U_i$ no record with $q_i\ge0.864$ remains, so the positive rows pay every previously unpaid record with $0.800\le q_i\le0.844$ or $0.85635\le q_i<0.870$.
\item\label{it:c7b-feature} On the optional feature path, every record in $\mathcal U_i$ with $0.844<q_i<0.85635$ has $\psi_i\le0.158$.
\end{enumerate}
\end{proposition}

\begin{proposition}[Signed comparison]\label{prop:c7b-signed}
Let $\mathcal J_i$ be as in Appendix~\ref{app:lower-bands}, on the same paired record. Let $\mathcal J'_i$ be its intersection with $\{0.844<q_i<0.85635\}$, excluding every record that passes at least one of the two sufficient tests of Proposition~\ref{prop:c7b-pair}\ref{it:c7b-tests} in a negative-constant row containing its fit. Let $\mathcal X_E$ be the exact nonnegative exterior reassembly \eqref{eq:c4-B} of Appendix~\ref{app:exterior-reassembly}. Then the necessary signed comparison for either retained set is
\begin{equation}\label{eq:c7b-2}
\begin{gathered}
 r\sum_{i\in V}\E[\ind_{\mathcal J'_i}(-P_i^{\rm pair})_+]
 \ \ge\ [C_0(T)-\theta\epsilon_A-rd]n+\mathcal X_E+r\sum_{i\in V}\E(P_i^{\rm pair})_+,\\
 C_0(T)-\theta\epsilon_A-rd>0.00003644104.
\end{gathered}
\end{equation}
The upper stripe conditions of Appendix~\ref{app:outer-domain} also apply to these records when their stated feature premises hold.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:c7b-pair} and~\ref{prop:c7b-signed}]
\emph{Step 1: Expansion at the fixed slope.}
Write $p=QQ'$ and $t=Q+Q'-2p$ on the late independent pair, and let
\begin{gather*}
 M=B-A,\qquad d_0=h(s^2)-h(s),\qquad k=h'(s^2)-h'(\theta s+rs^2),\\
 d_h=0.50\theta/(rL),\qquad \beta=B+L-(2A-1).
\end{gather*}
The count label and all remaining labels are those of Appendix~\ref{app:outer-domain}. Let
\begin{align*}
 W_\lambda(p,t)&=\sum_j w_jh(p+a_jt)-A(1-p)h(t/(1-p))-\lambda t,\\
 d_e(p)&=2\sqrt p(1-\sqrt p),\qquad
 \phi_\lambda(p)=\min_{d_e(p)\le t\le1-p}W_\lambda(p,t),\\
 R_\theta(m)&=h(\theta m+rm^2)-\theta h(m)-rh(m^2),\\
 f_*(s)&=\sum_j w_j[h(s^2+2a_js(1-s))-h(s)],\\
 C_\lambda(m)&=-(B+L)d_0+L[R_\theta(m)-R_\theta(s)]-f_*(s)+d
                           +2m(1-m)(\lambda-A\ln2).
\end{align*}
For brevity we omit the site subscripts on $m_i$, $q_i$ and $g_i^K$ in the calculations below, writing $m$, $q$ and $g$.
The exact expansion \eqref{eq:c8-11} in the proof of Appendix~\ref{app:lower-bands}, before lowering the common term, is algebraic in $W_\lambda$ and valid at this fixed slope. The linear terms from changing the slope cancel because $\E\widehat t=2m(1-m)$. In detail, the part outside the rank, receiving, and early payment is
\begin{multline*}
 C_\lambda(m)-\beta m A_0(q)+M\E h(p)+\E W_\lambda(\widehat p,\widehat t)+Mg\\
     +L\left\langle u_i^C-kv_i^C-d_h\E_X(0.09-m_i^C)_+\right\rangle_i.
\end{multline*}
Here $u_i^C$, $v_i^C$, $m_i^C$ are the common-cell product entropy, the variance of the omission mean, and the omission mean, respectively. The independent count-one channel law still comes from the count and the independent pooled returns conditional on their full receipt. The fixed slope therefore changes no label or receiving process.

\medskip\noindent\emph{Step 2: The count reserve.}
The count part $Mg+\E[W_\lambda(\widehat p,\widehat t)-\phi_\lambda(p)]$ is at least $8.14g+2D_aO_\lambda$. The supporting argument of Appendix~\ref{app:lower-bands} uses $W_{tt}\ge4D_a/(1-p)$ throughout the count interval, and on the fine edge $\partial_tW_\lambda=d(\sqrt p)-\lambda$, where
\[
 d(u)=D_a\ln\frac u{1-u}+A\ln2+\sum_jw_ja_j\ln\frac{1+(1-2a_j)u}{2a_j+(1-2a_j)u}.
\]
Those inequalities apply here with the same $B$, $A$, $a_j$, $w_j$: the proof applies to every slope between $0.58$ and $0.80$, using $d(0.55)<0.58$, $d(0.70)>0.80$, $(4/3)D_a<0.565$ and $M-0.565>8.14$. In particular, the minimizer is interior below the edge switch and is on the edge above it. The square-root displacement (2) in the proof of \rec{f2728246056eebff} prices a posterior outside the edge by at most $0.565g$. Its hypotheses hold for the independent pair and the history label. The concavity check of $\phi_\lambda$ in Appendix~\ref{app:lower-bands} also uses only this slope range. Conditional Jensen thus gives $\E\phi_\lambda(\widehat p)\ge\E\phi_\lambda(p)$. This proves the count reserve with the observed split. Adding $BR_i^L$ gives the independent group in \eqref{eq:c7b-1}.

\medskip\noindent\emph{Step 3: The common term.}
For the common term we combine the rank with the slope $b$ of the selected row. The rank monotonicity in \rec{551e6481e090b404} used in Appendix~\ref{app:outer-domain} gives $Q(b)\ge0$ at the record, and
\begin{multline*}
 L\left\langle u_i^C-kv_i^C-d_h\E_X(0.09-m_i^C)_+\right\rangle_i+(L/r)j_\theta(m,\zeta_i)\\
 =L\left[\left\langle u_i^C-(k-b)v_i^C-d_h\E_X(0.09-m_i^C)_+\right\rangle_i-d_s(b)\right]+Q(b).
\end{multline*}
Use $k_b=k-b$, $F_b(p)=h(p)-k_bp$, and write $\widetilde m_0$ for the outward-rounded lower endpoint used for $m_0$ in the computation. At any mean $m$ between $\widetilde m_0$ and the mean of the record, use
\[
 t(m)=t_+m/\widetilde m_0,\qquad t_-(m)=\sqrt{t(m)^2-0.09d_h}.
\]
The tests check $k_b>0$, $0.09d_h<t_+^2$, and $t(0.640)^2<F_b(0.4)$. With the common support of \rec{3ae47d8df89ebab1}, define $C_{b,m}(x)$ to be the minimum in its equation (2) using these parameters. The common term above the rank reserve is at least
\begin{equation}\label{eq:c7b-3}
 L[k_bm^2-t(m)^2-d_s(b)+\E_{\mu} C_{b,m}(x)],
\end{equation}
because the common histories are independent given the copied cell and their average one-arm law is $\mu$. We have kept the full $Q(b)$; the common-cell slack can also be retained. No common receiving term is used for this lower bound.

\medskip\noindent\emph{Step 4: The finite independent support.}
The finite independent support used here is
\begin{gather*}
 \mathcal P(p)=f_0-0.000065+f_1p-cpD(p)+\sum_{j\in I}c_jp^j,\\
 D(p)=1+(1-p)\ln(1-p)/p,
\end{gather*}
where
\begin{gather*}
 (f_0,f_1,c)=(-0.5568188705,\,2.8444306950,\,0.4389971740),\\
 I=(2,3,4,5,6,7,8,9,10,11,12,14,18,24,32,48,64),
\end{gather*}
and the corresponding $c_j$ are
\begin{gather*}
(-3.0286009069,\ 1.5241761985,\ 0.7620875992,\ -0.3006207733,\ -1.4477462641,\\
0.2177385998,\ 0.1633036998,\ 0.1270137665,\ 0.1016108132,\ 0.0831359381,\\
0.0692797817,\ 0.0502465999,\ -0.0884463871,\ -0.0973559132,\ 0.0092178137,\\
0.0040526628,\ 0.0022671208).
\end{gather*}
The command $\mathrm{K1}$ listed at the end of this subsection, run with assertions enabled, verifies $\mathcal P\le\phi_\lambda$ with uniform slack greater than $0.000018849872$. To see what the finite test verifies, evaluate lower bounds for $\phi_\lambda$ at both endpoints of each closed product interval by the fixed-slope optimizer and strong-convexity enclosure in the proof of Appendix~\ref{app:lower-bands}. The chord is a lower bound by the concavity of $\phi_\lambda$. If the second derivative of the polynomial on a cell of width $w$ is at least $-a$ with $a\ge0$, its excess above its chord is at most $aw^2/8$. The second derivative used is
\[
 -c/(1-p)+\sum_j j(j-1)c_jp^{j-2}.
\]
At the interval ending at $1$, the maximum chord excess of the logarithm part is at most $cw/2$, since the chord gap of $-(1-p)\ln(1-p)$ there is at most $w/\exp(1)$. The remaining polynomial is treated with its second derivative. These tests accept a cover by $67$ closed product cells and compare the gap with directed arithmetic. The code also verifies $c>0$ and $c_j<(M+c)/[j(j-1)]$ for every displayed $j$. Thus $Mh(p)+\mathcal P(p)$ is concave in $p$, because after constants, a linear term and $-Mp\ln p$ all its higher power series coefficients are nonpositive. At fixed one-arm mean its diagonal expectation is concave in the probability weights by the squared-moment argument of Appendix~\ref{app:lower-bands}.

\medskip\noindent\emph{Step 5: Transfer of the mean.}
At the forecast law of the record, a scalar lower bound after keeping the count reserve and $Q(b)$ is therefore
\begin{equation}\label{eq:c7b-4}
\begin{aligned}
F_m={}& C_\lambda(m)-\beta m A_0(q)+\E_{\mu\times\mu}[Mh(p)+\mathcal P(p)]\\
     &+ L[k_bm^2-t(m)^2-d_s(b)+\E_\mu C_{b,m}].
\end{aligned}
\end{equation}
We move the mean down to $\widetilde m_0$, which is $\max(s,0.295/A_0(q_l))$ enclosed from below: in the code it is the grid point whose integer numerator is the maximum of the two lower endpoints in fixed-point arithmetic with denominator $2^{104}$. The mean $m$ of the record is at least $m_0$, since $e_i=mA_0(q)>0.295$, $q\ge q_l$, $A_0$ decreases and $m\ge s$. During the transfer we keep the current size-biased law $\nu(dx)=x\mu(dx)/m$, reconstructing $\mu$ at each smaller mean by multiplying the positive rates by the corresponding factor and assigning the remaining mass to zero. This maintains $\int A_0\,d\nu=A_0(q)$ and is feasible by the reciprocal bound used in Appendix~\ref{app:lower-bands}.

After normalization of \eqref{eq:c7b-4} by $m^2$, the size-biased independent product expectation is constant in $m$. The remaining independent derivative times $m^3$ is
\[
 m C_\lambda'(m)-2[C_\lambda(m)+\mathcal P(0)]+\beta m A_0(q).
\]
The support replay encloses this above $3.518436969582$ using $96$ closed mean cells and $A_0(q)\ge A_0(0.870)$. It covers the grid lower endpoint of $s$ as well. The normalized common term is nondecreasing. Indeed, its constant $k_b-(t_+/\widetilde m_0)^2$ is fixed and $-d_s(b)/m^2$ is nondecreasing, since the conjugate is nonnegative, as one sees by testing $v=0$. For the integral, $C_{b,m}(x)/(mx)$ has the monotonicity shown in Appendix~\ref{app:lower-bands}: with $t(m)/m$ constant, below the first upper crossing of $F_b(x^2)$ the only varying part is the nonpositive hinge correction, which increases in $m$. Above it the first arm is the minimum, since the other arm minus this arm is at least $d_h(x-0.18)>0$ between the two crossings and $d_h(x-0.09)>0$ beyond them. Its normalized derivative is
\[
 [(t_+/\widetilde m_0)^2-F_b(x^2)/m^2]/x\ge0.
\]
The formulas agree at the switches. This argument uses $k_b\le k<0.51$, so the earlier upper crossing has $x>0.60$. Thus $(F_m/m^2)'>3.5184/m^3$ between switches, with the corresponding integral bound through the switches. If $F_{\widetilde m_0}>b_0$, integration proves
\begin{equation}\label{eq:c7b-5}
\begin{aligned}
 F_m&>b_0+(b_0+1.7592)[(m/\widetilde m_0)^2-1]\\
 &\ge b_0+(b_0+1.7592)[(m/m_0)^2-1].
\end{aligned}
\end{equation}
All the row constants satisfy $b_0+1.7592>0$.

\medskip\noindent\emph{Step 6: The finite check at the comparison mean.}
The finite check of $F_{\widetilde m_0}$ uses the mean-preserving grid rounding proved in Appendix~\ref{app:lower-bands}.
For completeness, the rate nodes are $\lfloor 2^{104}j^2/(2n_g^2)\rfloor/2^{104}$ for $0\le j\le n_g$, and their reflections, where $n_g$ is the number of grid nodes; below, $q_l$ and $q_h$ denote the left and right endpoints of the fit interval of the row. Round each source arm independently to adjacent nodes with mean equal to its initial rate. The concavity just proved of the independent product kernel gives a lower bound after rounding. The common kernel is concave in the rate by the same root and upper-branch derivative test of Appendix~\ref{app:lower-bands}, applied afterwards at $F_b$; the minimum of the two concave arms is concave. Jensen thus gives a lower bound there too. With $\varepsilon$ the largest directed entropy-chord gap in these nodes, the rounded entropy lies between $\widetilde m_0 A_0(q_h)-\varepsilon$ and $\widetilde m_0 A_0(q_l)$, and the penalty in the scalar is at most $\beta\varepsilon$. The calculation subtracts that full amount. Its constant also includes the upper enclosure of $Ld_s(b)$ from the bracket on the unique maximizing conditional rank variance. For $y=s^2+v$ the root equation is
\[
 b-k-h'(\theta s+ry)+h'(y)=0,
\]
with positive derivative of the conjugate objective at zero and negative derivative at $s(1-s)$ for the selected slopes. Hence derivative bisection and the interval derivative on the remaining bracket enclose the conjugate.

The rounded score is concave in the weights at fixed mean. Vertices at interior entropy have at most two rates and vertices at an entropy endpoint have at most three. The three-rate weights are fixed by mass and mean once their middle weight is solved by the entropy defect of the outer chord, as in Appendix~\ref{app:lower-bands}. The code tests all these vertices. Feasibility discards a vertex only by a directed probability or entropy interval exclusion. Values of all fixed functions are computed in directed fixed-point arithmetic. The elementary arithmetic in the finite arrays uses outward next-representable binary64 enclosures on each side, including at every potentially feasible vertex.

\begin{computation}
The following commands, run from the calculation directory with the default \code{python} wrapper, replay the finite table, with the positive rows required to pass in their respective calls.
\begin{itemize}
\item \code{python computation/sub49_upper_cross_directed_038880.py 56 0 1 2 10 11 12 13 --require}
\item \code{python computation/sub49_upper_cross_directed_038880.py 84 14 15 16 17 20 21 --require}
\item \code{python computation/sub49_upper_cross_directed_038880.py 105 31 32 33 --require}
\item \code{python computation/sub49_upper_cross_directed_038880.py 56 4 5 6 7 8 9}
\end{itemize}
\end{computation}

For all $22$ rows, the respective directed output exceeds the value of $b_0$ stated in the table. The \code{--support} replay also verifies $0.640A_0(0.864)<0.295$, so the entropy floor and $m_i<0.640$ from Appendix~\ref{app:outer-domain} make $q_i\ge0.864$ empty on $\mathcal U_i$. Inequality \eqref{eq:c7b-5}, the receiving and early prices, and the independently retained count and rank reserves give \eqref{eq:c7b-1}. The two row tests make its sum strictly positive because all other displayed charges are nonnegative.

\medskip\noindent\emph{Step 7: The feature restriction on the optional continuation.}
For the optional continuation, whenever $e_i\le0.350$ the feature at a late prefix is at most $0.158$. Indeed, the available full surviving complement has entropy no larger than $e_i$, and the optional exhaustion gives its feature at most $0.158$. The conditional expectation giving the late forecast from that full-complement forecast and Jensen for
\[
 \chi(x)=h(0.91x)/0.91-h(x)+x\ln(0.91)
\]
give the same inequality on the prefix. Convexity follows from
\[
 \chi''(x)=1/[x(1-x)]-1/[x(1-0.91x)]\ge0;
\]
both features divide by the same $m_i$. On the surviving fitted range above $0.844$, $e_i\le 0.640 A_0(0.844)<0.350$. For an elementary bound, $A_0(0.844)<A_0(0.84)$, and $h(0.84)\le 0.16(1-\ln 0.16)<0.16\cdot2.84$; these imply the asserted strict bound. The latter logarithm bound follows, for example, from the first seven terms of the exponential series at $1.84$. This proves the stated feature restriction using the optional pass.

\medskip\noindent\emph{Step 8: The signed comparison.}
By \eqref{eq:c8-2} of Appendix~\ref{app:lower-bands}, the negative score on either retained set is supported on $\mathcal J_i$, and its exact positive and negative parts enter the same comparison. The positive rows, the empty range, and the two sufficient tests exclude exactly the indicated additional records from that negative support. Substitute $\mathcal J'_i$ for $\mathcal J_i$ in that inequality. The exterior is unchanged as the full reassembly of Appendix~\ref{app:exterior-reassembly}, and the remaining tight-stripe comparisons of Appendix~\ref{app:outer-domain} still apply on their own domains. This proves \eqref{eq:c7b-2} with all earlier prices retained.
\end{proof}

\begin{computation}
The label $\mathrm{K1}$ is local to this subsection and denotes the following command.
\begin{itemize}
\item[$\mathrm{K1}$] \code{python computation/sub49_upper_cross_directed_038880.py --support}
\end{itemize}
\end{computation}

\subsection{Strict positivity in the final feature interval}\label{app:last-band}
\recordnote{44565ab07ec91f22}

This subsection proves the third comparison of Estimate~\ref{cond:bands}: the paired score $P_i^{\rm pair}$ is nonnegative, with an explicit strict margin, when the fitted rate lies in the final interval $[0.844,0.85635]$. It carries out, with directed arithmetic, the finite-support reduction described in Section~\ref{sec:analytic}.

\paragraph{Set-up and notation.}
Let $\F$ be a finite union-closed family of distinct finite sets with nonempty union, all of whose occurrence probabilities under the uniform law on $\F$ are at most $0.38880$. We take the maximal-incidence-first deletion order at $T=9.55$ of Appendix~\ref{app:max-first} and exhaust its optional final feature continuation. We use the supported paired late public records and the quantities
\[
 s=0.61120,\ \theta,\ r=1-\theta,\ L,\ B,\ d=0.00145,\ \mathcal Y_i^L,\ \mathcal E_i^A,\ m_i,\ q_i,\ e_i,\ \psi_i,\ g_i^K,\ \zeta_i,\ j_\theta,\ \langle\cdot\rangle_i
\]
of Appendices~\ref{app:outer-domain} and~\ref{app:adjacent-bands}. In particular $\mathcal Y_i^L$ and $\mathcal E_i^A$ are as defined in Appendix~\ref{app:outer-domain}, $j_\theta$ is the function $J_\theta$ of Section~\ref{sec:identity}, and $g_i^K$ is the quantity $g_i$ defined there. Here $m_i$ is the omission mean, $e_i=\E h(Q)$, and $q_i$ satisfies $h(q_i)/q_i=e_i/m_i$, where $Q$ is the late omission forecast of the site $i$. The feature is $\psi_i=\E\chi(Q)/m_i$, with
\[
 \chi(x)=h(0.91x)/0.91-h(x)+x\ln(0.91).
\]
Put $\eta_A=\mathcal E_i^A/r$, $P_i^{\rm pair}=\mathcal Y_i^L+d+\eta_A$, and
\[
 \mathcal R_i^{\rm all}=B\langle\mathcal R_i\rangle_i+L\langle g_i^W+D_i^\sigma\rangle_i+P_i^{\rm rec},
\]
that is, the exact independent and common receiving group together with the two paired pool arities of Appendix~\ref{app:outer-domain}. Define $k=h'(s^2)-h'(\theta s+rs^2)$ and, for $0\le b\le k$, put
\[
 d_s(b)=\max_{0\le v\le s(1-s)}[bv-j_\theta(s,v)/r],
 \qquad Q_i^{\rm rank}(b)=L[j_\theta(m_i,\zeta_i)/r-b\zeta_i+d_s(b)] .
\]

\begin{proposition}[Strict margin in the final interval]\label{prop:c9-main}
For every supported late public record with
\[
 s\le m_i\le0.640,\qquad e_i>0.295,\qquad 0.844\le q_i\le0.85635,
\]
there is a $b\in[0.119,0.314]\cap[0,k]$ such that on the same record
\[
 P_i^{\rm pair}>0.00043998+Q_i^{\rm rank}(b)+\mathcal R_i^{\rm all}+\eta_A .
\]
The three payments $Q_i^{\rm rank}(b)$, $\mathcal R_i^{\rm all}$ and $\eta_A$ are nonnegative.
\end{proposition}

The proof occupies the rest of this subsection. Lemmas~\ref{lem:c9-feature}--\ref{lem:c9-score} bound the feature and reduce the paired score to the scalar lower bound \eqref{eq:c9-5}; the proof of Proposition~\ref{prop:c9-main} then treats that bound in five steps. Throughout, we fix a late record as in Proposition~\ref{prop:c9-main} and write $m=m_i$, $e=e_i$, $q=q_i$, $\psi=\psi_i$ on it. We put $A_0(x)=h(x)/x$ for $x>0$.

\begin{lemma}[Entropy and feature bounds]\label{lem:c9-feature}
On the fixed late record,
\[
 e\le 0.64A_0(0.844)<0.328323819081<0.350
 \qquad\text{and}\qquad 0\le\psi\le0.158 .
\]
\end{lemma}
\begin{proof}
The function $A_0$ has derivative $\ln(1-x)/x^2<0$ for $0<x<1$. Thus $e=mA_0(q)\le 0.64A_0(0.844)<0.328323819081<0.350$; the directed replay at the end of this subsection verifies the numerical inequality. The entropy of the site at its full complement in the retained set is at most $e$, since its late predecessors form a subset of that complement. Exhaustion of the optional feature pass of Appendix~\ref{app:max-first} therefore gives at most $0.158$ for the feature on that complement. The late forecast is the conditional expectation of the complement forecast. The function $\chi$ is convex, since $\chi''(x)/[-h''(x)]=0.09x/(1-0.91x)$ for $0<x<1$; also $\chi(0)=\chi'(0+)=0$. Conditional Jensen yields $0\le\psi\le0.158$. This argument uses the optional path, for every family in the statement.
\end{proof}

\paragraph{The paired score and the count reserve.}
We use the constants of Appendix~\ref{app:lower-bands}, explicitly
\begin{gather*}
 (w_2,w_3)=(0.03,0.97),\quad a_j=2^{-j},\quad A=\sum_{j=2}^3 w_j h(a_j)/\ln2,\\
 M=B-A,\quad D_a=A-0.12875,\quad \beta=B+L-(2A-1),\quad d_h=0.50\theta/(rL).
\end{gather*}
We use $\lambda=2^{-104}\lfloor 2^{104}(0.745)\rfloor$, the fixed slope of Appendix~\ref{app:adjacent-bands}. Let $\mu$ be the law of $Q$. In the independent fine pair $Q,Q'$ put $p=QQ'$, $t=Q+Q'-2p$, $u=1-p$, and $v=t/u$ at $p<1$. The count history $J=K_{<i}$ gives $(\widehat p,\widehat t)=\E[(p,t)\mid J]$, $\widehat v=\widehat t/(1-\widehat p)$, and
\[
 g=g_i^K=\E \KLb(p\Vert\widehat p),
\]
with $\KLb$ the Bernoulli relative entropy; the last equality follows from $g=\E h(\widehat p)-\E h(p)$ in \rec{e4e3eeea57013edc}. Terms with zero weight $u$ or $1-\widehat p$ are zero. Let
\begin{align*}
 W_\lambda(p,t)&=\sum_j w_j h(p+a_j t)-Au h(t/u)-\lambda t,\\
 \phi_\lambda(p)&=\min_{2\sqrt p(1-\sqrt p)\le t\le1-p}W_\lambda(p,t),
\end{align*}
with endpoint value $0$ at $p=1$, $t=0$. For $p<1$, let $V(p)$ be the minimizing $t/(1-p)$, and set $V(1)=1$. The exact count reserve is
\[
 \mathcal C^{\rm ct}=Mg+\E[W_\lambda(\widehat p,\widehat t)-\phi_\lambda(p)].
\]
The proof of Appendix~\ref{app:adjacent-bands}, using the count gap, gives
\[
 \mathcal C^{\rm ct}\ge c g+\gamma_{\rm ct}O,
 \qquad\text{where}\quad c=8.14,\quad \gamma_{\rm ct}=2D_a,\quad
 O=\E(1-\widehat p)(\widehat v-V(\widehat p))^2,
\]
as well as concavity of $\phi_\lambda$ on $[0,1]$. These statements hold at $\lambda$ with the observation $J$.

We next bound $V$; these bounds also control the rounding below. At an interior optimizer write $w_j^*=p+a_j(1-p)V$ and
\[
 G(p,V)=\sum_jw_ja_jh'(w_j^*)-A h'(V)-\lambda .
\]
The implicit equation is $G(p,V(p))=0$.

\begin{lemma}[Bounds on the minimizer]\label{lem:c9-V}
Put $l=0.69$, $h_*=0.824$, $D_*=D_a/[l(1-l)]$, $c_1=l/8$ and $\bar a=0.12875$.
\begin{enumerate}
\item The interior solution of $G(p,V(p))=0$ increases in $p$, and the minimizer switches only once from the interior to the lower edge. The interior has $p<0.49$ and $0.69<V<0.824$.
\item On the interior, $V'\le\bar a/(c_1D_*)<0.76$, $|V''|<16$ and $dV(z^2)/dz<0.84$. On the edge, where $V(p)=2\sqrt p/(1+\sqrt p)$ with $\sqrt p>0.55$, the same three bounds hold.
\item The map $z\mapsto V(z^2)$ is nondecreasing and $0.84$-Lipschitz.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $w_j^*\ge a_jV$ and $1-w_j^*=u(1-a_jV)$,
\[
 G_p=-\sum_j\frac{w_ja_j}{u w_j^*},\quad G_V\ge\frac{D_a}{V(1-V)},\quad
 G_{pV}=\sum_j\frac{w_ja_j^2}{(w_j^*)^2}.
\]
In particular the interior solution increases. The single switch from interior to lower edge is as in the proof of Appendix~\ref{app:adjacent-bands}. At $p=0$, $G(0,0.69)<0$. The edge slope minus $\lambda$ is negative at $\sqrt p=0.55$ and positive at $\sqrt p=0.70$. These strict signs are checked in the replay below. Hence the interior has $p<0.49$, $0.69<V<0.824$; the upper bound uses continuity and the edge value $2(0.70)/(1+0.70)<0.824$. On the interior $u w_j^*\ge 0.69/8$ since, at fixed $V$, the quadratic $u(p+a_juV)$ is concave in $p$ and its endpoint values on $[0,0.49]$ are at least $0.69/8$. Differentiation also gives
\begin{gather*}
 G_{pp}\le \bar a/c_1^2,\quad G_{pV}\le 1/l^2,\\
 G_{VV}\le A(2h_*-1)/[h_*(1-h_*)]^2+\bar a/[l(1-h_*/4)]^2 .
\end{gather*}
For the first bound use $\partial_p(uw_j^*)=1-2w_j^*$; for the last use the channel numerator bounded by $w_j a_j^3$ and denominator $(w_j^*)^2(1-a_j V)^2$. The checks evaluate $V'\le\bar a/(c_1D_*)<0.76$ and
\[
 |V''|\le (|G_{pp}|+2|G_{pV}|\,|V'|+|G_{VV}|\,|V'|^2)/D_*<16
\]
with the specified upper bounds. Also $u\ge 0.51$ and $w_j^*\ge c_1+(1-c_1)p$, so
\[
 \frac{dV(z^2)}{dz}\le
 \frac{2\bar a}{0.51 D_*}\frac{z}{c_1+(1-c_1)z^2}
 \le \frac{2\bar a}{D_*\sqrt{c_1(1-c_1)}}<0.84 .
\]
The middle step uses the maximum $1/[2\sqrt{c_1(1-c_1)}]$ of the displayed rational function and $2\cdot0.51>1$. On the edge $V(p)=2\sqrt p/(1+\sqrt p)$, with $\sqrt p>0.55$; its first two derivatives in $p$, and its derivative in $\sqrt p$, give the same three bounds, as checked in the set-up run of the replay. Thus $z\mapsto V(z^2)$ is nondecreasing and $0.84$-Lipschitz.
\end{proof}

\begin{lemma}[A count-only payment]\label{lem:c9-count}
Let $f(p)=\min(1,a_f+b_f\sqrt p)$ with $a_f,b_f\ge0$ be a selected forecast function, and let $0<\gamma_f\le1$ and $0<\sigma_f\le1$. Put $u_*=0.84$ and $b_*=\max(b_f,u_*)$, and let $D_f$ be the largest eigenvalue of the real symmetric matrix
\[
 \begin{pmatrix}
 1/\gamma_{\rm ct}&u_*/\sqrt{c\gamma_{\rm ct}}\\
 u_*/\sqrt{c\gamma_{\rm ct}}&(b_*^2+u_*^2)/c
 \end{pmatrix}.
\]
Set $\alpha$ to the directed dyadic lower endpoint of $\sigma_f(1-\gamma_f)/D_f$, and $\beta_f=\alpha/\gamma_f$. Then
\begin{equation}\label{eq:c9-3}
\begin{gathered}
 \mathcal C^{\rm ct}\ge\E G_f(Q,Q'),\\
 G_f(x,y)= (1-p)[\alpha(v-V(p))^2-\beta_f(v-f(p))^2],\quad p=xy,\ t=x+y-2xy .
\end{gathered}
\end{equation}
The value of $G_f$ is $0$ at $(x,y)=(1,1)$.
\end{lemma}
\begin{proof}
Work in the squared norm $\|a\|^2_u=\E(1-p)a^2$ and let $\Pi$ be its orthogonal projection onto $J$-measurable functions. The projection of $v$ is precisely $\widehat v$, since $\E[(1-p)v\mid J]=\widehat t$ and $\E[1-p\mid J]=1-\widehat p$. Define $T_{\rm spl}=\|v-V(p)\|_u^2$ and $A_f=\|v-f(p)\|_u^2$. Jensen for the logarithm implies
\[
 \KLb(p\Vert\widehat p)\ge -2\ln\bigl(\sqrt{p\widehat p}+\sqrt{(1-p)(1-\widehat p)}\bigr),
\]
which is at least $(\sqrt p-\sqrt{\widehat p})^2$ by $-\ln x\ge 1-x$. Hence $\|\sqrt p-\sqrt{\widehat p}\|_u^2\le g$. Both $f(z^2)$ and $V(z^2)$ are nondecreasing, by Lemma~\ref{lem:c9-V} for the latter, so their difference is $b_*$-Lipschitz. Comparison with the $J$-measurable value $f(\widehat p)-V(\widehat p)$ gives
\[
 \|(I-\Pi)(f(p)-V(p))\|_u\le b_*\sqrt g .
\]
Also $\|\Pi(v-V(p))\|_u\le\sqrt O+u_*\sqrt g$, by adding and subtracting $V(\widehat p)$ and using contraction of the projection. Decompose $v-V(p)$ as
\[
 (I-\Pi)(v-f(p))+(I-\Pi)(f(p)-V(p))+\Pi(v-V(p)).
\]
The last two terms are orthogonal, and the first has norm at most $\sqrt{A_f}$. It follows that
\[
 (\sqrt{T_{\rm spl}}-\sqrt{A_f})_+^2\le b_*^2 g+(\sqrt O+u_*\sqrt g)^2
 \le D_f(\gamma_{\rm ct}O+c g),
\]
where $D_f$ is the eigenvalue in the statement. Here $z_+=\max(z,0)$. For $0<\gamma_f\le1$,
\[
 (\sqrt T-\sqrt A)_+^2\ge(1-\gamma_f)T-(1/\gamma_f-1)A\qquad\text{for }T,A\ge0:
\]
when $T\ge A$ their difference is $(\sqrt{\gamma_f T}-\sqrt{A/\gamma_f})^2$, and when $T<A$ the right side is nonpositive. With $\alpha$ and $\beta_f$ as in the statement, the bound $\mathcal C^{\rm ct}\ge c g+\gamma_{\rm ct}O$ now gives \eqref{eq:c9-3}. The program evaluates the two-by-two eigenvalue by its formula and multiplies according to the definition of $\alpha$.
\end{proof}

For parameter rows with no forecast function we use $G_f=0$, which is justified by $\mathcal C^{\rm ct}\ge0$. The two quadruples $(a_f,b_f,\gamma_f,\sigma_f)$ used below are
\[
 (0.55,0.9,0.84,0.6)\qquad\text{and}\qquad(0.4,1.2,0.82,1).
\]

For the common group, fix a slope $b$ with $0\le b\le k$, to be selected in the finite table of parameter rows below, and put $k_b=k-b$ and $F_b(p)=h(p)-k_bp$. Let $\mu_C$ denote the law of the late forecast conditional on the copied word and its public cut $C$; let $m_C$ be its mean. The distribution of $C$ here includes the averaging over the cut in $\langle\cdot\rangle_i$. Write $d_0=h(s^2)-h(s)$, $r_0(m)=h(\theta m+rm^2)-\theta h(m)-rh(m^2)$, and
\begin{align*}
 C_\lambda(m)={}&-(B+L)d_0+L[r_0(m)-r_0(s)]-\sum_j w_j h(s^2+2a_js(1-s))\\
 &+h(s)+d+2m(1-m)(\lambda-A\ln2).
\end{align*}

\begin{lemma}[Lower bound for the paired score]\label{lem:c9-score}
With the notation above, the following hold on the fixed late record.
\begin{enumerate}
\item The unpriced common term
\[
 L[\langle u_i^C-k v_i^C-d_h\E_X(0.09-m_i^C)_+\rangle_i]+(L/r)j_\theta(m,\zeta_i)
\]
is exactly
\begin{equation}\label{eq:c9-4}
 L\big[k_b m^2+\E_C\iint F_b(xy)\,d\mu_C(x)d\mu_C(y)
          -d_h\E_C(0.09-m_C)_+-d_s(b)\big]+Q_i^{\rm rank}(b).
\end{equation}
\item The rank reserve $Q_i^{\rm rank}(b)$ is nonnegative.
\item The paired score satisfies
\begin{equation}\label{eq:c9-5}
\begin{aligned}
P_i^{\rm pair}\ge{}& C_\lambda(m)-\beta e+
   \E_{\mu^2}[M h(xy)+\phi_\lambda(xy)+G_f(x,y)]\\
 &+L\big[k_bm^2+\E_C\E_{\mu_C^2}F_b(xy)-d_h\E_C(0.09-m_C)_+-d_s(b)\big]\\
 &+Q_i^{\rm rank}(b)+\mathcal R_i^{\rm all}+\eta_A .
\end{aligned}
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
As in \rec{e4e3eeea57013edc}, the average of the one-arm laws $\mu_C$ is $\mu$, the common product uses two independent draws conditional on the same $C$, and $\E_C m_C^2=m^2+\zeta_i$. This gives the identity of the first claim. The rank reserve is nonnegative by the mean monotonicity in \rec{551e6481e090b404} and the definition of the conjugate $d_s(b)$; here $\zeta_i\le m(1-m)\le s(1-s)$. The exact expansion for the fixed slope in Appendix~\ref{app:adjacent-bands} (the change in slope cancels using $\E\widehat t=2m(1-m)$), \eqref{eq:c9-3}, and \eqref{eq:c9-4} now give \eqref{eq:c9-5}.
\end{proof}

All count forecasts in \eqref{eq:c9-3} are evaluated at the late record. In particular the term $\mathcal R_i^{\rm all}$ in \eqref{eq:c9-5} contains both $(0.03,0.97)$ pool returns on their full receipt, as well as the independent and common receiving terms. The quantity $\eta_A$ includes the exact early pairing, its stopped trace, and its early receiver.

\begin{proof}[Proof of Proposition~\ref{prop:c9-main}]
We bound from below the scalar part of \eqref{eq:c9-5}, that is, its right-hand side without the last line $Q_i^{\rm rank}(b)+\mathcal R_i^{\rm all}+\eta_A$.

\medskip\noindent\emph{Step 1: normalization at the least admissible mean.}
For a closed fit tile $[q_l,q_h]$, let $m_0$ be the dyadic with integer numerator equal to the larger of the directed lower numerators for $s$ and $0.295/A_0(q_l)$ at denominator $2^{104}$. Since $q\ge q_l$, $e>0.295$ and $m\ge s$, the mean $m$ is at least $m_0$. For each $m'\in[m_0,m]$ multiply the positive part of every law $\mu_C$ by $m'/m$, supplying the balancing probability at zero. These are probability laws, with the same label weights. They induce this same dilution of $\mu$, preserve the size-biased law $\nu(dx)=x\mu(dx)/m$ for positive $x$, and preserve $e/m=A_0(q)$ and the feature numerator divided by the mean. In the normalized scalar part of \eqref{eq:c9-5}, divided by $(m')^2$, the common product energy and the term $k_b(m')^2$ are constant: $F_b(0)=0$ and each common product of two positive draws scales quadratically. The hinge has the monotonic direction because, for $a,x\ge0$ and $0\le\rho\le1$,
\[
 (a-\rho x)_+\ge\rho^2(a-x)_+ .
\]
The normalized negative conjugate is nondecreasing since $d_s(b)\ge0$ by taking variance zero.

The same quadratic scaling applies to $M h(p)+\phi_\lambda(p)-\phi_\lambda(0)$. For the rest of the independent part, the derivative in $m'$ after normalization, times $(m')^3$, is at least $3.518256969615$ before the $G_f$ correction. The set-up run of the replay encloses
\[
 m'C_\lambda'(m')-2[C_\lambda(m')+\phi_\lambda(0)]+\beta m'A_0(0.870)
\]
on $96$ consecutive closed cells covering the permitted means, and $q\le0.85635<0.870$. For the correction, write its expectation as
\[
 G_f(0,0)+2m'\int\frac{G_f(x,0)-G_f(0,0)}{x}\,d\nu(x)+(m')^2\,c_f
\]
for a constant $c_f$ independent of $m'$, by expanding the diluted measure as a constant atom at zero plus a signed measure linear in $m'$. The identity follows by expanding the product of those two measures. Since $f(0)=a_f$, we have $G_f(0,0)\le\alpha$ and
\[
 G_f(x,0)-G_f(0,0)=2(\beta_f a_f-\alpha V(0))x-(\beta_f-\alpha)x^2.
\]
The contribution to the derivative numerator is at least $-2\alpha-4m'\beta_f a_f>-1.2$, using the replayed bounds $\alpha<0.30$, $\beta_f<0.35$, $a_f<0.65$ and $m'\le0.640$. The scalar part of \eqref{eq:c9-5} normalized by the square of the mean is therefore nondecreasing from $m_0$ to $m$. In particular a positive strict lower bound at $m_0$ holds also at $m$. The rank reserve and all receiving and early quantities in \eqref{eq:c9-5} are still the terms at the observed mean $m$ and the observed record.

\medskip\noindent\emph{Step 2: conditional rounding.}
At $m_0$ round every draw independently to the two adjacent nodes, keeping its conditional mean. For integer $N$, use the nodes
\[
 x_j=2^{-104}\lfloor 2^{104}j^2/(2N^2)\rfloor,\qquad 0\le j\le N,
\]
their reflections $1-x_j$, and a single copy of $1/2$. Use this same rule within each diluted common cell. The global rounded one-arm law $\mu^\#$ is the average of the rounded common laws. Its mean is $m_0$; every common mean is unchanged by rounding. For each grid cell, the difference of entropy from its chord is between zero and a directed upper bound $\delta_h$. A tangent of $h$ at the trial point of the replay bounds this difference above on the whole cell: after subtracting the chord, the tangent bound is affine and its maximum is bounded by interval arithmetic. The sum of the entropy and convex feature losses therefore gives two enclosures
\begin{equation}\label{eq:c9-6}
 m_0 A_0(q_h)-\varepsilon_h\le e^\#\le m_0 A_0(q_l),\qquad
 m_0\psi_l\le f^\#\le m_0\psi_h+\varepsilon_\chi,
\end{equation}
for a closed feature tile $[\psi_l,\psi_h]$, where $e^\#=\int h\,d\mu^\#$ and $f^\#=\int\chi\,d\mu^\#$. Here $\varepsilon_h$ is the greatest cell bound $\delta_h$. The upper feature chord gap on a cell ending at $z$ is at most $\delta_h\cdot 0.09z/(1-0.91z)$: compare second derivatives on the cell, using $\chi''/(-h'')$ and the two endpoints of the chord. The greatest such bound gives $\varepsilon_\chi$. These arguments include endpoint cells by continuity.

The common $F_b(xy)$ and $\phi_\lambda(xy)$ give nonnegative gains in the direction of a lower bound after rounding, by separate concavity in each rate. For $M h(xy)$, the curvature ratio to $h(x)$ on a cell ending at $z$, with the other arm $y$ fixed, is
\[
 y(1-x)/(1-xy)\ge y(1-z)/(1-yz).
\]
Thus for one-arm rounding the product entropy decrease at $x$ is bounded below by that ratio times the one-arm entropy decrease. Averaging the other arm, which is independent with mean $m_0$ before and after either step, and applying Jensen to the convex function $y\mapsto y(1-z)/(1-yz)$, the ratio is bounded below by $s_{\rm lo}(1-z)/(1-s_{\rm lo}z)$, where $s_{\rm lo}=2^{-104}\lfloor 2^{104}s\rfloor$. At $z=1$ the claimed lower bound is zero. Both steps therefore allow the net entropy penalty to be bounded, per draw before rounding, by
\[
 \delta_h\big[\beta-2M s_{\rm lo}(1-z)/(1-s_{\rm lo}z)\big]_+ .
\]
The program encloses this using its interval for $s$, which includes $s_{\rm lo}$.

For the rows with a forecast function let $S_j=(1-p)j(p)^2-2t j(p)$ for $j=V,f$. Then
\[
 G_f=-(\beta_f-\alpha)t^2/(1-p)+\alpha S_V-\beta_f S_f .
\]
The first term is separately concave: $t^2/u$ is convex for $u>0$ as a function of the affine arguments $(t,u)$, with continuous endpoint $0$ at $(x,y)=(1,1)$ since $0\le t\le u$. For $y$ fixed let derivatives be in $x$, with $p'=y$ and $t'=1-2y$. For a twice differentiable branch of $j(p)$ write its composed derivatives as $j_x,j_{xx}$. Then
\[
 S_j''=2u j_x^2-4(y j+t')j_x+2(uj-t)j_{xx}.
\]
Using $|y V+t'|\le1$, $|uV-t|\le1$ and the derivative bounds of Lemma~\ref{lem:c9-V}, we get $S_V''\le 2(0.76)^2+4(0.76)+2(16)<37$. At an optimizer switch the slope jump of $V$ is nonnegative, since the edge branch crosses the interior solution from below, and $uV\le t$ at the switch, since $t\ge2\sqrt p(1-\sqrt p)$. The slope jump of $S_V$ is therefore nonpositive. Its one-arm chord error in the required direction is at most $37 w^2/8$ for cell width $w$.

For $-S_f$ on the unclipped branch its second derivative is exactly
\[
 \frac{b_f\sqrt y(a_f-y)}{2x^{3/2}}
 +\frac{3b_f\sqrt y[1-(2-a_f)y]}{2\sqrt x}+2b_f^2y^2 .
\]
The last positive term is absorbed by the negative $y^{3/2}$ term, since there $1/\sqrt x\ge b_f\sqrt y/(1-a_f)$ and $3(2-a_f)/[2(1-a_f)]>2$. Hence an upper bound, also nonnegative on the constant clipped branch, is
\[
 \frac{b_f\sqrt y(a_f-y)_+}{2x^{3/2}}+\frac{3b_f}{2\sqrt x}+\frac{b_f^2}{2}.
\]
Maximize $\sqrt y(a_f-y)_+$ by taking $y=a_f/3$. Integration against the chord gives the gaps for $-\sqrt x$, $x^{3/2}$, $x^2$ with coefficients
\[
 2b_f(2a_f/3)\sqrt{a_f/3},\qquad 2b_f,\qquad b_f^2/4,
\]
respectively. The first chord gap over endpoints $l,z$ is $(\sqrt z-\sqrt l)^2/[4(\sqrt z+\sqrt l)]$, obtained by maximizing $\sqrt x$ minus its chord. For the second, the program uses $3w^2/(32\sqrt l)$ if $l>0$, and $z\sqrt z$ if $l=0$, by the second derivative bound or the endpoint range. The third gap is $w^2/4$. At the clip $xy=p_c=((1-a_f)/b_f)^2$, the upward derivative jump of $-S_f$ is
\[
 b_f^2(y-p_c)(1-y)/(1-a_f).
\]
This follows by using the unclipped derivative $b_f^2 y/[2(1-a_f)]$ and $u-t=(1-x)(1-y)$ at $f=1$. On the cell the jump is bounded by maximizing the quadratic in $y$ on the possible range $[p_c/z,p_c/l]\cap[0,1]$, with the upper restriction dropped at $l=0$. The replay encloses this using the projection of $(1+p_c)/2$ onto the enlarged interval. A jump of size $J_+$ contributes at most $J_+ w/4$ to the chord gap, by subtracting $J_+(x-x_c)_+$ for the clip point $x_c$ and using the chord gap of this hinge. These bounds extend at $y=0$ and $x=0$ by continuity.

The replay sums the two one-arm penalties, with coefficients $\alpha,\beta_f$ on these two count bounds and the net entropy charge just derived. It uses a linear upper cost $a_j^{\rm loss}$ on $\mu^\#$, charging every grid endpoint the maximum cost of its incident cells. This dominates the cell penalty even conditional on the rate before rounding and includes both one-arm rounding steps.

\medskip\noindent\emph{Step 3: finite common price and quadratic objective.}
At each selected pair $(b,t_+)$ the replay gives $k_b>0$ and $t_+^2<F_b(0.4)$, and initializes two nonnegative lists $r_\pm(x)$ from the two roots $t_+$ and $\sqrt{t_+^2-0.09d_h}$. The proof uses the following independently checked condition on the final lists:
\begin{equation}\label{eq:c9-7}
 r_\pm(x)+r_\pm(y)\ge\sqrt{[F_b(x^2)+F_b(y^2)-2F_b(xy)]_+}
 \quad\text{for every grid pair }x,y .
\end{equation}
Floating-point improvement of the proposed lists is followed by verification using directed entropy and products. The diagonal expression in the square root is zero on a repeated node. At a fixed mean the iid $F_b$ product energy is concave in the weights: expand
\[
 h(p)=-p\ln p+p-\sum_{j\ge2}p^j/[j(j-1)];
\]
the logarithmic term has iid expectation $-2m_0\int x\ln x\,d\mu^\#$ at mean $m_0$, and the other nonlinear terms are negatives of squared moments. The same argument holds at any fixed common-cell mean. Hence the energy minus a linear price is minimized, at fixed mass and mean, on one- and two-rate laws, which are the only possible vertex supports. For two nodes with masses $a,1-a$, the difference between the energy and the linear price with entries $F_b(x^2)-r_\pm(x)^2$ is at least $[a r_\pm(x)-(1-a) r_\pm(y)]^2$ by \eqref{eq:c9-7}. In a rounded common cell choose the plus list if its diluted mean is at least $0.09$ and the minus list otherwise, so the latter price includes $d_h(x-0.09)$ per rate to account exactly for the hinge. Thus the term in \eqref{eq:c9-5} after rounding is bounded below using the global linear common price
\begin{equation}\label{eq:c9-8}
 a_j^{\rm com}=\min\{F_b(x_j^2)-r_+(x_j)^2,\ F_b(x_j^2)-r_-(x_j)^2+d_h(x_j-0.09)\}.
\end{equation}
The term $L[k_bm_0^2-d_s(b)]$ remains in the constant. The directed conjugate evaluation uses the formula and derivative bisection of Appendix~\ref{app:adjacent-bands}, with endpoint signs checked for each slope.

At the rounded nodes take $K_g$ to be the matrix of $M h(xy)+\phi_\lambda(xy)+G_f(x,y)$, or the same with the polynomial lower support $\mathcal P(p)$ of Appendix~\ref{app:adjacent-bands} in place of $\phi_\lambda$, according to the recipe of the parameter row. The set-up run replays the proof of that support on $67$ closed product cells with slack greater than $0.000018849872$; the program uses its exact listed coefficients and $\lambda$. To evaluate an exact-$\phi_\lambda$ entry, for an interval of products it encloses the optimal $v=V(p)$ by the directed derivative residual at a numerical trial $v$: the unconstrained root lies within the one-sided distances $[G(p,v)]_+/(4D_a)$ below and $[-G(p,v)]_+/(4D_a)$ above, using $G_V\ge 4D_a$. The constrained root is the maximum of the unconstrained root and $2\sqrt p/(1+\sqrt p)$. A certified nonnegative edge derivative gives the edge directly. Substitution in $W_\lambda$ encloses the minimum; the endpoint $p=1$ is evaluated as zero. The same optimizer enclosure serves $G_f$ on all rows with a forecast function. The numerical trial is used only to make the checked derivative residual small.

If $G_f=0$ the polynomial version suffices, and $w^{\mathsf T}K_gw$ is concave in the grid weights $w$ at fixed mean $m_0$, by the negative moment series checked in Appendix~\ref{app:adjacent-bands}. Otherwise, let $P$ denote the exact orthogonal projection off the span of the constant and rate vectors of the grid. The directed matrix arithmetic in the replay certifies
\begin{equation}\label{eq:c9-9}
 PK_gP=-NN^{\mathsf T}+UU^{\mathsf T}+E,\qquad \max_{j,l}|E_{jl}|\le\rho_g.
\end{equation}
The names $N,U$ in \eqref{eq:c9-9} denote arrays of fixed exact binary64 values, produced by a numerical eigendecomposition and then checked without using its accuracy. The projection is
\[
 I-\mathbf1\mathbf1^{\mathsf T}/n_g-cc^{\mathsf T}/(c^{\mathsf T}c),
\]
with $n_g$ grid nodes and $c$ the rate vector minus its ordinary average. The interval check encloses the projection, both Gram products, and every entry of the residual by directed multiplication and addition. For any probability vector $w$, $w^{\mathsf T}Ew\ge-\rho_g$. Its projection $v_m=(I-P)w$ depends only on mass and mean. For the fixed grid anchor $a$ used in the program, take masses $0.17,0.32,0.51$ represented by binary64 values at the nodes nearest $0.08,0.30,0.98$. The identity $\|U^{\mathsf T}(w-a)\|^2\ge0$ gives
\begin{equation}\label{eq:c9-10}
\begin{aligned}
 w^{\mathsf T}K_gw\ge{}& -\|N^{\mathsf T}w\|^2+
 2w^{\mathsf T}(K_gv_m+UU^{\mathsf T}a)\\
 &-v_m^{\mathsf T}K_g v_m-a^{\mathsf T}UU^{\mathsf T}a-\rho_g .
\end{aligned}
\end{equation}
This is concave in $w$ and the replay uses the same interval matrix $K_g$ in the linear and constant terms. The three replayed Gram residuals, respectively for grid subdivisions $75$, $92$, and $61$ with forecast functions, are bounded above by
\[
 6.399\cdot10^{-13},\qquad 8.005\cdot10^{-13},\qquad 5.305\cdot10^{-13}.
\]

The objective bounded by evaluating vertices is the right scalar of \eqref{eq:c9-5} at $m_0$ after \eqref{eq:c9-6}--\eqref{eq:c9-8}, after the cost $\sum_j w_j a_j^{\rm loss}$ is subtracted, and with either the polynomial quadratic or \eqref{eq:c9-10}. It includes the site term $-\beta e^\#$, the linear common price $L\sum_j w_j a_j^{\rm com}$, and the constant $C_\lambda(m_0)+L[k_b m_0^2-d_s(b)]$. In the feature band $[0.154,0.158]$, use this same grid with $N=92$ and the same per-fit-tile mean $m_0$ for both halves of each of the two middle fit tiles $[0.8525,0.85560]$, $[0.85560,0.85585]$. In the half where $M_2^\#=\sum_j w_jx_j^2\le0.516$, add $0.95(M_2^\#-0.516)$ to the polynomial objective without forecast function, using $(b,t_+)=(0.280,0.445)$. In the half where $M_2^\#\ge0.516$, add $-0.15(M_2^\#-0.516)$ to the exact-envelope objective with forecast function, using $(b,t_+)=(0.300,0.427)$. Each added term is nonpositive on the chosen branch and affine in $w$; hence it suffices to verify the respective lower objectives on the whole polytope with \eqref{eq:c9-6}. The choice depends only on the same rounded law at the same comparison mean. Mean transfer as in Step~1 is then applied with the chosen $b$ and $G_f$ held fixed.

\medskip\noindent\emph{Step 4: vertex exhaustion.}
The polytope of grid weights uses nonnegative probabilities, mass one, mean $m_0$, and the two closed interval constraints \eqref{eq:c9-6}. By the support-count argument of \rec{e4e3eeea57013edc} (see also Section~\ref{sec:analytic}), each vertex has at most two rates if both moments are slack, at most three if one is constrained at a boundary, and at most four if both are constrained. Each endpoint pair $x_i<x_l$ must bracket $m_0$, and the replay checks that $m_0$ is strictly between consecutive grid nodes. For two outer endpoints, interpolate to mean $m_0$, giving outer masses $w_i^0,w_l^0$, entropy $e_0$, and feature $f_0$. For every interior node $x_j$, replacing its interpolant in these endpoints by unit mass at $x_j$ changes entropy by the positive chord gap $h_j$ and feature by the negative of the positive gap $f_j$. Thus all candidates for these endpoints have
\[
 e=e_0+\sum_j w_j h_j,\qquad f=f_0-\sum_j w_j f_j .
\]
The program discards these endpoints only if directed bounds show $e_0$ above the entropy band or $f_0$ below the feature band. For a support of three nodes it tries each interior node and entropy boundary, using $w_j=(e-e_0)/h_j$ and checking the feature interval, and each feature boundary with $w_j=(f_0-f)/f_j$ and checking the entropy interval. For a support of four nodes it tries every pair of interior nodes $j<k$ and each combination of moment endpoints. Set $r_j=f_j/h_j$, $r_k=f_k/h_k$, $E_*=e-e_0$ and $F_*=f_0-f$. The candidate masses are, as in \eqref{eq:four-weights},
\[
 w_j=\frac{r_kE_*-F_*}{(r_k-r_j)h_j},\qquad
 w_k=\frac{F_*-r_jE_*}{(r_k-r_j)h_k}.
\]
The program checks $h_j,f_j,r_k-r_j>0$ by directed bounds whenever those quantities are used; its preliminary feasibility screen uses $r_jE_*\le F_*\le r_kE_*$ with $E_*,F_*\ge0$, which is necessary for positive weights. Each outer mass is reduced by the interior masses times their interpolation weights at the two outer nodes. A candidate with probability or band enclosures overlapping feasibility is evaluated with directed arithmetic, so all feasible vertices are covered, including equalities at interval endpoints. The linear and quadratic objectives are evaluated term by term, enclosing probabilities after intersection with $[0,1]$. All scalar logarithms and square roots are bounded at the fixed-point scale; the array arithmetic rounds elementary operations outwards using adjacent binary64 values. The numerical eigendecomposition and list improvement are proposals verified by \eqref{eq:c9-7} and \eqref{eq:c9-9}.

\medskip\noindent\emph{Step 5: replay and conclusion.}
\begin{computation}
The following six commands, run from the calculation directory, perform the directed checks used in this subsection.
\begin{itemize}
\item \code{python computation/sub49_optional_finish_038880.py --setup}
\item \code{python computation/sub49_optional_finish_038880.py 63 0 1 2 3 4 5 6 7 8 9 10 11 12 13 14 15 16 17 18 20 21 --require}
\item \code{python computation/sub49_optional_finish_038880.py 75 --predictor=.55,.9,.84,.6 --custom .85557 .85635 .149 .154 .305 .414 --require}
\item \code{python computation/sub49_optional_finish_038880.py 92 --batch .8525,.85560,.154,.158,.280,.445,.95,.516 .85560,.85585,.154,.158,.280,.445,.95,.516 --require}
\item \code{python computation/sub49_optional_finish_038880.py 92 --predictor=.4,1.2,.82,1 --exact-phi --batch .8525,.85560,.154,.158,.300,.427,-.15,.516 .85560,.85585,.154,.158,.300,.427,-.15,.516 --require}
\item \code{python computation/sub49_optional_finish_038880.py 61 25 --count --require}
\end{itemize}
\end{computation}

For the grid-$63$ rows the fit cuts are $0.844,0.848,0.8525,0.85557,0.85635$, except when superseded by the explicit second-moment or tail grids. In order across those four fit tiles, the grid-$63$ contacts $(b,t_+)$ by feature band are as follows.
\begin{center}
\begin{tabular}{@{}lllll@{}}
\toprule
Feature band & 1 & 2 & 3 & 4\\
\midrule
$[0,0.112]$ & $(0.119,0.411)$ & $(0.125,0.405)$ & $(0.133,0.400)$ & $(0.133,0.398)$\\
$[0.112,0.125]$ & $(0.143,0.428)$ & $(0.140,0.417)$ & $(0.142,0.410)$ & $(0.142,0.410)$\\
$[0.125,0.140]$ & $(0.208,0.439)$ & $(0.207,0.430)$ & $(0.205,0.422)$ & $(0.205,0.422)$\\
$[0.140,0.149]$ & $(0.297,0.435)$ & $(0.287,0.424)$ & $(0.285,0.419)$ & $(0.285,0.419)$\\
$[0.149,0.154]$ & $(0.304,0.426)$ & $(0.304,0.420)$ & $(0.303,0.414)$ & grid 75\\
$[0.154,0.158]$ & $(0.309,0.435)$ & $(0.314,0.418)$ & moment/tail & moment/tail\\
\bottomrule
\end{tabular}
\end{center}
The last grid-$61$ tail has $(b,t_+)=(0.310,0.416)$, and uses the forecast function with quadruple $(0.4,1.2,0.82,1)$ and the polynomial envelope. The grid-$75$ contact and forecast function are specified by the third command. Each replay exits with its requirements satisfied. The following table gives conservative lower bounds from the directed minimizations.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Closed feature and fit region & Lower bound\\
\midrule
$[0,0.112]$, all fits & $0.00084993$\\
$[0.112,0.125]$, all fits & $0.00069085$\\
$[0.125,0.140]$, all fits & $0.00248814$\\
$[0.140,0.149]$, all fits & $0.00254622$\\
$[0.149,0.154]$, $q\le 0.85557$ & $0.00043998$\\
$[0.149,0.154]$, $q\ge 0.85557$ & $0.00045427$\\
$[0.154,0.158]$, $q\le 0.8525$ & $0.00108832$\\
$[0.154,0.158]$, $0.8525\le q\le 0.85560$, low/high $M_2^\#$ & $0.00144519,\ 0.00073642$\\
$[0.154,0.158]$, $0.85560\le q\le 0.85585$, low/high $M_2^\#$ & $0.00232143,\ 0.00131269$\\
$[0.154,0.158]$, $0.85585\le q\le 0.85635$ & $0.00321204$\\
\bottomrule
\end{tabular}
\end{center}
In particular, the smallest printed lower endpoint before rounding the displayed table down is $+0.000439984700$ (grid $63$, row $18$, with $3{,}436{,}550$ candidate vertices); the gap between it and $0.00043998$ exceeds the last decimal place of the printed replay. The outer/middle cut endpoints are shared closed endpoints, both halves of each second-moment split cover equality, and the six feature bands cover all of $[0,0.158]$. Therefore each needed scalar lower bound at $m_0$ is strictly above $0.00043998$. The mean transfer in Step~1 and insertion into \eqref{eq:c9-5} give the asserted inequality on the late record. Nonnegativity of $\mathcal R_i^{\rm all}$ and $\eta_A$ is part of Appendix~\ref{app:outer-domain}, and the nonnegativity of the rank reserve was proved with \eqref{eq:c9-4} in Lemma~\ref{lem:c9-score}.
\end{proof}

\section{Computer-assisted verification}\label{app:replay}

The certified comparisons of Appendix~\ref{app:details} are finite computations
in directed (outward-rounded) arithmetic. Their inputs, their source code and
their recorded outputs are collected in the \code{anc/} directory of the source ZIP.
This appendix describes these files, the arithmetic conventions, the six groups
of terminal comparisons and the way to repeat them, and the finite exhaustion
used in the last interval.

Each Python script keeps its own precision, parameter boxes and finite-support
coverage test. The numerical output bounds a mathematical quantity only in the
region specified by the corresponding derivation in Appendix~\ref{app:details}.

The calculation directory is \code{anc/}. Local paths in the calculation
commands and the proof records are relative to that directory.
\begin{itemize}
\item The file \code{proof/records.json} indexes the twelve records printed in
 Appendix~\ref{app:details}, the forty supplementary records cited as [S$n$],
 and the records they cite, directly or indirectly. Its \code{records} object maps each 16-digit hexadecimal identifier to a
 JSON filename in the same directory. In that file, the identifier gives
 the statement, proof, cited record identifiers, and published sources.
 The fields \code{appendix_records} and \code{supplementary_records} identify
 the records cited directly in the paper.
\item The directory \code{computation/} contains the eighteen calculation
 scripts named in the text, the seven JSON inputs for the terminal checks, and
 additional parameter files and tables. The other calculation scripts are
 grouped by subject in \code{programs/}. Each section is labeled with the
 original script path. Run \code{python3 prepare_data.py} from \code{anc/}
 to restore those scripts at the paths used by the calculations.
\item The catalogs \code{data/parameters-01.json} and
 \code{data/parameters-02.json}
 map historical input paths to their JSON values. The sections of \code{data/historical.log} contain
 recorded outputs and are named by their original paths. For each item,
 \code{data/index.json} gives its path, byte offset in the corresponding
 catalog, byte length, and SHA-256 digest. The script \code{prepare_data.py}
 restores these items under \code{computation/} for use by the cited scripts.
 It also reassembles the Astronage clock certificate from the JSON tables in
 \code{data/clock0905/} and checks its published SHA-256 digest.
\item The directory \code{transcripts/} contains \code{exterior.log},
 \code{early.log}, \code{outer.log}, \code{lower.log}, \code{upper.log} and
 \code{last.log}, one transcript per group in Section~\ref{sec:c10-manifest}.
\item The entry point for the six groups is \code{replay.py}. The manifest
 \code{checksums.json} lists the SHA-256 digest of each other file in the
 ZIP, using paths relative to the ZIP root.
\end{itemize}
Some earlier records cite the separately published Astronage release. The
source material for those earlier records also has gaps. Eight checker
scripts cited there and two input logs for \code{sub54_38840_raw_audit.py}
were absent from the original calculation archive. Three historical records
(\code{247b832feaf7eb42}, \code{32fab3b739801756}, and \code{a1b073c2968bc005})
quote transcript digests that differ from the supplied bytes. The digest of
each of these three supplied logs is in \code{data/index.json}. These historical checks
are outside the six terminal groups listed below.

The transcripts are supporting output. They do not replace the interval
inequalities or the finite coverage arguments of Appendix~\ref{app:details}.

\subsection{Arithmetic conventions}\label{sec:c10-arith}

The interpreter must keep assertions enabled: the scripts state their
requirements as assertions, and \code{replay.py} stops with an error if
assertions are disabled.

The arrays of the rounded-vertex computations use NumPy with binary64 numbers
and directed rounding on each elementary operation: the result of every
addition, subtraction, multiplication and division is moved by \code{nextafter}
to the adjacent binary64 number in the outward direction. The precise rules are
recalled in Section~\ref{sec:c10-vertex}. The enclosures of logarithms and
square roots in the displayed comparisons use integer endpoints. Some optional
scripts upstream of the terminal comparisons may also use SciPy. The original
calculation archive reports that the main checks were tested with Python 3.13.18
and NumPy 2.5.4.

A trial optimizer, a trial polynomial or a spectral decomposition only proposes
a witness. Its correctness is established by the subsequent interval test,
which includes the remainder terms and all closed boundary cells.

\subsection{Manifest of the terminal comparisons}\label{sec:c10-manifest}

The terminal comparisons are divided into six groups.
\begin{center}
\begin{tabular}{@{}lp{0.66\linewidth}@{}}
\toprule
Group & Mathematical role\\
\midrule
\code{exterior} & Bounds on the second and feature deletion tiers and on the remaining receipt coefficient.\\
\code{early} & Early fitted reads, the stopped trace and the positive intercept.\\
\code{outer} & Low-rate and outer late regions, tight receiving terms, and the fitted and separated-support alternatives.\\
\code{lower} & Arbitrary forecast laws through fitted rate $0.800$.\\
\code{upper} & The fitted intervals adjacent to the final feature band.\\
\code{last} & The final feature band, with entropy, feature, count and rank prices on the same comparison.\\
\bottomrule
\end{tabular}
\end{center}
The tables printed in the transcripts and in the recorded outputs, including intermediate rows that can have negative values before their exact receiving terms are restored, are part of the proof. In
particular, a negative scalar intermediate should be read together with its
explicitly retained reserve.

\subsection{Selected directed lower bounds}\label{sec:c10-bounds}

The six groups of the manifest were replayed with assertions enabled. The tests
that exhaust the rounded high part of the lower fitted interval checked
$46{,}254{,}706$ feasible or potentially feasible vertices. The following table
records lower endpoints in the units of the individual comparisons.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Comparison & Lower endpoint\\
\midrule
Second deletion tier, unnormalized site margin & $0.0000040593$\\
Feature deletion tier, unnormalized site margin & $0.000012375161$\\
Intercept after both allowances & $0.000036441047$\\
Lower interval, compact normalized surplus & $0.000000047323$\\
Lower interval above fitted rate $0.700$, rounded objective & $0.000327532304$\\
Final feature interval, paired margin before nonnegative reserves
 & $0.000439984700$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{How to replay}\label{sec:c10-replay}

\begin{computation}
Extract the source ZIP. From its root, use the following commands to list
and run the checks of all six groups with Python~3 and NumPy.
\begin{itemize}
\item \code{cd anc}
\item \code{python3 replay.py --list all}
\item \code{python3 replay.py all}
\end{itemize}
\end{computation}

To run a cited script directly, first run \code{python3 prepare_data.py}
from \code{anc/}. The script verifies the SHA-256 digest of each restored
program and input before writing it at its original path.
On repeated runs it keeps existing local files.

The entry point \code{replay.py} takes as arguments any of the six group names
of Section~\ref{sec:c10-manifest}, or \code{all}, which is also the default.
With the option \code{--list} it only prints the numbered checks of the
selected groups. With the option \code{--case} followed by an
integer it runs only the check with that number in each selected group; for
example, \code{python3 replay.py last --case 1} runs the first check of the
group \code{last}.

Before running a check, \code{replay.py} verifies that assertions are enabled
and restores the calculation scripts and data automatically. It then runs the checks of
each selected group in order, each as a separate
process of the same interpreter, started in \code{anc/}. In the
environment of these processes the variable \code{PYTHONOPTIMIZE} is removed,
and each of \code{OPENBLAS_NUM_THREADS}, \code{OMP_NUM_THREADS} and
\code{VECLIB_MAXIMUM_THREADS} is set to \code{1}. The output of each check is
preceded by a line consisting of the group name and the number of the check in
square brackets, followed by the command. A check that ends with an error, in
particular with a failed assertion, stops the batch. When all requested checks
have ended without error, the line
\code{Requested checks completed with assertions enabled.} is printed.
A run may create derived parameter tables under \code{anc/computation/}.
To repeat a calculation from the distributed inputs, start with a fresh
extraction of the source ZIP.

\paragraph{The checks of the six groups.}
The six groups consist of $4$, $4$, $19$, $12$, $5$ and $6$ checks,
respectively. They are listed below in the order and with the numbering used by
\code{replay.py}; each line is a script in \code{computation/} followed by its
arguments, and is run by the Python interpreter. The text of the commands is
reproduced without change; in particular, decimals appear there as the scripts
read them.

\medskip\noindent Group \code{exterior}.
\begin{enumerate}[nosep,leftmargin=*]
\item \code{computation/sub53_four_state_exterior_038880.py check computation/sub53_four_state_exterior_038880_mixed.json}
\item \code{computation/sub53_mixed_adaptive_exterior_038880.py check computation/sub53_mixed_adaptive_038880_original_feature.json}
\item \code{computation/sub53_mixed_adaptive_exterior_038880.py prices}
\item \code{computation/max2_38880_literal_anchor_budget.py}
\end{enumerate}

\medskip\noindent Group \code{early}.
\begin{enumerate}[nosep,leftmargin=*]
\item \code{computation/max2_38870_mixed_budget_sensitivity.py early .38880 9.55 .014 .01746 .000072}
\item \code{computation/max2_38870_mixed_budget_sensitivity.py trace .38880 9.55 .014 .01735 .000072}
\item \code{computation/sub53_mixed_038880_high_checks.py budget}
\item \code{computation/max2_38880_mixed_total_correlation.py}
\end{enumerate}

\medskip\noindent Group \code{outer}.
\begin{enumerate}[nosep,leftmargin=*]
\item \code{computation/max2_38880_low_fit_probe.py channel low .00145 0.037 0.0}
\item \code{computation/max2_38880_low_fit_probe.py joint low .00145 0.037 0.0}
\item \code{computation/max2_38880_low_fit_probe.py fit low .00145 0.037 0.0 38840_raw_low 0 130}
\item \code{computation/max2_38880_low_fit_probe.py band low .00145 0.037 0.0 0 18}
\item \code{computation/max2_388704_outer_smaller_tail.py 512 --file sub53_mixed_038880_9.55_.001_outer_profile.json .622 .850 48 1.04 .002 .622}
\item \code{computation/max2_388704_outer_smaller_tail.py 512 --file sub53_mixed_038880_9.55_.001_outer_profile.json .850 .856 16 1.04 .002 .625}
\item \code{computation/max2_388704_outer_smaller_tail.py 512 --file sub53_mixed_038880_9.55_.001_outer_profile.json .850 .902 34 1.04 .002 .64}
\item \code{computation/max2_388704_outer_smaller_tail.py 512 --file sub53_mixed_038880_9.55_.001_outer_profile.json .902 .91324 24 1.00 .015 .64}
\item \code{computation/max2_388704_outer_smaller_tail.py 512 --file sub53_mixed_038880_9.55_.00136_outer_profile.json .850 .85225 6 1.04 .002 .622}
\item \code{computation/max2_388704_outer_smaller_tail.py 512 --file sub53_mixed_038880_9.55_.00136_outer_profile.json .856 .8595 5 1.01 .006 .625}
\item \code{computation/max2_38880_fitted_radius.py}
\item \code{computation/max2_38880_separated_rank.py}
\item \code{computation/sub53_mixed_038880_high_checks.py middle 9.55 setup}
\item \code{computation/sub53_mixed_038880_high_checks.py middle 9.55 tight-new -.007 1 2 3 4 5 6 7}
\item \code{computation/sub53_mixed_038880_high_checks.py middle 9.55 tight-new -.0018 1}
\item \code{computation/sub53_mixed_038880_high_checks.py middle 9.55 inner -.00036 1 2 3 4 5 6}
\item \code{computation/sub53_mixed_038880_high_checks.py middle 9.55 inner -.00036 7 8 9 10 11 12}
\item \code{computation/sub53_mixed_038880_high_checks.py middle 9.55 inner -.00036 13 14 15 16 17 18}
\item \code{computation/sub53_mixed_038880_high_checks.py middle 9.55 inner -.00036 19 20 21 22 23}
\end{enumerate}

\medskip\noindent Group \code{lower}.
\begin{enumerate}[nosep,leftmargin=*]
\item \code{computation/sub49_exact_count_source_calibration_038880.py}
\item \code{computation/sub49_wide_two_rate_038880.py}
\item \code{computation/sub49_hermite_038880.py}
\item \code{computation/sub49_hermite_038880.py --entropy}
\item \code{computation/sub49_hermite_038880.py --mean}
\item \code{computation/sub49_hermite_038880.py --motion}
\item \code{computation/sub49_weighted_score_038880.py --contact}
\item \code{computation/sub49_weighted_score_038880.py --compact 0 8}
\item \code{computation/sub49_weighted_score_038880.py --compact 8 16}
\item \code{computation/sub49_weighted_score_038880.py --compact 16 24}
\item \code{computation/sub49_weighted_score_038880.py --compact 24 32}
\item \code{computation/sub49_rounded_score_038880.py}
\end{enumerate}

\medskip\noindent Group \code{upper}.
\begin{enumerate}[nosep,leftmargin=*]
\item \code{computation/sub49_upper_cross_directed_038880.py --support}
\item \code{computation/sub49_upper_cross_directed_038880.py 56 0 1 2 10 11 12 13 --require}
\item \code{computation/sub49_upper_cross_directed_038880.py 84 14 15 16 17 20 21 --require}
\item \code{computation/sub49_upper_cross_directed_038880.py 105 31 32 33 --require}
\item \code{computation/sub49_upper_cross_directed_038880.py 56 4 5 6 7 8 9}
\end{enumerate}

\medskip\noindent Group \code{last}.
\begin{enumerate}[nosep,leftmargin=*]
\item \code{computation/sub49_optional_finish_038880.py --setup}
\item \code{computation/sub49_optional_finish_038880.py 63 0 1 2 3 4 5 6 7 8 9 10 11 12 13 14 15 16 17 18 20 21 --require}
\item \code{computation/sub49_optional_finish_038880.py 75 --predictor=.55,.9,.84,.6 --custom .85557 .85635 .149 .154 .305 .414 --require}
\item \code{computation/sub49_optional_finish_038880.py 92 --batch .8525,.85560,.154,.158,.280,.445,.95,.516 .85560,.85585,.154,.158,.280,.445,.95,.516 --require}
\item \code{computation/sub49_optional_finish_038880.py 92 --predictor=.4,1.2,.82,1 --exact-phi --batch .8525,.85560,.154,.158,.300,.427,-.15,.516 .85560,.85585,.154,.158,.300,.427,-.15,.516 --require}
\item \code{computation/sub49_optional_finish_038880.py 61 25 --count --require}
\end{enumerate}

\subsection{The terminal vertex routine}\label{sec:c10-vertex}

The finite exhaustion used in the last interval is carried out by the function
\code{vertices} of the script \code{computation/sub49_optional_finish_038880.py}.
It enumerates the two-, three- and four-point vertices of
Section~\ref{sec:analytic} on a grid and bounds a quadratic objective from
below at each of them. We describe what it computes. Its arguments are the
directed enclosures and signed coefficients defined in
Appendix~\ref{app:last-band}; the complete definitions of these enclosures and
of the grid are in the archived source. The notation of this subsection is
local to it.

\paragraph{Enclosures.}
An enclosure $z=[\underline z,\overline z]$ is a pair of binary64 numbers, or
of binary64 arrays of the same shape, with the operations below applied
entrywise. Write $\operatorname{dn}(t)$ and $\operatorname{up}(t)$ for the
binary64 numbers adjacent to the binary64 number $t$ below and above it; they
are computed by \code{nextafter}. The inner operations in the following
formulas are the binary64 operations. For enclosures $y$ and $z$,
\begin{align*}
 y+z&=\bigl[\operatorname{dn}(\underline y+\underline z),\
            \operatorname{up}(\overline y+\overline z)\bigr],\qquad
 y-z=\bigl[\operatorname{dn}(\underline y-\overline z),\
            \operatorname{up}(\overline y-\underline z)\bigr],\\
 y\cdot z&=\bigl[\operatorname{dn}(\min P),\ \operatorname{up}(\max P)\bigr],
 \qquad P=\{\underline y\,\underline z,\ \underline y\,\overline z,\
            \overline y\,\underline z,\ \overline y\,\overline z\},\\
 y/z&=y\cdot\bigl[\operatorname{dn}(1/\overline z),\
            \operatorname{up}(1/\underline z)\bigr],
\end{align*}
where the division asserts $\underline z>0$. A scalar interval with integer
endpoints is converted to an enclosure by dividing its endpoints by the
fixed-point scale and moving the results one step outward. These definitions
are in the script \code{computation/sub49_rounded_score_038880.py}.

Two tests are used. An enclosure $z$ is \emph{admitted} if
$\overline z\ge0$ and $\underline z\le1$, that is, if it meets $[0,1]$. An
enclosure $z$ \emph{meets} the interval between two enclosures $u$ and $v$ if
$\overline z\ge\underline u$ and $\underline z\le\overline v$. Feasibility is
tested by enclosure in this sense, so a potentially feasible vertex is always
retained.

\paragraph{Input.}
The routine receives the following enclosures.
\begin{itemize}
\item Arrays \code{x}, \code{h} and \code{f} of length $n$: the grid rates
 $x_0<\dots<x_{n-1}$, the entropies $h_j$ of $h(x_j)$ and the features
 $\chi_j$ of $\chi(x_j)$.
\item A scalar \code{m}: the prescribed mean $m$, which is the mean $m_0$ of
 Appendix~\ref{app:last-band}.
\item Scalars \code{elo}, \code{ehi}, \code{flo} and \code{fhi}: the endpoints
 $e^-,e^+$ of the closed entropy interval and the endpoints $f^-,f^+$ of the
 closed feature interval.
\item An $n\times n$ array \code{energy}, an array \code{site} of length $n$
 and a scalar \code{const}: the coefficients of the objective. For nodes
 $d_1<\dots<d_p$ with weights $w_1,\dots,w_p$ the objective is evaluated as
 \begin{equation}\label{eq:c10-1}
  \mathrm{Obj}=\mathtt{const}
   +\sum_{a=1}^{p}\bigl(\mathtt{site}_{d_a}w_a+\mathtt{energy}_{d_ad_a}w_a^2\bigr)
   +2\sum_{1\le b<a\le p}\mathtt{energy}_{d_ad_b}w_aw_b .
 \end{equation}
\end{itemize}

\paragraph{Enumeration.}
All quantities below are enclosures and all operations are those defined
above.
\begin{enumerate}[label=\textup{Step \arabic*.},ref=\arabic*,leftmargin=*]
\item\label{item:c10-position}
 \emph{Position of the mean.} Let $n_-$ be the number of nodes with
 $\overline{x}_j<\underline m$. The routine asserts
 $\underline{x}_{n_-}>\overline m$. Thus $m$ lies strictly between two
 consecutive nodes, and the outermost nodes of a vertex form a pair $(i,l)$
 with $0\le i<n_-\le l\le n-1$. The following steps are carried out for each
 such pair.
\item\label{item:c10-outer}
 \emph{Outer pair.} Compute
 \[
  w_i^0=\frac{x_l-m}{x_l-x_i},\qquad w_l^0=\frac{m-x_i}{x_l-x_i},\qquad
  e_0=w_i^0h_i+w_l^0h_l,\qquad f_0=w_i^0\chi_i+w_l^0\chi_l .
 \]
 In the notation of Section~\ref{sec:analytic} with $a=x_i$ and $b=x_l$, these
 enclose the masses $w_a^0,w_b^0$ and the chord values $\ell_h(m)$,
 $\ell_\chi(m)$. If $\underline{e_0}>\overline{e^+}$ or
 $\overline{f_0}<\underline{f^-}$, the pair is discarded: inserting mass at
 interior rates increases the entropy and decreases the feature, so no vertex
 with these outermost nodes is then feasible.
\item\label{item:c10-two}
 \emph{Two-point vertex.} If $e_0$ meets $[e^-,e^+]$ and $f_0$ meets
 $[f^-,f^+]$, evaluate \eqref{eq:c10-1} at the nodes $(i,l)$ with the weights
 $(w_i^0,w_l^0)$.
\item\label{item:c10-gaps}
 \emph{Chord gaps.} If $l=i+1$, pass to the next pair. Otherwise compute, for
 every interior node $j$ with $i<j<l$,
 \begin{gather*}
  \kappa_j=\frac{x_l-x_j}{x_l-x_i},\qquad
  \kappa'_j=\frac{x_j-x_i}{x_l-x_i},\\
  H_j=h_j-\kappa_jh_i-\kappa'_jh_l,\qquad
  F_j=\kappa_j\chi_i+\kappa'_j\chi_l-\chi_j,\qquad r_j=F_j/H_j .
 \end{gather*}
 These enclose the chord gaps $H_x$, $F_x$ and the ratio $r_x$ of
 Section~\ref{sec:analytic} at $x=x_j$. The routine asserts
 $\underline{H_j}>0$ and $\underline{F_j}>0$ for every interior node.
\item\label{item:c10-three}
 \emph{Three-point vertices.} One moment constraint is active.
 \begin{enumerate}[label=\textup{(\alph*)}]
 \item For each entropy endpoint $e_*\in\{e^-,e^+\}$ with
  $\overline{e_*}\ge\underline{e_0}$ and each interior node $j$, put
  \[
   w_j=\frac{e_*-e_0}{H_j},\qquad w_i=w_i^0-w_j\kappa_j,\qquad
   w_l=w_l^0-w_j\kappa'_j .
  \]
  If $w_i$, $w_j$ and $w_l$ are admitted and $f_0-w_jF_j$ meets $[f^-,f^+]$,
  evaluate \eqref{eq:c10-1} at the nodes $(i,j,l)$ with the weights
  $(w_i,w_j,w_l)$.
 \item For each feature endpoint $f_*\in\{f^-,f^+\}$ with
  $\underline{f_*}\le\overline{f_0}$ and each interior node $j$, put
  $w_j=(f_0-f_*)/F_j$ and define $w_i,w_l$ as in (a). If $w_i$, $w_j$ and
  $w_l$ are admitted and $e_0+w_jH_j$ meets $[e^-,e^+]$, evaluate
  \eqref{eq:c10-1} at the nodes $(i,j,l)$ with the weights $(w_i,w_j,w_l)$.
 \end{enumerate}
\item\label{item:c10-four}
 \emph{Four-point vertices.} Both moment constraints are active. The routine
 asserts $\underline{r_k-r_j}>0$ for every pair of interior nodes $j<k$. For
 each $e_*\in\{e^-,e^+\}$ and each $f_*\in\{f^-,f^+\}$ put
 \[
  E_*=e_*-e_0,\qquad F_*=f_0-f_* ,
 \]
 and skip the combination if $\overline{E_*}<0$ or $\overline{F_*}<0$. A pair
 $j<k$ passes the preliminary screen if
 \[
  \operatorname{dn}\bigl(\underline{r_j}\max(0,\underline{E_*})\bigr)
   \le\overline{F_*}
  \qquad\text{and}\qquad
  \operatorname{up}\bigl(\overline{r_k}\max(0,\overline{E_*})\bigr)
   \ge\underline{F_*} .
 \]
 This is the condition $r_jE_*\le F_*\le r_kE_*$, which is necessary for
 nonnegative interior weights, tested with outward rounding. For each pair
 that passes, the weights are those of \eqref{eq:four-weights}:
 \begin{gather*}
  w_j=\frac{r_kE_*-F_*}{(r_k-r_j)H_j},\qquad
  w_k=\frac{F_*-r_jE_*}{(r_k-r_j)H_k},\\
  w_i=w_i^0-w_j\kappa_j-w_k\kappa_k,\qquad
  w_l=w_l^0-w_j\kappa'_j-w_k\kappa'_k .
 \end{gather*}
 If all four weights are admitted, evaluate \eqref{eq:c10-1} at the nodes
 $(i,j,k,l)$ with the weights $(w_i,w_j,w_k,w_l)$.
\item\label{item:c10-eval}
 \emph{Evaluation.} Whenever \eqref{eq:c10-1} is evaluated, every weight
 enclosure $w$ is first replaced by
 $[\max(0,\underline w),\min(1,\overline w)]$. The terms of \eqref{eq:c10-1}
 are then added one by one in enclosure arithmetic, starting from
 \code{const}. The candidate is counted, and the lower endpoint
 $\underline{\mathrm{Obj}}$ is compared with the smallest lower endpoint found
 so far.
\end{enumerate}

\paragraph{Output.}
The routine returns three items. The first is the smallest lower endpoint
$\underline{\mathrm{Obj}}$ over all evaluated candidates, or $1$ if that is
smaller; the running minimum is initialized at $1$. The second is the number of
evaluated candidates. The third describes a candidate attaining the minimum, by
the lower endpoints of its rates and the midpoints of its weight enclosures; it
is used only for reporting. The calling method \code{compare} prints these
items, and under the option \code{--require} the script asserts that the first
item is positive.

\paragraph{Parameter rows.}
The same script contains the table \code{ROWS} of parameter rows reproduced in
Table~\ref{tab:c10-rows}. The column headings are the names of the arguments of
\code{compare}, which receives one row, forms from it the mean and the four
interval endpoints, and calls \code{vertices}. The pair
$[\mathtt{q0},\mathtt{q1}]$ is an interval of the fitted rate $q$, the pair
$[\mathtt{fl},\mathtt{fh}]$ is a feature band, and $(\mathtt{b},\mathtt{t})$
are the contact parameters $(b,t_+)$ of Appendix~\ref{app:last-band}. Rows are
numbered from $0$, as in the commands: the first argument of the script is the
grid parameter, and the following integers select rows. The group \code{last}
calls rows $0$ to $18$, $20$ and $21$ with grid parameter $63$ and row $25$
with grid parameter $61$; its remaining comparisons pass their parameters on
the command line.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rllllll@{}}
\toprule
Row & \code{q0} & \code{q1} & \code{fl} & \code{fh} & \code{b} & \code{t}\\
\midrule
0 & $0.844$ & $0.848$ & $0$ & $0.112$ & $0.119$ & $0.411$\\
1 & $0.848$ & $0.8525$ & $0$ & $0.112$ & $0.125$ & $0.405$\\
2 & $0.8525$ & $0.85557$ & $0$ & $0.112$ & $0.133$ & $0.400$\\
3 & $0.85557$ & $0.85635$ & $0$ & $0.112$ & $0.133$ & $0.398$\\
4 & $0.844$ & $0.848$ & $0.112$ & $0.125$ & $0.143$ & $0.428$\\
5 & $0.848$ & $0.8525$ & $0.112$ & $0.125$ & $0.140$ & $0.417$\\
6 & $0.8525$ & $0.85557$ & $0.112$ & $0.125$ & $0.142$ & $0.410$\\
7 & $0.85557$ & $0.85635$ & $0.112$ & $0.125$ & $0.142$ & $0.410$\\
8 & $0.844$ & $0.848$ & $0.125$ & $0.140$ & $0.208$ & $0.439$\\
9 & $0.848$ & $0.8525$ & $0.125$ & $0.140$ & $0.207$ & $0.430$\\
10 & $0.8525$ & $0.85557$ & $0.125$ & $0.140$ & $0.205$ & $0.422$\\
11 & $0.85557$ & $0.85635$ & $0.125$ & $0.140$ & $0.205$ & $0.422$\\
12 & $0.844$ & $0.848$ & $0.140$ & $0.149$ & $0.297$ & $0.435$\\
13 & $0.848$ & $0.8525$ & $0.140$ & $0.149$ & $0.287$ & $0.424$\\
14 & $0.8525$ & $0.85557$ & $0.140$ & $0.149$ & $0.285$ & $0.419$\\
15 & $0.85557$ & $0.85635$ & $0.140$ & $0.149$ & $0.285$ & $0.419$\\
16 & $0.844$ & $0.848$ & $0.149$ & $0.154$ & $0.304$ & $0.426$\\
17 & $0.848$ & $0.8525$ & $0.149$ & $0.154$ & $0.304$ & $0.420$\\
18 & $0.8525$ & $0.85557$ & $0.149$ & $0.154$ & $0.303$ & $0.414$\\
19 & $0.85557$ & $0.85635$ & $0.149$ & $0.154$ & $0.303$ & $0.414$\\
20 & $0.844$ & $0.848$ & $0.154$ & $0.158$ & $0.309$ & $0.435$\\
21 & $0.848$ & $0.8525$ & $0.154$ & $0.158$ & $0.314$ & $0.418$\\
22 & $0.8525$ & $0.8545$ & $0.154$ & $0.158$ & $0.318$ & $0.412$\\
23 & $0.8545$ & $0.85557$ & $0.154$ & $0.158$ & $0.310$ & $0.416$\\
24 & $0.85557$ & $0.85585$ & $0.154$ & $0.158$ & $0.310$ & $0.416$\\
25 & $0.85585$ & $0.85635$ & $0.154$ & $0.158$ & $0.310$ & $0.416$\\
\bottomrule
\end{tabular}
\caption{The parameter rows \code{ROWS} of
\code{computation/sub49_optional_finish_038880.py}.}\label{tab:c10-rows}
\end{table}

\subsection{List of supplementary records}\label{app:records}

Look up each identifier in the \code{records} object of
\code{anc/proof/records.json}. The named file in that directory contains
the complete statement, proof, and cited identifiers under the same key.

\begin{center}\footnotesize
\begin{tabular}[t]{@{}lll@{}}\toprule
No. & Identifier & Cited in\\\midrule
\hypertarget{rec:197e50a5e76a59c0}{S1} & \texttt{197e50a5e76a59c0} & \ref{app:exact-receipt}\\
\hypertarget{rec:3af70b561935669b}{S2} & \texttt{3af70b561935669b} & \ref{app:exact-receipt}\\
\hypertarget{rec:e5ab67859117e4ab}{S3} & \texttt{e5ab67859117e4ab} & \ref{app:full-exterior}, \ref{app:max-first}, \ref{app:outer-domain}, \ref{app:very-low}\\
\hypertarget{rec:9fbf034490260c4d}{S4} & \texttt{9fbf034490260c4d} & \ref{app:full-exterior}\\
\hypertarget{rec:94ac32dd4d325635}{S5} & \texttt{94ac32dd4d325635} & \ref{app:full-exterior}, \ref{app:exterior-reassembly}\\
\hypertarget{rec:9cf2ef61bccf261d}{S6} & \texttt{9cf2ef61bccf261d} & \ref{app:full-exterior}, \ref{app:outer-domain}\\
\hypertarget{rec:96ddf1f74717d7f7}{S7} & \texttt{96ddf1f74717d7f7} & \ref{app:full-exterior}, \ref{app:very-low}, \ref{app:product-defect}, \ref{app:lower-bands}\\
\hypertarget{rec:65788b31efa44571}{S8} & \texttt{65788b31efa44571} & \ref{app:full-exterior}, \ref{app:max-first}, \ref{app:product-defect}\\
\hypertarget{rec:c21ce954db3834f5}{S9} & \texttt{c21ce954db3834f5} & \ref{app:full-exterior}\\
\hypertarget{rec:3cebc45c19022ec0}{S10} & \texttt{3cebc45c19022ec0} & \ref{app:full-exterior}\\
\hypertarget{rec:37879e3cd2c812d6}{S11} & \texttt{37879e3cd2c812d6} & \ref{app:full-exterior}\\
\hypertarget{rec:57c347e0d7243c88}{S12} & \texttt{57c347e0d7243c88} & \ref{app:full-exterior}\\
\hypertarget{rec:76100a9c505644df}{S13} & \texttt{76100a9c505644df} & \ref{app:full-exterior}\\
\hypertarget{rec:49a8652993727c8f}{S14} & \texttt{49a8652993727c8f} & \ref{app:full-exterior}, \ref{app:very-low}\\
\hypertarget{rec:7c9abda048a8f406}{S15} & \texttt{7c9abda048a8f406} & \ref{app:full-exterior}\\
\hypertarget{rec:90d4abc9c62df523}{S16} & \texttt{90d4abc9c62df523} & \ref{app:full-exterior}\\
\hypertarget{rec:5d445cdfc89fc606}{S17} & \texttt{5d445cdfc89fc606} & \ref{app:max-first}, \ref{app:exterior-reassembly}, \ref{app:inner-band}, \ref{app:lower-bands}\\
\hypertarget{rec:c7f54d39f52fc926}{S18} & \texttt{c7f54d39f52fc926} & \ref{app:max-first}, \ref{app:exterior-reassembly}, \ref{app:product-defect}, \ref{app:lower-bands}\\
\hypertarget{rec:a1e6651d3d0763bd}{S19} & \texttt{a1e6651d3d0763bd} & \ref{app:max-first}\\
\hypertarget{rec:5b56a02ef4cb5c21}{S20} & \texttt{5b56a02ef4cb5c21} & \ref{app:max-first}\\
\bottomrule\end{tabular}\qquad
\begin{tabular}[t]{@{}lll@{}}\toprule
No. & Identifier & Cited in\\\midrule
\hypertarget{rec:4342b4591f820d89}{S21} & \texttt{4342b4591f820d89} & \ref{app:max-first}\\
\hypertarget{rec:adc8acd7e3660a36}{S22} & \texttt{adc8acd7e3660a36} & \ref{app:exterior-reassembly}\\
\hypertarget{rec:33e24e5cc16469b3}{S23} & \texttt{33e24e5cc16469b3} & \ref{app:exterior-reassembly}\\
\hypertarget{rec:19c769c5a02dd719}{S24} & \texttt{19c769c5a02dd719} & \ref{app:exterior-reassembly}\\
\hypertarget{rec:ce83d723af6ef425}{S25} & \texttt{ce83d723af6ef425} & \ref{app:exterior-reassembly}\\
\hypertarget{rec:551e6481e090b404}{S26} & \texttt{551e6481e090b404} & \ref{app:outer-domain}, \ref{app:very-low}, \ref{app:separated-law}, \ref{app:inner-band}, \ref{app:adjacent-bands}, \ref{app:last-band}\\
\hypertarget{rec:384a04efca96a307}{S27} & \texttt{384a04efca96a307} & \ref{app:outer-domain}\\
\hypertarget{rec:a063ba0d0b14cc2f}{S28} & \texttt{a063ba0d0b14cc2f} & \ref{app:outer-domain}\\
\hypertarget{rec:242106edc16e98a7}{S29} & \texttt{242106edc16e98a7} & \ref{app:outer-domain}\\
\hypertarget{rec:b615ad847f75685c}{S30} & \texttt{b615ad847f75685c} & \ref{app:outer-domain}\\
\hypertarget{rec:b218523cf7f889a8}{S31} & \texttt{b218523cf7f889a8} & \ref{app:outer-domain}, \ref{app:separated-law}, \ref{app:inner-band}\\
\hypertarget{rec:9b347c5eb991cf24}{S32} & \texttt{9b347c5eb991cf24} & \ref{app:very-low}\\
\hypertarget{rec:e4e43983b8c9eca6}{S33} & \texttt{e4e43983b8c9eca6} & \ref{app:very-low}\\
\hypertarget{rec:d2c6346d3e14dfbc}{S34} & \texttt{d2c6346d3e14dfbc} & \ref{app:very-low}\\
\hypertarget{rec:90adf00be8c4e207}{S35} & \texttt{90adf00be8c4e207} & \ref{app:product-defect}\\
\hypertarget{rec:f2728246056eebff}{S36} & \texttt{f2728246056eebff} & \ref{app:product-defect}, \ref{app:separated-law}, \ref{app:inner-band}, \ref{app:lower-bands}, \ref{app:adjacent-bands}\\
\hypertarget{rec:b2047026324a8951}{S37} & \texttt{b2047026324a8951} & \ref{app:product-defect}\\
\hypertarget{rec:3ae47d8df89ebab1}{S38} & \texttt{3ae47d8df89ebab1} & \ref{app:product-defect}, \ref{app:separated-law}, \ref{app:inner-band}, \ref{app:lower-bands}, \ref{app:adjacent-bands}\\
\hypertarget{rec:ef9395c4a47ae9eb}{S39} & \texttt{ef9395c4a47ae9eb} & \ref{app:product-defect}, \ref{app:separated-law}\\
\hypertarget{rec:e4e3eeea57013edc}{S40} & \texttt{e4e3eeea57013edc} & \ref{app:last-band}\\
\bottomrule\end{tabular}
\end{center}

\end{document}